\documentclass[11pt,a4paper,twoside]{article}
\usepackage[inner=26mm,outer=26mm,top=28mm,bottom=32mm,
  headheight=22pt,headsep=22pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,fancyhdr,graphicx}
\usepackage{enumitem,titlesec,tikz,needspace}
\definecolor{ink}{HTML}{183653}
\definecolor{bodytext}{HTML}{172432}
\definecolor{sea}{HTML}{006B61}
\definecolor{ruleblue}{HTML}{8299A8}
\definecolor{slate}{HTML}{354A5D}
\definecolor{pale}{HTML}{ECF4F3}
\usepackage[unicode,colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea,
 linktoc=all,bookmarksnumbered=true,bookmarksopen=false,pdfdisplaydoctitle=true,
 pdftitle={Counterexamples in General Relativity},
 pdfauthor={Adam Henriksson},
 pdfsubject={Limits of the Hoop Conjecture for Black-Hole Formation}]{hyperref}
\usepackage{bookmark}
\font\headtitlefont=rm-lmssbx10 at 20.12bp
\font\headsubtitlefont=rm-lmss10 at 16.19bp
\def\titleface#1\par{\raisebox{0pt}[14.49414pt][4.57709pt]{\headtitlefont#1}\par}
\def\subtitleface#1\par{\raisebox{0pt}[11.1928pt][3.55325pt]{\headsubtitlefont#1}\par}
\setlist{itemsep=2.5pt,topsep=5pt,leftmargin=1.8em}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{8pt plus 2pt minus 1pt}%
  {\normalfont}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\ud}{\,\mathrm d}
\newcommand{\calE}{\mathcal E}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\topic}[1]{\par\addvspace{9pt}\noindent{\color{ink}\bfseries #1.}\enspace\ignorespaces}
\newcommand{\runningtitle}{Limits of the Hoop Conjecture for Black-Hole Formation}
\let\plainrule\headrule
\renewcommand{\headrule}{{\color{ruleblue}\plainrule}}
\fancypagestyle{first}{\fancyhf{}%
  \fancyfoot[C]{\small\sffamily\color{sea}\thepage}}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\thesection.}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.55em}{}
\titleformat{\subsubsection}[runin]{\normalsize\bfseries\color{ink}}{\thesubsubsection.}{.55em}{}[.]
\titleformat{\paragraph}[runin]{\normalsize\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{18pt plus 3pt minus 3pt}{9pt}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\paragraph}{0pt}{8pt plus 2pt minus 1pt}{.45em}
\allowdisplaybreaks[2]
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{6\baselineskip}}
\newcommand{\resultspace}[1]{\AddToHook{env/#1/before}{\par\Needspace{5\baselineskip}}}
\resultspace{theorem}\resultspace{proposition}\resultspace{lemma}
\resultspace{definition}\resultspace{remark}\resultspace{corollary}
\begin{document}
\color{bodytext}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 4pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 4pt}
\thispagestyle{first}
\begingroup\centering
\vspace*{-5pt}
{\color{ink}\titleface Counterexamples in General Relativity\par}
\vspace{5bp}
{\color{ink}\subtitleface Limits of the Hoop Conjecture for Black-Hole Formation\par}
\vspace{14pt}
{\large\color{ink}Adam Henriksson\par}
\vspace{2.2pt}
{\small\sffamily\color{sea}Revised 2 January 2027\par}
\endgroup
\vspace{20pt}
\noindent{\bfseries\color{ink}Abstract.}\enspace
Even for a spherical cloud of dust, the relation between its size
and the formation of a black hole depends on the choice of spacelike
slice. Let $M$ be the ADM mass and measure the circumference of an
enclosing sphere by twice its intrinsic diameter. For each $D>0$ we
construct a solution in which all the dust enters a black hole,
although the infimum of the circumferences over all enclosing spheres
on all global maximal Cauchy slices at rest at infinity exceeds $DM$.
In a fixed expanding solution every event can send a signal to future
null infinity, yet we can make the circumference arbitrarily small
by changing the slice only in vacuum.

A material hoop takes time to turn. In the collapsing solution the
infimum of the proper circumferences of the rigid turns considered
here is $4\pi M$, and no turn attains it. In a separate example a
rigid circular hoop turns in vacuum around a contracting triaxial
body. Its circumference exceeds $4\pi M$ but is less than $4\pi$
times either the Brown--York energy or the Liu--Yau mass of the
sphere it sweeps out. Every event remains visible.

We present a \mbox{computer-assisted} proof.
Lean verifies Theorems~\ref{thm:unified} and~\ref{thm:out}.
For Theorem~\ref{thm:incoming}, the formal proof covers the initial
data, transport and uniqueness under the stated hypotheses.
The argument for existence and decay of the coupled Einstein--Vlasov
solution is given only on paper, as are the proofs in
Sections~\ref{sec:turn}--\ref{sec:pair-extension}.
The results have not been independently reviewed.

% File: introduction
\section{Introduction}\label{sec:introduction}

A round sphere of areal radius $2M$ has great circles of length $4\pi M$.
Thorne's hoop conjecture~\cite{thorne} relates the formation of a
black hole to the compression of a mass $M$ within a circumference
of roughly $4\pi M$ in every direction. We take $G=c=1$.
Even for a ball of dust, measuring its circumference requires a
choice of which events on the boundary to regard as simultaneous.

To see why this matters, consider a spacelike graph $t=f(x)$ in flat
spacetime. The length of a curve $x(s)$ on the graph is
\[
  \int\sqrt{|x'(s)|^2-\bigl((f\circ x)'(s)\bigr)^2}\,\ud s .
\]
It can be small along a long arc if the graph is nearly null in the
direction of the arc. Wald~\cite[Section~4]{wald} pointed out the
difficulty this poses for the hoop conjecture. Senovilla~\cite[p.~1]{senovilla}
discussed restricting the choice of slice. We examine what happens
both with and without such a restriction.

We use the ADM mass~\cite{adm} of the isolated system in its rest frame.
Let $F$ be a smooth sphere bounding a compact region that contains
all the matter on a spacelike Cauchy slice $\Sigma$. Following
Flanagan~\cite[eq.~(2.2)]{flanagan}, write
\[
 C_2(F)=2\sup_{x,y\in F}d_F(x,y),
\]
where the paths used to calculate $d_F$ must stay on $F$. For a round
sphere of radius $R$ this gives $2\pi R$. For a second
measure of circumference choose a diffeomorphism from the unit
sphere to $F$. Take the supremum of the lengths of the images of
all plane sections of the unit sphere, then the infimum over
diffeomorphisms. On the round sphere the answer is again $2\pi R$.
Indeed, a great circle through the preimages of two antipodal
points gives two arcs of length at least $\pi R$ each.

We say an event is visible if it can send a signal to the specified
future null infinity. The black region consists of all other events,
and its boundary is the event horizon.

\topic{A necessary condition}
Must a black hole be accompanied by a small enclosing surface on
some maximal Cauchy slice? A maximal slice has zero mean curvature.
We require it to approach a constant Schwarzschild time at infinity,
with the falloff in Section~\ref{sec:delayed}. In the collapsing solution
of Theorem~\ref{thm:unified} a small fraction of the final mass suffices
to confine the outgoing null front from the central singularity.
The remaining shells fall in so much later that the edge of the body
is still far out on every such slice. For any proposed $D>0$ we can
arrange that
\[
                 \inf_{\Sigma}\inf_F C_2(F)>DM .
\]
There is nevertheless a later Cauchy slice on which a round trapped
sphere of areal radius less than $2M$ encloses all the dust. In particular, this
later slice cannot be maximal with the prescribed end if $D\ge4\pi$.

\topic{A sufficient condition}
If we may choose the slice freely, does $C_2(F)<4\pi M$ on one slice
imply that a black hole forms? In Theorem~\ref{thm:out} the infimum is
zero and the black region is empty. The matter is expanding. We vary
the slice only in the vacuum outside it. One can even choose a single
diffeomorphism of the unit sphere onto $F$ under which the images of
\emph{all} plane sections are short. Section~\ref{sec:fixed} shows
what changes when this map is fixed in advance.

Both questions concern a surface enclosing the matter. Our
examples do not test the bound proposed by Gibbons~\cite{gibbons}
for the Birkhoff invariant of an outermost apparent horizon or
the criterion of Schoen and Yau~\cite{sy} for a trapped or
anti-trapped surface in terms of energy density, momentum density
and the size of a region.

Our dust constructions extend~\cite{dust} and use the spherical
solutions of Lema\^{i}tre, Tolman and Bondi~\cite{lemaitre,tolman,bondi}.
Sections~\ref{sec:incoming} and~\ref{sec:wave} treat a contracting
triaxial gas by a small-data argument. We also consider measurements
through each material event and the geometry of the slices at all
times. In Theorems~\ref{thm:histories} and~\ref{thm:long}, based
on~\cite{spatial}, the first and second fundamental forms agree
throughout two histories. Only one has a black region.

\topic{A material hoop}
Following Ames, Andr\'easson and Rinne~\cite[p.~2]{aar}, consider a
hoop turned about a diameter. Each point must move on a timelike
curve and each small piece must keep its length in its own rest
frame. In Sections~\ref{sec:neutral-body} and~\ref{sec:localmass} a
ring of circumference $9\pi/2$ turns around a neutral body of ADM
mass one. The Brown--York energy and Liu--Yau mass of the sphere
are both $3/2$. Changing the mass alone reverses the inequality.

In Theorem~\ref{thm:age} a different choice of clocks shortens the
geodesic chords through the centre of an isolated gas while every
enclosing surface still has large area. In
Theorem~\ref{thm:isolated-gas} the circumference of a rigid hoop
around all the particles lies between $4\pi$ times the ADM mass
and $4\pi$ times the integrated matter energy.
Section~\ref{sec:scope} specifies which results are proved formally.

We use signature $(-,+,+,+)$ and $G_{ab}=8\pi T_{ab}$. The mass
and coordinate normalizations are specified separately for each
solution.
% File: contents
\clearpage
\pdfbookmark[1]{Contents}{contents}
\begingroup
\noindent{\Large\sffamily\bfseries\color{ink}Contents}\par
\newcommand{\guidegroup}[1]{\par\vspace{8pt}\noindent{\bfseries\color{ink}#1}\par\vspace{2pt}}
\newcommand{\guideentry}[1]{\noindent
  \hyperref[#1]{\makebox[1.9em][r]{\sffamily\ref*{#1}}\hspace{.9em}%
  {\color{bodytext}\nameref*{#1}}\hfill\sffamily\pageref*{#1}}\par}
\small\setlength{\baselineskip}{13.5pt}
\guidegroup{Spacelike slices and enclosing surfaces}
\guideentry{sec:introduction}
\guideentry{sec:delayed}
\guideentry{sec:question}
\guideentry{sec:out}
\guideentry{sec:outend}
\guideentry{sec:short}
\guideentry{sec:fixed}
\guideentry{sec:incoming}
\guideentry{sec:wave}
\guideentry{sec:time-symmetric}
\guidegroup{Measurements through a material event}
\guideentry{sec:statement}
\guideentry{sec:dust}
\guideentry{sec:dust-2}
\guideentry{sec:affine}
\guideentry{sec:slices}
\guideentry{sec:extension}
\guideentry{sec:particles}
\guideentry{sec:free}
\guideentry{sec:axis}
\guidegroup{What the geometry of the slices determines}
\guideentry{sec:histories}
\guideentry{sec:histories-2}
\guideentry{sec:round-complete}
\guideentry{sec:matched}
\guideentry{sec:long}
\guideentry{sec:leaf}
\guidegroup{Rigid hoops, contracting bodies and nonround horizons}
\guideentry{sec:turn}
\guideentry{sec:charged}
\guideentry{sec:neutral-body}
\guideentry{sec:localmass}
\guideentry{sec:long-core}
\guideentry{sec:gas}
\guideentry{sec:clocks}
\guideentry{sec:isolated-gas}
\guideentry{sec:pair-extension}
\guidegroup{Conclusions and verification}
\guideentry{sec:measurement-choice}
\guideentry{sec:scope}
\noindent\hyperref[sec:references]{\hspace*{2.8em}{\color{bodytext}References}\hfill\sffamily\pageref*{sec:references}}\par
\endgroup
\clearpage
% File: delayed
\section{Delayed collapse on maximal slices}\label{sec:delayed}

Flanagan~\cite[p.~28]{flanagan} suggested restricting the
measurements to maximal slices. We require zero mean curvature on
the entire Cauchy slice and impose a rest condition at infinity.
For maximal slicing in dust collapse see Eardley and Smarr~\cite{es}.
In spherical symmetry the estimate of Iriondo, Malec and
\'O~Murchadha~\cite[Section~VIII, eq.~(56)]{imo} gives $R\ge m_H$
on a regular maximal slice, where $R$ is the areal radius and
$m_H$ the Hawking mass. We shall make the ratio of the edge radius
to the ADM mass arbitrarily large, uniformly over the allowed slices.
We write $M_*$ for the prescribed ADM mass, since we rescale the
solution at the end of the construction.

\begin{theorem}[Delayed accretion]
\label{thm:unified}
Fix an ADM mass $M_*>0$, a number $D>0$ and a fraction
$0<\alpha\le 1$. There is a smooth spherical Einstein--dust
development of mass $M_*$ with an entirely visible rest-frame
maximal Cauchy slice. Every dust worldline crosses the event
horizon. A later spacelike Cauchy slice contains a round apparent
horizon and a strictly trapped sphere enclosing all the matter.

There are finite numbers $P,P_\alpha>D M_*$ such that the following
hold on \emph{every} rest-frame global maximal Cauchy slice. Take
any smooth compact region $U$ with embedded spherical boundary
$F$. Put
\[
 C_{\min}(F)=\min\{2\diam F,\sqrt{\pi |F|}\},
\]
where the diameter is intrinsic and $|F|$ is the induced area.
Let $L(F)$ be the supremum of $2\pi r$ over all round spheres
of radius $r$ admitting a short map of nonzero degree from $F$.
A short map is a continuous map of Lipschitz constant at most one.
\begin{enumerate}
\item If $U$ encloses all the matter, then $C(F)\ge P$ whenever
$C(F)\ge L(F)$ or $C(F)\ge C_{\min}(F)$. This includes the free
sweep width.
\item If the Kodama charge, the energy measured by the unit normal
or the rest mass in $U$ reaches $\alpha M_*$, then $C(F)\ge P_\alpha$
whenever $C(F)\ge C_{\min}(F)$. It suffices that a measurable
collection of particles enclosed by $U$ reaches that threshold.
\item Let $m$ be any positive mass bounded above by the maximum
of four quantities, the three integrals in part~2 and the spacetime
Hawking mass of $F$.
We may also impose the cap $m\le M_*$. Whenever $C(F)\ge C_{\min}(F)$,
\[
                 C(F)\ge 30.4\,m>30\,m>8\pi m.
\]
On every concentric sphere of positive area radius $R$ the
Misner--Sharp mass~\cite{ms} satisfies $R>12.3\,m_{\rm MS}$.
\end{enumerate}
The causal, regularity and end conventions are specified below.
\end{theorem}

We use the construction of Theorem~4 of \cite{dust}. A small part
of the mass suffices to confine an outgoing light ray from the
centre. Most of the mass arrives after a long delay. The delay
forces the edge of the body to have large area radius on every
admissible maximal section, even though all the matter eventually
falls into the black hole. We first compute the infimum for the
whole body. Section~\ref{sec:four} gives the local estimates
needed to complete the proof.

\subsection{The maximal-slice necessity test}

Consider first the measurement $C_2(F)=2\diam F$. If a black hole
forms, must some maximal slice at rest admit an enclosure of all
the matter with $C_2\le D M_*$? The answer is negative even if
we ask only for this bound on the infimum over slices and enclosures.

On an arbitrary frontier we take intrinsic distance to be the
infimum of lengths of finite joins of arcs in the frontier.
An arc on $[0,1]$ is continuous, differentiable on the open
interval and has a continuous length primitive whose derivative
there is the metric speed. Its length is the increment of that
primitive. We allow reversals and give points with no such
connection distance $+\infty$.

\begin{theorem}[The diameter test]\label{thm:main-max}
For every $M_*,D>0$ and $0<\alpha\le1$ there is a smooth
spherical Einstein--dust model of ADM mass $M_*$ with zero ADM
momentum. A maximal Cauchy slice is entirely visible, every
material worldline crosses the event horizon, and a later
smooth spacelike Cauchy slice contains a strictly future-trapped
sphere enclosing the body. The model has the null end, past
completeness and extension properties specified below.

Let $\mathcal L$ be the class of maximal sections specified below.
For $\Sigma\in\mathcal L$ write $r_b(\Sigma)$ for the physical
area radius of the material edge. In polar coordinates let $Q$
range over compact sets containing $[0,r_b(\Sigma)]\times S^2$.
Use only the positive-radius part of $\partial Q$, with its
induced length distance. Then
\[
  D M_* < \inf_{\Sigma\in\mathcal L}\,\inf_Q C_2(\partial Q)
        = \inf_{\Sigma\in\mathcal L} 2\pi r_b(\Sigma) < \infty .
\]
The strict lower bound holds also for the based sweep, the free
sweeps with the topological conditions below and the short-map
measurements. It also holds for any measurement which dominates
one of them or $C_2$ on each boundary.
On rotationally invariant boundaries it holds for the supremum of
the lengths of the parallels. The same model satisfies the
fractional and local mass bounds of Theorem~\ref{thm:unified}.
\end{theorem}

We use two descriptions of sections in $\mathcal L$. We include
the explicit maximal disks with their exterior ends, one for each
negative central time. We also include every maximal Cauchy section
given in a smooth spacetime chart along $\{0\}\times\R^3$, with
proper projection at the end onto the exterior spatial coordinates
and Schwarzschild time $t=T(x)$ there, where
$|x|\|DT(x)\|\to0$ as $|x|\to\infty$.

For the intrinsic formulation, call a Cauchy set $\Sigma$ a
rest-frame maximal section if it has smooth local spacelike
parametrizations, the divergence of its local unit normal vanishes
on the surface, and the end is a Schwarzschild time graph
$t=t_\infty+o(1)$ with $Dt=o(1/r)$. The limiting time is arbitrary.
We prove below that every such set belongs to $\mathcal L$.
Neither a global parametrization nor rotational symmetry is
assumed.

On such a section take any compact $U\subset\Sigma$ containing
the material part. Measure its relative boundary with the physical
metric, pulled back by the inverse of the Cartesian areal projection
$Y|_\Sigma$. Put $C_{\min}=\min(C_2,C_A)$, using the definition of
$C_A$ by covers given below. Then
\[
  D M_* < \inf_{\Sigma,U} C_{\min}
      = \inf_{\substack{\Sigma,U\\\partial U\ {\rm smooth}}} C_{\min}
      = \inf_\Sigma 2\pi r_b(\Sigma)<\infty .
\]
On each fixed slice the intersection with the closed material
world tube is a minimizer. Its boundary is a smooth round sphere.
Thus we obtain the same infimum if we require smooth spherical
boundaries. We make no assertion about attainment of the infimum
over the slices.

For a general compact frontier $F$ we use its subspace topology
for continuity and its intrinsic distance for lengths and Lipschitz
bounds. Cohomology means Alexander--Spanier cohomology with
integer coefficients. These conventions apply even when $F$ is
not a manifold. A free sweep is a continuous map $S^2\to F$.
Its loops are the images of the parametrized latitudes, with
constant loops at the poles. Its width is the supremum of their
lengths, computed by partitions in the intrinsic distance. We
take an infimum over an empty class of sweeps to be $+\infty$.

\begin{theorem}[Whole-body measurements]
The preceding infimum is unchanged if we use any of the following
measurements, either for compact enclosures or for enclosures with
smooth boundary.
\begin{enumerate}
\item The supremum of $2\pi r$ for short maps to a round sphere of
radius $r$ whose pullback $H^2(S^2)\to H^2(F)$ is injective.
\item The infimum of the widths of sweeps for which the map
$S^2\to F$ induces an injection $H^2(F)\to H^2(S^2)$.
\item On topologically spherical boundaries, the infimum of the
widths of noncontractible sweeps.
\end{enumerate}
On spherical boundaries the first two conditions both amount to
nonzero integer degree. For each enclosure we may independently
choose a measurement at least as large as the first one or as
$C_{\min}$. The infimum over any family of enclosures still exceeds
$D M_*$. It equals the displayed infimum if the family includes
every round material section and the chosen measurement there is
at most the round circumference.
\end{theorem}

\begin{proof}
Angular projection onto the round sphere of radius $r_b(\Sigma)$
is short and induces an injection on second cohomology, as we show
below. Its composite with any sweep in the second class is therefore
noncontractible. The same holds for the third class by the
composition property for noncontractible maps of two-spheres.
More generally, on any frontier we may use the class of sweeps
whose angular composite is noncontractible. Some loop in this
composite must contain antipodal points. Otherwise
each loop contracts to its point of longitude zero by the shorter
great-circle arcs, continuously in latitude. The sweep would then
factor up to homotopy through an interval. The two arcs between
antipodal points give the lower bound $2\pi r_b(\Sigma)$ for the
width. For the sweeps in items~2 and~3 the argument works with
any short map in item~1, so their widths also bound the first
measurement from above.

On the round material boundary the radial parametrization is a
homeomorphism. Its latitude at parameter $t\in[0,1]$ has speed
$2\pi r_b(\Sigma)|\sin(\pi t)|$ when traversed in unit time.
Summing the distance estimates over arbitrary partitions gives the
upper bound $2\pi r_b(\Sigma)$, including at the poles. This proves
sharpness for all three measurements and gives the asserted infima.
\end{proof}

The diameter argument also applies to covering sweeps with a
base point or prescribed direction, as specified below. For any
continuous surjective marking $S^2\to F$, two points of $F$ have
preimages on some great circle. Its two arcs each have length at
least the intrinsic distance of the two points after mapping.
Thus the supremum of the marked great-circle lengths is at least
$2\diam F$. In particular, on an intrinsically round enclosure
every ordinary great circle has this length. For a general marking
the conclusion concerns the supremum over directions for a
\emph{single} marking. No motion of a rigid hoop through spacetime
is assumed.

For a rotational marking, suppose a symmetry pairs opposite
meridian arcs. The two arcs have equal length. Join any two
points first by way of one pole and then by way of the other.
The sum of the two path lengths is at most the supremum of the
closed meridian lengths. Thus the larger of this supremum and the
supremum of the parallel lengths also bounds twice the diameter.

We may require the enclosure to contain a neighbourhood of the
entire material section. For these strict enclosures the infima
for twice the diameter, area circumference, short maps and free
sweeps still coincide. Indeed a closed ball of radius
$r>r_b(\Sigma)$ in physical areal coordinates has smooth spherical
boundary. Its angular metric is the round one, and the same round
upper estimates hold for each of the four measurements. Let $r$
decrease to $r_b(\Sigma)$ and then take the infimum over sections.
The same argument applies to any measurement with the stated
lower bound and the round normalization.

Requiring rectifiable loops in the integer-degree definition of
free sweep width removes only sweeps of infinite width. For marked
circles one may take all plane sections of the unit sphere under
one smooth embedding, since these include its great circles.
For a based sweep all the loops pass through a fixed point and
together cover the boundary. One may restrict the families
separately at each base point. If a direction is prescribed,
take the supremum of the loop lengths in each family, then
the infimum over families for that point and direction.
Finally take the supremum over the
directions and the base points. The set of directions must be
nonempty at each point. On a smooth surface, for instance, one
may prescribe the oriented initial tangent of each regular loop.

Taking $\alpha=1$ already rules out a universal positive
coefficient for the diameter test. The order of the quantifiers
matters. We construct the spacetime \emph{after} fixing $D$.

\subsection{The radial construction}

As in Section~16 of \cite{dust}, we first choose units adapted to
the inner shells. Write $M$ for the final mass in these units,
$a$ for the outward comoving label, and $b$ for the label of the
material edge. We first compare the radii on all maximal graphs.

\begin{theorem}[Radial comparison]\label{thm:delay}
Given $D>0$ and $0<\alpha\le1$, there exist finite $K,M,T$, a smooth
mass profile $m$ and comoving dust fields on the positive-label region
$t\le g(a)$ with the following properties. The integral of $m'$ from
the centre to $b$ is $M$. The matter density is positive for
$0<a<b$ and vanishes for $a\ge b$. The mixed Einstein equations hold
in the regular polar charts. There is a vacuum event with $a>b$
and $t<g(a)$ at which both future radial null derivatives of the
area radius are negative.

There is a label $L<b$ such that $m(L)<e^{60}+1<\alpha M/4$.
Every regular solution of the radial maximal equations below has
strictly increasing area radius and satisfies
\[
 R(a)>12.3\,m(a)\quad(0<a\le b),\qquad
 R(a)>0.8T>DM\quad(L\le a\le b).
\]
The bound $R>DM$ on $[L,b]$ applies also to the comoving part
of any maximal section satisfying the chart and end conditions
above.
\end{theorem}

We can construct the dust and prove these estimates before
establishing the existence of a maximal Cauchy slice. To prove
black-hole formation we must also follow causal curves to the
null end. The trapped sphere by itself does not give that
conclusion.

\subsection{Constructing the long delay}\label{sec:delay-construction}

Choose $M,T,K$ so that
\[
 \begin{gathered}
 4(e^{60}+1)<\alpha M,\qquad T>10^6 M,\qquad
 \alpha T>10(D+1)M,\\
 K\ge10001,\qquad K^2\ge10^5(1+M).
 \end{gathered}
\]
Let $\chi$ be the smooth step from zero to one on $[0,1]$ in
Section~\ref{sec:dust}. Put
\[
 k(a)=(a-1)\chi(2a-3),\qquad \Gamma(a)=\sqrt{1+k(a)^2},
 \qquad q(a,r)=\sqrt{k(a)^2+2m(a)/r}.
\]
We usually suppress the label $a$ in $q$. Let $t=g(a)$ be the outgoing null
front from the central singularity, and put $S=R(a,g(a))$ and
$A=\partial_aR(a,g(a))$, with the partial derivative taken at
fixed $t$. The front equations are
\[
 g'=\frac{A}{\Gamma},\qquad S'=A\left(1-\frac{q(S)}{\Gamma}\right).
\]
The front bounds the comoving chart in the future. The event
horizon will meet each dust line earlier.

Put $a_*=K+1$. Up to $a=a_*-0.01$ we use the central solution
and continuation of $A$ in Section~\ref{sec:dust}, with the
present value of $K$. Only the inner part of that construction
is needed here. In particular $m=K^{-6}a^3$ there, $k=0$ near the centre, and
$R=a(a^2-\nu t)^{2/3}$ for $a\le 1$, where
$\nu=\tfrac32\sqrt{2K^{-6}}$. The outgoing solution starts at
$g(0)=0$. For $a\ge 2$ we have $k=a-1$.
On $[a_*-0.01,a_*-0.005]$ interpolate $A$ smoothly to $\Gamma^2$
and the cubic mass to $0.0009+0.0675(a-a_*)$. The two
interpolations use the same increasing step. The mass derivative stays positive
since the affine profile lies above the cubic one throughout
the transition. At its start $S$ lies in $[0.99,1.08]$.
Indeed $S(1)=(1-\nu g(1))^{2/3}$, $0\le g(1)\le2$ and the
integral of $A$ from $1$ to the start is at most $0.03$.
Over these labels $0<S'\le A$ because $2m$ stays below $S(1)$.
Here $0<A/\Gamma^2\le1$ and $0<m\le0.001$, so $0<S'\le1$
until $a_*$. For $s=a-a_*\ge0$ within the matter, $k=K+s$ and
\[
 S'=\frac{1-2m/S}{1+q(S)/\Gamma}.
\]
Initially $0.99\le S\le1.1$. As long as $S>2m$, the denominator
gives $S'\le0.50001(1-2m/S)$. The inequality
$(S-4m)^2\ge0$ then yields
\[
 \frac{S'}S\le\frac{0.50001}{8m}
 <\frac{17}{18}\frac{0.0675}{m}.
\]
While $m'=0.0675$, the function $\log S-\tfrac{17}{18}\log m$
decreases. If $m$ reaches one before contact, the bound
$S'\le0.50001$ gives $S<9$ there. At $m=e^{60}$ we would
therefore have $S<9e^{60\cdot17/18}<2e^{60}$. Hence the first
contact $S=2m$ occurs by mass $e^{60}$. This coarse bound suffices
for the choice of parameters. For the Hawking mass estimate we
will need the sharper comparison used in \cite{dust} to obtain
the bound $6000$.

At first contact $s=C$ we decrease $m'$ smoothly over a length
$\epsilon=e^{-10(T+1)}$ to the constant rate $\epsilon$. For
$C\le s\le C+T$ the extra mass is at most $\epsilon(T+1)$.
As long as $S\ge0.9$, the difference $\Delta=2m-S$ satisfies
\[
 \Delta'=2m'+\frac{\Delta}{S(1+q(S)/\Gamma)},\qquad
 0\le\Delta\le 2 e^{2T}\epsilon(T+1)<0.01 .
\]
The estimate follows by an integrating factor and gives
$S>0.98$ throughout this interval by continuation. Put
$L=a_*+C+T$. Over the final interval of length $0.001/(M+1)$
interpolate the mass smoothly to $M$, keeping $m'>0$ up to the
edge and all positive-order derivatives zero there. While
$S\ge0.9$ we have $S'\ge-3M$. Thus $S>0.9$ from $a_*$ through
the edge, with $S(b)<2M$.

Continue with $m=M$ and $A=\Gamma^2$ on a short vacuum collar
$[b,b+\delta]$ where the solution $S_0$ stays above $0.9$.
We can use all $a>b$ as labels for this continuation. For
$x=a-b>0$ put $y=b+x(1-e^{-\delta/x})$. Then $b<y<b+\delta$,
$y'>0$ by $e^{\delta/x}>1+\delta/x$, and $y-a$ vanishes to
all orders at $b$. With $S(a)=S_0(y)$ set
\[
 \frac{A(a)}{\Gamma(a)^2}
 =y'(a)\frac{1+q(a,S(a))/\Gamma(a)}{1+q(y,S(a))/\Gamma(y)} .
\]
The chain rule gives the front equation, and $g$ follows by
integrating $g'=A/\Gamma$. Since $S(b)<2M$, there is a vacuum
event below the front with $0<R<2M$. Both $-q(R)+\Gamma$ and
$-q(R)-\Gamma$ are negative there.

\subsection{From the light ray to the maximal graph}

At a fixed positive label and $t\le g(a)$ the radius is the unique
solution $R\ge S$ of
$\int_S^R q(r)^{-1}\ud r=g(a)-t$. The integral increases without
bound. Its derivative in $R$ is positive, so the implicit function
theorem gives smooth dependence on $a,t$. Differentiating at fixed
time and using the front equations gives
\[
 X=\partial_aR=q(R)\left(\frac{A}{q(S)}+
 \int_S^R\frac{kk'+m'/r}{q(r)^3}\ud r\right)
 \ge A\,\frac{q(R)}{q(S)}>0 .
\]
In particular there are no shell crossings. The metric and density
are
\[
 -\ud t^2+(X/\Gamma)^2\ud a^2+R^2\ud\Omega^2,\qquad
 \rho=\frac{m'}{4\pi R^2 X}.
\]
Substitution of $R_t=-q(R)$ and its derivatives gives
$G^t{}_t=-8\pi\rho$, with all other mixed components zero in
the polar charts. The central parabolic solution gives a smooth
Cartesian chart at the axis for $t<0$.

On a spacelike graph $t=f(a)$ write $R,X$ for their values
on the graph, and define the rapidity $\eta$ by
$\tanh\eta=\Gamma f'/X$. With $q=q(R)$ the radial maximal
equations are
\[
 R'=X\left(1-\frac q\Gamma\tanh\eta\right),\qquad
 \Gamma\eta'=\frac{2X}R(q-\Gamma\tanh\eta)
       +\frac{kk'+m'/R-mX/R^2}{q}.
\]
The second equation is the vanishing divergence of the unit
normal. We require $R,\eta$ and
$J=R^2(q\cosh\eta-\Gamma\sinh\eta)$ to extend continuously
to zero with $R(0)=\eta(0)=J(0)=0$. For the comparison we
need only these equations and initial values, $R\ge S$ and
$X\ge A q(R)/q(S)$.

Whenever $\eta\le0$ off the axis,
$\Gamma\eta'\ge X(2k^2+3m/R)/(qR)>0$, so $\eta\ge0$.
Differentiation gives $J'=m'R\sinh\eta/\Gamma$. Thus $J\ge0$
and $\tanh\eta\le q/\Gamma$. The central estimates give
$R\ge S>12.3m$ for $0<a\le a_*$. In the intermediate layer
$a_*\le a\le L$, as long as $R\ge12.3m$,
\[
 \begin{aligned}
 R'&\ge\frac{X}{\Gamma^2}(1-2m/R)
 \ge\frac{q(R)}{q(S)}(1-2m/R)\\
 &>0.9999(1-2/12.3)>12.3(0.0675)>0.8 .
 \end{aligned}
\]
Here $q(R)/q(S)\ge(1+2M/(0.9K^2))^{-1/2}>0.9999$.
Since $m'\le0.0675$, the difference $R-12.3m$ increases
before any possible first zero. By the final layer the
increase in $R$ exceeds $0.8T>12.3M$. The first inequality
above keeps $R$ increasing through that layer independently
of its mass derivative. This proves the radial comparison on
every initial segment of the graph.

For later use put $x=m/R$, $u=J/R^2$ and
$w=\Gamma\cosh\eta-q\sinh\eta$. Then $w$ is the derivative of
$R$ with respect to outward proper distance and
$w^2=1-2x+u^2$. If $J\ge mR$ then $u\ge x$ and $w\ge1-x$.
Hence $\Gamma=w\cosh\eta+u\sinh\eta\ge\sinh\eta$, so
$J'\le m'R\le(mR)'$ wherever $J\ge mR$. It follows that
\[
 0\le J\le mR,\qquad 0.915<w\le 1-x.
\]
To extend the comparison to all measuring sections, we show
below that the normal component of every rotational Killing
field vanishes. We use Gaussian coordinates, timelike convergence
and decay on the rest end to do this. The height in comoving
coordinates is then radial and satisfies the equations just
derived.

\subsection{Visibility and the late barrier}\label{sec:edge-clock}

\begin{theorem}[Uniform transition to non-escape]\label{thm:escape}
On the same solution there are $0<\epsilon<U$ such that every event
of the material ball at $t\le -U$ is visible, and every event of the
ball at $g(a)-\epsilon\le t<g(a)$ is in the black region. The static
asymptotic end has energy $M$ and zero momentum.
\end{theorem}

An event is visible if a future causal path from it reaches the
specified null end. We allow a finite chain of continuous causal
arcs, differentiable on the open parameter intervals, followed
by an affinely parametrized null geodesic in the closed exterior
reaching the conformal boundary. The arcs may have angular motion
and arbitrarily many contacts with the material edge. The black
region is the complement of the visible set.

\begin{proof}
Use comoving Cartesian coordinates through the matter and a vacuum
collar. Match to ingoing Eddington--Finkelstein coordinates $(v,r)$
with $r=R$. On the edge the radius $R_b(h)=R(b,g(b)-h)$ increases
with the lag $h=g(b)-t$. Its advanced time is given by
\[
 v_b(0)=0,\qquad v_b'(h)=-\frac{1}{\Gamma(b)+q(b,R_b(h))}.
\]
Thus $v_b$ decreases from zero to $-\infty$. On the vacuum overlap,
with $B=X/\Gamma$, the change of coordinates is determined by
\[
 \ud v=\frac{\ud t+B\ud a}{\Gamma+q},\qquad
 \ud r=X\ud a-q\ud t .
\]
The first form is closed by $m'=0$ and $R_t=-q$. The absolute
Jacobian is $X/\Gamma$, and substitution gives the Schwarzschild
metric $-(1-2M/r)\ud v^2+2\ud v\ud r+r^2\ud\Omega^2$.
Along a line of fixed $v$ the radius increases strictly with $a$.
In particular there is no ambiguity in the overlap.

The outgoing null coordinate is
\[
 P=(1-r/(2M))\exp(r/(2M)-v/(4M)).
\]
Both $v$ and $P$ are nondecreasing along future causal arcs in
vacuum. Put $P_*=P(S(b),0)$ and keep $r>0$ subject to
\[
 \begin{cases}
 r\ge R_b(h) &\text{if }v=v_b(h)<0,\\
 P<P_*&\text{if }v\ge0 .
 \end{cases}
\]
At equality in the first condition identify the edge events at
the same lag and direction. In the matter keep $t<g(a)$,
identifying all directions at $a=0$. As in the matching argument
following Section~\ref{sec:dust}, the two Cartesian charts give
a Hausdorff, second-countable four-manifold. In static coordinates
at infinity the Schwarzschild end has ADM mass $M$ and zero momentum.

Inside, write $h=g(a)-t$ and $X_h=X(a,g(a)-h)$, where the subscript
denotes evaluation. The projected cone inequality is
\[
 X_h|\dot a|\le A\dot a-\Gamma\dot h .
\]
Each radial path lifts at fixed direction. For $h\ge3$ one has
$X_h\le C h$ for a finite constant $C$. This follows from the
central solution for $a\le2$ and
$X_h\le A+(k'+m'/(kS))h$ farther out. Thus the outgoing path
$h(a)=(3+2M)e^{C(b-a)}$ satisfies the cone inequality and reaches
the edge with $R_b(3+2M)>2M$, since $R\ge S+kh$. All sufficiently early
points can first wait for this path. An outgoing null ray from
the edge then reaches a finite retarded time at infinity.

For $a\le 2$ we have $X_h\ge A$, but the large value of $A$ in
the delayed layer need not preserve this inequality. On $[2,b]$ the
equation $\partial_h q=-m/R^2$ and $X_h\ge A q(R)/q(S)$ imply
\[
 A-X_h \le \frac{Am}{S^2 q(S)}h \le L_0h .
\]
Set $\lambda(a)=2L_0\max(a-1,0)$ and
$w(a)=\epsilon\exp(\int_0^a\lambda(z)\ud z)$.
By compactness away from the axis one can choose $\epsilon>0$
so that $\Gamma w'\le A$ and $R_b(w(b))<2M$.
For $0<h\le2w$ we have $A-X_h\le\Gamma w'$. Thus
$\dot h\le w'\dot a$ for either sign of $\dot a$. A first-crossing
argument preserves $h\le w$. In the vacuum the inequalities
$r\le2M$ and $v\ge v_b(w(b))$ persist, by monotonicity of $P$
and $v$. The advanced time inequality forces $h\le w(b)$ at
every re-entry. Thus no path starting at $0<h\le\epsilon$ can
escape.
\end{proof}

\subsection{The constructed maximal family}

The maximal equations are singular at $a=0$. To start the
solution with $f(0)=t_0<0$, put
\[
 r=(a^2-\nu f)^{-1/3},\qquad
 \tanh\eta=a v,\qquad v=z+2\nu r/3 .
\]
Here $r,v$ are auxiliary variables in the parabolic core. With
$y=a^2$ and $D_0=1+4yr^3/3$ we have $R=a/r^2$, $X=D_0/r^2$
and $q=2\nu ar/3$. Substitution gives
\[
 r'=aF(y,r,z),\qquad az'+3z=a^2G(y,r,z),
\]
where the two polynomials are
\begin{align*}
 F&=-\tfrac23r^4+\tfrac{\nu}{3}r^2D_0v,\\
 G&=(1-yv^2)(\tfrac{4\nu}{3}r^4-\tfrac83r^3v)
       -2\nu rv^2+2v^3-\tfrac{2\nu}{3}F .
\end{align*}
Write $r_0=(-\nu t_0)^{-1/3}$. Integrating the equations for
$r$ and $a^3z$ and rescaling to $[0,1]$ gives
\begin{align*}
 r(as)&=r_0+a^2s^2\int_0^1 t F(a^2s^2t^2,r(ast),z(ast))\ud t,\\
 z(as)&=a^2s^2\int_0^1 t^4 G(a^2s^2t^2,r(ast),z(ast))\ud t .
\end{align*}
For the pair of continuous paths $s\mapsto(r(as),z(as))$ the
right sides are analytic in the paths and in $a^2$. At $a=0$
their derivative in the paths vanishes. The analytic implicit
function theorem gives a unique nearby pair, starting from
$(r_0,0)$. Restriction and rescaling give the same paths by
uniqueness. Evaluating at $s=1$ shows that $r,z$ and hence
$f=(a^2-r^{-3})/\nu$ are analytic in $a^2$ near the centre.

Away from the centre the equations are regular. On any initial
segment $t_0\le f<g$, the radial comparison bounds $q/\Gamma$
strictly below one for the fixed model and therefore bounds the
rapidity. At a first contact with the front we would have
$f'=(A/\Gamma)\tanh\eta<g'$, which is impossible. The solution
therefore continues to the edge and a little way into vacuum.
There $m'=0$ gives constant $J_b=J(b)$. Returning to the areal
coordinate $r$, put $F_0=1-2M/r$, $u=J_b/r^2$ and
$w=\sqrt{F_0+u^2}$. The change of coordinates gives
\[
 \frac{\ud v}{\ud r}=\frac1{w(w+u)},\qquad
 \frac{\ud t_{\rm static}}{\ud r}
   =\frac{\ud v}{\ud r}-\frac1{F_0}
   =-\frac{u}{F_0 w}.
\]
Since the edge radius exceeds $12.3M$, these formulas continue
the graph to infinity with intrinsic metric
\[
 (1-2M/r+J_b^2/r^4)^{-1}\ud r^2 + r^2\ud\Omega^2 .
\]
The static slope is $O(r^{-2})$, so the height tends to a constant.
To see that a whole disk can be placed in the early visible
region, use $R'\ge X(1-2m/R)/\Gamma^2$ to obtain
\[
 0\le f'\le X/\Gamma\le2\Gamma(b)R',\qquad
 f(b)-t_0\le2\Gamma(b)R(b,f(b)).
\]
If $f(b)$ stayed bounded below as $t_0\to-\infty$, the radius
on the right would stay bounded above. Hence $f(b)\to-\infty$.
Theorem~\ref{thm:escape} gives visibility throughout the disk for
sufficiently negative $t_0$. Its exterior starts beyond $2M$, so
the whole graph is visible.

In these units put $r_b=R(b,f(b))$. Every compact polar enclosure
of the full areal ball has its boundary at $r\ge r_b$. Angular projection
contracts lengths to the round sphere of radius $r_b$. The intrinsic
distance between points of the boundary on opposite rays is at least
$\pi r_b$. For a based sweep fix a point and cover the boundary
by loops through that point. Any loop through two points has
length at least twice the distance between them, by cutting
the loop at those points. For the free width require the sweep to be
noncontractible after angular projection. Some loop projects
through an antipodal pair and has length at least $2\pi r_b$.
Consequently all three measurements are at least
$2\pi r_b>2\pi(0.8T)>DM$.

\begin{theorem}[Cauchy property]\label{thm:delayed-cauchy}
For every negative central time the radial construction gives a
Cauchy slice. Some such slice lies entirely in the visible region.
On every member of this family the three whole-body measurements
above exceed $DM$.
\end{theorem}

\begin{proof}
Let $J$ be the causal relation generated by the arcs specified
above. We must show that every continuous $J$-ordered curve
without endpoints in either time direction meets the slice in
exactly one event. Pauses in the parametrization are allowed.

Let $v_e,P_e$ be the two null coordinates of the edge of the disk.
In the exterior the graph has $v$ strictly increasing to $+\infty$
and $P$ strictly decreasing to $-\infty$. Write $P=p(v)$ on it
and extend $p$ to $v<v_e$ by $p(v)=P_e+v_e-v$. The function
$P-p(v)$ has no extra zeros there, since the earlier edge has
$P<P_e$ and $P$ decreases with radius at fixed $v$.
Inside use the value of this function at the edge for the
rescaled lag $h(g(b)-f(b))/(g(a)-f(a))$. This matches at the seam.
Its sign in the dust is the sign of $t-f(a)$. The spacelike
slope inequality in a neighbourhood of the graph, and monotonicity
of $v,P$ outside, force any crossing to be in the increasing
direction. Two zeros on one causal path must have equal values of
the clock $\tau$ defined below.

Fix one event on the curve. Its causal future below the graph
lies in a compact box, as does its causal past above the graph.
In the dust, the positive minimum of $g-f$ keeps the first set
away from the deleted front. For the second set one uses the
late barrier with sufficiently small $\epsilon$ to exclude
approach to the front. The exterior bounds follow from the
monotonicity of $v$ and $P$ and their values on the graph. To
see why confinement forces an endpoint, consider the Cartesian
areal vector $Y=R\omega$ and the clock
\[
 \tau=v-r\quad\text{outside},\qquad
 \tau=v_b(g(b)-t)-R(b,t)\quad\text{inside}.
\]
At each fixed interior $t$ the radius increases strictly in $a$
up to $R(b,t)$, and the exterior at the same clock reading lies
beyond that radius. Thus $(\tau,Y)$ is continuous and injective.
The exterior cone inequality gives
\[
 |\dot Y|^2=\dot r^2+r^2|\dot\omega|^2
 \le(\dot v-\dot r)^2-(2M/r)\dot v^2,\qquad \dot\tau\ge0 .
\]
Inside, put $\Gamma_b=\Gamma(b)$, $q_b=q(b,R(b,t))$. We have
\[
 |\dot Y|\le(\Gamma+q)\dot t,\qquad
 \dot\tau=\left(q_b+\frac1{\Gamma_b+q_b}\right)\dot t
 \ge \frac{\dot t}{\Gamma_b+1}.
\]
Indeed $(X\dot a/\Gamma,R\dot\omega)$ has norm at most $\dot t$
and $\dot R=X\dot a-q\dot t$. The bound on $\Gamma+q$ is uniform
for this model since $R\ge S$ and $m/S$ stays bounded even at
the centre. The estimates give $|\Delta Y|\le C\Delta\tau$
on either side by the mean value theorem. For an arc in the
comoving chart which meets the edge repeatedly, cut at the first
and last contact. Between these contacts estimate the chord
using comoving coordinates all the way across the vacuum collar.
The two clocks agree at the endpoints. This gives the same
estimate, with a fixed larger constant if necessary, for every
causally ordered pair.

On a confined tail the increasing clock has a finite limit,
so $(\tau,Y)$ is Cauchy. On a compact set the inverse of this
map on its image is continuous. The limit therefore gives an
endpoint in the manifold. Neither tail can stay confined.
Continuity now gives a zero of the sign function, and equality
of clocks at two ordered events forces equality of the events.
This proves existence and uniqueness of the crossing. Early
visibility and the length comparisons above finish the argument.
\end{proof}

\subsection{An elementary diameter estimate for measurable collections}

We give a proof of the diameter estimate in Lemma~30 of
\cite{dust} which avoids the convex hull construction. It applies
to any measurable collection $S$ of particles. Denote by
$E_\Sigma(S)$ its Kodama charge~\cite{kodama} and by
$E_{\rm prop}(S)$ its energy measured by the unit normal.
Suppose the chords between particles of $S$ in the areal chart
$R\omega$ have length at most $d>0$, and $m\le\kappa R$.
The charge is the spherical average of
$e(\omega)=\int\mathbf{1}_S(a,\omega)\ud m(a)$.
Here the solid angle is normalized to have total measure one.
In construction units the Kodama vector is the dual of $\ud R$
on the time--radial plane, oriented to the future in the untrapped
region. In comoving coordinates it is
\[
 K_{\rm Kod}=\Gamma\partial_t+(q\Gamma/X)\partial_a .
\]
Writing $N$ for the future unit normal, we have
$T(N,K_{\rm Kod})=\rho\Gamma\cosh\eta$. The volume density
relative to $\ud a$ and normalized solid angle is
$4\pi R^2X/(\Gamma\cosh\eta)$. Their product is $m'$, as claimed.
The normal energy density $T(N,N)=\rho\cosh^2\eta$ gives the
weight $\cosh\eta/\Gamma$ relative to $\ud m$.

If the occupied radii on a ray are at most $b_0$, the charge
on that ray is at most $\kappa b_0$. Indeed we may stop the
integral at mass $\kappa b_0$ or at the material edge, whichever
comes first.

If all occupied radii are at most $d$, pair opposite rays.
Each pair has combined charge at most $\kappa d$, since every
two occupied radii on the opposite rays sum to at most $d$.
A missing ray contributes zero.

Now suppose some occupied point $rn$ has $r>d$. Put
$c=(d/r)^2$. For any occupied
$s\omega$ we have $s\ge r-d>0$, and expansion of
$\|rn-s\omega\|^2\le d^2$ gives
\[
  cs\le 2r\big(c-1+\langle n,\omega\rangle\big).
\]
Indeed the right side minus the left, multiplied by $s$, is
$d^2-\|rn-s\omega\|^2+(1-c)(s-r)^2$.
The spherical mean of the positive part of
$c-1+\langle n,\omega\rangle$ is $c^2/4$, by integrating the
cap areas. Averaging the ray estimate now gives
$\kappa rc/2=\kappa d^2/(2r)<\kappa d/2$. In either case,
taking $\kappa=1/12.3$ gives
\[
 E_\Sigma(S)\le\frac{d}{2\cdot12.3},\qquad
 E_{\rm prop}(S)\le1.094 E_\Sigma(S)<0.045d
\]
on our maximal graphs. Here $\tanh\eta\le q/\Gamma$ gives
$\cosh\eta/\Gamma\le(1-2m/R)^{-1/2}<1.094$.

For the fractional estimate choose one occupied point on each
nonempty shell. The other occupied points lie in the cap of chord
radius $d$ about it. The fraction of solid angle is therefore at
most $\min(1,d^2/(4R^2))\le d/(2R)$. Integrating separately on
either side of $L$ gives
\[
 \max(E_\Sigma,E_{\rm prop})\le
  1.094\left(m(L)+M\frac{d/2}{0.8T}\right).
\]
If either energy reaches $\alpha M$, then $d/2>0.4\alpha T$.
Indeed the reverse inequality would bound the right side by
$1.094(\alpha M/4+\alpha M/2)<\alpha M$.

\subsection{Physical units and the later slice}\label{sec:late-slice}

To prescribe ADM mass $M_*>0$ put $c=M_*/M$.
Use $c^2g$ as the spacetime metric. The connection and the
covariant Ricci tensor are unchanged. Dust density is divided by
$c^2$ and the unit velocity by $c$. The trace-reversed field
equation therefore still holds. In physical coordinates the
Schwarzschild mass is $M_*$ and the momentum vanishes.
The causal cones and Cauchy property are unchanged. On the null
end put $z=1/r_{\rm phys}$ and use physical retarded time $u$.
The conformal metric is
\[
 -z^2(1-2M_*z)\ud u^2+2\ud u\ud z+\ud\Omega^2 .
\]
The end contains a neighbourhood on the positive $z$ side for
$u$ bounded below. The generators at $z=0$ have affine parameter
$u$ ranging over $\R$. Every material line crosses the frontier of
the causal escape set. This uses persistence of non-escape and
the existence of both an early visible and a late invisible interval.

We now construct a late Cauchy slice with arbitrarily small
positive lag at the material edge. The estimate for $A-X_h$
above gives $X_h\ge A(1-C_0h)$ throughout the body for some
$C_0>0$. Put $s=g(a)$, take $\lambda>2C_0$ and choose
$\delta>0$ with $\lambda\delta e^{\lambda g(b)}<1$.
Start the height at $-\delta$ and take its derivative with
respect to $s$ to be $1-\lambda\delta e^{\lambda s}$, tapered
smoothly to zero in intervals of length $\delta/4$ at both ends.
This makes the height constant near the centre and the edge.
The resulting lag satisfies
$\delta e^{\lambda s}\le h\le2\delta e^{\lambda s}$.
Thus at positive labels the derivative of the height lies
between zero and $(1-C_0h)A/\Gamma$, with strict upper inequality.
The graph is spacelike there and in the constant central patch.
For small $\delta$ its edge is inside $2M$.

Continue through the vacuum collar with increasing advanced
time $v=V(r)$ satisfying $fV'<2$, where $f=1-2M/r$. The radial
coefficient $V'(2-fV')$ is positive. We may take $V'=1/f$
for large $r$, giving a constant static time there. The same
crossing and confinement argument proves the Cauchy property.
This late slice need not be maximal.

The future null directions $\partial_v+(f/2)\partial_r$ and
$-\partial_r$ give expansions $f/r$ and $-2/r$. Every sphere
between the edge and $2M$ is strictly trapped. At $2M$ the
outward expansion vanishes. To see that this sphere is outermost,
consider a compact filling in the slice whose exterior boundary
admits smooth half-space charts carrying future outgoing null
normals with nonpositive first variation of area density.
At a farthest point the tangential derivative of radius vanishes.
The side of the filling fixes the sign of the normal. The second
derivative test there bounds the outward expansion from below
by that of the tangent round sphere, using the same null normal
at the point of contact. The latter expansion is positive at $r>2M$.
This excludes any point of the filling or its boundary beyond
$2M$ in construction units, or $2M_*$ in physical units.

\subsection{Global slice coordinates from local data}

\begin{lemma}[Global coordinates]
Let $\Sigma$ be a Cauchy set in the constructed spacetime. Suppose
that through each point there is a smooth local three-dimensional
parametrization in $\Sigma$ with spacelike differential. There is
a smooth spacetime chart on an open neighbourhood of
$\{0\}\times\R^3$ which maps the zero section onto $\Sigma$.
\end{lemma}

\begin{proof}
Each material line meets $\Sigma$ once. Write $t=F(x)$ for the
resulting height on $|x|\le b$. In comoving coordinates a tangent
vector with zero spatial part cannot be spacelike. Inverting the
spatial projection on any one of the local parametrizations thus
gives a smooth local representative of $F$, even at the edge.

Fix a direction $n$ and write $v_e(n)$ for advanced time at the
edge event. The exterior points of $\Sigma$ on this ray have
precisely the labels $v>v_e(n)$, each once. Indeed, for $v<0$ the
ingoing null ray of fixed $v,n$ from infinity reaches the edge.
Continue it to the future along that material line. The intersection
with $\Sigma$ occurs on the material part exactly when $v\le v_e(n)$.
For $v\ge0$ the ray stays in vacuum. Its radii form an open upper
interval with infimum $r_0$. Parametrize it by $r=r_0+\exp(-s)$.
An endpoint in the exterior would attain the excluded infimum.
A limit on the seam would have negative advanced time. Both paths
are past inextendible since their areal radii diverge.

Put $a=|x|$ and $B=X/\Gamma$. Write $v(a,t)$ for the advanced
time in the overlap, continued smoothly a little way inside the
material edge. For example, integrate $(\partial_a v)_t=
B/(\Gamma+q)$ from $b$ at fixed $t$, using $v_b(g(b)-t)$ as
the initial value. At the edge
\[
 \left.\frac{\ud}{\ud a} v(a,F(an))\right|_{a=b}
   =\frac{B+\partial_a F}{\Gamma+q}>0
\]
by spacelikeness. Compactness of the angular sphere
gives one inner collar on which this derivative stays positive.
It suffices to compare local representatives at interior labels
where they agree on open sets. Choose a smooth nondecreasing
cutoff $\chi$ rising from zero to one within that collar and
constant near both ends. Preserve the direction and use radius
\[
  a+\chi(a)(b+\exp(v)-a)
\]
in the body and $b+\exp(v)$ outside. The expressions agree on the
chart overlap. At the axis this is the original Cartesian
projection. On the transition the radial derivative along the graph
is $1-\chi+\chi e^v\ud v/\ud a+\chi'(b+e^v-a)>0$.
The image runs from zero to $b+\exp(v_e(n))$. The preceding
ray argument accounts for exactly the remaining radii.

A tangent vector in the kernel of this projection in the body
must have zero angular part, and the positive radial derivative
then forces it to vanish. At the axis we use the Cartesian
projection directly. In the exterior the ambient kernel is a
radial null line and hence transverse to the section. The
inverse function theorem on each local patch gives a smooth
global inverse. Its continuous left inverse is the projection
itself, so we have an embedding. Use a smooth partition of unity
to combine local future timelike fields. Their convex combinations
remain future timelike. The local flow of this field is transverse
to $\Sigma$ and hence gives a local diffeomorphism near the zero
section. Two flow lines that meet lie on the same integral curve.
By acausality this curve meets $\Sigma$ at most once, and the
strict increase of $\tau$ rules out a return to the same event.
The resulting chart is therefore injective on its domain, whose
time width may depend on the spatial point.
\end{proof}

In this chart the comoving and ingoing expressions for the
metric pull back to a common smooth nonsingular matrix $g$.
Its spatial block is positive definite on the zero section.
There we have a smooth unit normal $N$. The chart imposes no
choice of lapse or shift.

To test maximality we can require that the trace of the first
variation of the induced metric under $(0,x)+sN(x)$ vanish.
Equivalently we can require
\[
  \frac1{\sqrt{|\det g|}}\,
  \partial_\mu\!\left(\sqrt{|\det g|}\,N^\mu\right)=0
\]
on the surface for a local extension of $N$ as a unit field.
The physical unit normal is obtained by dividing by $c$.
Differentiation of the unit constraint makes the normal term in
the trace zero. The tangential trace equals half the trace of
the metric variation, independently of the extension. Intrinsically,
orthogonality to the surface means orthogonality to the velocities
of all differentiable curves in it. The chart spans exactly
these velocities. This proves the equivalence in the chart and,
where a graph exists, gives the graph criterion used above.

The rest condition prescribes the entire static graph over all
sufficiently large Cartesian radii and excludes any other points
there. Since $\R^3$ has one end, the exterior projection in the
chart is proper at infinity. For the argument below it suffices
that points escaping to infinity in the chart eventually lie
in the exterior with $r\to\infty$ and that $r\|DT\|\to0$.

\begin{lemma}[Normal coordinates]
A maximal section in such a chart has a Gaussian neighbourhood
with the same parametrized zero section and spatial metric.
Its width need not be constant.
\end{lemma}

\begin{proof}
First map the time coordinate smoothly into the regular open
set by a map equal to the identity near the section. This gives
smooth coefficients and inverses for the geodesic equation.
Shoot unit normal geodesics. For smooth dependence, write the
integral equation on a Banach space of paths on a fixed interval,
with the time of travel as parameter. At time zero the derivative
of the left side minus the right side with respect to the path is
the identity. The implicit function theorem and local uniqueness
give a smooth
map $P(s,x)$ near each $(0,x)$. Its differential there sends the
time vector to $N(x)$ and the spatial vectors to themselves,
so it is locally invertible.

For global injectivity shrink the domain in the original chart.
Retain only points $p$ with $\|P(p)-p\|<1$ where the map is
locally invertible and no distinct $q$ within distance two with
$|q^0|\le |p^0|$ has the same image. This condition holds in a
neighbourhood of each $(0,x)$. Otherwise we could find distinct
pairs $p_i,q_i$ with $p_i\to(0,x)$ violating the condition.
After taking a subsequence the $q_i$ converge to a zero-section
point since their spatial coordinates are bounded and
$|q_i^0|\le|p_i^0|$. At time zero $P$ is the identity, so this
point is $(0,x)$, contrary to local injectivity. Now take the
interior of the retained set. Any pair with equal images would
be at distance less than two. The point with larger absolute
time would violate the condition.

Metric compatibility along the geodesics propagates unit speed
and orthogonality. Thus the new form is
$-\ud s^2+g_{ij}(s,x)\ud x^i\ud x^j$. A further retraction gives
the smooth extensions used for the spatial coefficients. The
mixed derivatives on the initial section are fixed by the
initial velocity, so the trace of the first variation is
unchanged. Composing with the original chart gives the
neighbourhood in the spacetime.
\end{proof}

\subsection{The reduction to a radial graph}

Let $\psi$ be the normal component of an infinitesimal spatial
rotation. Differentiating the isometry equations and the trace
of the second fundamental form in Gaussian coordinates gives
\[
 \partial_i\!\left(\sqrt{\det g}\,g^{ij}\partial_j\psi\right)
  =\sqrt{\det g}\,\bigl(|K|^2+\operatorname{Ric}(N,N)\bigr)\psi .
\]
Here $g$ denotes the spatial metric on the slice and $K$ its
second fundamental form. The Einstein equation gives
$\operatorname{Ric}(N,N)\ge0$. Since a rotation grows at most
linearly in $r$, the end condition $r\|DT\|\to0$ gives
$\psi\to0$. Multiply by a smooth nondecreasing function
$\chi(\psi)$ vanishing near zero. The product has compact support,
so integration by parts gives
\[
 \int \left(\chi'(\psi)|\nabla\psi|^2+
 (|K|^2+\operatorname{Ric}(N,N))\psi\chi(\psi)\right)\ud V=0 .
\]
Both terms are nonnegative. Thus $\chi(\psi)$ has zero gradient
and vanishes identically. Varying $\chi$ on both sides of zero
gives $\psi=0$. Every rotation is tangent to the section.

Each comoving line meets a Cauchy surface exactly once. Rotation
tangency therefore makes the height on the ball radial. The
comparison for the maximal equations applies, in particular
$R(b)>12.3M$ in construction units. The edge time $v_e$ is the
same in every direction. For $v>v_e$ the ingoing rays used in the
global coordinate lemma write the surface as $r=r(v,\omega)$.
Rotation tangency again removes the angular dependence.
Spacelikeness gives $2\ud r/\ud v>1-2M/r$, so the radius keeps
increasing from its edge value. It tends to infinity by the end
condition. Thus the Cartesian areal projection $Y$ is bijective,
taking $(a,\omega)$ to $R(a)\omega$ in the body.

On the exterior graph extend the unit normal by static time
translation. The maximal equation reduces to
$\partial_r(r^2 N^r)=0$, since the spacetime volume density is
$r^2\sin\theta$. Matching at the edge fixes $-r^2 N^r=J_b$.
The exterior formulas for $w$ and the static slope obtained for
the explicit disks therefore hold on every measuring section.
In particular $J_b\le MR(b)\le Mr$ gives $0<w\le1$ there as
well. The spatial metric
$w^{-2}\ud R^2+R^2\ud\Omega^2$ dominates the Euclidean metric,
including at the seam by continuity. In particular any chord
between boundary points bounds their intrinsic distance from
below. The same diameter bound holds for chords between enclosed
points, by extending the line in both directions to the last
points of the compact enclosure. We need no symmetry of the
enclosure.

\subsection{Taking both infima}

For the explicit disks the Cartesian areal projection is a
homeomorphism onto $\R^3$ with smooth inverse into the spacetime.
The ambient projection is a smooth left inverse, so the inverse
parametrization is an immersion even at the axis and the join.
The disks satisfy both the maximal graph equation and the static
end condition. For an arbitrary measuring section we may find
the edge by intersecting the section with one fixed material
worldline at $a=b$. Spherical symmetry gives the same radius
in every direction.

Write $r_b$ in physical units. On every compact polar enclosure
the angular projection contracts the intrinsic metric into the
round sphere of radius $r_b$. The last hit on each ray shows that
the projection is onto. On the round boundary itself, join any
two directions by two quarter circles using a common perpendicular.
Their combined length is $\pi r_b$. The antipodal lower bound
therefore gives an exact minimum for twice the diameter. For
the relaxed based sweep we require only coverage and the
possibility of cutting a loop at any of its points. From a
given base point go to each point in turn by paths arbitrarily
close to minimizing and then retrace the path. This gives the
reverse inequality, so this based width equals twice the
diameter. Further restrictions on the families can only
increase it.

Before taking either infimum we have the uniform bound
\[
   2\pi r_b \ \ge\ 2\pi c(0.8T)\ >\ D M_*.
\]
The same estimate holds for every sweep with noncontractible
angular projection. For the short-map test we may even restrict
to maps which extend continuously over the polar cylinder
and agree with angular projection at large radius. For each
radius $r$ at which the restriction to the boundary is short,
we obtain the lower bound $2\pi r$. Angular projection itself
works with $r=r_b$. We may choose independently for each
boundary which of these estimates to use.

For a boundary invariant under rotations about a fixed axis,
take a ray making an angle with the axis whose sine is $3/5$.
Rotating its last intersection with the boundary gives a simple
parallel of length at least $2\pi(3/5)r_b>c(0.8T)>DM_*$.
This bound, too, survives both infima.

We now justify the cohomological assertion about angular
projection. In the Alexander--Spanier description a cochain is
an arbitrary integer function of tuples of points. Identities
need hold only near the diagonal, with all vertices in a
sufficiently small neighbourhood of each given point.

To prove injectivity for a compact polar enclosure, suppose a
two-cocycle pulled back by angular projection is exact on its
boundary, and choose a primitive there. Choose a nearest boundary
point for every point of the cylinder. This map is continuous
at every boundary point. The cochain prism formula corrects the
pulled-back primitive to a primitive on a neighbourhood of the
boundary. Subtract its coboundary and set the result to zero
on the filling and at nonpositive labels. The resulting cocycle
on the cylinder is zero at the bottom and represents the original
class at large radius. Homotopy invariance on the compact angular
sphere forces that class to vanish. This proof works for every
continuous extension agreeing with angular projection at large
radius, even when rays re-enter the enclosure.

For the free sweep, the map from the suspension sphere to the
boundary itself is required to induce an injection. The angular
composite then has the same property. To see directly that this
forces noncontractibility, write $b_i(x)$ for the integer indicator
of $x_i>0$, using coordinates $0,1,2$. With $\delta$ the alternating
coboundary, put
\[
  a(x,y)=b_1(x)(b_2(y)-b_2(x)),\qquad
  w(x,y,z)=b_0(x)(\delta a)(x,y,z).
\]
At every point one coordinate has fixed nonzero sign locally.
This implies $\delta w=0$ near the diagonal. If $w$ had a primitive,
subtracting it from $a$ on the northern hemisphere and from zero
on the southern hemisphere would give two closed one-cochains.
Both are exact by the contractions to their poles. Subtract their
primitives on the equator. This would give a primitive for $a$,
whose increment from the negative to the positive third axis would
have to be one on the semicircle $x_1\ge0$ and zero on $x_1\le0$.
This proves that $w$ represents a nonzero class. The angular
composite preserves this class up to a nonzero pullback, so the
antipodal argument applies.

\topic{The integer on a topological sphere}
The same calculation with $kw$ in place of $w$ gives increments
$k$ and $0$, so no nonzero multiple of the class vanishes.
To see that the class generates, take any closed two-cochain $z$.
Contraction and the neighbourhood extension argument give primitives
$p_+,p_-$ on neighbourhoods of the two closed hemispheres. On the
equator $p_+-p_-$ is closed. Solve for primitives $\ell_+,\ell_-$
of this difference on neighbourhoods of the two semicircles
$x_1\ge0$ and $x_1\le0$. Their difference is locally constant at
each of the two common endpoints. Subtract the value at the
negative endpoint from the one at the positive endpoint and call
the result $k$. After adjusting a constant, $\ell_+-k b_2$ and
$\ell_-$ agree near both endpoints. The glued primitive therefore
has coboundary $p_+-p_--ka$ on the equator. Extend it to a
primitive $\ell$ on an equatorial neighbourhood by the
one-dimensional cochain prism formula. Now
$p_+-ka-\delta\ell$ and $p_-$ agree near the seam. Using the
first for $x_0>0$ and the second elsewhere gives a primitive of
$z-kw$. All these identities are local in the vertices of a tuple.

Choose homeomorphisms from the two spheres to the unit sphere.
The resulting integer coefficient of the pulled-back generator
is the cohomological degree. Uniqueness gives degree one for the
identity and multiplication under composition. Pullback is
injective exactly when the integer is nonzero, independently of
the identifications. Thus on a spherical frontier the short-map
and free-sweep definitions can equivalently use integer degree
directly. The analogous assertion for all noncontractible sweeps
uses the fact that the composite of two noncontractible maps of
$S^2$ to itself is noncontractible. One can also prove this
composition property using the transition functions of the Hopf
fibration.

\subsection{Area comparison by intrinsic balls}

For a compact set $Q$ in the areal chart, define $C_A$ as the
infimum of $2\pi Y$ over $Y>0$ with the following property.
For every $\epsilon>0$ the frontier admits a finite cover by
open intrinsic balls with centres on the frontier and radii
$0<\delta_i\le\epsilon$ satisfying $\sum_i\delta_i^2\le4Y^2$.
Distances use the physical metric. If no such $Y$ exists, put
$C_A=+\infty$. This is the spherical Hausdorff normalization,
chosen to give $\sqrt{\pi A}$ on smooth boundaries.

Fix a shell of radius $R>0$ in construction units. For every
particle of this shell in the enclosure, the last point of the
enclosure on its ray is on the frontier, at some $t\ge R$.
Choose $0<r<cR$ and use a cover at resolution $cR-r$. If a ball
centred at physical position $z$ covers this last point, chord
comparison gives $\|ct\omega-z\|<\delta_i$ and $\|z\|\ge r$.
Expand
\[
 \|ct\omega-z\|^2=(ct-\|z\|)^2+
 2ct\|z\|\left(1-\left\langle\omega,z/\|z\|\right\rangle\right).
\]
Thus the directions of the last points covered by this ball
lie in a cap of chord radius $\delta_i/r$ on the unit sphere.
The cap fraction is at most $\delta_i^2/(4r^2)$ even if this
bound exceeds one. Summing over the cover gives
\[
 \text{occupied fraction}\ \le\sum_i\frac{\delta_i^2}{4r^2}
 \le\frac{Y^2}{r^2}.
\]
Letting $r$ increase to $cR$ bounds the fraction by
$\min(1,Y^2/(cR)^2)\le Y/(cR)$. In the fractional estimate we
can now replace $d/2$ by $Y/c$. In particular $Y/c>0.4\alpha T$
whenever the threshold is reached.

For an estimate without a lower mass threshold use $R>12.3m$
and put $B=Y/(12.3c)$. The fraction is bounded by the smaller
of $1$ and $(B/m)^2$. Integrate first against $\ud m$, using
the primitive $-B^2/m$ beyond the cut at $B$. Each of the two
parts contributes at most $B$. Multiplying by the largest
possible weight gives
\[
  e\le 2\cdot1.094\,cB,\qquad 35.3e\le 2\pi Y .
\]
Here $e$ may be the Kodama charge, the normal energy or the rest
mass in physical units. Their respective weights relative to
$c\ud m$ and normalized solid angle are $1$, $\cosh\eta/\Gamma$
and $1/\Gamma$. Taking the infimum gives $35.3e\le C_A$.

For an enclosure of the whole material ball both $ct$ and
$\|z\|$ are at least the physical
edge radius $r_b$, since the centres lie on the frontier. Every
direction occurs, so
\[
  1\le\sum_i\frac{\delta_i^2}{4r_b^2}\le\frac{Y^2}{r_b^2}.
\]
Thus $C_A\ge2\pi r_b$. The round edge attains equality by the
area identification below. Together with the diameter calculation
this proves the formula for the infimum of $C_{\min}$.

\topic{Agreement with Riemannian area}
Let $\nu$ be a finite measure on the boundary and $B(x,r)$ the
open ball for its intrinsic length distance. Suppose these balls
are measurable for small radii and
\[
  \frac{\nu(B(x,r))}{r^2}\longrightarrow\pi
  \qquad(r\downarrow0)
\]
uniformly in $x$. Then $C_A=\sqrt{\pi\,\nu(\partial Q)}$.
The upper density bound gives $C_A\ge\sqrt{\pi\,\nu(\partial Q)}$
by summing over any fine cover. Here is the less immediate reverse
inequality, which requires only the lower density bound.

Fix $B>\nu(\partial Q)/\pi$ and a desired resolution $\epsilon$.
For sufficiently small $\delta\le\epsilon/2$, let $L$ be the
supremum of $\sum_i r_i^2$ over finite packings with
$0<r_i\le\delta$ and centre distances at least $r_i+r_j$.
Disjointness and lower density give $L<B$. Choose a packing of
weight $v$ with $4L-3v<B$. For sufficiently small
$0<\rho\le\delta$ it satisfies
\[
       \sum_i(r_i+\rho)^2 < B-4L+4v .
\]
Among packings satisfying this inequality with their own weight
on the right, choose one whose weight differs from the supremum
by less than $\rho^2$. The balls enlarged by $\rho$ cover the
boundary. Otherwise adjoining a radius-$\rho$ ball at an
uncovered point preserves separation and increases both sides
by $4\rho^2$, contradicting the choice of packing. The sum of
the squared enlarged radii is at most $B$. Taking $B=4Y^2$
and then the infimum proves the claim.

On a compact smooth boundary this density hypothesis follows
by using geodesic normal coordinates below a common injectivity
radius. The volume Jacobian tends to one uniformly on shrinking
tangent disks by compactness. Equivalently, one can compare the
metric and area density in a finite collection of local charts
with their values at the centres of the balls.

\subsection{The Hawking mass}

We first work in construction units. Consider a smooth embedded
sphere disjoint from the centre. Write $d$ for its intrinsic
diameter and $4\pi Y^2$ for its area. With the convention of
Hawking~\cite{hawking}, put
\[
  W_H=\frac{1}{16\pi}\int \langle\vec H,\vec H\rangle\ud A,
  \qquad m_H=\frac{Y}{2}(1-W_H).
\]
The integrand is the signed squared length of the spacetime mean
curvature vector, with traces taken as sums. Write $X$ for the
isotropic Cartesian position, $\rho=\|X\|$ and
$\ud\mu=\ud A_e/(16\pi)$, where $\ud A_e$ is Euclidean area.
Choose a Euclidean unit normal $N_e$ and use the sign
$H_e=\operatorname{div}_{F}N_e$ for Euclidean mean curvature.
Put $z=\langle X,N_e\rangle^2/\rho^2$ and
$p=2\langle X,N_e\rangle/\rho^2$. Recall that $x=m/R$,
$u=J/R^2$ and $w^2=1-2x+u^2$. Isotropic radius satisfies
$\ud\log\rho=\ud R/(wR)$, so the length scale is $R/\rho$.
This gives a global chart. Indeed the smooth radial metric has
$w=1+O(R^2)$ even and smooth at the centre, so integrating
$(1/w-1)\ud R/R$ gives a smooth even logarithm of $\rho/R$.
At infinity $w\to1$ and $\rho\to\infty$.
The spatial trace and the trace of the second fundamental form
of the slice along the surface give
\[
 W_H=\int \left[(H_e-(1-w)p)^2
                  -(1-3z)^2 u^2/\rho^2\right]\ud\mu .
\]
The signed formula uses the radial and tangential eigenvalues
$2u/R,-u/R,-u/R$, up to simultaneous change of sign.

For a Euclidean vector field $V$ along the sphere, integration of
the tangential divergence gives
\[
 \int\operatorname{div}_F V\ud\mu
   =\int H_e\langle V,N_e\rangle\ud\mu .
\]
Here the divergence on the left traces the ambient derivative
over an orthonormal tangent pair. Taking $V=2X/\rho^2$ gives
$\int(p^2-H_ep)\ud\mu=0$. We shall also use the notation
\[
 T_e=\int H_e^2\ud\mu,\quad
 N_-=\frac1{4\pi}\int \max(0,-K_F)\ud A,\quad
 I(\beta)=\int\beta(1-z)\rho^{-2}\ud\mu .
\]
Here $K_F$ denotes the intrinsic Gaussian curvature.

\topic{The sharper contact estimate}
For the radial weights the bound $m(L)<e^{60}+1$ is too coarse.
Use the comparison of \cite{dust} on the affine part of the
mass profile. With $z_0=S/m$, $b_1=0.50001/0.0675$,
$\delta=\sqrt{2b_1-b_1^2/4}$ and $P_0(z)=(z-b_1/2)^2+\delta^2$,
we have
\[
 \frac{\ud z_0}{\ud\log m}\le-\frac{P_0(z_0)}{z_0}.
\]
Thus $\log m+G(z_0)$ is nonincreasing, where
\[
 G(z)=\tfrac12\log P_0(z)+\frac{b_1}{2\delta}
          \arctan\frac{z-b_1/2}{\delta},\qquad G'(z)=z/P_0(z).
\]
For $z\ge2$ we have $P_0(z)\le z^2$, with equality at contact.
Since $b_1/(2\delta)\le3.54$ and $(b_1/2-2)/\delta\le\sqrt3$,
the change in the arctangent term is at most
$3.54(\pi/2+\pi/3)<9.27$. With $S\le1.1$ at the start we
obtain $\log m_c\le9.37-\log2$ at contact. Now $m_c>0.49$
and $m(L)-m_c\le\epsilon(T+1)\le0.001$, so
$\log m(L)\le9.373-\log2$, in particular $m(L)<6000$.

\topic{The radial weights}
Let $V_j(\rho)=\int_0^\rho x(s)^j\ud s/s$ for $j=1,2$,
with $x$ viewed as a function of isotropic radius.
Integration by parts in $R$ gives
\[
 \begin{aligned}
 0.915\, V_1(\infty)
 &\le \int_0^\infty \frac{m}{R^2}\ud R
 = \int_0^M\frac{\ud m}{R}\\
 &\le \frac{12}{K^6}
    +\frac{1+\log(12.3m(L)/0.9)}{12.3}+\frac M{0.8T}.
 \end{aligned}
\]
In the first term $K$ is the parameter of the dust profile.
For $a\le1$ use $R\ge a^{5/2}/2$ and $m'=3a^2/K^6$.
From there to $L$ use $R\ge\max(0.9,12.3m)$, and in the last
layer use $R>0.8T$. The middle term is less than $1.006$ by
the contact estimate. This gives $V_1\le1.10$ and
$V_2\le V_1/12.3<0.090$. Taking $V=2V_jX/\rho^2$ in the
divergence identity adds the term $2x^j(1-z)/\rho^2$ when the
derivative falls on $V_j$. Thus
\[
 I(x^j)=\frac12\int V_j(H_ep-p^2)\ud\mu
        \le \frac{\sup V_j}{8} T_e .
\]
The inequality uses $H_ep-p^2\le H_e^2/4$.
Consequently $I(x)\le 1.10\,T_e/8$ and
$I(x^2)\le0.090\,T_e/8$.

\topic{The curvature terms}
With $\delta_0=1-w$ we have $x\le\delta_0<0.085$.
Completing the square gives
\[
 (H_e-\delta_0 p)^2-u^2p^2+0.164(p^2-H_ep)
 \ge0.835H_e^2.
\]
Indeed, after moving the right side to the left the determinant
of the quadratic form is bounded below by
$0.165\cdot0.164-0.164^2$ for $\delta_0\le0.082$, using
$u\le\delta_0$. For $0.082\le\delta_0\le0.085$ use
$\delta_0^2-u^2=2(\delta_0-x)$ and $x\le0.082$ to bound it
below by
$0.330\delta_0-(\delta_0+0.082)^2$, positive by concavity
and the two endpoint values. Now use $p^2=4z/\rho^2$,
$(1-3z)^2\le1+3z$ and the constant-weight identity to get
$0.835\,T_e\le W_H+I(x^2)$.

To bound the negative curvature of $F$, write $K_T,K_r$ for
the sectional curvatures of an angular and a radial plane in the
slice. The radial metric gives $K_T=(1-w^2)/R^2=(2x-u^2)/R^2$.
The maximal constraint implies $2K_T+4K_r\ge0$. Hence the
sectional curvature of the plane tangent to $F$ satisfies
\[
 zK_T+(1-z)K_r\ge -x(1-z)/R^2 .
\]
Let $A^\circ$ denote the trace-free part of the second form of
$F$ in the slice. By the Gauss equation,
\[
 4\pi N_-\le\tfrac12\int_F|A^\circ|^2\ud A+16\pi I(x).
\]
The first integral is conformally invariant, since apart from
scaling, the change in the second form is pure trace. In the
Euclidean metric $|A_e^\circ|^2=H_e^2/2-2K_e$, with $K_e$ the
Gaussian curvature of the Euclidean induced metric. Gauss--Bonnet
gives $\tfrac12\int_F|A^\circ|^2\ud A=4\pi(T_e-1)$.
Thus $N_-\le T_e-1+4I(x)$, and
\[
 T_e\ge1,\qquad W_H>0.823\,T_e,\qquad N_-\le1.55\,T_e-1 .
\]

For a first estimate in terms of intrinsic diameter use geodesic
polar coordinates about a point of the smooth sphere. The area
integral up to the cut distance in each direction accounts for
the full surface since the cut locus has area zero.
The nonnegative Jacobi factor $j$ along each ray satisfies
$j(0)=0$, $j'(0)=1$ and $j''=-K_Fj$.
Integrating twice up to the cut at $\ell\le d$ gives
\[
 \int_0^\ell j(s)\ud s\le
 \frac{d^2}{2}\left(1+\int_0^\ell\max(0,-K_F(s))j(s)\ud s\right).
\]
Averaging over directions gives
$4Y^2\le d^2(1+2N_-)\le d^2(3.10T_e-1)$.
For $1-0.823T_e>0$ bound $\sqrt{3.10T_e-1}$ by
$1.45+1.07(T_e-1)$ and multiply by $(1-0.823T_e)/4$.
For the other sign $m_H\le0$. Thus
\[
            m_H\le 0.0642d,\qquad m_H\le 0.0885Y .
\]

The estimates persist under smooth approximation. In
Section~\ref{sec:four} we obtain a stronger bound using chord
diameter alone. That proof also treats spheres through the centre
and does not require the polar area formula.

For a compact region with the stated geometric data, let $e$
be bounded above by the largest of the three physical matter
integrals and $c m_H$. For $z_*=e$ or $z_*=\min(e,M_*)$, and $C$
at least the lesser of twice intrinsic diameter and area
circumference, we obtain
\[
           z_*>0 \quad\Longrightarrow\quad
           8\pi z_* < 30z_* < C .
\]
Each of the four masses satisfies both bounds, so their maximum
does as well. For the three matter integrals we need no curvature
or frame assumptions. Moreover $C>D M_*$ whenever either the
physical Kodama charge or the normal energy reaches $\alpha M_*$,
even for a measurable subcollection of the enclosed particles.

\subsection{The three matter measures}

Let $\mathcal T$ denote the closed material world tube. On each
rest-frame maximal Cauchy section $\Sigma$ we obtain three finite
Borel measures $\mu_K,\mu_E,\mu_R$ on spacetime by integrating
the Kodama flux, the energy measured by the normal and the
Lorentzian length $\sqrt{-g(j,j)}$ of the energy current
$j=-T(N,\cdot)^\sharp$, respectively. For dust the last density
is $\rho$ times the Lorentz factor of the particles relative to
$N$, so the last measure is rest mass.
Write $m_3(U)=\max\{\mu_K(U),\mu_E(U),\mu_R(U)\}$.

\begin{theorem}[Enclosed energy]
In this model the support of each measure is
$\Sigma\cap\mathcal T$, the closure on the section of positive
dust density. The total Kodama charge equals $M_*$. For closed $U$,
having this entire charge is equivalent to containing the material
section. Following the dust between any two measuring sections
transports both the Kodama and rest measures exactly.
For a compact $U\subset\Sigma$ and any $C\ge C_{\min}(\partial U)$,
\[
 m_3(U)\ge\alpha M_*\ \Longrightarrow\ C>D M_*,
 \qquad 0<e\le m_3(U)\ \Longrightarrow\ C>30e>8\pi e.
\]
The first bound holds also for the infimum over these regions
and sections. Both inequalities apply to the corresponding
integrals of any enclosed measurable collection of particles.
\end{theorem}

\begin{proof}
At each positive label the normal in construction units is
$N=\cosh\eta\,\partial_t+(\Gamma/X)\sinh\eta\,\partial_a$.
The three densities are $\rho\Gamma\cosh\eta$,
$\rho\cosh^2\eta$ and $\rho\cosh\eta$. As in the diameter
estimate, the volume density in normalized angular measure
is $4\pi R^2X/(\Gamma\cosh\eta)$. The axis has measure zero.
Rescaling multiplies the volume by $c^3$ and each density by
$c^{-2}$. The three measures are therefore the pushforwards
of $c\ud m$ times normalized solid angle with respective
weights $1$, $\cosh\eta/\Gamma$ and $1/\Gamma$.
Only $\cosh\eta/\Gamma$ depends on the section. Following
the dust thus preserves both the Kodama and rest measures.

The largest measure on any region is at most $1.094$ times
the Kodama charge. On a centred material ball the latter equals
the Misner--Sharp mass computed from the area radius. Since
$m'>0$ in the interior, each measure has full support on
$\Sigma\cap\mathcal T$. A closed set of full charge must
contain that support. The diameter and area estimates now
give the inequalities, with a uniform lower bound for all
sections in the fractional case.
\end{proof}

\subsection{Past completeness and Cauchy extensions}

Every future causal geodesic extends to arbitrarily early affine
times. Indeed, without a past endpoint its clock $\tau$ must
tend to $-\infty$ by the compactness argument above. Write
$l=\tau/M$. In construction units let $E=-g(U,\dot\gamma)/M$,
where $\gamma$ is the geodesic and $U=\partial_t$ in the dust.
Continue this observer into vacuum by
\[
 U=A_b\partial_v-q_b\partial_r,\qquad
 q_b=q(b,r),\qquad A_b=(\Gamma(b)+q_b)^{-1}.
\]
The two definitions agree at the edge by the change of
coordinates. On the early part of the geodesic, for fixed constants
$A_0,B_0>0$ the two geodesic equations give
\[
  \dot l\le B_0 E,\qquad
  \dot E+\frac{A_0 E\dot l}{l^2}\ge0 .
\]
In the dust, $R_t\le0$ and $X_t\le0$ at sufficiently early
times give $\dot E\ge0$ by the time equation. To see the sign of
$X_t$, use $-q R^2 X_t=kk'R^2+m'R-mX$. On $a\le2$ the sign
follows from the central comparison of Section~\ref{sec:dust}.
On $2\le a\le b$ the quadratic term dominates uniformly as
$h\to\infty$ since $R\ge S+kh$ and $X=O(1+h)$.

In vacuum, $-\tau\le2r$ since at $v<0$ the edge at advanced
time $v$ has radius at least $h\ge-v$. Thus $r\ge4M$ when
$l\le-8$. The cone inequality then makes $ME=\Gamma(b)\dot v-
A_b\dot r$ comparable to $\dot\tau=\dot v-\dot r$. The
geodesic equation gives
\[
 M\dot E=q_b r|\dot\omega|^2-
 \frac{M}{q_b r^2}(q_b\dot v+A_b\dot r)^2 .
\]
The radial component $q_b\dot v+A_b\dot r$ in the observer's
frame has magnitude at most $ME$. Since $q_b\ge1$ and
$M/r\le2/|l|$, this proves the second inequality.
The inequalities apply to the respective smooth expressions,
including the dust expression on the closed set of material
times. Thus $E\exp(-A_0/l)$ is nondecreasing. To see this even
with repeated crossings, compare on the complementary intervals
and use the dust derivative on the closed set, adding a small
positive linear function before applying the first-decrease
argument. Since $l<0$, the energy is bounded towards the past.
The first inequality now precludes $l\to-\infty$ in finite
affine time. At a finite past parameter endpoint the geodesic
therefore has a limit in spacetime. To continue a nonconstant
geodesic, use a small chart there with a future increasing time
coordinate $s$ whose differential is timelike. Cone comparison
gives $\|\dot\gamma\|\le C\dot s$ in coordinates. Bounded
Christoffel symbols imply $|\ddot s|\le C'\dot s^2$, hence
$|\ud\log\dot s/\ud s|\le C'$. The finite range of $s$ bounds
the velocity, and the geodesic equation then bounds the
acceleration. The velocity thus has a limit too, and the local
existence theorem continues the geodesic.

We next show that this spacetime has no proper Cauchy extension
under the following hypotheses. Take a connected, locally compact,
$\sigma$-compact Hausdorff space with a closed partial order and
compact order intervals. Assume that ordered pairs can be joined
by continuous ordered paths. Through each point $x$ require an
endless continuous ordered curve whose later points are strictly
to the future of $x$ and to the future of a neighbourhood of
$x$, with the reverse property to the past. Suppose an open
embedding sends the endpoints of causal arcs to ordered pairs
and takes a constructed initial slice to an acausal set meeting
every endless ordered path. First suppose also that the scalar
curvature and the exterior Kretschmann scalar admit continuous
extensions to the target.

Write $S$ for the image of the initial slice and $B$ for a
compact set in the extension. We first show that the part of
$S$ causally related to $B$ is compact. The future and past of
$S$ are closed. For instance, through a point outside the future
of $S$ the assumed endless curve meets $S$ at a later point $p$.
All nearby points precede $p$ and, by closedness of the order,
do not follow $p$. Acausality therefore keeps them outside the
future of $S$. The intersection of the two closed sets is $S$.

Suppose at some point $x$ there were no neighbourhood whose
past meets $S$ in a set contained in a compact set. The same
failure must occur at some predecessor of $x$ on the boundary of
each compact neighbourhood of $x$. Indeed every path from outside
that neighbourhood to a point sufficiently near $x$ crosses its
boundary. If the bound held at every boundary predecessor, a
finite cover would give it near $x$ too. For this cover the
other boundary points can be excluded by closedness of the order.
Using a compact exhaustion we could thus choose a backward chain
of strict predecessors leaving every compact set, each still in
the closed future of $S$. Join the steps by ordered paths and
continue to the future along an endless curve. This path cannot
meet $S$, since a strictly earlier member of the chain already
follows some point of $S$. This contradicts the Cauchy property.
Finitely many such local bounds suffice on $B$, and the past
of $B$ is closed by compactness and closedness of the order.
Reversing time proves the claim.

We now show that the inverse image of $B$ is compact. Choose $R_0$
larger than the edge radius on the initial slice and all radii
of the part of that slice just bounded. In vacuum $r\le R_0$,
since a timelike line at a larger fixed radius would connect
the event to the slice. Also $v\le V(R_0)$, where $v=V(r)$
on the exterior part of the initial slice. Otherwise one could
wait at $R_0$ and take an ingoing null ray to the event.
The edge radius tends to infinity as $v_b\to-\infty$, bounding
$v$ below. In the dust choose a lag $B_0\ge3$ with
$R_b(B_0)>R_0$. The early escape path with $B_0$ in place of
$3+2M$ takes every sufficiently early particle to this edge
radius, from which one can wait for the initial slice. This
bounds the dust lag above. In vacuum the invariant
$48M_*^2/r_{\rm phys}^6$ excludes approach to zero radius.

Finally the part of the past of $B$ following the central event
at lag one is compact. Indeed finitely many local future comparison
points for $B$ give a finite union of compact diamonds containing
this closed set. Since the scalar curvature at the centre is
$4/(3c^2h^2)$, some central event at lag $0<\delta<1$ cannot
precede any point of $B$. To see what this excludes, set $a=x^3$.
On the body we have $3x^2(X_h-A)\le C h$ for some $C>0$.
Near the centre this follows by differentiating the parabolic
formula in the lag, where $|\partial_h X_h|=O(a^{-2/3})$.
Away from the centre use smoothness for bounded $h$ and the
linear growth estimate for large $h$. Thus the path
$h=\delta e^{-Cx}$ satisfies the outgoing cone inequality.
By waiting at fixed labels it reaches all events with
$0<h\le\delta e^{-Cb^{1/3}}$. From the edge, rays of constant
$P>0$ then reach all retained vacuum events with $P$ sufficiently
close to $P_*$, since the edge value increases strictly to $P_*$
as $h$ decreases to zero. This excludes approach to the deleted
front on both sides. The inverse image of $B$ is closed and now
confined to compact coordinate boxes with their matching edge
identified. It is compact. Local compactness of the target makes
the image closed as well as open, hence surjective.

\topic{Replacing the curvature hypotheses by local isometry}
Keep the causal and topological conditions. Around each target
point require a regular metric in coordinates with $C^2$
coefficients and $C^1$ inverse. In the overlapping charts
the embedding is a $C^3$ map with invertible differential
which pulls this metric back to the physical metric. A finite
cover of any compact set gives curvature bounds there. At the
centre this bounds $4/(3c^2h^2)$, where $h$ is the lag. In
vacuum the angular bivector is an eigenvector of the curvature
operator with eigenvalue $4M/(c^2r^3)$. Here the contraction
uses both orders of the two indices with no factor $1/2$.
Bounds on the coordinate coefficients bound this eigenvalue. The argument
requires no choice of a bounded orthonormal frame in an
indefinite metric. These bounds replace the two separate
curvature-extension hypotheses in the exclusion argument.

\topic{Time orientation}
We may instead derive the causal relation on the target from its
metric. Take a connected second-countable Hausdorff space covered
by four-dimensional coordinate charts, with the regular metric
and inverse above and a continuous timelike observer in each
chart. The observer selects the future cone by the sign of its
scalar product with a causal velocity. Generate the relation by
continuous arcs with future causal derivatives at interior
parameters, allowing concatenation and pauses. Assume causality,
compact point diamonds and the Cauchy property of the embedded
section. Every time-oriented isometric open embedding satisfying
these conditions is surjective.

Indeed, to check time orientation it suffices to compare the
target observer pulled back by the inverse differential with
the source observer. The Lorentz signature and the Cauchy--Schwarz
inequality give the same future cone for both observers.
Differentiating the chart expression for the embedding therefore
transports every source causal arc.

A continuous timelike observer gives a narrow open cone of straight
timelike segments in a small coordinate ball. This provides local
future and past comparison arcs through each point. To prove
closedness of the relation at a limiting pair $(x,y)$, first replace
$x$ by a point $x'$ just to its timelike past. The approximating
second endpoints eventually lie in a compact diamond between $x'$
and a fixed point to the timelike future of $y$. Thus $x'$ precedes
$y$. A second compact diamond allows $x'$ to tend to $x$.

The target is locally compact by its charts and hence metrizable
under the stated topological hypotheses. Choose an auxiliary
compatible metric. From any point choose a causal successor whose
distance is at least half the supremum of the distances to successors
truncated at one. The resulting chain cannot converge. At a putative
limit, the local comparison above would give a single distinct
successor for every sufficiently late point. Their step sizes
would then be bounded away from zero. Joining the steps by ordered
paths and repeating the construction to the past gives an endless
line. Inserting short timelike arcs at the start ensures the local
comparison property. Thus all the order hypotheses used in the
extension argument follow.

\subsection{The four local masses on a spherical boundary}
\label{sec:four}

On a rest-frame maximal section $\Sigma$ let $U\subset\Sigma$
be compact, with relative boundary the image of a smooth injective
immersion $z:S^2\to\Sigma$. We may take the derivatives in any
spacetime chart. Choose Gaussian coordinates along the section.
In the physical metric $g$, let $\mathbf H$ be the trace, without
averaging, of the second fundamental form of the surface.
With area $A$, write
\[
  m_H=\sqrt{\frac{A}{16\pi}}
   \left(1-\frac{1}{16\pi}\int g(\mathbf H,\mathbf H)\ud A\right),
  \qquad m_4(U)=\max\{m_3(U),m_H\}.
\]
The three volume terms can all be integrated against the full
Riemannian volume of $\Sigma$. Changing from the comoving chart to
Cartesian areal coordinates identifies the two Gram densities on
the material part. The stress vanishes on the exterior. Thus for
each of the three scalars $f_k$ the equality
$\mu_k(U)=\int_U f_k\ud V_\Sigma$ holds on every Borel set.

\begin{theorem}[Uniform bound for four masses]
\label{thm:four}
Use the same spacetime as above. For any assignment $e\le m_4(U)$,
take $m=e$ or $m=\min\{e,M_*\}$. Whenever $m>0$ and
$C\ge C_{\min}(\partial U)$,
\[
  C\ge 30.4\,m>30\,m>8\pi m .
\]
The infimum of $C/m$ over all these choices is finite and at
least $30.4$, even allowing the parametrization and Gaussian
coordinates to vary. It remains finite for smooth domains.
No positive lower bound on $m/M_*$ is imposed.
\end{theorem}

\begin{proof}
Project $z$ by the areal chart of the section. The inverse chart
is smooth with injective differential, so this gives an embedded
sphere on the Cartesian frontier. Pass to isotropic coordinates.
For the two tangent vectors of the sphere, take the Gram matrix
and project the ambient covariant second derivatives to the
orthogonal complement. Contract with the inverse Gram matrix.
The signed squared norm of this trace, integrated against
the induced area and divided by $16\pi$, is exactly $W_H$ in
the isotropic calculation above. The trace is continuous even
at the centre. Multiplying the metric by $c^2$ multiplies area
by $c^2$ and squared mean curvature by $c^{-2}$, so $m_H$
scales by $c$. The material section determines the radial
fields entering the formula, even at the edge by one-sided
limits. Changing the Gaussian coordinates preserves the result.

For a smooth immersion in the isotropic chart we claim the
stronger estimates in construction units
\[
     m_H \le 0.057\,d,\qquad m_H\le 0.0885\,Y_A ,
\]
where $d$ is now the Euclidean chord diameter in areal
coordinates and $Y_A$ the area radius. The polar decomposition
of the differential gives the adapted frame. We use a dilation
identity and a variance estimate in place of geodesic polar
coordinates.

First suppose the surface avoids the centre. In the notation
of the isotropic calculation put $\lambda=R/\rho$,
$Z=\lambda X$, and let $X^\top$ be the tangential projection
of $X$. Set
\[
 B=H_eN_e+(1-w)\rho^{-2}X^\top .
\]
Since $1-w=(2x-u^2)/(1+w)\le1.05x$, orthogonality and the
estimate for $I(x^2)$ give
$\int\|B\|^2\ud\mu\le T_e+1.05^2 I(x^2)\le1.0125 T_e$.
Apply the Euclidean first variation to the field
$\lambda(Z-z_*)$ for any constant vector $z_*$. Using
$\rho\lambda'=(w-1)\lambda$ gives
\[
 \int\lambda\langle Z-z_*,B\rangle\ud\mu
 =\int \lambda^2(2-(1-w)(1-z))\ud\mu
 \ge 1.915\int\lambda^2\ud\mu .
\]

Take $z_*$ to be the mean of $Z$ for the probability measure
proportional to $\lambda^2\ud\mu$. If $V$ is the variance
and $Q$ the covariance matrix, average
$\|Z-Z'\|^4\le d^2\|Z-Z'\|^2$ over two independent copies.
Expansion about the mean and the second moment inequality give
\[
 4V^2+4\operatorname{tr}(Q^2)\le 2d^2V.
\]
Since $\operatorname{tr}(Q^2)\ge V^2/3$, we get $V\le3d^2/8$.
Cauchy--Schwarz in the dilation identity now yields
\[
 Y_A^2=4\int\lambda^2\ud\mu
 \le\frac{4(3/8)1.0125}{1.915^2}d^2T_e
 \le 0.644^2 d^2 T_e .
\]
Combine this with $W_H\ge0.823 T_e$ and $T_e\ge1$.
If $1-0.823 T_e$ is positive, use
$\sqrt{T_e}\le(1+T_e)/2$ in $m_H=Y_A(1-W_H)/2$ to obtain
the claimed bounds. Otherwise $m_H\le0$. A surface through the
centre can be translated by arbitrarily small vectors in the
isotropic chart to avoid it. The area radius, Hawking mass and
areal chord diameter converge by smoothness and compactness.
This proves the estimates in both cases. In physical units,
chord comparison and $35\cdot0.057<2$ give
$35\,m_H<C_{\min}$.

The chord and covering estimates for the three fluxes give
$30.4\,m_3\le C_{\min}$. Taking the maximum proves the uniform
bound, which persists under the cap. For finiteness, choose
the material ball on the visible section, use its Kodama
charge and lift the round parametrization by the inverse
areal chart. Its boundary has finite circumference.
\end{proof}

\begin{corollary}[A larger uniform coefficient]\label{cor:four-refined}
Under the hypotheses of Theorem~\ref{thm:four} one has
\[
             \frac C m\ge\frac{2000}{57}>35 .
\]
For the three matter integrals alone one has
$C_{\min}\ge35.3\,m_3(U)$ on every compact region of a measuring
section.
\end{corollary}

\begin{proof}
For any compact region the intrinsic ball estimate and the
estimate for measurable collections give, in physical units,
\[
  35.3\,m_3(U)\le C_A(\partial U),\qquad
  m_3(U)\le0.045\diam(\partial U).
\]
Since $35.3\cdot0.045<2$, this proves the second assertion.

For the Hawking mass retain the full chord estimate
$m_H\le0.057d$ in physical units. Since $d\le\diam(\partial U)$,
twice the diameter is at least $(2000/57)m_H$. The area bound
$m_H\le0.0885Y_A$ gives the same conclusion for $C_A=2\pi Y_A$.
Taking the maximum of the four masses proves the first assertion,
also after imposing the ADM cap.
\end{proof}

These estimates apply directly on the relative boundary in
spacetime, with lengths computed along physical arcs. We can
also prescribe an interior triaxial subregion of Kodama charge
$\beta M_*$ for any $\alpha\le\beta<1$. Choose a material
ellipsoid and vary its scale continuously. Its boundary has
zero charge. By taking ellipsoids sufficiently close to balls
we can bracket the desired fraction. Conservation gives the
same charge on every measuring section. The subregions are
nonspherical, while the total source remains spherical.

\subsection{Uniform bounds on the same spacetime}

For a concentric sphere in the matter, strict increase of area
radius gives a unique shell label $a$. The Kodama charge is
$c m(a)$, which equals the Misner--Sharp mass since
$1+R_t^2-\Gamma^2=2m/R$ in construction units. In the exterior
the metric in the advanced-time and radial directions is
\[
 c^2\begin{pmatrix}-(1-2M/r)&1\\1&0\end{pmatrix}.
\]
The physical area radius $R=cr$ has differential $(0,c)$, so
$R(1-|\nabla R|^2)/2=cM=M_*$. The charge is constant there
and the strict gap at the edge persists outward.

\begin{proof}[Proof of Theorem~\ref{thm:unified}]
Take $P=\inf_\Sigma 2\pi r_b(\Sigma)$, and for $P_\alpha$ take
the infimum of $C_{\min}$ over compact regions with
$m_3(U)\ge\alpha M_*$. The round edge on the early slice gives a
finite upper bound for both numbers. The uniform estimates prove
that both exceed $D M_*$. On a smooth compact region the area
measure and arc lengths agree with the corresponding quantities
in the Cartesian chart. This proves parts 1 and 2, since each
integral of a captured collection is bounded by the associated
measure of the region. For part 3 apply Theorem~\ref{thm:four}
and the radial computation above. By Corollary~\ref{cor:four-refined},
the infimum of $C/m$ over smooth domains and positive admissible
masses lies in $[2000/57,\infty)$.
\end{proof}

\subsection{Two separately conserved dust components}

\begin{corollary}[A constituent of prescribed charge]
Given $0<\beta<1$, one may arrange that a smooth dust component
with Kodama charge $\beta M_*$ has nonspherical support on every
measuring section, in the Cartesian areal coordinates of that
section. The infimum of $C_{\min}$ over all smooth compact
enclosures of that component on such sections is finite and
strictly greater than $D M_*$.
\end{corollary}

\begin{proof}
Take $\alpha=\beta$ in the construction. Choose an interior ball
in material coordinates with charge exceeding $\beta M_*$. Fit
a triaxial ellipsoid around it inside the matter. For $e>1$ close
to one, its defining function can be taken to be
$e^2x_1^2+e x_2^2+x_3^2$. Choose a smooth cut-off equal to one
on the ball and positive exactly inside the ellipsoid. If its
weighted charge is $Q$, multiply it by $\beta M_*/Q<1$ to get
a concentration $q$. Split the density as $q\rho+(1-q)\rho$.
The concentration is constant along each comoving worldline.
Both components obey the geodesic and continuity equations, and
their stresses add to the source of the original metric.

The closure of the positive set of the first component is the
transported ellipsoid. Its unequal axis radii and central symmetry
exclude a spherical support about any centre after the strictly
increasing radial change of coordinates. Transport preserves the
two Kodama charges. Apply the mass-fraction bound to any
enclosure. The regular boundary of the component itself gives
a finite upper bound for the infimum. The second component is
present everywhere the total density is positive. Thus the
total stress and geometry are still spherical.
\end{proof}

\subsection{A toroidal component with prescribed charge}

A different concentration gives a support which cannot be made
spherically symmetric even by a homeomorphism. In the same
development fix $\alpha\le\beta<1$. Choose $0<a<d<b$ and set
$s=x_2^2+x_3^2$. In material coordinates take
\[
 E_{a,d}=\{x:(2s-d^2-a^2)^2+4s x_1^2\le(d^2-a^2)^2\}.
\]
On this set $a^2\le s\le d^2$. The pair
$(2s-d^2-a^2,2\sqrt{s}\,x_1)$ ranges over the closed disk of
radius $d^2-a^2$. Together with $(x_2,x_3)/\sqrt{s}$ it gives
product coordinates with smooth inverse. In particular the
boundary is regular, and the solid retracts onto a circle.
A compact connected spherically symmetric subset of three-space
is a point, a ball, a shell or a sphere, as one sees from its
interval of radii. None admits such a retraction. Indeed its
first cohomology vanishes, whereas the inclusion of a retract
would pull back the lifted circle cocycle to its nonzero class.

Expanding the inequality gives
$s(\|x\|^2-d^2-a^2)+a^2d^2\le0$. As $a$ tends to zero and
$d$ tends to $b$, the interiors exhaust the open ball off the
axis. The omitted axis and the material edge carry zero charge.
Smooth concentrations positive inside these solids and zero
outside can thus capture more than $\beta M_*$. Scale one down
to charge exactly $\beta M_*$ and transport it with the dust.
On every measuring section the support of the first component
is homeomorphic to a disk times a circle. Its own smooth
boundary has finite circumference, while the infimum of
$C_{\min}$ over its regular enclosures exceeds $D M_*$. The
second component still fills the entire positive-density region
of the spherical source.

\subsection{Null expansions and energy conditions}

On a smooth spherical boundary $F$ choose null normals $\ell,k$
with $g(\ell,k)=-2$. In each spacetime chart compute their
expansions by tracing the normal contractions of the covariant
second derivatives of a local parametrization. The signs of
both traces may be reversed together. In an orthogonal tangent
frame of equal lengths one obtains
$u=-\theta_\ell\theta_k=g(\mathbf H,\mathbf H)$.
The product is unchanged by interchanging the normals or
rescaling them reciprocally. The transformation law for the
second derivatives and connection terms identifies it in the
dust and exterior charts, including the overlap. Thus every
choice of Gaussian coordinates gives the same continuous
function on the boundary. Transferring its integral by the
boundary homeomorphism gives
\[
 m_H(F)=\sqrt{\frac{\mu(F)}{16\pi}}\left(
 1-\frac{1}{16\pi}\int_F u\,d\mu\right),\qquad
 35m_H(F)< C_{\min}(F),
\]
where $\mu$ is induced area. This gives the Hawking mass in the
four-mass estimate directly from the null expansions.

For future causal vectors $v,w$, the two contractions of $v,w$
with the dust velocity have the same sign, so $T(v,w)\ge0$.
For any vector $v$ we have $T(v,v)\ge0$. Splitting $v$ into
components parallel and orthogonal to the dust velocity gives
$T(v,v)+\rho\,g(v,v)/2\ge0$. Hence $\operatorname{Ric}(v,v)\ge0$
for every vector.

On the late slices one may describe compact fillings by a
regular local defining function and test the outward null
trace in the exterior chart. The outermost filling in this
class has boundary area $16\pi M_*^2$, area circumference
$4\pi M_*$ and twice intrinsic diameter $4\pi M_*$. These
slices are distinct from the maximal sections in the necessity
test.

\subsection{Rigidity of the kinetic description}

The two components also have an exact description by particle
measures. Use unit rest mass, physical four-velocity $U$ and
physical proper density $\rho$. For a transported concentration
$q$ put $\nu_x=q(x)\rho(x)\delta_{U(x)}$ on the future mass
shell, and replace $q$ by $1-q$ for the second species. In a
physical chart let
$\ud\lambda(x,v)=\ud\nu_x(v)\sqrt{|\det g(x)|}\ud x$.
These measures agree under tangent lifts. For every compactly
supported $C^1$ test function $\psi$ in the position and velocity
coordinates over the chart we have
\[
  \int \left(v^i\partial_{x^i}\psi-
      \Gamma^i_{jk}v^j v^k\partial_{v^i}\psi\right)\ud\lambda=0 .
\]
The differential operator is tangent to the mass shell, so only
the restriction of the test function to the shell matters.
To prove the identity, restrict $\psi$ to the velocity graph.
The geodesic equation supplies its vertical derivative, and
conservation of the component current gives the integral
identity. The second moment
$\int g(v,\cdot)\otimes g(v,\cdot)\ud\nu_x(v)$ is the
component stress. Summing over the species recovers all
sixteen coordinate Einstein equations.

One can recover the occupation measure from any measuring section.
Push the rest-current crossing measure of each species to the
material labels $a\in\R^3$. Take its product with proper time
$\ud s$ and restrict to $s<c\,g(\|a\|)$, where $g$ is the upper
comoving time in construction units. The image under the particle
paths is exactly the occupation measure in the material chart.
Each path solves the geodesic spray equation throughout its
lifetime. For the toroidal concentration the difference between
each of the three matter densities and the corresponding density
of the first species has $L^1$ norm at most
$1.094(1-\beta)M_*$ on every measuring section. The same bound
holds for the difference of the integrals on every region.

This concentration at one velocity is forced by the metric.
Indeed, in the comoving chart the three diagonal spatial stresses
vanish. Each is an integral of a square against a nonnegative
measure. Hence almost every velocity is orthogonal to all three
spatial basis vectors. On the future unit mass shell this leaves
only the comoving velocity. The remaining diagonal equation fixes
the weight. By change of charts the result holds throughout the
matter, and in vacuum the measure vanishes. Thus any two species
of nonnegative finite shell measures with finite second moments
satisfying the stress equations pointwise on the fixed metric
have the same sum at each event and the same summed occupation
measure. If the second moments are specified only almost
everywhere, the pointwise conclusion holds only almost everywhere.
At positive density the momentum marginal admits no Lebesgue density. A smooth
velocity distribution would require a change of metric.

\subsection{The closed transitive causal order}

Let $J$ be the causal relation generated by the chart arcs and
$K$ the intersection of all closed transitive relations containing
$J$. Recall the clock $\tau$ and the injective map
$X=(\tau,Y)$ used in the endpoint argument. The estimate
\[
           d(X(x),X(y))\le C(\tau(y)-\tau(x))
\]
passes to $K$ because it defines a closed transitive relation.
It gives antisymmetry. Each continuous function nondecreasing
for $J$ is also nondecreasing for $K$.

We use three further monotone functions. Write
$W(a)=\exp(\int_0^a\lambda(z)\ud z)$ for the weight in the
late barrier and $P_b(h)=P(R_b(h),v_b(h))$. In vacuum take
\[
  \max(v,0),\qquad -\min(r,S(b)),\qquad
  \max\{P,P_b(\epsilon W(b))\}.
\]
In the matter extend the first two by $0$ and $-S(b)$, and
the third by $P_b(W(b)\min\{\epsilon,h/W(a)\})$. The
extensions agree at the edge. The second function is nondecreasing
because $S(b)<2M$ and the radius cannot increase along a
future causal arc below $2M$. Monotonicity of the third follows
by using the barrier for every smaller positive $\epsilon$.

At any regular upper endpoint the last function is strictly
below $P_b(0)$. Inverting the edge function bounds material
lag away from zero in its past. In vacuum the first two functions
bound $v$ above and $r$ away from zero. A lower bound on $\tau$
then bounds $r$ above and $v$ below since $\tau=v-r$. In the
matter it bounds the lag above. These estimates confine the
part of the past in question to a compact box. In particular every
$K$-diamond is compact. For nearby endpoint pairs use a
slightly earlier lower bound and a later timelike comparison
event to obtain a common compact box. For $J$ this bounds the
closure of each diamond. As the endpoints approach the same
point, the distance estimate and injectivity give the no-return
condition for strong causality.

Fix $t$ and restrict $K$ to pairs $(x,y)$ for which
$\tau(x)<t<\tau(y)$ implies the existence of an intermediate
event of clock value $t$. This restriction is closed. Indeed,
for a convergent sequence whose limiting clock values strictly
straddle $t$, the intermediate events lie eventually in a common
compact box and have a convergent subsequence. Splitting at
the middle clock value shows transitivity, and continuity along
arcs gives inclusion of $J$. By minimality the restriction
equals $K$.

Take a maximal chain in a diamond through its endpoints. Its
closure is still a chain, so it is compact. A gap in its clock
image would have two endpoints, and the interpolation just proved
would allow us to enlarge the chain. Thus the image is an
interval. The clock is injective on the chain and has a
continuous inverse. This gives a continuous ordered path
joining the endpoints.

Extend both exterior null coordinates to the dust by their
values at the edge at the same comoving time. These monotone
functions, together with the material lag estimates, give the
two confinement bounds for each constructed maximal or late
section. For any fixed event its future below the section and
its past above the section lie in compact boxes. An ordered
tail in such a box converges by the clock estimate. Every
endless continuous $K$-ordered path must therefore meet each
of these sections. This argument does not require $K=J$.

It remains to show that each intersection consists of one
event, allowing pauses in the parametrization. For any open
chart neighbourhood $U$, the pairs whose whole $K$-diamond lies
in $U$ form an open set. Indeed a sequence of points in the
diamonds outside $U$ would have a subsequence converging to
such a point for the limiting pair. A closed transitive
inequality on chart endpoints valid on arcs in $U$ passes to
these pairs. To see this, restrict $K$ by requiring the inequality
whenever the diamond lies in $U$. The resulting relation is
closed and contains $J$. It is transitive since for
$(x,y),(y,z)\in K$ the diamond from $x$ to $z$ contains
both smaller diamonds. It therefore equals $K$.

At a point $p$ of the spacelike graph take a normal covector
$\ell$ and a future timelike observer $N$. Put $L=\ell(N)\ell$.
Positivity of the metric on $\ker\ell$ gives $L(v)>0$ for
nonzero future causal $v$. Compactness of the coordinate unit
sphere gives $L(v)\ge\epsilon\|v\|$ on all nearby cones.
Pairing the coordinate displacement with a norming functional
and applying the scalar mean value inequality gives
$L(y-x)\ge\epsilon\|y-x\|$ on arcs, hence on nearby $K$-pairs.
First-order tangency gives
$|L(y-p)|\le(\epsilon/2)\|y-p\|$ on the graph close to $p$.
Thus $p$ is locally unrelated to distinct graph points.

To determine the side near $p$, choose a short future timelike
continuation to $q$ accessible from every point sufficiently
near $p$. If such a point $y$ with $pKy$ and $y\ne p$ were
on or below the section, the path from $y$ to $q$ would meet
the section inside the small diamond of $p,q$. Local acausality
and antisymmetry exclude this. The past argument reverses time.
Along any continuous ordered path the strict future side is then
preserved, as one sees by considering the first return to the
section. This proves uniqueness.

Every intermediate relation $J\subseteq R\subseteq K$ consequently
admits the same early and late Cauchy sections. Conversely, every
set meeting each endless continuous $R$-ordered path in one event
has the corresponding property for $J$. Thus the lower bounds
apply for any such choice of relation, with the same maximality
and end conditions.

\subsection{Surface and causal conventions}

Before returning to the necessity question, we collect the
conventions relevant to a comparison with \cite{dust}.

\begin{enumerate}
\item Two parametrizations of the same embedded sphere give the
same Hawking integral. After projection both are injective and
have the same image, so change of variables identifies their
integrals. The result is independent also of the Gaussian
coordinates used along the section.
\item On a regular compact region of the section one can construct
the area measure directly by assembling the chart Gram densities.
It is the unique measure satisfying the local area formulas. Uniform
estimates on small balls identify $C_A$ with $\sqrt{\pi A}$. The
intrinsic arc distance agrees with that on the Cartesian frontier.
These statements require no lower bound on the captured mass.
\item On the late sections the round filling through $2M$ in
construction units is weakly outer trapped and contains every
competitor in the stated smooth class. This holds also if
one only requires, near each exterior boundary point, a regular
smooth local sublevel description of the filling with nonpositive
outgoing null trace. The defining functions need not agree on
overlaps. Both definitions give the same round apparent horizon.
\item The integer degree is defined cohomologically. We need
no identification with a degree defined by triangulations or
regular values. For the rotational measurement the marking
pairs opposite meridians by a symmetry.
\item We use the Cauchy-surface formulation of global hyperbolicity
on the source and causality with compact point diamonds on the
target, with the arc convention stated above. No general
equivalence of definitions of causal curves is assumed.
\end{enumerate}

\subsection{Enclosing the matter on a maximal slice}

We can now state the obstruction using sets of events alone.
Recall that $\mathcal T$ consists of events whose comoving
material vector has norm at most $b$, and $Y$ is the Cartesian
areal projection. Consider a measuring section $\Sigma$ and a
compact set of events $U$ satisfying
\[
           \Sigma\cap\mathcal T\ \subseteq\ U\ \subseteq\ \Sigma .
\]
Here we allow the constructed disks and every section in a
smooth spacetime chart satisfying the Cauchy, maximal graph
and rest-end conditions. Measure the boundary of $Y(U)$ with
the physical metric of the section in areal coordinates, using
the definition of $C_A$ by intrinsic balls.

\begin{corollary}[Enclosure of the material section]
For any $M_*>0$ and $D>0$ there is a delayed collapse of mass
$M_*$ with an entirely visible measuring section and
\[
 D M_* < \inf_{(\Sigma,U)}
       \min\bigl\{ 2\diam(\partial Y(U)),\, C_A(\partial Y(U))\bigr\}.
\]
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:main-max} with $\alpha=1$. The early
visible disk and its closed material ball give an admissible
pair. For every measuring section, $Y|_\Sigma$ is a homeomorphism
onto $\R^3$ taking the material section to the closed ball of
physical radius $r_b(\Sigma)$, and taking relative frontiers to
frontiers. Thus $Y(U)$ is a compact enclosure of this ball.
Angular projection and the intrinsic ball estimate give
\[
  \min\{2\diam(\partial Y(U)),C_A(\partial Y(U))\}
  \ge 2\pi r_b(\Sigma)\ge 2\pi c(0.8T)>DM_* .
\]
The last bound is independent of the pair. Taking the infimum
proves the assertion.
\end{proof}
The conclusion concerns the restriction to maximal slices in
the prescribed rest frame. We next allow the measuring slice
itself to vary without the maximality condition.
% File: question
\section{Short hoops on freely chosen slices}\label{sec:question}

We now allow the choice of a smooth, complete, asymptotically flat
spacelike Cauchy slice $\Sigma$. A compact domain $Q\subset\Sigma$
has to contain the closed matter support in its interior, and its
boundary $F$ must be a smooth sphere. The mass $M$ is again the ADM
mass in the rest frame. All lengths on $F$ are measured in the
induced metric.

Let $\mathcal C$ be the family of nonempty plane sections of the
unit sphere, including small circles and the limiting one-point
sections. We call a diffeomorphism $P\colon \Sph\to F$ a marking.
With the convention of~\cite{dust} put
\[
 C_{\rm circ}(F)=\inf_P\sup_{C\in\mathcal C}
                      \operatorname{length}_F(P(C)).
\]
For comparison, use $C_2(F)=2\diam_F F$ and
$C_A(F)=\sqrt{\pi\,\operatorname{area}(F)}$. All three give
$2\pi R$ on the ordinary round sphere of radius $R$.
For $C_{\rm circ}$ the lower bound follows by joining preimages of
two antipodes with a great circle and measuring both arcs.
The last two quantities require no choice of marking.

Flanagan~\cite[pp.~26, 35, 45]{flanagan} already observed that
$C_2/m$ can be arbitrarily small without a horizon. His example
uses surfaces of constant lapse approaching the singular source
of a static axisymmetric vacuum metric of mass $m$.
Here we keep a smooth dust body fixed and make all the marked
circles short on a single enclosing sphere.

\begin{definition}[The sufficiency question]\label{def:test}
Fix $D>0$. If one such $\Sigma,Q$ gives $C_{\rm circ}(\partial Q)<DM$,
must there be an event unable to communicate with future null infinity?
The same question can be asked with $C_2$ or $C_A$. A related local
question asks whether the chosen slice must contain a smooth closed
embedded marginally outer trapped surface, with the outward normal
pointing towards the end.
\end{definition}

Taking $D=4\pi$ gives the usual coefficient. We prove that the
answer is negative for every $D>0$, even with a strict inequality.
One marking works for all the circles at once. It may depend on
$D$. Section~\ref{sec:fixed} explains why this qualification matters.

\topic{Sweep widths}
At $p\in F$ consider continuous surjections $c\colon[0,1]^2\to F$
with $c(t,0)=c(t,1)=p$. Write $c_t(s)=c(t,s)$. The based width is
\[
 C_3(F)=\sup_{p\in F}\inf_c\sup_{0\le t\le1}\ell(c_t),
\]
where $\ell$ is the supremum of sums of intrinsic distances over
finite partitions. Flanagan's families in
\cite[p.~26, eq.~(2.3)]{flanagan} partition the surface away from
$p$. Our $C_3$ allows the loops to overlap.

For $C_{\rm int}$ require each loop to be $C^1$ and integrate
its speed. For $C_{\rm simple}$ require in addition that the
family be jointly smooth and periodic in $s$, that its end loops
collapse to $p$, and that the intermediate loops be simple,
regular and pairwise disjoint off $p$. For $C_{\rm dir}$ further prescribe
an oriented unit tangent $v$ at $p$ and require $c_t'(0)$ to be a
positive multiple of $v$ for every $0<t<1$. Take the infimum over
these families separately for each $(p,v)$, then the supremum over
$(p,v)$. We have
\[
 C_2\le C_3\le C_{\rm int}\le C_{\rm simple}
 \le C_{\rm dir}\le C_{\rm circ}.
\]
For the first inequality the two arcs from $p$ to any point
visited by a loop each have length at least the distance to that
point. Integrated length dominates partition length, and the next
two restrictions can only increase the infimum. The last inequality
follows from the pencil of circles in Section~\ref{sec:short}.

For a free sweep the base point can move. Take a continuous map
$\Sph\to F$ and use the supremum of the partition lengths of
its latitude loops. The essential free width is the infimum of
these suprema over maps that are not nullhomotopic. A marking
gives such a sweep, so this width too is bounded above by
$C_{\rm circ}$.

For each slice let $c_C(\Sigma)$ be the infimum of $C(\partial Q)$
over its admissible enclosures. With $\mathcal T$ the closed
spacetime support of the matter put
\[
 H_{\rm any}(C)=\inf_\Sigma c_C(\Sigma),\qquad
 H_{\rm event}(C)=\inf_{p\in\mathcal T}\ \sup_{\Sigma\ni p} c_C(\Sigma).
\]
One short measurement suffices for the first test. In the second
we follow Flanagan's order of optimization for a world tube
\cite[pp.~27--28, eqs.~(2.4)--(2.5)]{flanagan} at fixed $p$.
Flanagan asks whether the bound holds at some interior event.
For a strict upper bound this amounts to taking the infimum over
such events. We take the infimum over the closed support, including
its boundary. Even at the most favourable event we must consider
every eligible slice through it.
Section~\ref{sec:out-event} specifies the common class of slices
and also allows contact with the support.

\begin{theorem}[Neutral dust, one fixed spacetime]\label{thm:out}
There is a smooth globally hyperbolic Einstein--dust spacetime
with one asymptotically flat end, ADM mass $M=1/512$ and a smooth
future null infinity. All causal geodesics are future complete.
On the selected slices the material support is
compact, connected and nonspherical.
The dust satisfies the dominant, weak and strong energy conditions.
Every event can communicate with that end. There is no black region,
no event horizon and no smooth closed weakly future trapped surface.
For every $\epsilon>0$ the following hold simultaneously.
\begin{enumerate}
\item On one slice there is an enclosing sphere with a marking
for which the supremum of the circle lengths is below
$\min(\epsilon,4\pi M)$. On this sphere $C_2$, $C_A$ and all
the sweep widths just defined satisfy the same strict bound.
The slice stays fixed on the matter and near spatial infinity
as $\epsilon$ varies. The ADM energy, dust rest flux, integrated
proper density and integrated normal energy agree on each such
slice, with zero ADM momentum.
\item On this slice every nonempty compact side with regular boundary
has strictly positive outward future null expansion somewhere.
In particular no such boundary is marginally outer trapped.
On any smooth spacelike Cauchy section the same obstruction holds
for compact sides containing the whole support.
\end{enumerate}
For the admissible sections in Section~\ref{sec:out-event} the same
body also satisfies
\[
 H_{\rm any}(C)=0<4\pi M<\tfrac12\le H_{\rm event}(C)
\]
for the diameter, marked-circle and stated sweep tests. For the free
test use enclosures with spherical frontier. The area claim concerns
the favourable-slice bound alone.
\end{theorem}

At the time of measurement the outer boundary of the dust is
a round sphere of radius $1/4$, so $2M/R=1/64$. An off-centre
vacuum cavity makes the support nonspherical. The dust is expanding.
We make the enclosing surface short by tilting the slice in a
vacuum annulus. This leaves every particle on the same side of
the surface and leaves its position on the slice unchanged.
Theorem~\ref{thm:incoming} considers a solid body moving inward.
Neither construction requires the measuring slice to be maximal
or the circles to lie in planes of a prescribed physical frame.

The two changes are illustrated in Figure~\ref{fig:twist}.
Twisting and stretching the marking reduces the contribution
from motion along parallels. Tilting the slice shortens the
remaining travel between latitudes. Both estimates have to hold
uniformly over the family of circles.

\begin{figure}[htbp]
\centering
\noindent\resizebox{\linewidth}{!}{% File: illustration.tex
%
}
\caption{\label{fig:twist}The equator and its
images under $T$ and $B_{16}\circ T$ of Section~\ref{sec:short}.
The dashed arcs are on the far side. The lower plots show a graph
on the unit sphere with latitude $\theta$,
$f(\theta)=(0.98/11)\arcsin(0.995\sin(11\theta))-0.14$,
and its meridional length rate $\sqrt{1-f'(\theta)^2}$ on separate
vertical scales. At a turn the rate returns to one.
The plots use the flat metric. The proof estimates the total length,
including the turns, uniformly over the circles.}
\end{figure}
% File: out
\section{An expanding neutral dust body}\label{sec:out}

We construct the spacetime in Theorem~\ref{thm:out}. The construction
uses two expanding, marginally bound dust solutions. They agree on an
open region of homogeneous dust, so we can change the centre of one
solution there. This permits an eccentric vacuum cavity while retaining
an exactly Schwarzschild exterior. The spacetime, the matter
worldlines and the mass stay fixed as we vary the Cauchy section
and the marking. We leave the past end of the time interval open.
The dust expands, so a requirement of inward motion would exclude
this example.

\subsection{Local fields and matching}

Write $x\in\R^3$ for the material label, $a=|x|$, and $t$ for proper
time along the lines of constant $x$. In a patch with centre $z$ and
smooth profile $J$, put $r=|x-z|$ and set
\begin{align*}
 D&=J+\tfrac23 rJ', & L&=1+tJ, & Y&=1+tD,\\
 A&=L^{2/3}, & R&=rA, & X&=Y L^{-1/3},\\
 m&=\tfrac29 r^3J^2, & \rho&=\frac{JD}{6\pi LY}.
\end{align*}
Throughout the patch $J,D\ge0$ and $L,Y>0$. With $\delta$ Euclidean,
the metric and stress tensor are
\begin{equation}\label{eq:out-local}
 g=-\mathrm dt^2+G,\qquad
 G=A^2\delta+(X^2-A^2)\mathrm dr^2,\qquad
 T=\rho\,\mathrm dt^2 .
\end{equation}
At either centre the profile is locally constant, so $X=A$ there and
the Cartesian expression extends smoothly. The vector $\partial_t$ is
unit future timelike and geodesic, since $g_{tt}=-1$ and $g_{ti}=0$.
In particular the matter has zero pressure and no charge.

Take a smooth nondecreasing function $\chi$, zero on $(-\infty,0]$,
one on $[1,\infty)$ and strictly between zero and one on $(0,1)$.
Choose $|c|=1/16$. The two profiles are
\[
 B(r)=\frac34+\left(\frac{3}{32r^{3/2}}-\frac34\right)\chi(8r-1),
 \qquad F(r)=\frac34\chi(64r-1),
\]
where $B=3/4$ near zero. Use $(z,J)=(c,F)$ if $|x-c|<3/64$
and $(0,B)$ elsewhere. In the collar $1/32<|x-c|<1/16$ we have
$a<1/8$ and both profiles are identically $3/4$. There $G$ is
isotropic and $\rho$ depends only on $t$. Thus the two Cartesian
fields coincide throughout a neighbourhood of the matching sphere.

Write $D_J=J+2rJ'/3$ and $V=3/(32r^{3/2})$. On the transition
interval $1/8<r<1/4$ we have $V\ge3/4$ and $D_V=0$, so
\[
 D_B=\tfrac34(1-\chi(8r-1))
       +\tfrac{16}3 r(V-\tfrac34)\chi'(8r-1)>0 .
\]
Thus $B>0$, with $D_B>0$ inside $1/4$ and $D_B=0$ outside and at
that radius. Also $D_F\ge F\ge0$ and $F>0$ exactly for $r>1/64$.
For $a\ge1/4$ we have $m=M=1/512$ and
\begin{equation}\label{eq:out-vacuum}
 R=a\left(1+\frac{3t}{32a^{3/2}}\right)^{2/3},\qquad
 X=R_a,\qquad R_t=\frac{1}{16\sqrt R}.
\end{equation}
In $(t,R)$ the radial metric is
$-\mathrm dt^2+(\mathrm dR-R_t\mathrm dt)^2$, the outgoing
Painlev\'e--Gullstrand form with $R_t=\sqrt{2M/R}$.

For the time domain set
\[
 H(a)=\int_2^a\frac{\chi(s-2)}{16\sqrt s}\ud s,\qquad
 \tau=t+H(a),\qquad \Omega=\{(t,x):\tau>-b\},
\]
using a zero integrand for $s\le2$. Thus $H=0$ for $a\le2$,
$0\le H'\le1/16$, $H(a)\le a/16$, and
$H'=1/(16\sqrt a)$ for $a\ge3$. We choose $0<b<1/10$ so that on
each patch
\begin{equation}\label{eq:out-duration}
 (2b+H(a))\max(J,D_J)\le\tfrac14 .
\end{equation}
Indeed, for $a\le2$ choose $b=1/(16(K+1))$ with $K>0$ bounding
$|B|+|D_B|+|F|+|D_F|$ on $[0,2]$. For $a\ge2$ use $2b+H(a)\le a$
and the vacuum formula. Hence $L,Y\ge3/4$ on $\Omega$ and $X>0$.
There are no shell crossings in either patch.

\subsection{Einstein equations and the material mass}

For $r>0$ the spatial metric in polar coordinates is
$X^2\mathrm dr^2+R^2\mathrm d\omega^2$. Direct differentiation gives
\[
 R_r=X,\qquad R_t^2 R=2m,\qquad R_{tt}R^2=-m,\qquad
 4\pi\rho R^2 X=m'=\tfrac23 r^2 JD .
\]
Dividing the spatial components by their squared scale factors gives
\begin{align*}
 \operatorname{Ric}_{tt}&=-X_{tt}/X-2R_{tt}/R,\\
 \operatorname{Ric}_{rr}/X^2&=X_{tt}/X+2X_tR_t/(XR),\\
 \operatorname{Ric}_{\theta\theta}/R^2
 &=\operatorname{Ric}_{\phi\phi}/(R^2\sin^2\theta)
 =R_t^2/R^2+R_{tt}/R+X_tR_t/(XR).
\end{align*}
The mixed $tr$ entry vanishes by $R_{tr}=X_t$ and the other mixed
entries vanish. Differentiating the two evolution identities in $r$
gives $X_{tt}/X=-m'/(R^2 X)+2m/R^3$ and
$X_tR_t/(XR)=m'/(R^2X)-m/R^3$, without dividing by $R_t$.
Every displayed Ricci component after scaling is therefore $4\pi\rho$.
At a centre the metric is locally $-\mathrm dt^2+A^2\delta$ and
the two expressions $-3 A_{tt}/A$ and $A_{tt}/A+2(A_t/A)^2$
again equal $4\pi\rho$. This proves scalar curvature $8\pi\rho$ and
the full Einstein equation with source $T$. At points on
the polar axis we first rotate the chart so that the coordinate
change has a smooth local inverse. For a future
causal vector $v$ the energy current is $\rho v^t\partial_t$ and
\[
 T(v,v)-\tfrac12\operatorname{tr}_g(T)g(v,v)
 =\tfrac12\rho\big((v^t)^2+G(v_x,v_x)\big).
\]
Thus both the dominant and strong energy conditions hold.

The Cartesian volume factor is $A^2X=LY$, whence
\[
 \rho(t,x)\sqrt{\det G(t,x)}=\rho(0,x)=JD/(6\pi).
\]
This gives current conservation and a direct mass computation. For
the unmodified centred profile the radial integral at $t=0$ is
$\int_0^\infty m'(r)\ud r=M$. Inside the displaced matching ball
the original density is constant. Its mass there equals
$\tfrac29(3/64)^3(3/4)^2$, precisely $m_F(3/64)$, so replacing
it preserves the integral.

Let $\iota_f(x)=(f(x),x)$ be a smooth spacelike graph in $\Omega$
over all of $\R^3$,
with $h_f=\iota_f^*g=G(f(x),x)-\mathrm df^2$ and future unit normal $n$.
Then $n^t=(1-|\mathrm df|_{G^{-1}}^2)^{-1/2}\ge1$ and the determinant
identity gives $n^t\sqrt{\det h_f}=\sqrt{\det G}$. Consequently
\begin{equation}\label{eq:out-masses}
 \int \rho\ud V_{h_f}
 \ \le\ \int \rho n^t\ud V_{h_f}=M
 \ \le\ \int T(n,n)\ud V_{h_f}.
\end{equation}
All integrals are finite by compact material support. The middle term
is the flux of the rest current. The identity for its pullback also
holds on arbitrary differentiable graphs in the domain. Both
inequalities are equalities when $\mathrm df=0$ on the dust, in
particular on the selected short sections, which have $f=0$ for
$a\le1/2$. The ADM computation requires a choice of end.

\subsection{Causal order and Cauchy sections}\label{sec:out-causal}

We use the least closed transitive relation $\preceq$ containing the
endpoints of future causal arcs in $\Omega$. An arc is continuous on
its closed parameter interval and differentiable on the interior,
with $\dot t\ge0$ and $G(\dot x,\dot x)\le\dot t^2$. The Cauchy
condition uses every continuous ordered curve $\R\to\Omega$ with no
limit in $\Omega$ at either end. Pauses are allowed, and uniqueness
of a crossing refers to the event.

For any finite $T$ there is $\eta_T>0$ with
\begin{equation}\label{eq:out-bounds}
 G\ge\eta_T^2\delta\quad(t\le T),\qquad
 G\ge\tfrac14\delta\quad(t\le b),\qquad
 G\le C^2(1+t)^2\delta\quad(t\ge0)
\end{equation}
for a fixed $C$. Indeed \eqref{eq:out-duration} bounds $J,D$ by
$1/(8b)$. For $t\le T$, $L\le1+\max(T,0)/(8b)$ and $Y\ge3/4$.
For $t\le b$, $L\le9/8$, giving $A,X\ge1/2$. For $t\ge0$,
$A\le L$ and $X\le Y$.

\begin{proposition}\label{prop:out-order}
The relation $\preceq$ is a closed partial order with compact diamonds.
Every comparable pair can be joined by a continuous ordered path.
Every endless continuous ordered curve has a finite past endpoint
on $\tau=-b$ in the ambient coordinates and tends to $t=+\infty$
to the future. Every smooth spacelike graph satisfying
$|f(x)+H(a)|<b/2$ is Cauchy.
\end{proposition}

\begin{proof}
Time is nondecreasing along causal arcs. Put
$d_0(p,q)=\max\{|t_q-t_p|,|x_q-x_p|\}$. The speed estimate gives
\[
 d_0(p,q)\le C_T(t_q-t_p),\qquad
 C_T=\max(1,\eta_T^{-1}),\qquad p\preceq q,\quad t_q<T.
\]
To see the passage to the closed order, impose time monotonicity and
the disjunction of this estimate with $t_q\ge T$. The resulting
relation is closed, is transitive by the triangle inequality and
contains every causal arc by the mean value theorem. In particular
equal times on an ordered pair imply equality. For $t_q<b$ we get
$\tau_q-\tau_p\ge(7/8)(t_q-t_p)$ since $H$ has Lipschitz constant
$1/16$. For $t_q\ge b$ we have $\tau_q\ge b$. Thus
$\min(\tau,b)$ is nondecreasing. A diamond lies in a bounded closed
coordinate box with $\tau\ge\min(\tau_p,b)>-b$, and is compact.
The same box can be chosen uniformly for endpoints in compact sets.

Consider pairs admitting an ordered trace, indexed by real coordinate
time and held constant before and after the endpoint times. Every
causal arc gives such a trace by intermediate values, and traces
concatenate. The condition is closed locally in the endpoints. Indeed,
put all possible traces in the product of copies of the common compact
box, one copy for each time. The order and prescribed time conditions
are closed in the product, so projection onto the endpoints gives a
closed set. Minimality of $\preceq$ now gives traces for every ordered
pair. The speed estimate ensures continuity.

A finite one-sided limit of coordinate time gives a finite spatial
limit by the same estimate. In the future the lower bound on
$\min(\tau,b)$ excludes the edge. In the past, time cannot approach
$-\infty$, since below $b$ the gain of $\tau$ would force $\tau$ to
drop below $-b$. Thus the past limit of an endless curve lies on the
edge and its future time is unbounded.

For the graph let $Z=t-f(x)$. Near any zero, spacelikeness,
continuity and compactness of the unit sphere give $\mathrm dZ\ge
\lambda\,\mathrm dt$ on the future cones for some $\lambda>0$.
This also gives $Z(q)-Z(p)\ge\lambda(t_q-t_p)$ for nearby ordered
pairs. In detail, suppose the differential estimate holds in a ball
of radius $r$ about $z$ and choose $T>t_z$. Impose the increment
estimate on ordered pairs whenever
\[
 t_q<T,\qquad d_0(z,p)+C_T(t_q-t_p)<r.
\]
The speed bound and the triangle inequality give both strict
inequalities for $(p,w)$ and $(w,q)$ whenever
$p\preceq w\preceq q$. The implication is closed in the endpoints and stable under
composition, and the differential estimate proves it on causal arcs.
Thus it holds for $\preceq$. Along any ordered path every zero
therefore has a neighbourhood of nondecreasing height, with strict
increase for distinct events. By continuity, two zeros force a whole
interval of zeros between them and the path is constant on that
interval. Applying this to the connecting traces gives acausality.
Finally the strip bound and the endpoint limits give opposite signs
along every endless path.
\end{proof}

This gives global hyperbolicity in the usual spacetime sense as
well. In a convex normal neighbourhood the endpoints of a causal
subarc can be joined by a causal geodesic. By finite subdivision
every locally Lipschitz future causal curve is therefore ordered.
The graph $t=-H(a)$ is spacelike by \eqref{eq:out-bounds} and
$H'\le1/16$, so the proposition gives a smooth Cauchy surface.

All comoving lines are endless timelike curves. Hence every smooth
spacelike Cauchy hypersurface in this domain is a graph, even without
the strip condition. Label projection is bijective by the Cauchy
property. Its differential is injective on each tangent space by
spacelikeness, hence invertible, giving a smooth inverse. Thus compact
sides, their frontiers and the closed support transport to label
space, and \eqref{eq:out-masses} applies.

For a section with $f=-H$ on the end and $f$ smooth and spacelike
everywhere, $h_f$ is uniformly comparable with $\delta$. On the end
this follows from $A,X\to1$ and $H'\to0$, and on the remaining
compact set from strict positivity. The length distance on the graph
induces the usual topology, is complete and is proper. No common
positive lower comparison over a sequence of different sections
is required here.

\subsection{The support in the metric of the section}

The positivity set of the density on any section in the domain is
$\{a<1/4,\ |x-c|>1/64\}$. Its closure is
\[
 S=\overline B(0,1/4)\setminus B(c,1/64).
\]
The closed support in spacetime is exactly $\{(t,x)\in\Omega:x\in S\}$.
The set $S$ is compact and connected. For example, each point can be
joined to the outer sphere by continuing the ray from $c$. The
boundary has two disjoint smooth spherical components with different
centres. In particular the outer component alone is round in the
labels. We next show directly that the complete ambient metric of a
selected section detects the asymmetry.

\begin{proposition}\label{prop:out-support}
Suppose $f=0$ on $a\le1/2$ and $h_f$ is uniformly comparable with
$\delta$. For every point $o$ of the section there are $x$ in the
interior of $S$ and $y$ outside $S$ at equal ambient $h_f$-distance
from $o$. There are also two points of $S$ equidistant from $o$
which lie in distinct orbits of the full isometry group of $S$
with the restricted ambient distance.
\end{proposition}

\begin{proof}
For points $v,w$ in the closed ball of radius $1/4$ the ambient
distance is $|v-w|$. The chord realizes that length in the flat
region, and leaving the ball of radius $1/2$ costs at least $1/4$
on the way out and $1/4$ on the way back. This accounts for all
possible shortcuts through the tilted part of the graph.

If distance from $o$ is nonconstant on the outer sphere, choose
a value strictly between two of its values. By continuity and
connectedness this same value occurs on nearby concentric spheres
on either side, giving the desired pair. Otherwise let the common
distance be $d$. An observer inside the sphere must then be the
origin. For one outside, distance to any interior $v$ equals
$d+1/4-|v|$, by the crossing of the sphere and the inward radial
segment. In both cases $-c$ and $c$ give the pair.

For the second assertion, every distance-preserving permutation of
$S$ fixes $0$, the unique point with all distances to $S$ at most
$1/4$. It cannot take $2c$ to $-2c$, since the preimage of $-c$
would have to be the midpoint $c$ of $0$ and $2c$. Let $z(s)$,
$0\le s\le1$, run along a semicircle from $2c$ to $-2c$ of
radius $1/8$ about $0$. The two paths
$(1+s(1-s))z(s)$ and $-z(s)$ lie in $S$ and exchange endpoints.
The difference of their distances from $o$ vanishes somewhere.
At an interior zero their norms differ, and at either endpoint the
midpoint argument applies.
\end{proof}

\subsection{Access to the end and future completeness}\label{sec:out-future}

Every event can reach every prescribed material label at all sufficiently
late times by piecewise timelike paths. First wait at the initial label
$x$ until $s\ge0$. For a target $y$ use the leg
\[
 x(u)=x+u(y-x),\qquad 1+t(u)=(1+s)\exp\big((1+C|y-x|)u\big),
 \qquad 0\le u\le1 .
\]
By \eqref{eq:out-bounds}, $\dot t>\sqrt{G(\dot x,\dot x)}$. We can
wait again at $y$. In particular any causal past set containing
arbitrarily late events on one comoving line contains $\Omega$.
For the null end take $y$ in the exterior and continue along an
outgoing radial null ray. Proposition~\ref{prop:outvisible} shows
that each generator of future null infinity receives such signals
at all sufficiently late retarded times. Thus the black region and
its horizon are empty.

\begin{proposition}\label{prop:out-complete}
Every nonzero future causal geodesic extends to infinite future affine
parameter and has $t\to+\infty$.
\end{proposition}

\begin{proof}
Put $\beta=J/L$, $\delta_1=D/Y$ and $W(v)=X^2\mathrm dr(v)^2$.
At a centre set $W=0$. Differentiation gives
\begin{equation}\label{eq:out-rate}
 \tfrac12\partial_tG(v,v)
  =\tfrac23\beta G(v,v)+(\delta_1-\beta)W(v),\qquad
 0\le W(v)\le G(v,v).
\end{equation}
The formula also holds in the constant cores since $\beta=\delta_1$.
The quantities $\beta$ and $\delta_1$ both lie in $[0,1/b]$ by
\eqref{eq:out-duration}. Along an affinely parametrized geodesic let
$E=\dot t$. The time equation and causality imply
\[
 \dot E=-\tfrac12\partial_tG(\dot x,\dot x),\qquad
 -\frac2b E^2\le\dot E\le\beta E^2\le\frac1b E^2,\qquad
 t\dot E\le E^2\quad(t>0).
\]
Here $E>0$ persists by conservation of the metric square of the velocity
and uniqueness of the solution through zero velocity. Whenever $t>0$,
$E/t$ is nonincreasing, so $t$ grows at most exponentially from any
such time. Hence $t$ remains bounded on finite future affine intervals.
The functions $\log E-t/b$ and $\log E+2t/b$ are respectively
nonincreasing and nondecreasing. These bounds keep $E$ bounded above
and away from zero on every such interval.

The speed estimate now bounds position and velocity in Cartesian
coordinates, and $\min(\tau,b)$ never decreases. Thus the phase
curve stays in a compact subset of the open
phase domain. Local existence, uniqueness and continuation for the
smooth geodesic field give a solution through every future causal
initial datum and an extension of every finite segment in its given
affine parameter. If $t$ were bounded for all future parameter, the
lower bound on $E$ would contradict this.
\end{proof}

\subsection{Why extending the past cannot produce a black region}
\label{sec:past-extension}

The open past edge is a choice of domain. We do not assume that
dust remains smooth when continued backwards. Nevertheless the
escape conclusion is stable under every smooth, time-oriented
globally hyperbolic extension in which the image contains a Cauchy
surface. We require the open isometric embedding $i$ to preserve
the time orientation and retain the same null end. The extension
need not obey a particular field equation
outside $i(\Omega)$.

\begin{proposition}
In any such extension the image is a future set. Every Cauchy
section used in Theorem~\ref{thm:out} is still Cauchy, and every
event of the extension can send a signal to all sufficiently late
points of each generator of the original future null infinity.
\end{proposition}

\begin{proof}
Suppose $i(p)\le y$ with distinct endpoints. By the
Avez--Seifert theorem for globally hyperbolic spacetimes
\cite{minguzzi}, take a causal geodesic between them, affinely
parametrized on $[0,1]$. If it leaves the image, the first exit
time $a$ exists and is positive by openness. Lift the segment
on $(0,a)$ to the original chart. Proposition~\ref{prop:out-complete}
continues the lift through $a$ with a point of $\Omega$ at $a$.
Continuity and uniqueness of limits in the extension contradict exit.
The whole segment lifts. In particular the ambient order between
image points implies the original order.

Take an endless causal curve in the extension. It meets the image
by the assumed Cauchy surface. Its parameter set in the image is open
and upward closed. For parameter domain $\R$ this set is all of
$\R$ or $(a,\infty)$. In the second case use $a+\exp(s)$ as new
parameter. The lifted curve is endless. A past endpoint in the chart
in the second case would put the point at $a$ inside the image.
In all other cases an endpoint would give an ambient endpoint.
Every original Cauchy section therefore meets this curve, and
acausality follows by lifting comparable pairs.

Finally put any added event on an endless causal curve. Its
intersection with the assumed Cauchy surface must be to the future
of that event, by the future set property. From the intersection
the previously constructed signals apply. This proves the claim.
\end{proof}

There is also no identification of a finite point of the null end
with an added spacetime point. In the smooth conformal collar below,
a transverse timelike arc from the interior to that boundary point
puts a whole neighbourhood on the physical side in the future of
some interior event. This uses openness of the timelike cone in a
small coordinate box, with the conformal defining coordinate
decreasing along the arc. A second limit in the extension would
belong to that closed causal future, hence be in the original image.
This contradicts convergence to the boundary in the original collar.

\subsection{Two null expansions and a strict minimum test}

For an orthonormal spacelike tangent pair $e_1,e_2$ let $\mathcal A$
be the sum of the covariant accelerations of two surface curves with
these initial tangents. Use the sign
$\theta_N=-g(N,\mathcal A)$ for a future null normal $N$.
This equals the local first variation of area density along a normal
field with that value. Indeed, differentiating the square root of the
Gram determinant at an orthonormal pair gives
$\sum_i g(\nabla_{e_i}N,e_i)$, and differentiating normality gives
the stated sign. Only the normal component of $\mathcal A$ enters.

\begin{proposition}\label{prop:out-notrapped}
There is no nonempty compact spacelike surface without boundary in
$\Omega$ on which both future null expansions are everywhere
nonpositive.
\end{proposition}

\begin{proof}
For $\epsilon>0$ use the function
$\Phi=t-\epsilon |x|^2/2$. Suppose a compact weakly future trapped
surface is given. On the compact set choose $G\ge\eta^2\delta$ and
$|x|\le D_0$. Take $\epsilon D_0\le\eta/4$. Then $\mathrm d\Phi$
is positive on every nonzero future null vector. At a minimum of
$\Phi$, $\mathrm d\Phi(e_i)=0$. Write $e_i=(u_i,v_i)$.
Since $|u_i|\le\eta|v_i|/4\le\sqrt{1+u_i^2}/4$, we have
$|u_i|\le1/2$. With $\ell,N$ the two future null normals, weak
trapping gives $g(\ell,\mathcal A),g(N,\mathcal A)\ge0$. As
$g(\ell,N)<0$, the normal component of $\mathcal A$ is a nonpositive
linear combination of $\ell$ and $N$, so
$\mathrm d\Phi(\mathcal A)\le0$.

Let $\Gamma_i=\Gamma(e_i,e_i)$ in Cartesian coordinates. Applying
the ordinary second derivative test to the two curves gives
\[
 \mathrm d\Phi(\mathcal A)\ \ge\
 P+\epsilon Q,\qquad
 P=\sum_i\Gamma_i^t,\qquad
 Q=\sum_i\big(|v_i|^2-\langle x,(\Gamma_i)_x\rangle\big).
\]
We show that the right side is strictly positive uniformly for all
sufficiently small positive $\epsilon$. Consider all orthonormal
pairs with $|u_i|\le1/2$ over the compact set. They form a compact
set by the lower bound on $G$. Set $\sigma=u_1^2+u_2^2\le1/2$.
The spatial Gram matrix is $I+uu^\top$ with largest eigenvalue
$1+\sigma$. Since $X\,\mathrm dr$ has spatial dual norm at most one,
$\sum_i W(v_i)\le1+\sigma$. The time connection is
$\Gamma_i^t=\partial_tG(v_i,v_i)/2$. By \eqref{eq:out-rate},
\[
 P\ge\tfrac23\beta(2+\sigma)-\beta(1+\sigma)
   =\tfrac13\beta(1-\sigma)\ge0.
\]
It is strictly positive except possibly on the closed cavity, since
$J>0$ everywhere else, including the vacuum exterior. On the closed
cavity the connection vanishes by flatness on its interior and
continuity. There $Q=\sum_i|v_i|^2>0$. By compactness, $P$ has
a positive minimum on $\{Q\le0\}$ if that set is nonempty, and $Q$
is bounded. This proves the claimed strict inequality and supplies
the contradiction at the minimum.
\end{proof}

The proof only asks for two twice differentiable tangent curve germs
forming an orthonormal pair at each point, with the two independent
future null normals and the indicated expansion inequalities.
The same calculation excludes the corresponding inequalities for
the pointwise rates of change of area density. This includes
the case where both expansions vanish.

\subsection{An outward barrier for compact sides}

We now test the outward expansion alone. Let $Q$ be a compact
subset of the section in label coordinates. A regular boundary
is locally given by $Q=\{\psi\le0\}$, $\partial Q=\{\psi=0\}$
with $\psi$ smooth and $\ud\psi\ne0$. Its future outgoing normal is
$n+\mathrm d\iota_f(\nu)$, where $\nu$ is the outward unit normal
within the section.

We also use a pointwise test for a general compact $Q$. At each
$x\in\partial Q$ require two twice differentiable curves in
$\iota_f(\partial Q)$ through $\iota_f(x)$ with orthonormal initial
velocities. Require a future null normal $N$ to this pair with
$\theta_N\le0$ and
\[
 g(N,\mathrm d\iota_f(v))\ge0
 \quad\text{whenever }x+sv\notin Q\text{ for all sufficiently small }s>0.
\]
We call this weak outer trapping. At a regular boundary the last
condition selects the outward normal up to a positive factor.

\begin{proposition}\label{prop:out-outer}
On any smooth spacelike Cauchy section every compact side containing
the entire closed support fails the weak outer trapping condition.
On a selected short section this holds for every nonempty compact
side. In particular no such side has a marginally outer trapped
boundary. For a smooth boundary there is a point of strictly positive
outgoing expansion and a local outgoing deformation giving strictly
positive area density derivative there.
\end{proposition}

\begin{proof}
First suppose $S\subset Q$. In the vacuum use the optical function
and the outgoing future null vector
\[
 U=t-\int_1^R\frac{d\xi}{1+1/(16\sqrt\xi)},\qquad
 K=X\partial_t+\partial_a,\qquad
 \mathrm dU=-\frac{g(K,\cdot)}{X(1+R_t)} .
\]
Minimize $U\circ\iota_f$ on the compact nonempty set
$Q\cap\{a\ge1/4\}$. In the graph radial direction,
$g(K,\mathrm d\iota_f(\partial_a))=X(X-f_a)>0$. Thus the
minimizer belongs to $\partial Q$. If $a>1/4$, every graph direction
of positive pairing immediately leaves $Q$. At $a=1/4$ the whole
sphere is in $Q$, so the tangential derivatives of $U\circ\iota_f$
on that sphere vanish. Positive pairing therefore implies strictly
outward radial derivative, and these rays again leave $Q$.
Nearby frontier points are all in $a\ge1/4$, because $S$ contains
the full inner collar of this sphere.

At the minimum $K$ is normal to any tangent pair on the frontier.
Its pairing with graph vectors is nonzero as a linear functional.
The outward condition forces the functional of any outward future
null normal to be a positive multiple of this one, by containment
of the corresponding open half-spaces. The same proportionality
then holds for the normals, since the null condition and time
orientation fix their component along $n$.

For a unit tangent $v$ orthogonal to $K$,
\[
 g(\nabla_vK,v)=\frac{K(R)}{R}=\frac{X(1+R_t)}{R}>0 .
\]
Indeed $v$ is a sum of an angular unit vector and a multiple of the
null generator. The angular metric is $R^2\mathrm d\omega^2$ and
$\nabla_K K$ is proportional to $K$. At $a=1/4$ the same differential
identity follows from the one-sided vacuum derivatives and smooth
matching. Twice differentiating $U$ on a boundary curve at its
minimum yields $-g(K,\nabla_v v)\ge g(\nabla_v K,v)$, with the
acceleration taken along that curve. The trace is strictly positive.

On the special sections $f=0$ on $a\le1/2$. If $Q$ has a point
with $a>1/4$, the minimum over the vacuum portion occurs at
$a>1/4$, since $U$ is constant on $a=1/4$ and strictly decreases
along graph rays in the vacuum. This does not require $S\subset Q$.
Otherwise take a point of maximum $a$ on $Q$. For $a>0$, comparison
with the Euclidean supporting sphere at $t=0$ gives spatial outward
trace at least $2/a$. The time contribution is nonnegative by
\eqref{eq:out-rate} with $\sigma=0$ in the preceding proof.
For a singleton at the origin the requisite tangent frame cannot
exist.

Finally, near a regular boundary point a smooth defining function
with nonzero differential provides the outward unit gradient in
$h_f$. This gives one smooth field $V=n+\mathrm d\iota_f(\nu)$
along the nearby graph. The deformation
$\iota_f(y)+sV(y)$ has strictly positive first derivative of the
area density at the selected point for every orthonormal tangent
frame. This is a local statement about area density.
\end{proof}

The graph is diffeomorphic to $\R^3$. By Jordan--Brouwer separation,
each connected smooth closed embedded surface in it bounds a compact
side. With the normal pointing towards the end, the proposition
therefore excludes every such marginally outer trapped surface
on the selected sections.

\subsection{Reference sections through every material event}\label{sec:out-event}

Here we compare $H_{\rm any}$ and $H_{\rm event}$ on the same
class of sections. We use smooth spacelike Cauchy graphs in $\Omega$
with $f(x)=-H(a)$ for all sufficiently large $a$. On each graph
the induced metric is uniformly comparable to $\delta$ and its
length distance is complete and proper. The closed material support
is $S$ and the rest flux is $M$. The ADM charges are computed in
Proposition~\ref{prop:outcharges}. A compact
enclosure $Q$ in the labels must contain $S$, with contact allowed.
One may impose an additional condition on $Q$ provided the closed
unit ball is admitted. For the free test require a spherical
frontier. Evaluate each test on $\partial Q$ in the metric of the
graph. The directional and marked-circle widths are $+\infty$
unless the frontier admits a smooth spherical parametrization
with smooth inverse.

For a general frontier we take the intrinsic distance to be the
infimum of lengths of finite joins of elementary arcs and their
reversals, with value $+\infty$ if there is no joining path.
An elementary arc is continuous on $[0,1]$ and differentiable on
$(0,1)$. It has a continuous length function whose derivative on
$(0,1)$ is its metric speed. Its length is the increment of that
function.

\begin{proposition}\label{prop:out-reference}
For every $p$ in the closed spacetime support there is a section
through $p$ in this class such that every compact $Q\supset S$
satisfies
\[
  2\diam_{h_f,\partial Q}(\partial Q)\ \ge\ \tfrac12 .
\]
On that same section every essential continuous free sweep of a
spherical $\partial Q$ has a loop of intrinsic partition length at
least $1/2$.
\end{proposition}

\begin{proof}
Put $T=t_p>-b$. We build a section equal to $T$ on $a\le2$ and
to $-H$ near infinity. For $D_0\ge |T|+4$ take
\[
 f_T(x)=T-(T+H(a))\chi\!\left(\frac{H(a)-D_0}{D_0}\right).
\]
The graph stays in $\Omega$ since both $T$ and $-H(a)$ exceed
$-b-H(a)$. It is bounded above by $|T|$. On the transition
$|T+H|\le3D_0$ and wherever the derivative can be nonzero we have
$a\ge D_0$. Thus
\[
 |\mathrm df_T|_\delta
 \le \frac{1+3\|\chi'\|_\infty}{16\sqrt{D_0}} .
\]
Choose $D_0$ large enough to put this upper bound strictly below
$\min(\eta_{|T|+1},1/C_{|T|+1})$, using the constants of
\eqref{eq:out-bounds} and Proposition~\ref{prop:out-order}.
This proves spacelikeness, and the speed estimate gives acausality
directly. The endpoint limits place every endless ordered path
strictly below this graph near its past endpoint and above it in
the future, so the graph is Cauchy. It has the required end and
agrees with $T$ on the whole support. This construction allows
arbitrarily late $T$.

Every point of $\partial Q$ has $a<1/5$ or $a\ge1/4$, since
$1/5\le a<1/4$ is interior to $S$. On the second part the vacuum
metric and radial graph give, with $w=x/a$ and $v_\perp=v-
\langle w,v\rangle w$,
\[
 h_{f_T}(v,v)=A^2|v_\perp|^2+
 \big(X^2-(\partial_a f_T)^2\big)\langle w,v\rangle^2,\qquad
 | \mathrm dw(v)|\le 8\sqrt{h_{f_T}(v,v)} .
\]
Indeed $A\ge1/2$ by \eqref{eq:out-duration} and $a\ge1/4$.
For any unit $n$ the function
\[
 P_n(x)=
 \begin{cases}
 0 & a<1/5,\\
 \langle n,w\rangle/8 & a\ge1/4
 \end{cases}
 \quad (x\in\partial Q)
\]
is continuous on the frontier, and the absolute value of its
derivative along any elementary boundary arc is bounded by the
metric speed. Applying the mean value theorem to the length
primitive plus or minus $P_n$ and passing to finite joins and
infima shows that its oscillation between any two points is bounded
by their intrinsic distance. Take the last points in $Q$ along the
rays $\pm n$. They exist by compactness, have $a\ge1/4$ and are on
the frontier. The jump of $P_n$ is $1/4$, proving the first claim.

For a spherical frontier, connectedness and the gap in radii put
the entire frontier in $a\ge1/4$. The radial projection
$w\colon\partial Q\to\Sph$ is essential. Indeed, if it were
nullhomotopic it would extend over $Q$ by the Hopf line argument
in the section on spherical enclosures and free sweeps below.
Gluing this extension to radial projection off $Q$ would extend
the identity of a large sphere over its ball, after rescaling the
target. This is impossible. By the composition argument there,
the radial projection of an essential sweep is essential as well.

Some projected loop must pass through the antipode of its initial
point. Otherwise the shorter great-circle arcs to the initial
point would contract each loop continuously in latitude, leaving
a map that factors through an interval. Let $n$ be the initial
point of such a projected loop. On the original loop, $P_n$ goes
from $1/8$ to $-1/8$ and back. The corresponding partition has
length at least $1/4+1/4$.
\end{proof}

For the diameter and the based, integrated, simple, directional and
marked-circle tests the general comparisons give a lower bound by
twice the intrinsic diameter. On the unit sphere all these tests and
the free test admit the common short witnesses of Theorem~\ref{thm:out}.
Thus for each of these tests $C$, with the enclosure convention just
given,
\[
 H_{\rm any}(C)=0,\qquad
 H_{\rm event}(C)\ge\tfrac12>4\pi M .
\]
The argument for $H_{\rm event}$ uses just one reference graph
through each event. Both bounds persist if the class of sections
is enlarged. We draw no conclusion here about the area of arbitrary
enclosing surfaces.
% File: outend
\section{Charges and future null infinity}\label{sec:outend}

The expanding model of Theorem~\ref{thm:out} uses two exterior
coordinates. The Cartesian labels measure the ADM charges on the
chosen graph. The areal radius gives an affine parameter along
escaping light rays. We derive both descriptions from the same
synchronous metric.

\subsection{The end of the spacelike graph}

Write $a=|x|$, $\omega=x/a$, and let $\sigma$ be the round unit
sphere metric. In the vacuum region $a\ge 1/4$ we have
\[
 g=-\ud t^2+X^2\ud a^2+R^2\sigma,\qquad
 R^{3/2}=a^{3/2}+\tfrac{3}{32}t,\qquad X=R_a=\sqrt{a/R}.
\]
The power identity holds on the positive branch. In fact
$H(a)\le a/16$ and $a\ge1/4$ give
$(3/32)(b+H(a))/a^{3/2}<1$. The time orientation is increasing $t$. We use
$0<b<1/10$ and the region $t>-b-H(a)$.

\begin{proposition}\label{prop:outcharges}
Suppose the smooth spacelike graph $t=f(x)$ equals $-H(a)$ for $a\ge 2$,
where $H'(a)=1/(16\sqrt a)$ for $a\ge 3$. Its first and second
forms $\gamma,K$ satisfy, componentwise for all sufficiently large $a$,
\begin{align*}
 |\gamma_{ij}-\delta_{ij}|&\le 2a^{-1},&
 |\partial_k\gamma_{ij}|&\le 4a^{-2},&
 |\partial_l\partial_k\gamma_{ij}|&\le 10a^{-3},\\
 |K_{ij}|&\le 2a^{-5/2},&
 |\partial_kK_{ij}|&\le 4a^{-7/2}.
\end{align*}
The ADM energy and mass are both $1/512$. The three momentum
integrals vanish already at each sufficiently large radius.
\end{proposition}

\begin{proof}
Set $\tau=t+H(a)$. The whole chart has $\tau>-b$, and on the
end our graph is $\tau=0$. There $H(a)=\sqrt a/8+c$ for $a>3$,
with $c$ constant. Use $z=a^{-1/2}$ and set
\[
 P=\left(1-\tfrac{3}{32}z^3 H(a)\right)^{1/3},\quad
 T=P^4,\quad S=P^{-2}-(H')^2,\quad J=S-T.
\]
Thus $P=(R/a)^{1/2}$ and $X=P^{-1}$ on the graph. The change
$\ud t=\ud\tau-H'\ud a$ gives
\[
 \gamma_{ij}=T\delta_{ij}+C x_i x_j,\quad C=J/a^2,\qquad
 \beta=B\partial_a,\quad B=H'/S,\qquad N=P^{-1}/\sqrt S .
\]
Here the ADM convention is
$g=-N^2\ud\tau^2+\gamma(\ud x+\beta\ud\tau,\ud x+\beta\ud\tau)$
at $\tau=0$. In particular the unit normal
$N^{-1}(\partial_\tau-\beta)$ is future pointing since its
$t$ component is $(1+BH')/N=N>0$. The inverse spatial metric
has tangential and radial coefficients $T^{-1},S^{-1}$.

For control of derivatives, every leading term of order $z^j$
used below has the exact form $z^j F(z)$ for large $a$, with
$F$ smooth at zero. Its radial derivative is
$-z^{j+2}(jF+zF')/2$. Apply this rule to
$P^3=1-3z^2/256-3cz^3/32$. It gives
\begin{align*}
 P &= 1-z^2/256+O(z^3),&
 T &= 1-z^2/64+O(z^3),\\
 S &= 1+z^2/256+O(z^3),&
 J &= 5z^2/256+O(z^3).
\end{align*}
In particular $T,S,N$ are positive near infinity. To see the
component estimates, put $D=a^{-1}\partial_a$. Differentiation
of $T\delta_{ij}+Cx_ix_j$ bounds each first and second derivative
respectively by
\begin{align*}
 &a|DT|+a^3|DC|+2a|C|,\\*
 &a^2|D^2T|+|DT|+a^4|D^2C|+5a^2|DC|+2|C|.
\end{align*}
The displayed expansions and $|x_i|\le a$ give the claimed constants.

Take $K=(\mathcal L_\beta\gamma-\partial_\tau\gamma)/(2N)$.
The relevant cancellation occurs at order $z^3$. Indeed the
tangential and radial coefficients, in a Euclidean orthonormal
frame, obey
\begin{align*}
 2N K_T &= BT'+2BT/a-\tfrac18 z^3P
          =-z^5/1024+O(z^6),\\
 2N K_S &= BS'+2B'S+\tfrac1{16} z^3P^{-5}
          =3z^5/2048+O(z^6).
\end{align*}
The last terms in the first expressions come from differentiating
the spacetime metric at fixed label $x$. For the radial Lie
derivative use $BS'+2B'S=2H''-BS'$ and $H''=-z^3/32$.
Thus $K_T=-z^5/2048+O(z^6)$ and
$K_S=3z^5/4096+O(z^6)$. Applying the preceding Cartesian
derivative estimate with $T,C$ replaced by
$K_T,(K_S-K_T)/a^2$ proves the bounds on $K$.

Finally take the outward Euclidean normal $\omega$ and Euclidean
area element $\ud A_0$ on $|x|=a$. Summation over the Cartesian
indices gives the exact integrand and energy
\[
 (\partial_j\gamma_{ij}-\partial_i\gamma_{jj})\omega_i
     =2a(C-DT),\qquad
 E(a)=\frac{1}{16\pi}\int_{|x|=a}2a(C-DT)\ud A_0
     =\tfrac12 a^3(C-DT).
\]
Since $a^3C\to 5/256$ and $a^3DT\to 1/64$, we obtain
$E(a)\to1/512$. For the momentum the integrand before the factor
$1/(8\pi)$ is
\[
 (K_{ij}-(\operatorname{tr}_\gamma K)\gamma_{ij})\omega_j
   =\left(K_S-S(2K_T/T+K_S/S)\right)\omega_i .
\]
Its integral vanishes by oddness. The limit of
$\sqrt{E(a)^2-|\mathbf P(a)|^2}$ is therefore the same positive mass.
\end{proof}

All bounds and fluxes depend only on the common end. For a graph
that coincides with such a reference graph outside a larger compact
set, the calculations apply there without change.

\subsection{A smooth outgoing collar}

With $M=1/512$ the expansion speed is
$v=R_t=1/(16\sqrt R)=\sqrt{2M/R}$. Define
\[
 D_0(R)=\int_1^R\frac{\sqrt s}{\sqrt s+1/16}\ud s,\qquad
 u=t-D_0(R),\qquad z=R^{-1}.
\]
For $R\ge1$ we have $(R-1)/2\le D_0(R)\le R-1$.
To invert this coordinate map, put
\[
 t=u+D_0(R),\qquad F_u(R)=R^{3/2}-\tfrac3{32}t,\qquad
 x=F_u(R)^{2/3}\omega .
\]
Whenever $R>2+4|u|$, these bounds give $t>0$ and $F_u(R)>1$.
Consequently the positive side of the collar
\[
 z(2+4|u|)<1,\qquad u\in\R,\qquad \omega\in\Sph
\]
is smoothly identified with the open physical subset defined by
$t>0$, $a>1$ and this collar inequality. The inverse relations
follow from the power identity for $R$. Inside the collar the
closure of the positive side adds exactly
$\mathcal I^+=\{(u,0,\omega)\}$. Here and below this denotes a
conformal completion at the outgoing end only.

Since $X\ud a=\ud R-v\ud t$, substitution gives
\begin{align*}
 g&=-(1-2M/R)\ud u^2-2\ud u\ud R+R^2\sigma,\\
 \bar g=z^2 g
   &=-z^2(1-2Mz)\ud u^2+2\ud u\ud z+\sigma .
\end{align*}
The second expression extends smoothly across $z=0$. The
radial block has determinant $-1$ and the angular restriction is
positive definite. At the boundary $\bar g(\partial_u,\cdot)=
\ud z$, and the induced form is $\sigma$ with null kernel
$\R\partial_u$. Near the boundary on the physical side $\partial_u$
has $\ud t(\partial_u)=1$ and is future timelike. The boundary
generators $(u,0,\omega)$ are affine for every real $u$, since
$\bar g_{uz}=1$ is constant and the coefficient of $\ud u^2$
has a double zero there.

\begin{proposition}\label{prop:outvisible}
From any event, every prescribed generator receives a causal
signal at all sufficiently large retarded times. The final segment
can be a future complete affine null geodesic. The visible set
is the whole region, and its frontier in the region is empty.
\end{proposition}

\begin{proof}
Fix $u,\omega$. The inverse-coordinate formula with
$R=R_0+s$ yields a null ray with $\ud t/\ud s=D_0'(R)>0$.
It stays in $t>0$, $a>1$ once it starts there with $R_0\ge1$,
since $F_u'(R)=3\sqrt R/2-(3/32)D_0'(R)\ge1/2$ for $R\ge1$.
Both $a$ and $t$ tend to infinity and the conformal endpoint is
$(u,0,\omega)$. In the physical metric all $g_{R\mu}$ are constant
and $g_{RR}=0$, so $\Gamma^\mu_{RR}=0$. Thus $s$ is affine.

One can check the affine equation in the original Cartesian
coordinates. Let $V$ be the velocity and $W$ an arbitrary test
vector. In outgoing coordinates $V$ has components $(0,1,0)$,
so $-g(W,V)=\mathrm Du[W]$. Differentiating the pullback quadratic
form in the base direction $W$, with $V$ fixed in the Cartesian
chart, gives
\[
  (\mathrm D_W g)(V,V)=-2\mathrm D^2u[W,V].
\]
Indeed at $(0,1,0)$ the explicit radial derivative of the outgoing
quadratic form vanishes, and its velocity derivative reads off
minus twice the $u$ component. Symmetry of the Hessian now gives
the Euler identity for every differentiable $W(s)$,
\[
 \frac{\ud}{\ud s}[-g(W,V)]
   =-\tfrac12(\mathrm D_W g)(V,V)-g(W',V).
\]

For $u>0$ we have $F_u(1)=1-3u/32<2^{3/2}$ and
$F_u(R)\to\infty$. Choose $R_0$ with $F_u(R_0)=2^{3/2}$.
The starting point is then on the label $2\omega$ at time at
least $u$. The causal access estimate for a fixed exterior label
gives a finite causal connection to this starting point for all
sufficiently large $u$. Appending the ray proves the assertion.
\end{proof}

\subsection{Which ordered curves have endpoints?}

To test for an endpoint before we know that a curve reaches the
exterior, extend the retarded coordinate to $t>0$ by
\[
 R_{\rm aux}=\big(a^{3/2}+\tfrac3{32}t\big)^{2/3},\qquad
 u=t-D_0(R_{\rm aux}).
\]
This agrees with the vacuum formula for $a\ge1/4$. We assign no
geometric meaning to $R_{\rm aux}$ in the interior.

\begin{proposition}
Let $c\colon\R\to\{t>-b-H(a)\}$ be continuous and ordered for
the least closed transitive relation containing the causal legs.
Assume $c$ has no limiting event to the future. Then $c$ has a
unique conformal endpoint in this collar if and only if $u$
is eventually bounded above. Every boundary point is attained
by a continuous ordered curve with no limiting event at either end.
\end{proposition}

\begin{proof}
The future endpoint argument in Proposition~\ref{prop:out-order}
gives $t\to\infty$. If $u\le B$ eventually, then
$D_0(R_{\rm aux})\ge t-B$, forcing $R_{\rm aux}\to\infty$.
For large $R_{\rm aux}$,
\[
 a^{3/2}=R_{\rm aux}^{3/2}-\tfrac3{32}t
 \ge R_{\rm aux}^{3/2}-\tfrac3{32}(B+R_{\rm aux}).
\]
Hence $a\to\infty$. On the rest of the curve we can use the
physical areal radius $R$.

On $a>1$, $t>0$, a future causal tangent satisfies
\[
 R^2|\dot\omega|^2\le\dot u^2+2\dot u\dot R,\qquad
 \dot t=\dot u+D_0'(R)\dot R\ge 0.
\]
If $\dot u<0$ the second inequality forces $\dot R\ge-\dot u$,
contradicting the first. For $\dot u>0$ the first gives
$\dot R\ge-\dot u/2$, and for $\dot u=0$ we have $\dot R\ge0$.
Since $R\ge1$, squaring now gives
\[
 |\dot\omega|\le \dot u+\dot R/R^2
       =\frac{\ud}{\ud s}(u-1/R).
\]
In particular $Z+d\cdot\omega$ is nondecreasing along causal legs
in this open set for $Z=u-1/R$ and every fixed $|d|\le1$.

For continuous ordered curves we need the same inequality for
nearby ordered pairs. Extend the test functions continuously by
using $\max(1,a)$ in the angular normalization and the vacuum
radius, and replacing $t$ by $\max(0,t)$ in that radius. The
extensions agree with the original functions on $a>1$, $t>0$.
Here is why passing to the closed order preserves this local
test. Fix a ball of radius $\rho$ about an exterior point $p$
inside the open set. Choose a time cap $T>t(p)$ and a causal
speed bound $C$ below $T$ in the product coordinates. Call an
ordered pair $(x,y)$ close if
\[
 t(y)<T,\qquad
 \operatorname{dist}(p,x)+C(t(y)-t(x))<\rho.
\]
Every ordered intermediate point splits a close pair into two
close pairs by the speed bound and the triangle inequality.
Requiring the test inequality on close pairs therefore gives
a transitive subrelation of the order. It is closed since the
closeness conditions are open and the extended test is continuous.
It contains the original legs by the derivative inequality. Hence
it equals the order by minimality. This gives local monotonicity
along the continuous curve and thus monotonicity throughout each
segment staying in the open set. Maximizing over $d$ yields
\[
 |\omega(s_2)-\omega(s_1)|\le Z(s_2)-Z(s_1)
 \qquad(s_1\le s_2)
\]
on the tail. Thus $Z$ increases to a finite limit, $\omega$ is
Cauchy and $u=Z+1/R$ converges. This proves eventual collar
membership and uniqueness of the endpoint. The converse follows
from convergence of its $u$ coordinate. For any specified $(u,0,\omega)$
we may start a ray at $R_0=3+4|u|$. Extend its past along its initial
fixed label, letting $t$ decrease to the excluded lower edge as
the parameter tends to $-\infty$.
\end{proof}

\subsection{Extensions retaining the outgoing end}

Section~\ref{sec:past-extension} showed that a single Cauchy set in
the image suffices to preserve every measuring section, assuming a
geodesic between comparable endpoints. For the escape assertion alone
one may use finite chains of segments. Suppose the region embeds
openly into a Hausdorff space with an ambient causal
order which is a closed partial order. Assume comparable points
can be joined by a continuous ordered path and each point lies
on an endless ordered line. Assume the graph remains Cauchy,
the embedding preserves physical causal connections, and each
ambient ordered pair can be joined by a finite chain of continuous
segments on compact parameter intervals. On each open portion of
a segment inside the image its inverse coordinates must solve the
future causal affine equation. 

The first exit argument applies separately to each segment.
Induction over the chain shows that the image contains its entire
ambient causal future. Every ambient point can then reach the
image as before.

Consequently any ambient past set containing at least one point
of every embedded outgoing ray is the entire extension. This
applies to the causal past of a retained future null infinity
under precisely that retention condition. The argument does not
require field equations outside the image or assert existence
of a particular maximal extension.
% File: short
\section{Making every marked circle short}\label{sec:short}

Flanagan~\cite[p.~27]{flanagan} used a smoothed sawtooth to
shorten distances in one direction on a spacelike graph. We shall
use the same idea along the meridians. First we must arrange that
motion along the parallels contributes little to the length of any
marked circle. The longest circle may change as we vary the graph,
so both estimates have to be uniform in the circle. This gives
a direct proof for the present sphere, without appealing to the
general deformation result in~\cite[Theorem~11]{dust}.

\subsection{Suppressing azimuthal length}

For $x=(X,Y,Z)\in\Sph$ and tangent $v$ write
\[
 a(x,v)=\frac{|Xv_Y-Yv_X|}{\sqrt{X^2+Y^2}}
\]
away from the poles and set $a=0$ at the poles. This seminorm is at
most $|v|$. Consider the two diffeomorphisms
\[
 T(X,Y,Z)=\left(X,\frac{Y+XZ}{\sqrt{1+X^2}},
                      \frac{Z-XY}{\sqrt{1+X^2}}\right),
 \quad
 B_L(x)=\frac{(X,Y,LZ)}{\sqrt{1+(L^2-1)Z^2}},\qquad L\ge1 .
\]
The first rotates the last two components and the second has inverse
$B_{1/L}$ on $\Sph$. Both have smooth extensions to diffeomorphisms
of the ambient space preserving radius. For $B_L$ use on the sphere
of radius $r>0$ the normalized stretch with factor
$\sqrt{1+(L^2-1)r^2}$. Its Cartesian denominator is
$\sqrt{1+(L^2-1)Z^2}$, so it and its inverse are regular at the
origin. Set $P_L=B_L\circ T$.

\begin{lemma}\label{lem:azimuth}
Parametrize each round circle $C$ at constant speed by
\[
 C(t)=d n+\sqrt{1-d^2}\,(e_1\cos t+e_2\sin t),
 \qquad 0\le t\le2\pi,
\]
where $n,e_1,e_2$ are orthonormal and $|d|\le1$. Then
\[
 \sup_C\int_0^{2\pi}a(P_L C,(P_L C)')\ud t\longrightarrow 0
 \quad\text{as }L\longrightarrow\infty .
\]
\end{lemma}
\begin{proof}
Put $y=T C$. Differentiation gives
$a(P_L C,(P_L C)')=a(y,y')/\sqrt{1+(L^2-1)y_3^2}$.
The numerator is bounded by a fixed constant times the radius of $C$.
The curve $Z=XY$ contains no nonconstant round circle.
Indeed if $X,Y,Z$ each have only modes $0,\pm1$, the coefficient
at frequency two of $XY$ is the product of the two first Fourier
coefficients. One of $X,Y$ must be constant. Then the equation
$Z=XY$ and that constant coordinate put the circle on a line,
which is impossible. Thus $y_3$ has a null zero set for every
nonconstant circle, by analyticity.

If the supremum does not tend to zero, take a sequence of circles
on which the integrals stay bounded away from zero as $L\to\infty$.
Pass to a convergent subsequence of heights $d$ and frames.
The parametrizations converge in $C^1$. If the limit is a point,
the bound by a constant times the radius suffices.
Otherwise the denominators diverge almost everywhere and dominated
convergence gives the conclusion.
\end{proof}

\subsection{Suppressing meridional length}

First work with $-\ud t^2+\ud x^2$. For a graph $t=f(x)$ its spatial
form is $\delta-\ud f^2$. On $\Sph$ let $z=Z$ and use the smooth
ambient extension
\[
 z(x)=x_3\big/\sqrt{|x|^2+(1-|x|^2)^2}.
\]
It has $|z|\le1$ and at radius one its differential has squared
norm $1-z^2$ and kills the radial direction. Set
\[
 d_n=\frac1{n+2},\qquad
 g_n(z)=\big((1-z^2)^2+d_n\big)^{-1/4}.
\]
For a tangent vector $v$ the ideal speed
\[
 v_n=\sqrt{|v|^2-(1-d_n)^2g_n(z)^2\,\ud z(v)^2}
\]
tends to $a(x,v)$ off the poles and is bounded by $|v|$.
Choose $P=P_L$ first by Lemma~\ref{lem:azimuth}.
For this fixed $P$ the positive excess $(v_n-a)_+$ has integral
tending to zero uniformly over the marked circles. To prove this,
argue by contradiction as in Lemma~\ref{lem:azimuth} and pass to
a convergent subsequence of circles. The marked velocities are uniformly bounded. Away
from polar times use the displayed limit with varying position and
velocity. At polar times the limiting velocity is zero almost
everywhere, since a differentiable curve has zero derivative at
nonisolated points of a level set. Domination gives the assertion.
We may therefore choose $n$ making the ideal lengths uniformly small.

Fix $d=d_n$, $g=g_n$. Compactness gives a neighbourhood $U$ of
$\Sph$ inside $1/2<|x|<3/2$ on which
$(1-d)g(z)|\ud z|\le 1-d/2$. Let $\chi$ be a smooth cutoff supported
there, taking values in $[0,1]$ and equal to one on the sphere.
For an amplitude $h>0$, set
\[
 \Phi(z)=\frac{\pi}{h}\int_0^z g(y)\ud y,\quad
 F_j(z)=\frac{(1-d)h}{\pi}\arcsin\!\big((1-d_j)\sin\Phi(z)\big)-h,
 \qquad f_j=\chi F_j(z).
\]
The graph heights lie in $[-2h,0]$. Differentiation gives
\[
 |F_j'|=(1-d)g
 \frac{(1-d_j)|\cos\Phi|}{\sqrt{1-(1-d_j)^2\sin^2\Phi}}
 \le (1-d)g .
\]
Choose $2h\sup|\ud\chi|\le d/4$, retaining freedom to take $h$
as small as desired. The global slope is at most $k=1-d/4<1$.
This bound is independent of $h$ and $j$.
At every $z$ with $\cos\Phi(z)\ne0$, even along $z_j\to z$,
$|F_j'(z_j)|\to(1-d)g(z)$. There are finitely many exceptional
latitudes. At almost every time on a limiting circle at such a
latitude, the derivative of $z$ along that circle vanishes. The slope
bound gives convergence of actual speed to ideal speed there too.
The same compactness and domination argument now shows that the
errors in integrated speed go to zero uniformly in $C$. The
restrictions of $f_j$ and $F_j(z)$ to the sphere agree, hence
their derivatives on all the relevant paths agree. One $j$ suffices
for every marked circle.

\subsection{Two applications of the slope margin}

We use the closed band $1/2\le |x|\le3/2$.
\begin{proposition}[A local comparison]\label{prop:collar}
Suppose the initial section is spacelike and the metric has
continuous coefficients in a collar of the closed band. Assume
$g_{(0,x)}=A(x)(-\ud t^2+\ud x^2)$ on the band, where $0<A<25$.
The metric may have mixed terms at other times. There are arbitrarily shallow smooth
spacelike graphs supported in the band and markings for which
every marked circle on the unit sphere has arbitrarily small
length in the induced metric.
\end{proposition}
\begin{proof}
After choosing $P,n$ in the flat calculation, fix its $k<1$.
On the compact set of base points in the closed band,
$|v|=1$, $|\alpha|\le k$, at time zero we have
\[
 0<g((\alpha,v),(\alpha,v))<25(|v|^2-\alpha^2).
\]
The same inequalities persist for all sufficiently small $|t|$.
By homogeneity they hold for every $v\ne0$, $|\alpha|\le k|v|$.
Now take $h$ small enough to stay within this common time thickness,
and only then choose $j$. Physical length is at most five times the
flat graph length. Outside the band the graph coincides with the
initial section.
\end{proof}

For the dust solution use instead the explicit comparison from
\eqref{eq:out-vacuum}. In the band for $-1<t\le0$ the two principal
length factors satisfy $1+t\le A\le1\le X$. Choose $2h$ less than
both $b/2$ and $1-k$. The graph $f_j-H$ is spacelike there since
$1+f_j>k$. On the unit sphere all tangential squared lengths
are bounded above by those in the flat calculation. Away from the
band the graph is $-H$ and the estimates in
Section~\ref{sec:out-causal} give the Cauchy property. This supplies
the required common marking and graph, with $f=0$ throughout the
matter and the original end untouched.

\subsection{Which widths become small?}

Any two points of the marked sphere lie on the image of a great
circle. The shorter arc bounds their intrinsic distance by half
the length of the loop. To obtain the directional bound, pull
the prescribed base point and tangent back by $P^{-1}$ and its
differential. Call the resulting point $p$ and normalize the
tangent to a unit vector $v$. Complete them to an orthonormal
frame $p,v,e$. For $0\le\alpha\le\pi$ use the pencil
\[
 c_\alpha(s)=p+\sin\alpha\bigl[
 (1-\cos s)(-\sin\alpha\,p+\cos\alpha\,e)+\sin s\,v\bigr],
 \qquad 0\le s\le2\pi .
\]
The planes through $p$ with normals $\cos\alpha\,p+\sin\alpha\,e$
turn about the tangent line $p+\R v$. Each point of $\Sph$ other
than $p$ lies on exactly one of these planes for $0<\alpha<\pi$.
The formula traverses the corresponding circle once at speed
$\sin\alpha$, with $c_\alpha'(0)=\sin\alpha\,v$. Both end loops
collapse smoothly to $p$. Rescale the two parameters to $[0,1]$
and apply $P$. This gives the required smooth partition for each
prescribed direction, with every loop in the same short family.
The latitude sweep under $P$ is essential since $P$ is a
homeomorphism. These bounds hold for both integrated speed and
partition length.

On a fixed admissible graph the infimum of $C_2$ stays positive
even if we vary the enclosing sphere. Indeed the support contains
a closed ball about the origin of some radius $r_0>0$. Two opposite
rays meet the enclosing sphere at points at least $2r_0$ apart in
the label coordinates. If $h_f\ge c_f^2\delta$ with $c_f>0$, then
$C_{\rm circ}\ge C_2\ge4c_fr_0$. The constant $c_f$ depends on
the graph. For free sweeps on a spherical frontier the antipodal
argument of Proposition~\ref{prop:out-reference} gives a loop
meeting two opposite rays. The two arcs again give the lower
bound $4c_fr_0$. Thus these infima approach zero only as the
graph varies.

Area needs a separate estimate. On the measuring sphere $F$ let
$A(z)$ be the radius coefficient at time $F_j(z)$
in the dust solution, or $A=1$ in the comparison flat metric.
The induced form in $(z,\varphi)$ is
\[
 \left(\frac{A^2}{1-z^2}-(F_j')^2\right)\ud z^2+
       A^2(1-z^2)\ud\varphi^2,\qquad
 b(z)=\sqrt{A^2-(1-z^2)(F_j')^2}.
\]
The potential $\int_{-1}^z b(s)\ud s$ has differential bounded by
metric speed, including at the poles by continuity. Its variation
between the poles is at most the intrinsic diameter. Since $A\le1$,
\[
 |F|=2\pi\int_{-1}^1 A b\ud z
 \le 2\pi\diam F=\pi C_2(F) .
\]
In particular a flat bound $C_2<(\epsilon/\pi)^2$ gives
$C_A<\epsilon$. In Proposition~\ref{prop:collar} both the diameter
and $C_A$ increase by at most a factor five relative to the flat
graph. This follows for area from the two tangential eigenvalue
bounds. Reducing the initial length target gives the simultaneous
claims. Together with the causal and end calculations this proves
Theorem~\ref{thm:out}. The strict lower bound for ordinary great
circles in the next section explains the role of the marking.
% File: fixed
\section{Fixed markings and ordinary great circles}\label{sec:fixed}

The choice of marking in Theorem~\ref{thm:out} matters even on
one fixed enclosing sphere. Throughout this section $|x|=1$ in
the comoving labels and $x$ represents the spacetime event
$(f(x),x)$. We measure lengths in the induced graph metric.
We use smooth ambient diffeomorphisms $Q$ preserving $|x|$,
as in Section~\ref{sec:short}. The identity gives the ordinary
circles in the labels.

\begin{theorem}\label{thm:outfixed}
On any admissible spacelike graph of the expanding example the
following statements hold.
\begin{enumerate}
\item Suppose $|\mathrm{D}Q_x v|\ge\delta|v|$ for every tangent vector
at every point of the unit sphere, where $\delta>0$. Every common
upper bound $L$ on the lengths of all the $Q$-marked circles satisfies
$L\ge 6\delta/5$. Each fixed marking admits such a $\delta$ independently
of the graph.
\item A common upper bound on the lengths of the ordinary great
circles alone is at least $3/20$. There is an ordinary great circle
of length greater than $1/8>4\pi M$ whose image is absent from
every marked family on that graph with all lengths at most $4\pi M$.
Here $M=1/512$.
\end{enumerate}
\end{theorem}

We first clarify which curves occur, then prove the two estimates
and the assertion about their images.

\subsection{The circle system}

Let $n,e_1,e_2$ be an orthonormal frame. An oriented parametrization
before marking is
\[
 c(t)=d n+\sqrt{1-d^2}\,(\cos t\,e_1+\sin t\,e_2),\qquad -1\le d\le1.
\]
Every round circle on the unit sphere has this form. Complete its two
given directions to an orthonormal frame. The centre must be on
the remaining axis and its signed coordinate determines the
radius. Conversely every such frame and height occurs. The image
of $Q\circ c$ is precisely
\[
 S_Q(n,d)=\{x\in\Sph\mid n\cdot Q^{-1}(x)=d\}.
\]
For $|d|=1$ the circle has collapsed to one point. For $|d|<1$,
the unmarked speed is $\sqrt{1-d^2}>0$, and applying
$\mathrm{D}Q^{-1}$ rules out a zero velocity after marking.
Equality of two values implies equality of their cosine and sine
coordinates, hence their parameters differ by an integer multiple
of $2\pi$. Thus the map of $\R/(2\pi\mathbb Z)$ is a closed
embedding. Composing with $x\mapsto(f(x),x)$ keeps it a closed
embedding and gives a smooth regular spacelike loop. Its spacetime
length is exactly the integral of graph speed by the pullback
identity.

Putting $d=\cos\theta$ and $t=\phi$ gives simultaneous latitude
sweeps about every marked axis. Use $\sin\theta$ in place of
$\sqrt{1-d^2}$ for $0\le\theta\le\pi$. This formula extends
smoothly in both angles through the poles. Each fixed $\phi$
meridian extends to a regular marked great circle and stays
regular at the poles. Each point has a unique $\theta$ in the
closed interval, and $\phi$ is unique modulo $2\pi$ away from
the poles.

Two distinct sections meet in at most two points. Pull back by
$Q$ and intersect their two planes with the sphere. Three distinct
points on the sphere therefore determine a unique nondegenerate
marked section, by taking the plane through their preimages.
Distinct marked great circles meet in a pair
$\{x,A_Q(x)\}$, where $A_Q(x)=Q(-Q^{-1}(x))$. Two distinct
points outside such an antipodal pairing determine a unique
marked great circle. Thus these incidence properties persist
simultaneously for all the short circles of the example.

\subsection{A lower bound that survives tilt}

For $|x|=1$ and $x\cdot v=0$ the radial coefficient of the
spacetime metric drops out. Write the graph speed as $s_x(v)$.
Then
\[
 s_x(v)^2=A_x^2|v|^2-\bigl(\mathrm{D}f_x v\bigr)^2,\qquad
 A_x=\left(1+\tfrac3{32}f(x)\right)^{2/3}\ge 9/10 .
\]
Indeed $H(1)=0$ gives $f(x)>-b>-1/10$. For $f(x)\ge0$ the
factor is at least one, and for $f(x)\le 0$ it is at least
$1+f(x)$.

\begin{lemma}
Let $u,v$ be tangent at $x$ and assume that for all real
$\alpha,\beta$ one has
\[
 |\alpha u+\beta v|^2\ge m^2(\alpha^2+\beta^2),\qquad m\ge0.
\]
Then $s_x(u)+s_x(v)\ge (9/10)m$.
\end{lemma}
\begin{proof}
Put $a=\mathrm{D}f_x u$, $b_1=\mathrm{D}f_x v$ and
$k=a^2+b_1^2$. If $k>0$, positivity of the graph form gives
$k^2\le A_x^2|a u+b_1 v|^2$. Also
$|-b_1 u+a v|^2\ge m^2k$. Adding after multiplying the latter
inequality by $A_x^2$ yields
\[
 k\le A_x^2(|u|^2+|v|^2-m^2).
\]
For $k=0$ this follows from $|u|\ge m$.
Thus $s_x(u)^2+s_x(v)^2\ge A_x^2m^2$, which proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:outfixed}, first assertion]
Take the usual polar parametrization before applying $Q$.
At a nonpolar point the $\theta$ velocity and the $\phi$ velocity
divided by $\sin\theta$ are orthonormal. Their images under
$\mathrm{D}Q$ satisfy the lemma with $m=\delta$. Write $v_\theta$
and $v_\phi$ for the physical speeds in the two actual angular
parameters. Multiplying the lemma by $\sin\theta\le 1$ gives
\[
 v_\theta(\theta,\phi)+v_\phi(\theta,\phi)
       \ge \tfrac9{10}\delta\sin\theta .
\]
The speeds are continuous including at the poles. Integrate over
$[0,\pi]\times[0,2\pi]$. At fixed $\phi$ the meridian segment
has length at most the length of its full marked great circle.
At fixed $\theta$ the parallel is a full marked circle. Fubini
therefore gives
\[
  2\pi L+\pi L\ge \tfrac9{10}\delta\,4\pi .
\]
This proves the claim. On the compact unit tangent bundle the
continuous function $|\mathrm{D}Q_xv|$ has a positive minimum
since the differential is injective. This argument uses only
the restriction of $Q$ to the sphere. It therefore applies to
any smooth marking of this same unit label sphere, fixed as
the graph varies.
\end{proof}

In particular, for a short system with all lengths bounded by
$\varepsilon>0$, there must be a point $x$ and a unit tangent
$v$ with $|\mathrm{D}Q_xv|<\varepsilon$. Otherwise the lower bound
would give $6\varepsilon/5\le\varepsilon$. Normalizing the image
of $v$ gives a unit tangent $w$ at $Q(x)$ with
$|\mathrm{D}(Q^{-1})_{Q(x)}w|>1/\varepsilon$. The markings in a
sequence with lengths tending uniformly to zero must thus lose
uniform control of the inverse differential, already in tangent
directions. For the identity marking, $\delta=1$ gives the lower
bound $6/5$ on the common upper bound for ordinary plane circles.
These conclusions keep the unit label sphere fixed. They impose
no restriction on the choice of a different enclosing surface.

\subsection{Testing only ordinary great circles}

For this test the preceding use of small parallels can be avoided.
Centrally project a unit square to the sphere. With a fixed
orthonormal frame $p,e_1,e_2$, put
\[
 r=\sqrt{1+s^2+t^2},\qquad
 x(s,t)=\frac{p+s e_1+t e_2}{r},\qquad 0\le s,t\le1.
\]
Each row is a segment of a great circle in the plane spanned
by $p+t e_2$ and $e_1$, with increasing angle
$\arctan(s/\sqrt{1+t^2})$. The same statement holds for columns
after interchanging the two directions. Thus the integrated
graph speed of any row or column is bounded by the common bound
on full great circles. This uses the chain rule for accumulated
arclength and positivity of the angle derivative.

\begin{proof}[Proof of Theorem~\ref{thm:outfixed}, second assertion]
Direct differentiation gives
\[
 x_s=\frac{e_1-(s/r)x}{r},\qquad
 x_t=\frac{e_2-(t/r)x}{r},\qquad
 r^4|\alpha x_s+\beta x_t|^2
    =\alpha^2+\beta^2+(\alpha t-\beta s)^2.
\]
Since $r^4\le9$, the lemma applies with $m=1/3$. The sum of the
two speeds is at least $3/10$ throughout the square. Fubini gives
$2L\ge3/10$ for any common upper bound $L$ on the ordinary great
circles. In particular some ordinary great circle has length
greater than $1/8$, which exceeds $4\pi/512$.

To compare lengths of two parametrizations of the same image,
suppose a regular smooth $2\pi$-periodic path $d(t)$ lies on a
nondegenerate marked circle
$Q\circ c$. Recover from $Q^{-1}(d(t))$ the normalized in-plane
coordinates $X(t),Y(t)$ with $X^2+Y^2=1$. Choose $\lambda_0$ so
that $(\cos\lambda_0,\sin\lambda_0)=(X(0),Y(0))$ and let
\[
 \lambda(t)=\lambda_0+\int_0^t (XY'-YX')\ud s .
\]
The differentiated unit identity gives
$X'=-\lambda'Y$ and $Y'=\lambda'X$. The derivative of
$(X-\cos\lambda)^2+(Y-\sin\lambda)^2$ is zero, so
$d=Q\circ c\circ\lambda$. Its endpoint angle difference is an
integer multiple of $2\pi$ since the path closes. That integer is
nonzero by Rolle's theorem and regularity.

Let $W$ be the physical speed of $Q\circ c$ and
$J(s)=\int_0^s W(r)\ud r$. Periodicity implies
$J(s+2\pi)=J(s)+J(2\pi)$. Consequently
\[
 \operatorname{length}(d)
   =\int_0^{2\pi}|\lambda'|W(\lambda)\ud t
   \ge |J(\lambda(2\pi))-J(\lambda(0))|\ge J(2\pi).
\]
If two marked sections traversed once have the same image,
applying the inequality in both directions gives equality of lengths. This
excludes the chosen long ordinary great circle from every family
with all lengths at most $4\pi M$.
\end{proof}

\subsection{Rigidity of the marked incidence system}

The designation of great circles adds information to the family
of all plane sections. The following rigidity statement makes
this distinction precise.

\begin{proposition}
Let $P,Q$ be two smooth norm-preserving markings. Suppose every
nondegenerate $P$-circle is a $Q$-circle as a set, and every
$P$-great circle is a $Q$-great circle. Then there is an orthogonal
linear map $U$ such that $P(x)=Q(Ux)$ for all $x\in\Sph$.
Conversely, if $P=Q\circ U$ on $\Sph$ for an orthogonal $U$,
then the two markings give the same families of circles and of
great circles.
\end{proposition}

\begin{proof}
The change $F=Q^{-1}\circ P$ maps ordinary circles to ordinary
circles, and great circles to great circles. Taking two distinct
great circles through a point gives $F(-x)=-F(x)$ by their
common antipodal pair.

Fix a pole $p$, put $q=F(p)$, and project away from $p$ onto
the equatorial plane by
\[
 \pi_p(x)=\frac{x-(p\cdot x)p}{1-p\cdot x}\quad(x\ne p).
\]
Let $D=\mathrm{D}(F^{-1})_q$ and
$Y(x)=D[\pi_q(F(x))]$. We claim that
\[
 Y(x)-Y(y)\ \text{is parallel to}\ \pi_p(x)-\pi_p(y)
 \qquad(x,y\ne p).
\]
Indeed, if a section through $p$ has equation $n\cdot x=n\cdot p$,
its projected points satisfy $n\cdot\pi_p(x)=n\cdot p$ as well.
Hence differences lie in the tangent line of that section at $p$.
For distinct $p,x,y$, take their unique common circle and its
image through $q$. The derivative $D$ maps the tangent line of the
image back to the original tangent line. This proves the claim.
For an explicit verification of the tangent assertion, if $c$
is the centre of the image circle and $w$ is a nonzero common
tangent to its plane and the unit sphere at $q$, differentiate
\[
 c+\cos t\,(q-c)+\sin t\,\frac{|q-c|}{|w|}w
\]
after applying $F^{-1}$. The curve has constant unit norm and
lies on the original plane after this application.

Since $Y(-p)=0$, comparison with $-p$ gives $Y(x)=a_x\pi_p(x)$
when $\pi_p(x)\ne0$. For two nonzero orthogonal projected
vectors the difference relation forces their two scales to be
equal. Take a unit $z\perp p$ and a unit $y\perp p,z$. Comparing
$z$ and $-z$ separately with $y$ gives $Y(-z)=-Y(z)$.
Injectivity of $D$ and oddness of $F$ now imply
$\pi_q(-F(z))=-\pi_q(F(z))$. The identity
\[
 |\pi_p(x)|^2=\frac{1+p\cdot x}{1-p\cdot x}
\]
shows that $q\cdot F(z)=0$ and $|\pi_q(F(z))|=1$.

For arbitrary $x\ne\pm p$ put $z=\pi_p(x)/|\pi_p(x)|$.
Comparing $x$ and $z$ with a common perpendicular $y$ as above
gives $Y(x)=|\pi_p(x)|Y(z)$. Cancel $D$ to obtain
$|\pi_q(F(x))|=|\pi_p(x)|$. The displayed identity recovers
$F(p)\cdot F(x)=p\cdot x$, including $x=\pm p$ by oddness.
As $p$ was arbitrary, the images of an orthonormal basis give
the required orthogonal map. Conversely an orthogonal change of
coordinates takes each section to the section with transformed
normal and the same height.
\end{proof}
% File: incoming
\section{A contracting triaxial body of massive particles}\label{sec:incoming}

Can the same small circumferences occur while the matter moves
inward? We replace the expanding dust by a gas of massive particles.
Its initial support is solid, and the asymmetry is visible on the
outer boundary itself. We first construct the data and prove
contraction from the initial velocities. We then specify the
small-data evolution result used for the global conclusions.
The formal proof takes the existence of a development with
these estimates as a hypothesis (Section~\ref{sec:scope}).

\begin{theorem}[A contracting support]\label{thm:incoming}
There are smooth asymptotically flat initial data for the uncharged
massive Einstein--Vlasov system, arbitrarily small in the norms
of \cite[(1.7)]{lt}, with positive ADM mass $m$ and zero ADM
momentum. The closed spatial support is a solid triaxial ellipsoid
whose boundary has nonconstant Gaussian curvature. At each interior
point other than the centre, the initial energy flux has a strictly
inward component normal to the concentric ellipsoid through the point.
All particles in a collar of the boundary move strictly inward
with a uniform margin.

For a short time, on sections given by Gaussian time near the gas
and fixed near infinity, the support lies in strictly smaller
concentric ellipsoids. Its diameter in the ambient spatial metric
strictly decreases.

In the global harmonic development specified in
Section~\ref{sec:gas-evolution}, every event can communicate
with the future null boundary of Section~\ref{sec:wave}.
There is a $T>0$ such that for every $\epsilon>0$ there is a
family of smooth complete asymptotically flat spacelike Cauchy
sections $\Sigma_s$, $0\le s\le T$, with the following properties.
\begin{enumerate}
\item They foliate a slab on the future side of the data.
The first section agrees with the data near the gas and near
infinity. The initial variation at the gas has unit normal speed.
\item On each section a smooth sphere encloses the gas. One marking
in spatial coordinates works for the whole family. The supremum of
the marked circle lengths, twice the intrinsic diameter and the
area circumference are all less than $\epsilon$.
\item The ambient diameter of the occupied set strictly decreases
with $s$. On each section the boundary of every nonempty compact
domain with smooth boundary has positive outward future null
expansion somewhere.
\end{enumerate}
\end{theorem}

Only the initial contraction is needed. The central particles
may move in different directions, and in fact the normal volume
element initially increases inside the body. The measuring sphere
lies in vacuum throughout the interval.

\subsection{Solving the constraints}

Use $K=-\frac12\mathcal L_n h$ and
$J_i=-T(n,\partial_i)$ for the future unit normal $n$.
Put $a_i=i$ for $i=1,2,3$ and
\[
 q(x)=\sum_i a_i x_i^2,\qquad
 B(z)=
 \begin{cases}\exp(-1/(1-z)),&z<1,\\0,&z\ge1,\end{cases}
 \qquad w=-B'.
\]
Thus $w=B/(1-z)^2$ below 1 and both functions are smooth and flat
at 1. Fix $\kappa=1/100$ and let $0<\lambda\le1$ be small.
For comparison with the Newtonian potential of a homogeneous
ellipsoid see \cite{difratta}. For the smooth density here we solve
$\Delta u=-\lambda w(q)$ directly. Define
\[
 d_i=a_i-(a_i-1)s^2,\quad b_i=a_i/d_i,\quad
 W=(d_2d_3)^{-1/2},\qquad Z=s^2\sum_i b_i x_i^2 .
\]
Then
\begin{equation}\label{eq:ellipsoid}
 u(x)=1+\frac{\lambda}{2}\int_0^1 W B(Z)\ud s .
\end{equation}
All $d_i$ are at least one, so differentiation is justified on
compact spatial sets, and $1\le u\le1+\lambda/2$. Indeed,
\[
 (s^2b_i)'=2s b_i^2,\qquad (s^3W)'=s^2W\sum_i b_i.
\]
Spatial differentiation gives
\[
 \Delta_x(WB(Z))
 =-W\left(2s^2w(Z)\sum_i b_i+
       4s^4w'(Z)\sum_i b_i^2 x_i^2\right)
 =-2\partial_s(s^3Ww(Z)).
\]
The two endpoint values of $s^3Ww(Z)$ are $0$ and $w(q)$.
This proves the Poisson equation including at the support boundary.
For $|x|>1$ only $s\le |x|^{-1}$ contributes, proving decay.
The difference between $u-1$ and the Newtonian potential below is
harmonic on $\R^3$ and tends to zero at infinity. Hence
\[
 u(x)=1+\frac{\lambda}{4\pi}
            \int_{\R^3}\frac{w(q(y))}{|x-y|}\ud^3y.
\]
Consequently $h=u^4\delta$ has
\[
 m=\frac{\lambda}{2\pi}\int_{\R^3} w(q(y))\ud^3y>0,\qquad
 h_{ij}=(1+2m/r)\delta_{ij}+O(\lambda r^{-2}).
\]
Here and below the spatial expansion can be differentiated any fixed
number of times with the corresponding extra inverse powers, by the
compact support of the integrand. The mass follows either by the ADM
flux or by integrating the Poisson equation.

Take $k=-\lambda\kappa B(q)$ and $K=kh$. This gives zero ADM momentum.
Writing gradients in the Euclidean coordinates, set
\[
 \rho=\frac{\lambda w(q)}{2\pi u^5}+\frac{3k^2}{8\pi},
 \qquad J_i=-\frac{\partial_i k}{4\pi}.
\]
The constraints follow from
$R_h=-8u^{-5}\Delta u$, $(\operatorname{tr}K)^2-|K|^2=6k^2$
and $\operatorname{div}K-\ud\operatorname{tr}K=-2\ud k$.
In the orthonormal frame $u^{-2}\partial_i$ the ratio of momentum to
energy extends smoothly to the closed support by
\begin{equation}\label{eq:velocity}
 V=-\frac{\kappa u^3 \nabla q}
        {2+(3/2)\lambda\kappa^2 u^5(1-q)^2B(q)} .
\end{equation}
Since $|\nabla q|^2\le12q$ and $u\le3/2$, we have $|V|\le4/25$
on $q\le1$. Both $x\cdot V$ and $\nabla q\cdot V$ are strictly
negative for $0<q\le1$. At $q=1$ these statements refer to the
extension of the ratio, since the density and flux vanish there.
The trace $3k$ is negative inside. Under our convention the expansion
of the normal congruence is therefore positive. It is the motion of
the particles that contracts the body.

\subsection{Realizing the sources and verifying contraction}

Use unit particle rest mass. In orthonormal spatial momentum variables
$p$, put $E=\sqrt{1+|p|^2}$ and $v=p/E$. The inverse is
$p=v/\sqrt{1-|v|^2}$. The differential of $v(p)$ has eigenvalues
$E^{-1},E^{-1},E^{-3}$, with the last direction radial. Let
$\psi(v)$ be $B(10^8|v|^2)$ divided by its positive integral over
$\R^3$. Its support has radius $10^{-4}$. Set
\[
 f_0(x,p)=\rho(x) E^{-6}\psi(v-V(x)).
\]
The translated support in $v$ lies in the open unit ball whenever
$\rho\ne0$. Since $\ud^3v=E^{-5}\ud^3p$ and $\psi$ is even, the
two moment integrals are
\[
 \int f_0 E\ud^3p=\rho,\qquad
 \int f_0 p\ud^3p=\rho V .
\]
This is a nonnegative smooth phase density of compact support. Its
spatial support is precisely $q\le1$. At $\lambda=0$ the Gaussian
curvatures of the Euclidean ellipsoid at its axial vertices are
$6/a_i^2$, by restricting the Hessian of $q$ to the tangent plane
and dividing by $|\nabla q|$. Their separation persists in $u^4\delta$
for small positive $\lambda$ by smooth convergence. In particular
the nonroundness is intrinsic to the outer surface.

Even the ambient distance restricted to the boundary detects an
asymmetry. The two endpoints $\pm e_1$ have distance at least two
since $u\ge1$. The point $e_3/\sqrt{3}$ has distance to every point
of the body at most $(1+\lambda/2)^2(1+1/\sqrt{3})<2$ for
$\lambda\le1/5$, by the straight segment. Therefore the isometries of
this restricted distance cannot act transitively on the boundary.

For the contraction argument it suffices to use the local
Cauchy theorem of Choquet-Bruhat~\cite{cb}, in the smooth form
stated in~\cite[Theorem~1]{andreasson}.
Near the gas use Gaussian time $\tau$ and carry the spatial
coordinates along the initial unit normals. The coordinate velocity
at $\tau=0$ is $u^{-2}v$.
On $1/10\le q\le1$ every momentum in the closed phase support satisfies
\[
  x\cdot v\le -q/200,\qquad \nabla q\cdot v\le -q/125 .
\]
Indeed, the denominator in \eqref{eq:velocity} is at most three,
$x\cdot\nabla q=2q$ and $4q\le|\nabla q|^2\le16$. The errors in
replacing $V$ by $v$ are at most $10^{-4}$ and $4\cdot10^{-4}$,
respectively. Both bounds remain strictly negative after multiplication
by $u^{-2}$. By compactness and smooth geodesic transport, there is
$c>0$ such that $\ud q/\ud\tau\le-c$ for those characteristics for
a short time. Those starting at $q<3/4$ remain in $q<7/8$ for
sufficiently short time. Thus the closed support at time $\tau>0$
lies in $q\le1-c\tau$ after shortening the interval. This argument
uses the transport of the closure of the positive set of $f_0$.

In fact the closed supports are strictly nested under the Gaussian
identification. For each $\zeta\in\operatorname{supp}\psi$ fix the
initial velocity field $V(x)+\zeta$ on a common neighbourhood of
$E_0=\{q\le1\}$. The position map $\Phi_{\tau,\zeta}$ of the flow
is uniformly $C^1$ close to the identity there for small $\tau$.
On a slightly enlarged ellipsoid it is injective by the mean value
inequality. Its image contains a fixed neighbourhood of $E_0$, since
the equation $\Phi_{\tau,\zeta}(x)=y$ can be solved there by
iteration of $x\mapsto y+x-\Phi_{\tau,\zeta}(x)$. At time zero
the time derivative of $q\circ\Phi_{\tau,\zeta}^{-1}$ is
$-u^{-2}\nabla q\cdot(V+\zeta)$. It is uniformly positive on a common
boundary collar and stays so for a short interval. Away from this
collar membership does not change. Each later image of $E_0$ is
therefore in the interior of its earlier image. Taking the union over
$\zeta$ proves the assertion, since this compact union is exactly
the spatial projection of the transported closed phase support.

A shorter argument gives strict decrease of two coordinate sizes.
On the compact initial phase support maximize
either $q$ of its position or the squared Euclidean separation of two
positions. At zero all maximizers in the first case have $q=1$.
In the second case the two positions are antipodes with $q=1$ by
the parallelogram law and $|x|^2\le q(x)\le 1$. The initial rates are
strictly negative in both cases. Compactness gives a common negative
bound on a neighbourhood of all maximizers for a short interval, and
all subsequent maximizers stay in this neighbourhood. Integrating
backwards along a later maximizer proves strict decrease with a linear
margin. This step works for every smooth continuation of the initial
velocities and makes no dynamical assumption about later accelerations.

\subsection{Ambient diameter in the evolving metric}

A quantitative comparison of all paths avoids a differentiability
assumption on distance at the cut locus. Write $h_s$ for the spatial
metric on the nearby normal slices, $N_s(x,v)=\sqrt{h_s(x)(v,v)}$ and
$d_s$ for their length distance. Localize the Gaussian motion to a
large ball with the variation identically zero outside a still larger
ball. For example, take a smooth cutoff of the Gaussian time height
equal to one on a neighbourhood of the matter. At zero its variation
is normal with lapse equal to the cutoff. Since $K$ vanishes outside
the matter, $\partial_s h_s|_0=-2K$ on the whole slice.
One can compose the time parameter with a smooth cutoff equal to
the identity near zero and extend the position flow from a
neighbourhood of the initial support by a cutoff in phase space.
Only the supported trajectories enter the estimate.

For small $\lambda>0$, there is $T\in(0,1/4]$ such that
for $s,t\in[0,T]$, $\Delta=|t-s|$,
\begin{align}
 \tfrac34 |v|\le N_s(x,v)&\le 2 |v|, \label{eq:speedband}\\
 N_t(x+\Delta w,v)&\le (1+\Delta/1000)N_s(x,v),
                \qquad |w|\le 1+|x|. \label{eq:moving}
\end{align}
To prove both bounds uniformly, write $u=1+(\lambda/2)U$ using
\eqref{eq:ellipsoid}. Smoothness on compact sets and the exterior
expansion give $(1+|x|)|\nabla U|\le B_0$ for some constant $B_0$.
For $|v|=1$, the derivative at $(0,x)$ of $h_s(x)(v,v)$
in direction $(a,w)$ is
\[
 -2a k(x) u^4 + 4u^3(\lambda/2)\nabla U\cdot w .
\]
It is smaller than $1/1000$ in absolute value for $|a|\le1$,
$|w|\le2(1+|x|)$ when $\lambda$ is small enough. Both this
strict bound and the strict version of \eqref{eq:speedband} persist
for short times, by compactness in the region of variation and
stationarity outside it. Along the straight path from $(s,x)$
to $(t,x+\Delta w)$, parametrized over $[0,\Delta]$, the enlarged
bound on the velocity is valid since
$1+|x+r w|\ge(1-r)(1+|x|)$ for $0\le r\le\Delta$.
The squared speed changes by at most $\Delta/1000$ for unit $v$.
The lower bound $N_s^2\ge9/16$ gives \eqref{eq:moving}
by squaring. Homogeneity removes the normalization of $v$.

Let $X_s(z)$ be the position of the particle with initial phase label
$z$, including limiting labels at the edge. For all sufficiently small
$\lambda$, every pair at initial physical distance at least two
has Euclidean separation at least $3/2$ and satisfies, at both ends,
\[
   \left|\dot X_0+X_0/100\right|<1/1000 .
\]
Indeed $|x-y|\le d_0(x,y)\le(1+\lambda/2)^2 |x-y|$. Thus as
$\lambda\downarrow0$ any limit of such a pair must be the two
endpoints $\pm e_1$ of the longest axis. At those endpoints
\eqref{eq:velocity} tends to $-x/100$, with velocity dispersion
at most $10^{-4}$. Compactness proves the assertion.

Here is a direct estimate when $\lambda\le10^{-5}$. At either endpoint
we have $|x|\ge2(1+\lambda/2)^{-2}-1\ge1-2\lambda$. For
$D_a=\operatorname{diag}(1,2,3)$ it follows that
\[
 |D_a x-x|^2=x_2^2+4x_3^2\le2(q-|x|^2)\le8\lambda .
\]
By \eqref{eq:velocity},
$u^{-2}V=-(1/100)cD_a x$ with
$c=u/(1+(3/4)\lambda\kappa^2u^5(1-q)^2B(q))$ and
$|c-1|\le\lambda$. Hence the error in the velocity estimate is
at most $10^{-4}+(\sqrt{8\lambda}+3\lambda)/100<1/1000$.

Take a maximizing pair at time $t$ for the physical diameter.
For $0\le s\le t$ small enough the two positions $x,y$ of this pair
at $s$ satisfy $|x|<2$, $|x-y|>1$ and
\[
  |\dot X_r(z)+x/100|<1/1000\quad(s\le r\le t)
\]
with the analogous bound at $y$. To justify the common neighbourhood,
compare the pair at $t$ with two fixed labels initially at the
longest-axis endpoints. Their initial physical separation is at least
two. Applying \eqref{eq:moving} in both time directions with $w=0$
bounds the fixed labels' $d_0$ separation at their new positions by
$(1+t/1000)^2$ times that of the maximizing pair at its new positions.
Consequently any limiting maximizing pair as $t\downarrow0$ has
initial physical distance at least two. The strict estimates persist
by compactness and continuity of positions and velocities.

For $s<t$ the new positions can now be written as
$x+\Delta(-x/100+b)$ and $y+\Delta(-y/100+b')$, where
$|b|,|b'|\le 1/1000$. Put $d=y-x$ and map the entire slice by
\[
 L(z)= z+\Delta\left(-z/100+b+
            \frac{d\cdot(z-x)}{|d|^2}(b'-b)\right).
\]
This sends both earlier endpoints to the later ones. Since $|d|>1$,
$|L(z)-z|\le\Delta(1+|z|)$ everywhere. The derivative is
$(1-\Delta/100)I$ plus an operator of norm at most $\Delta/500$.
The triangle inequality and \eqref{eq:speedband}--\eqref{eq:moving}
give
\begin{align*}
 N_t(L(z),DL\,v)
 &\le (1-\Delta/100)(1+\Delta/1000)N_s(z,v)
        +(2\Delta/500)|v|\\
 &\le (1-\Delta/320)N_s(z,v).
\end{align*}
Integrate along each piece of a path from $x$ to $y$ and take
the infimum over paths. If $\mathcal D(s)$ denotes the diameter
of the occupied set, the choice of the pair at $t$ gives
\[
          \mathcal D(t)\le (1-\Delta/320)\mathcal D(s)<\mathcal D(s).
\]
Here $\mathcal D(s)>0$ since the two selected positions are distinct.
The estimate uses only the initial normal velocities and the
stated metric variation.

\subsection{The small-data evolution}\label{sec:gas-evolution}

Lindblad and Taylor~\cite[Theorems~1.1 and~1.2]{lt} and,
independently, Fajman, Joudioux and Smulevici~\cite{fjs} proved
stability of Minkowski space for small Einstein--Vlasov data.
We use the harmonic coordinate estimates of Lindblad and Taylor.
For the global part of Theorem~\ref{thm:incoming} we need a smooth
development on $[0,\infty)\times\R^3$ satisfying
\eqref{eq:commuted-gas} for each sufficiently small $\lambda>0$.
We need the same estimate for the time-reversed data.
Section~\ref{sec:wave} derives causal geodesic completeness and
escape from these bounds.

We use $\operatorname{Ric}-\frac12 Rg=8\pi T$ and the invariant
mass-shell measure. Two factors in the source differ from those
in the displayed equations~\cite[(1.2), (1.8)]{lt}. We check the
smallness conditions first, then calculate both factors and their
effect on the estimates.

\paragraph{Smallness of the data.}
Take $\gamma=1/2$ and derivative order $N_*=16$. In the notation
of \cite{lt} the coefficient of $1/r$ is $M=2m$. In comparing
the norms we absorb $8\pi$ in the phase density. Take a smooth cutoff
$0\le\chi\le1$ equal to zero on $[0,1/2]$ and one on $[3/4,\infty)$.
Here $M\le\lambda$, since $w(q)\le1$ and the ellipsoid has volume
$4\pi/(3\sqrt6)$. Put $h_* = h-(1+\chi(r)M/r)\delta$.
The geometric norm in \cite[(1.7)]{lt} sums the $L^2_x$ norms of
\[
 (1+r)^{1/2+\gamma+j}
       \big(\nabla^{1+j}h_*,\nabla^j K\big),\qquad 0\le j\le N_*,
\]
with Cartesian derivatives. Since
$\nabla^{1+j}h_*=O(\lambda r^{-3-j})$, the squared integral on
$r\ge2$ is bounded by a constant times
$\lambda^2\int_2^\infty r^{-3+2\gamma}\ud r$. On bounded sets
\eqref{eq:ellipsoid} gives the required $O(\lambda)$ bounds, and
$K$ has compact support. The distribution and its derivatives
through order $N_*$ are $O(\lambda)$ on a common compact set in
phase space, also after changing from orthonormal to contravariant
coordinate momenta. We fixed the width of $\psi$ before decreasing
$\lambda$. Thus the $L^2_{x,p}$ and supremum norms of these derivatives,
the geometric norm and $M$ are all $O(\lambda)$.

Following \cite[Section 1.2]{lt}, prescribe zero shift and lapse
$N=(1-\chi(r)M/r)^{1/2}$. The initial metric and time derivatives
in harmonic time $\tau$ are
\begin{align*}
 g_{00}&=-N^2,& g_{0i}&=0,& g_{ij}&=h_{ij},\\
 \partial_\tau g_{00}&=6N^3 k,&
 \partial_\tau g_{0i}&=-2N^2\partial_i\log u-N\partial_i N,&
 \partial_\tau g_{ij}&=-2NK_{ij}.
\end{align*}
Substitution gives $g^{\alpha\beta}\Gamma^\mu_{\alpha\beta}=0$.
In the mixed derivative the leading terms cancel, since
$u=1+M/(4r)+O(\lambda r^{-2})$. Hence the first time derivative
of the metric is $O(\lambda r^{-3})$ at infinity. Higher initial
time derivatives follow from the reduced equations. In the exterior
the matter and all its initial derivatives vanish. The stationary
$M/r$ term is harmonic there, and every quadratic term with two
first derivatives is $O(\lambda^2 r^{-4})$. Solving for two time
derivatives and differentiating inductively gives
$O(\lambda r^{-2-j})$ for each derivative of total order $j$ of
the remainder. On a fixed ball the same recursion and transport give
$O(\lambda)$ through every fixed order. This also verifies smallness
in the reduced energy of \cite[(1.11)]{lt}, since each power of $r$
from a commutation is accompanied by a derivative.

\paragraph{The geometric source.}
In contravariant spatial momenta the invariant element on the future
unit mass shell is $\sqrt{|\det g|}\ud^3p/(-p_0)$, where
$p_0=g_{0\mu}p^\mu$. Indeed the normal to the mass shell in the
tangent space is $p$ itself. Contracting the volume form with $p$
and restricting to the shell gives this density, since
$\partial p^0/\partial p^i=-p_i/p_0$ and $p^\mu p_\mu=-1$.
Here $p_0<0$ as $\partial_\tau$ is future timelike. In the
orthonormal frame the measure becomes $\ud^3p/E$.
See also \cite{andreasson}. Write
$Q=(1,\widehat p)$, $\widehat p^i=p^i/p^0$,
$D=-g(Q,Q)$ and $b=-g_{0\mu}Q^\mu$. Then $p=D^{-1/2}Q$,
$-p_0=bD^{-1/2}$ and by the rank-one determinant formula
\[
 \det\left(\frac{\partial p^i}{\partial\widehat p^j}\right)
   =D^{-5/2}\big(D-\tfrac12\widehat p\cdot\partial_{\widehat p}D\big)
   =bD^{-5/2}.
\]
Consequently
\[
 T^{\mu\nu}=\int f\,\Lambda^{\mu\nu}(\widehat p,g)\ud^3\widehat p,
 \qquad
 \Lambda^{\mu\nu}=\sqrt{|\det g|}\,D^{-3}Q^\mu Q^\nu .
\]
The denominator $p^0$ printed in \cite[(1.2)]{lt} gives an extra
factor $b$ in the weight. It must be divided out.

Put $\mathcal T=8\pi T$ and
$\widehat{\mathcal T}=\mathcal T-\tfrac12g\,\operatorname{tr}_g\mathcal T$.
The harmonic Ricci tensor has principal part
$-\tfrac12g^{\alpha\beta}\partial_\alpha\partial_\beta g$.
The reduced equation therefore uses $-2\widehat{\mathcal T}$
in place of the positive trace reversal in \cite[(1.8)]{lt}.
The transport equation and the vacuum quadratic terms are unchanged.

\paragraph{Dependence of the estimates on the source.}
The characteristic estimates of \cite[Sections 2--4]{lt} are for
a given metric. Under the decay assumptions
of~\cite[Proposition~2.1]{lt} the support stays in $|x|\le K_0+c t$, $|\widehat p|\le c<1$,
with a fixed momentum bound. Here $t$ is harmonic time in the
chosen orientation. The constants can be chosen for the common
compact initial support. For a metric sufficiently close to Minkowski,
$b,D$ are bounded below by positive constants even on a slightly
larger velocity ball. Thus $\Lambda$ and its required derivatives
in $g,\widehat p$ are bounded there. One can cut off the weight
smoothly outside that ball.

Let $Z$ be a commutation field on spacetime and
$\widetilde Z=Z+A^i\partial_{\widehat p^i}$ its lift used in
\cite[Section 5]{lt}. For any such weight integration by parts gives
\[
 Z\int f\Lambda\ud^3\widehat p
 =\int\big((\widetilde Z f)\Lambda+
   f\,\widetilde Z\Lambda+f\Lambda\,
       \operatorname{div}_{\widehat p}A\big)\ud^3\widehat p .
\]
There is no boundary term. In particular
$\widetilde Z\Lambda=\partial_g\Lambda\,Zg+
\partial_{\widehat p}\Lambda\,A$. Iteration gives exactly the
products of commuted characteristics, metric factors and lift
coefficients estimated in~\cite[Propositions~5.2 and~5.4]{lt}, with
bounded derivatives of the new weight as coefficients. This
preserves the derivative counts in Propositions 5.8 and 5.9,
in particular the $L^1_x$ bound through order $N_*-1$ and the
$L^2_x$ bound through order $N_*$ in~\cite[Theorem~1.3]{lt}. Lowering indices
and taking the trace reversal are smooth algebraic operations on
the same metric range. The wave estimates of~\cite[Section~6]{lt}
use norms of the commuted source, so a fixed multiplier can be
absorbed in the constants. The propagation argument below gives harmonic gauge on
each local existence interval, as required for these wave estimates.

Write $\sigma$ for the exponent denoted by $\delta$ in
\cite[Sections~6--7]{lt}. Choose $0<\sigma<1/64$, so that
$8\sigma<\gamma<1-8\sigma$. In the matter region $r\le K_0+ct$,
the factor $1+|t-r|$ is comparable to $1+t$. Hence (7.2) there gives
\[
 |Z^I\Gamma|\le C\varepsilon (1+t)^{-2+2\sigma},
 \qquad |I|\le N_*-4 .
\]
Thus $1+a=2-2\sigma$ in (1.17) of~\cite{lt}. The exponent $a$
is $1-2\sigma$, correcting the value printed after (7.3).
It lies between $1/2$ and $1$, and the required order
$\lfloor N_*/2\rfloor+2=10$ is at most $N_*-4=12$.
In the argument of \cite[Section 7]{lt} one first enlarges
the constants for the terms linear in the data, then decreases the
smallness threshold for the higher order terms. Thus the same
stability estimates apply with this normalization.

Smoothness for smooth data requires no smallness assumption at
arbitrarily high orders. On each finite time interval the estimates
control two derivatives of $g$ and bound the momentum support.
Differentiating the characteristic equations once then bounds the
first derivatives of $f$. In the higher order energy estimate use
$(g,\partial g)$ as wave variables and commute transport to the
same order. The highest derivative of the force in transport is
of that order in $\partial g$ and multiplies a bounded first
momentum derivative of $f$. Conversely the differentiated moment
in the wave equation costs at most the same order of derivatives
of $f$, by Cauchy--Schwarz on the bounded momentum set. Thus the
usual differentiated energy estimates, with the mass term removed
at infinity, propagate each higher order on the finite interval.

\paragraph{Propagation of the constraints.}
Here the choice of source is essential. Let $\mathcal L$ be the
geodesic flow generator on the mass shell. The product of spacetime
volume and invariant fibre measure is preserved by this flow.
For a compactly supported test covector $Y$, integration of
$T^{\mu\nu}\nabla_\mu Y_\nu$ therefore gives the integral of
$f\mathcal L(p^\nu Y_\nu)$ over the shell, which vanishes by
integration by parts and $\mathcal L f=0$. Hence
$\nabla_\mu T^{\mu\nu}=0$.

Put $H_\mu=g_{\mu\nu}g^{\alpha\beta}\Gamma^\nu_{\alpha\beta}$.
For the reduction obtained by subtracting
$\tfrac12(\partial_\mu H_\nu+\partial_\nu H_\mu)$ from Ricci,
the Einstein defect of a reduced solution is
\[
 \operatorname{Ric}_{\mu\nu}-\tfrac12 Rg_{\mu\nu}-\mathcal T_{\mu\nu}
 =\tfrac12\big(\partial_\mu H_\nu+\partial_\nu H_\mu
                  -g_{\mu\nu}g^{\alpha\beta}\partial_\alpha H_\beta\big).
\]
Initially $H$ and its tangential derivatives vanish. The normal
projections of the left side vanish by the two constraints, with
$\rho=T(n,n)$ and $J_i=-T(n,\partial_i)$. In an orthonormal frame
with first vector $n$ these equations set every component of
$\nabla_n H$ to zero. Taking the divergence and using the contracted
Bianchi identity gives a homogeneous linear wave equation for $H$.
Indeed the mixed second derivatives cancel and replacing partial
by covariant derivatives contributes only lower order terms.
Uniqueness gives $H=0$ throughout the development.

Apply the same evolution result to $-K$ and $f_0(x,-p)$. The
estimates on the data are unchanged. Reversing time on that solution
gives the past half of the spacetime. The two developments agree
locally at the common Cauchy surface by Choquet-Bruhat's local
uniqueness theorem~\cite{cb}, in the form stated
in~\cite[Theorem~1]{andreasson}.
We prove escape to a null end separately in Section~\ref{sec:wave},
since geodesic completeness alone does not imply it.

\subsection{The enclosing sphere}

Write $(\tau,x)$ for the physical harmonic coordinates, with zero
initial shift and positive initial lapse $N(x)$. The time reversal
on the past side uses the same lapse. Under local geometric
identification the two harmonic charts agree by uniqueness for the
scalar wave equations for their coordinate functions, with matching
values and normal derivatives. Take the amplitude small enough that,
for every vector $(a,v)$, throughout the chart,
\[
 3\left|g((a,v),(a,v))-(|v|^2-a^2)\right|\le |v|^2+a^2.
\]
The vertical lines are timelike and every future causal tangent has
$|v|\le 2a$. In particular the harmonic time levels are Cauchy.
Indeed a finite limiting time forces the spatial part to converge,
giving an endpoint in the chart.

Set $A=u^2/N$ and use the auxiliary change of variables
\[
  \Phi(t,y)=(-8A(8y)t,8y),\qquad \widehat g=8^{-2}\Phi^*g .
\]
In computing the pullback the time component of
$8^{-1}\ud\Phi(a,v)$ is $-A(8y)a-t\,\mathrm d_y(A(8y))[v]$.
Consequently
$\widehat g|_{t=0}=u(8y)^4(-\ud t^2+\ud y^2)$, with
$1\le u^4\le16$. Apply Proposition~\ref{prop:collar} with the
auxiliary graph $t=f(y)\le0$ and use the physical graph
\[
 \tau=F(x)=-8A(x)f(x/8).
\]
Its height lies in $[0,\eta]$ for any prescribed $\eta>0$ if
$\|f\|_\infty\le\eta/(8\max_{|x|\le12}A(x))$. Its change is
confined to $4<|x|<12$. All causal assertions use the original
chart, so no uniform bound on the auxiliary coordinate velocities
at large $|t|$ is required.

Every bounded spacelike $C^1$ graph in this chart is Cauchy.
At a graph point every future causal velocity $(1,v)$ satisfies
$\mathrm dF(v)<1$. Otherwise slowing $v$ to
$v/\mathrm dF(v)$ would give a causal graph tangent. Slowing is
allowed because the spatial quadratic form is positive and the
vertical direction timelike. By compactness of the normalized
velocities the inequality persists with a strict margin in a
neighbourhood. Hence $\tau-F(x)$ increases there by at least a
positive multiple of the harmonic time increment. An inextendible
causal curve goes from below the graph to above it and has exactly
one intersection event.

The argument also applies to continuous inextendible curves ordered
by the least closed transitive relation containing the piecewise
causal arcs. The speed bound passes to this relation and bounds
each closed diamond in a compact box. For the local inequality near $z$ in a ball
of radius $r$, impose it on ordered pairs $(p,q)$ satisfying
\[
 \|p-z\|_\infty+2(\tau_q-\tau_p)<r ,
 \qquad \|(\tau,x)\|_\infty=\max(|\tau|,|x|).
\]
This condition forces all intermediate events $w$ into the ball.
By the speed bound it still holds for $(p,w)$ and $(w,q)$.
The implication from this
strict condition to the local non-strict increment bound is closed.
It is transitive by addition of the two increments. Together with
the speed bound it therefore passes to the least such relation,
and gives the same uniqueness of crossing.

On the graph of $F$ the induced metric is uniformly equivalent to
the Euclidean metric by positivity on the compact region of change
and the initial bounds elsewhere.
This gives completeness and properness.

The graph contains every initial material event and is acausal.
A particle trajectory meeting it must therefore meet it at its
initial event. The same argument applies to the closed support by
closedness of the order and compactness of the initial body.
The sphere $|x|=8$ lies in vacuum. All asymptotic data are unchanged
since the graphs agree on the end.

Finally pull the enclosing metric back by
$y\mapsto(F(8y),8y)$ on the unit sphere. It is $64$ times the
auxiliary graph form, hence at most $1600$ times the flat comparison
form $\ud y^2-\ud f^2$. The same marking bounds all physical lengths
by $40$ times their comparison lengths. The area element increases
by at most $1600$ by the two-dimensional Gram determinant bound.
Only the comparison graph needs to have height depending on
latitude alone. If $\ell$ bounds the comparison lengths, the shorter
arc through any two points gives $C_2\le \ell$ there, and
Section~\ref{sec:short} gives area at most $\pi \ell$. Thus the
physical marked lengths and $C_2$ are bounded by $40\ell$, and
$C_A$ by $40\pi\sqrt \ell$. All three can be made arbitrarily small
on the same sphere.

\subsection{The same short hoops during motion}\label{sec:lasting}

We first move the section at the gas while keeping the measuring
sphere fixed. These sections coincide on an open set in the vacuum.
We will separate them in Section~\ref{sec:slab}.

In the physical harmonic chart choose a smooth nonnegative function
$P$ which equals $1/N$ on $|x|\le2$, is positive for $|x|<3$
and vanishes on $|x|\ge3$.
For $s$ near zero use first $\tau=sP(x)$ and then
\[
             \tau=F_s(x)=F(x)+sP(x).
\]
The two changes have disjoint supports. For the first, the bound
$|s|\sup|\ud P|\le1/2$ ensures spacelikeness by the cone estimate.
For the second, each point has a neighbourhood meeting at most
one of the two supports. The graphs are complete Cauchy sections by
the same argument as above. The whole end is unchanged, as are the
measuring sphere and the length of every marked circle. In particular
the same marking works on the interval. A smooth scalar cutoff
equal to $s$ near zero and of sufficiently small absolute value
extends the family smoothly to all parameter values.

The displacement $sP$ has unit normal speed initially at the gas.
This is the only agreement with Gaussian time that we need.
At $s=0$ the derivative of the induced metric is $-2PNK=-2K$.
Indeed the temporal components in the graph tangents are
$s\,\ud P(v)$, the initial mixed metric vanishes and
$\partial_\tau g_{ij}=-2NK_{ij}$. On the support of $K$ we
have $PN=1$. A characteristic through a supported phase point
has initial harmonic coordinate velocity $N u^{-2}v$. Solving
$\tau=sP(x(\tau))$ gives $\ud\tau/\ud s=1/N$ at zero, so the
position derivative with respect to $s$ is precisely $u^{-2}v$.
The implicit function theorem, compactness of the initial support,
and the Cauchy property supply this parametrization on a common
short interval. The preceding proof of decrease of the physical
diameter therefore applies. The estimate for $q$ uses the same initial
velocities, so the occupied positions remain in $|x|\le1$ for
small $s\ge0$. There the graphs $sP$ and $F_s$ agree. Uniqueness
of crossing thus identifies the occupied positions on both graphs.
This includes the boundary of the support, since the phase flow
is smooth and the transported closed support is compact.

One must still exclude shorter paths through the changed vacuum
annulus. In the first displacement, \eqref{eq:moving} at $w=0$
and the initial distortion bound show that two points of the
body have distance at most
$2(1+s/1000)(1+\lambda/2)^2<3$ for $\lambda\le1/5$.
The two metrics coincide for $|x|<4$. In either metric a path
from the body to the body reaching radius four has length at least
$\tfrac34(3+3)$ already in the common region, by
\eqref{eq:speedband} applied up to the first exit and from the last
return. Hence the two infima of path lengths agree for all pairs
of occupied positions. This proves strict decrease for the
actual measuring sections as well.

\subsection{Disjoint sections on a common time interval}\label{sec:slab}

Fix the solution, $P$ and a short interval $0\le s\le T$ for the
displacement $sP$. These choices are independent of the hoop
tolerance. We also impose the time and height restrictions of
Section~\ref{sec:optical-barrier} before choosing that tolerance.
Choose a smooth radial function $0\le\xi\le1$ equal to zero for
$r\le29/10$ and to one for $r\ge3$. Given $\epsilon>0$, first
obtain $F$ with all marked lengths, $C_2$ and $C_A$ smaller than
$\epsilon/2$. For a constant $0<\alpha\le1$ use
\[
  \tau=G_s(x)=F(x)+s\big(P(x)+\alpha\xi(x)\big).
\]
Since $P+\alpha\xi>0$ these graphs are disjoint. They foliate the
slab between the first and last graphs with smooth time coordinate
$(\tau-F)/(P+\alpha\xi)$. For sufficiently small $\alpha$ the
graphs are spacelike by compactness on $r\le13$, uniformly in $s$.
Outside this set they are harmonic time levels. Each is a Cauchy
section by the bounded graph argument.

On the sphere $r=8$ the pullback metrics converge uniformly, as
$\alpha\downarrow0$, to the same positive metric for every $s$.
Its minimum on the compact bundle of Euclidean unit tangent vectors
is positive. Choose $\alpha$ so the upper comparison factor for
quadratic forms is at most $(3/2)^2$. This gives a factor $3/2$
for lengths, intrinsic diameter and area circumference. It works for
every circle at once with the same spatial marking. The graphs are
unchanged near the trajectories. More generally, any metric on
a section uniformly equivalent to the Euclidean metric and agreeing
with that of $sP$ for $r<29/10$ gives the same distances between
occupied positions. Indeed the earlier upper bound is less than $5/2$, and a
path reaching $29/10$ costs at least $2(3/4)(19/10)=57/20$.
Thus the contraction estimate persists on the whole interval. The
time lapse between sections at infinity is scaled by $\alpha$ and
may become arbitrarily small. The upper bound on the height of the
starting graph does not restrict the later displacement at the body.

The translation at infinity preserves the charges. In the notation
of Section~\ref{sec:wave}, at bounded harmonic times
$Z^Jh^1=O(r^{-3/2})$ for $|J|\le3$. With $B_\omega=r\partial_t+
t\partial_r$ the radial boost and $S=t\partial_t+r\partial_r$ the
scaling field,
\[
 (r^2-t^2)\partial_t=rB_\omega-tS,\qquad
 (r^2-t^2)\partial_r=rS-tB_\omega .
\]
Together with the rotations these give
$\partial h^1=O(r^{-5/2})$. Iteration gives another power of decay
for each further derivative needed here. On $\tau=\alpha s$ the
spatial metric is $(1+2m/r)\delta+O(r^{-3/2})$ with differentiated
remainder $O(r^{-5/2})$. The leading term is stationary with zero
shift, so the second fundamental form is $O(r^{-5/2})$. These
estimates prove completeness at infinity and leave the ADM energy
and momentum equal to $m$ and zero. The same estimates hold
uniformly on the interval.

\subsection{An outward barrier through the corrugated region}
\label{sec:optical-barrier}

The graphs can have large second derivatives even at small height.
To test for weakly outer trapped boundaries we transport the
outward null normals from the data slice. For the comparison at
a maximum of a function with future null gradient see
Dotti~\cite[Theorem~1]{dotti}. Here we use such a function only
in an annulus. We must also control the change to round spheres
on either side of it.

On the initial section each coordinate sphere has outward expansion
\[
  \theta_+=2\left(\frac{u+2x\cdot\nabla u}{u^3r}-k\right)>0 .
\]
Indeed the mean curvature in $u^4\delta$ gives the first term,
and the trace of $K$ on the sphere is $2k$. For small $\lambda$
the weighted gradient bound on $u$ gives positivity uniformly after
multiplication by $r$. In fact $u+2x\cdot\nabla u\ge1/11$ even for
$\lambda\le1$. To see this, $2zw(z)\le10/11$ for $z\ge0$. For
$z<1$ put $a=(1-z)^{-1}$. The maximum of
$(a^2-a)e^{-a}$ on $a\ge1$ occurs at $a=(3+\sqrt5)/2$.
There $e^a\ge1+a+a^2/2+a^3/6=23a/6>(11/5)(a^2-a)$.
Using $x\cdot\nabla Z=2Z$ and $0<W\le1$ in
\eqref{eq:ellipsoid} now gives
\[
 u+2x\cdot\nabla u=u-2\lambda\int_0^1 W Z w(Z)\ud s
                   \ge 1-10\lambda/11 .
\]

Launch affinely parametrized null geodesics with initial vector
$n+\nu_r$, where $\nu_r$ is the outward unit normal in the initial
section. Launch from a slightly larger annulus than $1/2\le r\le13$,
say $1/3\le r\le14$. The map from the initial position and affine
parameter to spacetime has invertible derivative at parameter zero,
since the launch velocity is transverse. It gives coordinates in a
common small time neighbourhood of the smaller annulus. Indeed any
failure of injectivity for arbitrarily short intervals would by
compactness limit to two copies of the same initial point, contrary
to local invertibility.

Assign to each point the initial radius $U$ of its generator.
The null velocity is orthogonal to the angular variations, since
its pairing with each is initially zero and has derivative equal to
half the angular derivative of its vanishing norm squared. Its
pairing with the variation of initial radius is positive by the
same calculation. Hence $\nabla^g U$ is a positive multiple of
that future null vector. In particular
$\operatorname{Hess}^g U(\nabla^g U,\cdot)=0$.
The trace of this Hessian over the two-dimensional quotient of
$(\nabla^g U)^\perp$ by the null line is initially positive, by the
formula for $\theta_+$. It stays positive after shrinking the time
neighbourhood by compactness. Every spacelike two-dimensional cut of
a level of $U$ has the same trace at a given point, since its tangent
plane maps isometrically onto the quotient. This gives positivity
even for the cuts by the steep portions of our sections.

Take a smooth radial cutoff $\beta$ equal to one on $[1,12]$,
supported in $(1/2,13)$, with values in $[0,1]$. On the section use
\[
       W_s(x)=r^2+\beta(r)\big(U(G_s(x),x)^2-r^2\big),
\]
extending the correction by zero. Squaring the radius makes $W_s$
smooth at the centre. On $1\le r\le12$ its
gradient in the section never vanishes, and the outward expansion
of its levels in the direction of increasing $W_s$ is positive.
Indeed $U>0$ and its null gradient decomposes as a positive multiple
of the future section normal plus the same multiple of the spatial
unit normal in that direction. In the cutoff transitions $F=0$ and all
relevant derivatives through order two of the graph are small
uniformly for small $T$. Regularity and positivity persist there by
continuity from $s=0$. Near the centre, coordinate spheres have
$H\ge c/r-C$ for uniform $c>0$ and bounded second fundamental
form of the section. To see the lower bound, take the trace of the
spatial Hessian of $r$ on the tangent plane and divide by the norm
of its gradient. The Euclidean Hessian on that plane is $\delta/r$,
the metrics are uniformly equivalent and the connection terms
bounded. At infinity the expansion is $2/r+O(r^{-2})$ by the end
estimates. On the remaining compact parts the initial strict bound
persists. We may choose $T$ and a small upper limit on the height
of $F$ before choosing the length budget, and decrease $\alpha$
afterwards.

Let $D$ be a nonempty compact domain in the section, locally given
at each boundary point by $\varphi\le0$ with $\varphi$ smooth and
$\ud\varphi\ne0$. Let $x$ maximize $W_s$ on $D$. Since $D$ has
interior, the maximum is positive and $x$ is away from the centre.
The gradient is nonzero there, so $x$ is on the boundary. Since
$\ud W_s$ vanishes on the tangent plane and is nonpositive on
inward directions, it is a positive multiple of $\ud\varphi$.
Thus $\partial D$ and the supporting level of $W_s$ have the same
tangent plane and outward normal. Write
$\Sigma$ for the section and $A$ for $\partial D$. At $x$,
\[
 0\ge\Delta_A W_s
  =\operatorname{tr}_{TA}\operatorname{Hess}^{\Sigma} W_s
      - H_A |\nabla^{\Sigma}W_s|.
\]
Thus $H_A$ is at least the mean curvature of the tangent level.
The traces of the section's second fundamental form $K_\Sigma$
agree on the common plane. Consequently
\[
 \theta_+(A,x)=H_A-\operatorname{tr}_{TA}K_\Sigma
 \ \ge\ \theta_+(\{W_s=W_s(x)\},x)>0 .
\]
Each expansion is the fractional rate of change of area density. For a variation
with initial velocity $n_\Sigma+\nu_A$, the sum of the future
unit normal to the section and the outward unit normal to $A$,
let $\gamma(\ell)$ be the two-dimensional induced metric in local
surface coordinates. Differentiating the Gram determinant gives
\[
 \left.\frac{\ud}{\ud\ell}\log\sqrt{\det\gamma(\ell)}\right|_0
 =\tfrac12\operatorname{tr}_{\gamma(0)}\gamma'(0)
 =H_A-\operatorname{tr}_{TA}K_\Sigma .
\]
Positive rescaling of the null normal preserves the sign. Thus no
such boundary is weakly outer trapped. The proof also covers the
overlapping family by taking $\alpha=0$.
% File: wave
\section{Escape in the small-data development}\label{sec:wave}

We construct the future null boundary for the triaxial gas.
We start by estimating the travel time of outgoing light. The term
$2m/r$ in the metric produces a logarithmic delay. We must show
that the remaining delay has a finite limit. We then use the
limiting times as coordinates and prove continuity and
nondegeneracy of the conformal metric. The earlier dust example
has an exactly Schwarzschild exterior and a smooth completion.
Here we assert only a continuous extension of the metric.

\subsection{The outgoing components of the metric}

Let $\eta=\operatorname{diag}(-1,1,1,1)$, let $I$ be the
$4\times4$ identity matrix, and put $r=|x|$, $\omega=x/r$. Set $t=\tau\ge0$ in the future harmonic
chart of Section~\ref{sec:gas-evolution}. With $M=2m$, put
\[
 g=\eta+h^0+h^1,\qquad h^0=\chi(r/(1+t))\,\frac{M}{r}I .
\]
The estimate we use is
\begin{equation}\label{eq:commuted-gas}
 |Z^J h^1|\le \frac{C\varepsilon (1+t)^{\delta_0}}
 {(1+t+r)(1+(r-t)_+)^{1/2}},\qquad |J|\le3.
\end{equation}
Here $\varepsilon$ bounds the data size, $s_+=\max(s,0)$ and
$Z^J$ is any product of translations, spatial rotations, Lorentz
boosts and scaling. We take the data small enough that the exponent
in \cite[(1.13)]{lt} satisfies $0<\delta_0<1/32$. Their estimate
holds for $|J|\le N_*-3$. Three commutations suffice here.
We use the weaker exponent $\delta=1/16$ below. In the past chart
the same estimate holds in reversed time $t=-\tau\ge0$.

Our cutoff is that of \cite[(6.27)]{lt}. Both this cutoff and
$\chi(r/t)\chi(r)$ in \cite[(1.10)]{lt} are one for
$r\ge3(1+t)/4$. At large $t$ their difference is supported where
$t/2\le r\le3(1+t)/4$. There $(r-t)_+$ is bounded and the
commuted difference of the mass terms is $O(M/(1+t))$, since
the rescaled arguments and their commuted derivatives are bounded.
For bounded $t$ the difference is smooth with compact spatial
support, using the constant extension of $\chi(r/t)$ near $t=0$
on the support of $\chi(r)$. Thus the change preserves
\eqref{eq:commuted-gas}. In particular the cones are uniformly
close to the Minkowski cones.

The harmonic coordinate condition is $\partial_\mu P^{\mu\nu}=0$
for the inverse metric density $P^{\mu\nu}=\sqrt{|\det g|}\,g^{\mu\nu}$.
In the region where the cutoff is identically one put
\[
 P=\eta^{-1}-2(M/r)\,\partial_t\otimes\partial_t+D.
\]
The subtracted term is the full linear contribution of $h^0$,
and its divergence vanishes. Thus $\partial_\mu D^{\mu\nu}=0$.
For $s\ge r\ge 3(1+t)/4$ and large $r$, Taylor expansion of $P$
and the commuted estimates give
\begin{equation}\label{eq:D}
 |Z^J D(t,s\omega)|
 \le C\left(\frac{(1+t)^\delta}
 {(1+t+s)(1+(s-t)_+)^{1/2}}+s^{-2}\right),\qquad |J|\le3.
\end{equation}
The pure $h^0$ remainder is quadratic. Terms involving $h^1$ obey
this bound since the other factors are bounded. The commuted $h^0$
terms remain $O(1/s)$ since $t/s\le4/3$.

Let $\ell=(-1,\omega)$ be the flat covector dual to
$L=\partial_t+\partial_r$. At fixed $t,\omega$, divergence gives
\[
 \partial_r(\ell_\mu D^{\mu\nu})
 =-L D^{0\nu}-
  \sum_i(\partial_i-\omega_i\partial_r)D^{i\nu}.
\]
Both terms gain an inverse power of $t+r$ in this region. Indeed
$(t+r)L$ is the sum of scaling and the radial combination of boosts,
and the spatial tangential derivatives are combinations of rotations
divided by $r$. The same bounds hold after one time or angular
derivative of this identity, by differentiating those expressions
for the operators. Integrate along the spatial ray from infinity
where $D$ tends to zero. With $a=\max(t,r)$ the first term of
\eqref{eq:D} gains the bound
\[
 \int_a^\infty \frac{(1+t)^\delta\ud s}
                       {(1+t+s)^2(1+s-t)^{1/2}}
 \le C\left(a^{-2+\delta}\sqrt{1+a}
             +\int_{2a}^\infty s^{-5/2+\delta}\ud s\right)
 \le C' r^{-3/2+\delta}.
\]
The remaining interval $r\le s\le t$, when present, contributes
at most $C(t-r)r^{-2+\delta}$. The term $s^{-2}$ with the extra
inverse power contributes $O(r^{-2})$. In particular, throughout
the band
\[
                 |t-r|\le C_0 r^{1/4}
\]
we have $\ell_\mu D^{\mu\nu}=O_{C_0}(r^{-5/4})$, also after one
time or angular derivative. The exponent $1/4$ leaves room for
the smaller band $|t-r|=O(r^{1/16})$ used for escaping curves.
All angular estimates are uniform on compact coordinate patches.

For $E$ a smooth local unit spatial vector perpendicular to $\omega$,
contract the linearized formula
$D=-(h^1)^\sharp+\tfrac12\operatorname{tr}_\eta(h^1)\eta^{-1}
+O(|g-\eta|^2)$ with $\ell$ and with the flat dual of $L$ or $E$.
The trace term vanishes. The quadratic remainders with their first
time and angular derivatives are $O(r^{-2+2\delta})$ in the band.
It follows that
\begin{equation}\label{eq:good}
 h^1(L,L),\ h^1(L,E)=O_{C_0}(r^{-5/4})
\end{equation}
with the same differentiated estimates. Angular differentiation
here differentiates the frame as well as the components.

There is also an exact identity for the outgoing component.
Fix $\omega$ and hold $\ell=(-1,\omega)$ constant under Cartesian
differentiation. Extend $D$ globally by the formula
\[
 D=P-\eta^{-1}+2M\zeta(r)r^{-1}\partial_t\otimes\partial_t ,
\]
where the purely spatial cutoff $\zeta$ vanishes near zero and is
one for large $r$. This term has zero divergence, so $J=D\ell$
is a conserved current. Put $E_*=\ell-g(L,\cdot)$. At large $r$
on the ray in direction $\omega$, for every time,
$X=L+J+(2M/r)\partial_t=P\ell$. Since $\ell(L)=0$ we have
$g(L,X)=0$, whence
\[
 E_*(X-L)=\ell(X)+g(L,L).
\]
Where $r\ge3(1+t)/4$ is large, \eqref{eq:D} bounds $J,\partial_tJ$ and their
scaling, boost and rotation derivatives by
$C r^{-15/16}(1+(r-t)_+)^{-1/2}$, a weight absorbing $r^{-2}$.
The original estimates bound $E_*,X-L$ and their time derivatives
by $C r^{-15/16}$. Since $\ell(X)=\ell(J)-2M/r$, the error in
recovering $h^1(L,L)$ from $-\ell(J)$ is quadratic.

\subsection{Affine length of causal geodesics}

We can deduce causal geodesic completeness from these bounds alone.
Parametrize a nonconstant future causal geodesic by $t$ and denote
its tangent by $V=(1,v)$.
The cone bound and smoothness imply continuation in this parameter
through every finite time. Indeed both $x$ and $v$ remain in a
compact set on any bounded interval, and the geodesic equation
in time parametrization is a smooth ordinary differential equation.
For an affine parameter $s$ increasing toward the future,
\[
 \frac{\mathrm d}{\mathrm dt}\log\frac{\mathrm dt}{\mathrm ds}
       =-\Gamma^0_{\alpha\beta}V^\alpha V^\beta .
\]
We prove absolute integrability of the right side.

Write $B_i=x_i\partial_t+t\partial_i$ and
$S=t\partial_t+x\cdot\nabla$. For large $t$, each of $g-\eta$,
its first derivatives and $Z(g-\eta)$ is $O(t^{-1+\delta})$
by \eqref{eq:commuted-gas} and the explicit mass term.
When $|t-r|>t^{1/4}$, the identities
\[
 (t^2-r^2)\partial_t=tS-\sum_i x_i B_i,\qquad
 t\partial_i=B_i-x_i\partial_t
\]
give $|\partial g|\le C t^{-1+\delta-1/4}$. Here
$r/|t-r|\le1+t/|t-r|$. Thus the connection is integrable
on this part of the trajectory.

In the complementary region $r\sim t$. With $L=(1,\omega)$,
\[
 \Gamma^0_{\alpha\beta}L^\alpha L^\beta
 =g^{0\mu}\big((L g_{\beta\mu})L^\beta
       -\tfrac12(\partial_\mu g_{\alpha\beta})L^\alpha L^\beta\big)
 =O(t^{-5/4}).
\]
Indeed $Lg=O(t^{-2+\delta})$ by scaling and the radial boost.
For $\mu=0$ use the time derivative in \eqref{eq:good}, and
for spatial $\mu$ use $g^{0\mu}=O(t^{-1+\delta})$. Replacing $L$
by $V$ costs at most $Ct^{-1+\delta}|v-\omega|$.

On $[R,2R]$ let $A$ be the set of times with
$|t-r|\le(2R)^{1/4}$. The speed bound
$|v|\le1+CR^{-1+\delta}$ gives almost everywhere on $A$
\[
 |v-\omega|^2\le 2(1-\dot r)+CR^{-1+\delta}.
\]
The integral over $A$ of $1-\dot r$ equals the change from $R$
to $2R$ of $t-r$ truncated to $[-(2R)^{1/4},(2R)^{1/4}]$.
Indeed this truncated function is absolutely continuous, with
derivative $\mathbf 1_A(1-\dot r)$ almost everywhere. Hence
$\int_A |v-\omega|^2\ud t=O(R^{1/4})$, even for repeated crossings.
Cauchy--Schwarz bounds the integral of the replacement error by
$O(R^{-1+\delta+5/8})$. Summing over dyadic $R$ proves the claim.
It follows that $\mathrm dt/\mathrm ds$ stays between positive
constants, so the future affine length is infinite.
Time reversal gives the past assertion.

\subsection{Escaping curves and a null collar}

At fixed $t,r,\omega$ with $r>0$, let $k=k(t,r,\omega)$ be
the positive root of
\[
 g(k\partial_t+\partial_r,k\partial_t+\partial_r)=0 .
\]
The root is smooth, bounded above and separated from zero. The
global bound gives $|k-1|\le C(1+t+r)^{-1+\delta}$.
In the band, the value of the quadratic at $k=1$ is
$2M/r+h^1(L,L)$ and the slope is $-2+O(r^{-1+\delta})$.
At $1+M/r$ the two terms of order $r^{-1}$ cancel. The residual
and its first time and angular derivatives are $O_{C_0}(r^{-5/4})$
by \eqref{eq:good}. Since the slope stays separated from zero,
implicit differentiation gives
\[
 e=k-1-M/r,\qquad
 |e|+|\partial_t e|+|\partial_\omega e|
 \le C_{C_0}r^{-5/4}.
\]
From each event with $r>0$ in the future chart we may follow
a constant-angle outgoing null curve $T'=k(T,r,\omega)$. From
$r=0$ we first take a short timelike path away from the centre.
The bounds on $k$ give continuation to all larger radii and
$|T(r)-r|=O(r^{1/16})$ by integration. The improved estimate then
gives a finite limit
\[
 \lim_{r\to\infty}\big(T(r)-r-M\log r\big)=u .
\]
This construction only requires causal curves. A constant-angle
null curve in this chart need not be a geodesic. Earlier events can
first reach the data slice along a timelike path.

To verify the geometric meaning of the limit, fix a bounded interval
of $u$ and prescribe $T=r+M\log r+u+z$ near infinity. Solve
\[
 z(r)=-\int_r^\infty e(s+M\log s+u+z(s),s,\omega)\ud s.
\]
For large $R$ all arguments of $e$ lie in the band when
$\|z\|_\infty\le1$ on $[R,\infty)$. Write $\mathcal I$ for the
integral operator on the right. On this closed ball of bounded
continuous functions,
\[
 \|\mathcal I z\|_\infty\le 4C_{C_0}R^{-1/4},\qquad
 \|\mathcal I z-\mathcal I y\|_\infty
      \le 4C_{C_0}R^{-1/4}\|z-y\|_\infty .
\]
Thus $\mathcal I$ has a unique fixed point for sufficiently large
$R$. The operator is continuously differentiable in the parameters
and the function argument. On a finite interval this follows by
smoothness, and the derivative integrals on the remaining tail
are uniformly small in operator norm. Since the operator norm of
the derivative in $z$ is less than one, the implicit function
theorem applies. Differentiating the fixed point equation gives
\[
 z=O(r^{-1/4}),\qquad T_u=1+O(r^{-1/4}),\qquad
 \partial_\omega T=O(r^{-1/4}).
\]

Put $\Omega=1/r$. For $|u|<j$, $j=1,2,\ldots$, choose increasing
$R_j$ so these estimates hold with $T_u>1/2$ on $r>R_j$, uniformly
in $\omega$. Uniqueness identifies the solutions on overlaps.
On the union of the regions $|u|<j$, $0<\Omega<1/R_j$ the map
\[
 (u,\Omega,\omega)\longmapsto
          (T(u,1/\Omega,\omega),\omega/\Omega)
\]
is an open embedding. The spatial coordinates determine $\Omega$
and $\omega$, and the allowed $u$ at fixed $\Omega$ form an interval
on which $T$ is strictly increasing with a differentiable inverse.
Adjoining $\Omega=0$ in these charts gives a Hausdorff space, since
a point of finite radius is separated from the boundary by a bound
on $r$. Each outgoing curve constructed above is eventually a
coordinate curve. Its remainder tends to zero and solves the same
integral equation, hence agrees with the fixed point on a tail.
More generally, on any bounded interval of $t-r-M\log r$, all
sufficiently large radii are covered. To see this, enlarge the
interval at both ends by one and use $T_u>0$ and $z=o(1)$ there.

Extend $\Omega$ positively and smoothly to the interior by replacing
$1/r$ near the centre by a smooth positive function. Write
$\bar g=\Omega^2g$. Put $Y=k\partial_t+\partial_r$. The coordinate vector
$\partial_\Omega$ maps to $-r^2Y$, which is null. For an angular
coordinate indexed by $A$, put $E_A=\partial_A\omega$. Then
\[
 \bar g_{\Omega u}=-T_u\,g(Y,\partial_t)\longrightarrow1,\qquad
 \bar g_{\Omega A}=-T_A\,g(Y,\partial_t)-r\,g(Y,E_A)
                       \longrightarrow0 .
\]
Indeed $T_A=o(1)$, and \eqref{eq:good} gives
$r\,g(Y,E_A)=o(1)$ since $(k-1)g(\partial_t,E_A)=O(r^{-2+\delta})$
in the collar. The $uu$ and $uA$ terms tend to zero. The angular
terms tend to the unit sphere metric $\sigma$. These limits are
uniform on compact parameter sets. Thus $\bar g$ extends continuously
and nondegenerately with boundary value
\[
 2\ud u\,\ud\Omega+\sigma,\qquad
 \Omega=0,\quad (u,\omega)\in\R\times\Sph .
\]
The boundary is null and each outgoing coordinate curve meets it
transversely. This proves escape for every event. No derivative
of the conformal metric at $\Omega=0$ is needed.

\subsection{Timelike and geodesic access}

For a timelike curve take $T'=k+r^{-2}$ at large $r$. The same
integrable error argument gives an endpoint. Along the curve
$\ud u/\ud r=r^{-2}/T_u$, so $\ud u/\ud\Omega\to-1$.
Its limiting tangent is timelike for the conformal metric.
With the positive delay $(1+t+r)^{-2}$ the corresponding limit
is $-1/4$, since $t/r\to1$.

Fix an angle and launch at radius one. For each of the null and
delayed equations, varying the launch time sweeps out every sufficiently
late retarded limit. Indeed, continuous dependence at finite radius
and the uniform integrable tail on compact launch intervals give
continuity of the endpoint map. It is strictly increasing. If $b$
is the chosen slope, the difference of two solutions is the initial
difference multiplied by the exponential of the integral of the
average of $\partial_t b$ between them. The integral converges
absolutely by the bound on $\partial_t e$ and the derivative of
the delay. For unboundedness, fix a retarded value $u$ and a point
of its outgoing null curve at a large radius $R$. Launch later
than that point's time. At $R$ the new curve lies above the given
one, and comparison keeps it above for $r\ge R$, also for a positive
delay. Its limiting value is at least $u$. A straight segment of
sufficiently small spatial speed joins any given event to each
sufficiently late launch. The endpoint map also depends continuously
on angle, by the same uniform estimates on compact launch intervals.
We may choose a common late launch time for all angles and take the
maximum of the corresponding limiting times. Every larger retarded time is then accessible in every
direction.

Finally we show that a future complete null geodesic from each event
reaches this end. Fix an event $p$. For integers $n$ sufficiently
large, take the earliest arrival in $J^+(p)$ at the tube $r=n$.
A trial curve as above bounds its arrival time by $n+M\log n+B$,
with $B$ independent of $n$. The minimum exists by compactness
of the angular sphere and closedness of the causal future in a
globally hyperbolic spacetime. The arrival belongs to
$J^+(p)\setminus I^+(p)$, since $I^+(p)$ is open and an earlier
point on the same timelike line at $r=n$ would also be reachable
if the arrival were timelike.
The Avez--Seifert theorem therefore gives a null geodesic from $p$
to this arrival~\cite{minguzzi}. This also identifies the order used in
Section~\ref{sec:incoming} with $J^+$. Indeed $J^+$ is closed and
transitive and contains each of our causal arcs, since the speed
bound makes such arcs Lipschitz in harmonic time. Conversely the
Avez--Seifert theorem joins every pair of distinct causally related
points by a causal geodesic.

Parametrize by harmonic time on the future end and put
$U=t-r-M\log r$. The global cones give
$|\dot x|\le 1+C(1+t)^{-1+\delta}$, so $r\le t+O_p(t^\delta)$.
If $\tau(p)<0$, the possible positions at $\tau=0$ form a
compact set by closedness of $J^+(p)$ and the speed bound. When $U\le B+1$ and $t$ is sufficiently large, $r$ must
also be at least $t-O(\log t)$, hence the improved band estimates apply.
Write $w=r\dot\omega$, $b_0=(1+M/r)^{-1}$ and $V_0=\partial_t+
b_0\partial_r$. Then
\[
 g(V_0,V_0)=O(t^{-5/4}),\quad
 g(V_0,\partial_r)=1+o(1),\quad g(V_0,w)=O(t^{-5/4})|w|.
\]
Expand the causal inequality for
$V_0+(\dot r-b_0)\partial_r+w$. The spatial quadratic term is at
least $\tfrac12((\dot r-b_0)^2+|w|^2)$. Absorbing the linear
$w$ term and using
$\dot U=-(1+M/r)(\dot r-b_0)$ gives, with uniform positive constants,
\[
 \dot U\ \ge\ -C t^{-5/4}+c|r\dot\omega|^2.
\]
Take $t_0$ so large that the negative tail has integral less than
one. Since $U\le B$ at arrival, a last crossing of $B+1$ after
$t_0$ is impossible. A passage through the centre would also require
such a crossing since $U\to+\infty$ as $r\to0$. The arrival
times tend to infinity by the speed bound.

Normalize the initial null directions by $\ud\tau/\ud s=1$
at $p$, where $s$ is affine parameter.
These directions form a compact sphere. Pass to a subsequence
of the first-arrival segments whose initial directions converge.
The geodesic with the limiting initial direction is future complete
and crosses each later time level. For any fixed $t\ge t_0$, the
segments reach this level for all sufficiently large $n$. Their
positions there converge to the point on the limiting geodesic by
continuous dependence in harmonic time. Since $U\le B+1$ keeps
$r$ bounded away from zero, the same inequality holds at the limit.

Adding $\int_{t_0}^t C s^{-5/4}\ud s$ to $U$ gives a bounded
increasing function. Hence $U$ has a finite limit. The differential
inequality also gives
$\int_{t_0}^\infty |r\dot\omega|^2\ud t<\infty$.
Since $r\sim t$, Cauchy--Schwarz gives finite total angular variation.
The limiting angle and retarded time give an endpoint in the
collar, since the bounded range of $U$ is covered there at large
$r$ and $U-u=z=O(r^{-1/4})$. This completes the proof
of Theorem~\ref{thm:incoming}.
% File: maximal
\section{Two tests on time-symmetric data}\label{sec:time-symmetric}

There are two ways to obtain short hoops even on a time-symmetric
slice if we change the matter or the choice of mass. The first
example uses electric charge. Earlier charged examples are due to Bonnor~\cite{bonnor} and
Ponce de Le\'on~\cite{deleon}. Hod~\cite{hod} discusses their mass
conventions. The second uses the rest mass of uncharged dust and tests
for a marginal surface on the given initial slice.

\subsection{A smooth two-centre potential}

Take a smooth nondecreasing function $\chi$ that is zero on
$s\le1/25$, one on $s\ge1/16$, and strictly between zero and one
in the intervening interval. For example, apply the step function
of Section~\ref{sec:out} to $(400s-16)/9$. In squared radius set
\[
 h(s)=64(1-\chi(s))+\chi(s)s^{-3/2},\qquad
 U(s)=4-\tfrac12\int_{1/16}^s h(y)\ud y
\]
with the second summand of $h$ zero near zero. For $r\ge1/4$,
$U(r^2)=1/r$. Each smoothed potential is positive and smooth at
the centre and
\[
 -\Delta U(|x-a|^2)=3h(s)+2s h'(s),\quad s=|x-a|^2.
\]
The right hand side is positive inside radius $1/4$ and zero from
that radius on. Indeed the inverse power term cancels upon
differentiation, leaving $192(1-\chi)+2s\chi'(s)(s^{-3/2}-64)$
in the transition. Write
\[
 V_a(x)=1+\frac{U(|x-a|^2)+U(|x+a|^2)}2 .
\]
For $0<|a|\le1/16$ the closed support of the source is the union of
two overlapping closed balls, hence compact and connected.
The union is centrally symmetric about the origin. A second
centre of symmetry would give a nonzero translation preserving a
bounded set. At radius $1/4+|a|$ the two axial points belong to
the union and every point on the orthogonal equator lies outside
it. Thus the support is nonspherical in these Cartesian coordinates.

\begin{theorem}[Static charged dust]\label{thm:charged}
There is a smooth static Einstein--Maxwell solution with a
nonspherical distribution of dust of unit specific charge. The
ADM mass, total charge and dust rest mass are all one. On every
static time slice, which is complete and maximal, the same coordinate
sphere encloses all the particles. The electromagnetic field extends
beyond it. Every ordinary plane section of this sphere has length
at most $23\pi/7<4\pi$. The bound also holds upon lifting the
sphere to any smooth spacelike graph over $\R^3$. Every event
is visible.
\end{theorem}
\begin{proof}
Use $|a|=1/16$, $V=V_a$ in the Majumdar--Papapetrou form~\cite{majumdar,papapetrou}
\[
 g=-V^{-2}\ud t^2+V^2\delta,\quad
 \mathcal A=V^{-1}\ud t,\quad U_{\rm d}=V\partial_t,\quad
 \rho=-\Delta V/(4\pi V^3).
\]
With $F=\ud\mathcal A$ the convention is
$\nabla_b F^{ab}=4\pi\rho U_{\rm d}^a$.
Since $\sqrt{|\det g|}=V^2$, the time equation reduces to
$-\Delta V=4\pi\rho V^3$, and the spatial equations vanish.
The spatial acceleration agrees with the Lorentz force,
\[
 (U_{\rm d}^b\nabla_b U_{\rm d})^i
   =-V^{-3}\delta^{ij}\partial_j V=F^i{}_b U_{\rm d}^b .
\]
The Einstein components are
\[
 G_{tt}=-2V^{-5}\Delta V+V^{-6}|\nabla V|^2,\quad
 G_{ti}=0,\quad
 G_{ij}=V^{-2}(\delta_{ij}|\nabla V|^2-2V_i V_j),
\]
which give the stated dust plus Maxwell stress. The dominant and
strong conditions hold. The expansion $V=1+1/r+O(r^{-3})$
gives ADM mass one. The integrated dust mass is
$\int\rho V^3\ud^3x=1$ by the exterior flux, which also gives
the charge.

Here $1\le V\le C$. Optical travel time uses $V^2|\ud x|$,
so the static levels are Cauchy with complete spatial metric and
zero second form. Time-translation energy $V^{-2}\dot t$ and
constant metric speed bound the entire affine velocity in coordinates,
giving geodesic completeness by smooth continuation. Every event can
reach the far exterior and then a radial null path with
$\ud t/\ud r=V^2$. Since $V^2=1+2/r+O(r^{-2})$, the retarded
time $u=t-r-2\log r$ has a finite limit. In coordinates
$(u,\Omega,\omega)$ with $\Omega=1/r$ and $\omega=x/r$, the exterior
potential is smooth in $\Omega$ and angle, with constant and first
terms $1+\Omega$. The apparent radial singularity in $\Omega^2g$
cancels because $V^4-(1+2\Omega)^2=O(\Omega^2)$. The mixed component
$(\Omega^2 g)_{u\Omega}=V^{-2}(1+2\Omega)$ tends to one and
$(\Omega^2 g)_{uu}$ tends to zero. Thus the rescaled metric is
nondegenerate at the null boundary. On the symmetry axis a radial
null geodesic stays on the axis by rotational symmetry. Conservation
of $V^{-2}\dot t=\dot r$ on its outgoing branch makes $r$ affine.

On $|x|=1/2$ each centre is at least $7/16$ away, giving
$V\le1+16/7=23/7$. Every planar circle there has Euclidean
length at most $\pi$ and its lift to a graph subtracts
$V^{-2}\ud f^2$ from the spatial metric. This proves the bound.
\end{proof}

\begin{theorem}[Neutral rest mass and marginal surfaces]\label{thm:neutral}
There are complete time-symmetric initial data for uncharged dust
with nonspherical support, ADM mass $1/4$ and rest mass $m\ge13/36$.
A sphere strictly encloses the particles and all its ordinary plane
sections are shorter than $4\pi m$. There is no smooth closed
immersed minimal or marginally outer trapped surface.
\end{theorem}
\begin{proof}
Now $|a|=1/64$. Write $W=1+(V_a-1)/8$, use $\gamma=W^4\delta$,
$K=0$ and dust at rest with $\rho=-\Delta W/(2\pi W^5)$.
The scalar curvature is $16\pi\rho$, and the momentum constraint
is zero. The end has $W=1+1/(8r)+O(r^{-3})$, giving the stated
ADM mass. The volume integral gives
\[
 m=\int \rho W^6\ud^3x
   =\frac14\int W\frac{-\Delta V_a}{4\pi}\ud^3x\ \ge\ \frac{13}{36}.
\]
Indeed on the support both distances are at most $9/32$ and
$W\ge13/9$. On $|x|=5/16$ both distances are at least $9/32$,
so $W\le13/9$. The resulting bound is
$2\pi(5/16)(13/9)^2<4\pi(13/36)$.
Every coordinate sphere is strictly mean convex. In fact
$r^2 h(r^2)\le5$ and $r h(r^2)\le25$ for the scalar profile used
above, by separating $r\le1/5$ and $h(r^2)\le r^{-3}$ elsewhere.
Also $2r^2h(r^2)-U(r^2)\le6$, using $U\ge4$ inside $1/4$ and
the exterior formula beyond it. Translating the centre by $a$
therefore gives
\[
 2h(|x-a|^2)(x-a)\cdot x-U(|x-a|^2)
 \le 6+50/64\le109/16 .
\]
Summing both translated estimates yields
$W+2\,x\cdot\nabla W\ge1-2(109/16)/16>0$.
The outward mean curvature is
$2(W+2\,x\cdot\nabla W)/(rW^3)$ for $r>0$. At the maximum
of $|x|^2$ on any closed immersed minimal surface its tangential
Laplacian would be strictly positive, a contradiction. Since $K=0$
the same applies to a marginally outer trapped surface.
\end{proof}

Theorem~\ref{thm:neutral} concerns the initial hypersurface.
It gives no prediction of the subsequent event horizon, and its
threshold uses the proper rest integral. The charged solution of
Theorem~\ref{thm:charged} has a different matter law.
% File: statement
\section{Hoops through a given event}\label{sec:statement}

Can a collapsing body admit a small enclosing hoop on one slice
if through each material event there is a slice on which every
enclosing hoop is large? To make the question precise, let
$c_C(\Sigma)$ be the infimum of a circumference $C$ over boundaries
enclosing the matter on a Cauchy slice $\Sigma$. We allow the closed
material section to meet the boundary of its compact enclosure.
Our lower bounds thus apply also when we require the matter to
lie in the interior.

Flanagan~\cite[p.~28, eq.~(2.5)]{flanagan} takes a supremum over
asymptotically flat spacelike hypersurfaces through a fixed point
inside the body. We use Cauchy slices and take a further infimum
over the closed spacetime support $\mathcal T$ of the matter. We compare
\[
 H_{\rm event}(C)=\inf_{p\in\mathcal T}\ \sup_{\Sigma\ni p} c_C(\Sigma),
 \qquad H_{\rm any}(C)=\inf_{\Sigma} c_C(\Sigma).
\]
To bound $H_{\rm event}$ from below we may choose one slice through
each $p$, provided the bound is uniform in $p$. To bound $H_{\rm any}$
from above we are free to choose both the slice and the enclosure.
We shall obtain arbitrarily large lower bounds in the first problem
at fixed total mass. In the same spacetime the second infimum is
zero for $C_2$ and $C_3$ if we allow topological Cauchy levels
with smooth enclosing spheres.

Following \cite{dust} we take $C_2$ to be twice the intrinsic diameter
of the boundary and $C_3$ to be a width defined by based sweeps.
We also consider sweeps of a spherical boundary in which the base
point may vary. The distinction matters in the proof of the lower
bound.

A second question, taken up in Section~\ref{sec:histories}, is
whether knowing the geometry of every level of a prescribed
foliation determines which events can escape. We give the first
and second fundamental forms at every time and spatial point, together with the normal
projections of the Einstein tensor. Even this information does
not suffice. The examples for the two questions have different
matter hypotheses.

\subsection{Conventions for the statements}

Write $x\preceq y$ for the least closed transitive relation containing
the future causal curve segments in the relevant construction.
The curves are continuous and may have zero velocity. On
the interior of a leg the derivative exists and lies in the
future cone. We allow finite concatenations. In the dust model
we also allow a curve for which each interior parameter has a
right-hand interval on which this derivative condition holds,
with no condition at the parameter itself. Closedness of the
relation refers to the product topology.
An \emph{ordered path} is a continuous map $c\colon\R\to X$ with
$c(s)\preceq c(t)$ for $s\le t$. It is \emph{endless} if it has no
limit at either end of the parameter line. A Cauchy set is acausal
and meets every endless ordered path. Its intersection with the
image of each such path therefore consists of one point.
In both constructions the order has compact diamonds, and ordered
paths connect comparable events. We need no assertion that a single
piecewise smooth causal curve joins every comparable pair.

An event is \emph{visible} if it can reach an outgoing Schwarzschild
null ray ending at future null infinity in the specified end.
We also call this escape. Equivalently, the event can reach
points of arbitrarily large areal radius in the specified exterior.

For a compact subset of a slice use its frontier in the slice.
Distances take values in $[0,\infty]$. An elementary boundary arc is
continuous on $[0,1]$ and differentiable on the open interval,
with a continuous length primitive whose derivative there is the
metric speed. We allow finite joins and reversals, then take the
infimum. Every $C^1$ arc with its usual length is admitted. Missing
connections give infinite distance. Thus a diameter lower bound
also applies with the more restrictive piecewise $C^1$ distance.
For a closed embedding $s\colon\R^3\to X$, the frontier of an
enclosure $Q$ in the slice is $s(\partial(s^{-1}Q))$. We can
therefore work throughout in the Cartesian parameters of the slice.

\begin{theorem}[Dust and event slices]\label{thm:dust}
Given $D>0$, there is a smooth four-dimensional Einstein--dust
spacetime with a regular central line for $t<0$,
a Schwarzschild exterior of mass one and a global product homeomorphism
with $\R\times\R^3$. Its stress satisfies the dominant, strong and
weak energy conditions. Every future causal geodesic extends to
arbitrarily negative affine parameter. The spacetime has an early
Cauchy slice all of whose events are visible, a connected escape
frontier, strictly trapped round spheres and late Cauchy levels
on which the entire closed support is black.

For every $p\in\mathcal T$ there is a smooth closed spacelike
Cauchy embedding $s_p$ through $p$ with a static end, whose ADM
energy and momentum in the constructed end coordinates are $(1,0)$.
The same $s_p$ works in both assertions below.
\begin{enumerate}
\item For every measurable particle collection $P$ of positive
conserved energy and every compact enclosure $Q$ of its positions,
$2\diam(\partial Q)>D\calE(P)$. The infimum of the ratio
$2\diam(\partial Q)/\calE(P)$ over $p,P,Q$ is finite and exceeds $D$.
The total energy is one. The energy of a concentric material
ball is the value of the mass profile at its outer label, and
the energy of any measurable collection dominates its rest mass.
\item For every spherical boundary enclosing the entire body,
each continuous non-nullhomotopic suspension sweep has a loop
of intrinsic partition length greater than $D$.
For $C_2$, $C_3$ and the free sweep width, the infimum over
$p$ and enclosures on $s_p$ is finite and exceeds $D$. For the
free width we restrict the infimum to spherical boundaries.
\end{enumerate}
For each $p\in\mathcal T$ and each prescribed axis there is a possibly different smooth
closed spacelike Cauchy embedding through $p$, invariant about that
axis, on which every such particle enclosure with invariant boundary
admits a simple parallel of length greater than $D\calE(P)$.
The slices $s_p$ also satisfy the extension criterion in
Section~\ref{sec:extension}.
\end{theorem}

\begin{theorem}[Complete records and escape]\label{thm:histories}
There are two smooth spherically symmetric Lorentzian metrics on $\R\times\R^3$ with
a common mass-one Schwarzschild end for $r\ge7$. Both have Cauchy
time levels. Every future-directed causal geodesic extends in
both affine directions. Their first and second fundamental forms agree
at corresponding points $(t,x)$ of every time level. At positive
radius in regular angular charts, the Einstein
tensors $\mathsf G$ give the same values of $\mathsf G(n,n)$,
$\mathsf G(n,V)$ and $\mathsf G(n,X)$, where $n$ is the future unit
normal, $V$ is any spatial vector and $X$ is the Kodama vector.

Every event in the first metric communicates with the specified
null infinity. In the second, all sufficiently early levels are
entirely visible. On all sufficiently late levels there is an
$H(t)\in(2,3)$ such that escape holds exactly for $|x|>H(t)$
and the spacetime frontier cuts the level in $|x|=H(t)$.
Thus the record determines neither visibility at a prescribed
event nor whether the black region is nonempty.

For each $t$ there is a common $r\in(4,7)$ at which the round
Einstein sources of both metrics violate the dominant energy
condition.
\end{theorem}

Theorem~\ref{thm:long} gives a second pair with a different exterior
mass for which all three energy conditions hold. In neither pair do we prescribe a common evolution law for
matter. The examples therefore have no bearing on uniqueness for
the Einstein--dust Cauchy problem.
% File: dust
\section{Prescribing a front and solving for the dust}
\label{sec:dust}
We first construct the solution used in Theorem~\ref{thm:dust}.
Most of the mass will lie in the last unit interval of material
labels. The radius at the outgoing front stays close to one there,
but a small displacement to the past increases it at a rate of
order $K$. This is the source of the large distances on the slices
constructed below. Put
\[
 K=10^4+200|D|+\exp\bigl(10^5(|D|+1)\bigr),\qquad b=K+2.
\]
Only the estimate for arbitrary particle collections will require
$\log K>10^5D$. The radial construction works for any $K\ge10^4$.
Let $\chi$ be the smooth step from zero to one on $[0,1]$ given by
$\chi(s)=\varphi(s)/(\varphi(s)+\varphi(1-s))$, where
$\varphi(s)=e^{-1/s}$ for $s>0$ and $\varphi(s)=0$ otherwise.
For a material radius label $a\ge0$ set
\begin{align*}
 k(a)&=(a-1)\chi(2a-3),&
 m(a)&=K^{-6}a^3+(1-K^{-6}a^3)\chi(a-K-1),\\
 \Gamma(a)&=\sqrt{1+k(a)^2},&
 q(a,r)&=\sqrt{k(a)^2+2m(a)/r}.
\end{align*}
Thus $m=1$ for $a\ge b$. On $(0,b)$ we have $a^3<K^6$,
so the product rule and $\chi'\ge0$ give $m'>0$.
Outside the body we retain the labels temporarily as coordinates.
Write $X=\partial_a R$ at fixed $t$. We seek
\begin{equation}\label{eq:dust}
 R_t=-q(a,R),\qquad
 ds^2=-dt^2+(X/\Gamma)^2da^2+R^2d\Omega^2,\qquad
 4\pi\rho R^2 X=m'.
\end{equation}
We prescribe the outgoing null front $t=g(a)$ and solve
\eqref{eq:dust} to its past. The escape frontier will cross each
dust world line strictly before this front.

\subsection{The central solution and its continuation}
Put $\nu=\tfrac32\sqrt{2K^{-6}}$. The central solution and its label derivative
are
\[
 R=a(a^2-\nu t)^{2/3},\qquad
 X=(\tfrac73 a^2-\nu t)(a^2-\nu t)^{-1/3}.
\]
They satisfy \eqref{eq:dust} with $k=0$. To solve $g_c'=X(a,g_c)$
from $g_c(0)=0$, use $a=x^3$ and $T(x)=g_c(x^3)$. The transformed
right-hand side is
\[
 x^6(7-3y)(1-y)^{-1/3},\qquad y=\nu T/x^6.
\]
For the iteration on $0\le x\le2$ replace $y$ by
$\min(1/4,\max(0,y))$. The positive power of $x$
gives continuity at zero and cancels the inverse power when taking
differences in $T$. The resulting right-hand side is uniformly Lipschitz in $T$
with constant $O(\nu)$. The solution of the integral equation is bounded above by
$\int_0^x14z^6\ud z=2x^7$ and below by zero. Thus $y\le 2\nu x<1/4$ on the interval needed below, including
the short continuation past $a=1$. The solution satisfies the
original equation for $x>0$. We obtain $g_c(a)=O(a^{7/3})$
without assuming smoothness across the singular tip.

Write $A=X(a,g(a))$ and $S=R(a,g(a))$ for the limiting data
at the front. On $1\le a\le1.01$ interpolate from $X(a,g_c(a))$
to $10^{-3}a^{-2}$ with weight $\chi(100(a-1))$ to prescribe $A$.
Set $A=10^{-3}a^{-2}$ thereafter. Continue $g,S$
from their central values at $a=1$ by solving
\begin{equation}\label{eq:front}
 g'=A/\Gamma,\qquad S'=A\bigl(1-q(a,S)/\Gamma\bigr).
\end{equation}
The interval of interpolation has length $1/100$ and $X(a,g_c(a))$
there is at most $5/2$. Consequently $\int_1^u A\ud a\le3/100$
for every $u\ge1$. For $r\ge4/5$ the speed is $3$-Lipschitz in
$r$ and $|1-q/\Gamma|\le1$. Replacing $S$ in the right-hand side
by $\max(S,4/5)$ gives a contraction of the integral operator with
constant at most $9/100$, independently of $u$. Both $S$ and $g$
change by at most $3/100$ from their values at $a=1$.
At that label $S=(1-\nu g_c(1))^{2/3}$ and
$S\le g_c(1)\le21S/20$. Indeed along the central front
$S'=g_c'(1-q)$ with $0\le q\le 1/21$ there, by the bound
$g_c(a)\le2a^{7/3}$ for $0\le a\le1$. Hence
$9/10<S,g<11/10$ for $a>1$, and the replacement has no effect.
The solutions on nested intervals agree by uniqueness.
The cutoff is flat at the join and the differential equations give
smoothness at positive labels.

\subsection{The label derivative and absence of crossings}

Use the lag $h=g(a)-t>0$. For fixed $a>0$, $R$ is the unique
solution above $S$ of
\[
 h=\int_{S(a)}^{R}\frac{\ud x}{q(a,x)}.
\]
The integral increases without bound. Its derivative in the upper
limit is positive, so joint smoothness follows locally from the
implicit function theorem. This representation works even where $k$
first becomes positive. Differentiating with $t$ fixed and using
\eqref{eq:front} gives
\[
 X=q(a,R)\left(\frac{A}{q(a,S)}
       +\int_S^R\frac{kk'+m'/x}{q(a,x)^3}\ud x\right).
\]
In particular $X>0$. For the nearly null graphs below we need the sharper inequality
$X>A$. At fixed label set $Y=kk'R^2+m'R-mX$. Then
\[
 X_t=-\frac{Y}{qR^2},\qquad
 \frac{dY}{dR}+\frac{m}{q^2R^2}Y=2kk'R+m'.
\]
At $R=S$ positivity follows for $a\le2$ from $aA<3S$ and the
cubic mass law. For $a\ge2$ use $k=a-1$, $S\ge9/10$ and
$A\le 10^{-3}$. An integrating factor preserves the strict sign.
Thus $X>A$ in the regular region. Integration of the speed also
gives $R\ge S+kh$. For $a\ge2$ we have $X-A\ge h/5$.
For example, in the equation $X_h=(kk'+m'/R-mX/R^2)/q$, at a
putative first contact with $A+h/5$ use
$R\ge9/10+kh$ and $q\le\sqrt{k^2+20/9}$. The comparison derivative
exceeds $1/5$. These bounds are uniform in the lag.

We will also need an upper bound. Since $q\ge k$ and
$qR\ge\sqrt{2mS}$, integration of the equation for $X_h$ gives
\begin{equation}\label{eq:dust-lag-growth}
  0\le X(a,g(a)-h)-A(a)\le c(a)h,\qquad
  c(a)=k'(a)+\frac{m'(a)}{\sqrt{2m(a)S(a)}} .
\end{equation}
Here $c$ is integrable on $(0,b]$. Near zero the cubic mass law
and $S(a)\ge a^{7/3}/2$ give $c(a)=O(a^{-2/3})$.

\section{Matching to Schwarzschild and locating the horizon}\label{sec:dust-2}

\subsection{The two charts}
In the outer chart use advanced time $v$ and areal radius $r$.
The Schwarzschild metric is
\[
 -(1-2/r)dv^2+2\,dv\,dr+r^2d\Omega^2.
\]
Let $r_e(h)=R(b,g(b)-h)$ and choose the edge clock $v_e$ with
$v_e(0)=0$ and $v_e'=-1/(\Gamma(b)+q(b,r_e))$. The overlap is
given by $r=R(a,g(a)-h)$ and
\[
 v=v_e(h)+\int_b^a
 \frac{A(z)+X(z,g(z)-h)}{\Gamma(z)(\Gamma(z)+q(z,R(z,g(z)-h)))}\ud z .
\]
The vacuum equations make the derivative in $h$ equal to
$-1/(\Gamma+q)$. In $(a,t)$ variables this says
$dv=(dt+(X/\Gamma)da)/(\Gamma+q)$. Substituting
$dr=X\,da-q\,dt$ proves the equality of the two forms.
The Jacobian has absolute value $X/\Gamma>0$. At fixed $v$ we have
$dr/da=X(\Gamma+q)/\Gamma>0$. The labels available at fixed $v$
form an interval, since $v$ decreases from $v(a,0)$ to $-\infty$
as $h$ increases and $v(a,0)$ increases with $a$. Thus the
overlap map is one-to-one.

Let
\[
 P(r,v)=(1-r/2)e^{r/2-v/4},\qquad P_* = P(S(b),0).
\]
Keep $r>0$, with $r\ge r_e(h)$ whenever $v=v_e(h)$ for $h>0$,
and $P<P_*$ for $v\ge0$. This last inequality removes the
prescribed outgoing front and events beyond it. Indeed at fixed lag
\[
 \partial_a r-\tfrac12(1-2/r)\partial_a v
   =\frac{\Gamma+q}{2\Gamma}(X-A).
\]
Thus $P$ is constant along $h=0$ and decreases outwards at positive
lag. Identify the two copies of
the edge at equal lag and direction. Identify all directions at
$a=0$ at equal lag. The comoving Cartesian chart $(t,a\omega)$
runs through the edge using the overlap just calculated. The
ingoing Cartesian chart $(v,r\omega)$ covers the open vacuum.
The quotient maps and the inverse charts are continuous, with smooth
transition maps on their overlaps. This gives a Hausdorff,
second-countable, boundaryless smooth four-manifold.

\subsection{The field equation at every event}
For $a>0$, set $B=X/\Gamma$. The mixed radial flux vanishes
because $\partial_t(X/B)=0$. Substitution of
$2m=R(1+R_t^2-\Gamma^2)$ into the diagonal curvature expressions
gives
\[
 G^t{}_t=-\frac{2m'}{R^2X},\qquad
 G^a{}_a=-\frac{2m_t}{R^2 R_t},\qquad
 G^\theta{}_\theta=G^\phi{}_\phi
 =-\frac{\partial_a(m_t/R_t)}{RX}.
\]
Since $m$ depends only on the label, the last three entries vanish.
The implicit formula for $R$ supplies the needed derivatives even
where $k$ first becomes positive. One can rotate the angular chart
about any given point to avoid its coordinate poles.
For the axis let $y=a\omega$,
$u=|y|^2$ and $C=(u-\nu t)^{2/3}$. In the core
$R=aC$, $X=C+2uC_u$, so the spatial Cartesian tensor is
\[
 C^2 I+4(C C_u+u C_u^2)y\otimes y.
\]
This expression is smooth for $t<0$ near $u=0$. Evaluating its
second derivatives on the axis gives scalar curvature $4/(3t^2)$.
The same calculation gives $G_{tt}=4/(3t^2)$
and all other Einstein components zero on the central line,
as required by the limiting density. In the retained exterior the corresponding ingoing
calculation gives zero Ricci tensor and Kretschmann scalar $48/r^6$.
The computation thus uses regular coordinates at every event.

In a local orthonormal frame comoving with the dust the stress is
$T(u,v)=\rho u^0v^0$. Raising an index gives trace $-\rho$. The negative
of the resulting endomorphism sends future causal vectors into
the future cone, including
the zero vector in vacuum. For causal $u$ the trace-reversed quadratic
form is $\rho((u^0)^2+|\vec u|^2)/2$. This gives the three energy
conditions. The density is positive precisely at material labels
$|y|<b$. Its closed support includes the edge $|y|=b$.

\subsection{Two clocks and a Cauchy time}

It is useful to generate the order by \emph{signals}. A signal
is a finite concatenation of future causal legs in the polar dust
and vacuum coordinates, allowing passage across the common edge,
waiting on a material line and arbitrary choice of direction upon
leaving the centre. Each such signal gives a causal curve in the
manifold. Conversely, the least closed transitive relation
containing these signals orders the endpoints of every future
causal curve in our convention. We explain the point at the
centre and at the edge, where the curve may cross infinitely often.

In the comoving chart a short straight chord from a point with
future timelike derivative is timelike, by openness of the cone
and convergence of difference quotients. The chord splits into
finitely many polar legs at the centre and at $|y|=b$. For a
causal curve $(t(s),y(s))$ near a fixed parameter $s_0$ replace
$t(s)$ by
\[
 t(s)+\epsilon\bigl(s-s_0+c(t(s)-t(s_0))\bigr).
\]
In a sufficiently small neighbourhood the factor multiplying
$\epsilon$ has absolute value at most one. Smoothness of the
spatial metric bounds the increase of the spatial speed by
$C\epsilon t'$ for a local constant $C$. Taking $c>C$ makes the
curve timelike. Closedness permits $\epsilon\downarrow0$. In
the open vacuum the polar coordinates apply directly. To pass
from short right-hand increments to the whole curve, start at
an interior parameter and take the supremum of the interval
ordered from that point. Closedness includes the supremum and
transitivity extends the interval unless the final endpoint
has been reached. Finally let the starting parameter decrease to
the initial endpoint. This proves the claimed equality of orders.

In the vacuum set $(U,V)=(P(r,v),v)$. In the dust set
\[
 U=P(r_e(h),v_e(h)),\qquad V=v_e(g(b)-t).
\]
The two formulas agree at the edge. Write $U_e(h)=P(r_e(h),v_e(h))$.
Using $r_e'=q$ and $v_e'=-1/(\Gamma+q)$ at the edge gives
\[
 U_e'(h)=-\frac{r_e}{8}(\Gamma+q)e^{r_e/2-v_e/4}<0 .
\]
As $h$ runs from zero to infinity, $U_e$ decreases from $P_*$
to $-\infty$. The advanced time on the edge at a given $U<P_*$
is therefore $v_{\rm edge}(U)=v_e(U_e^{-1}(U))$.

The future cone inequalities and $X\ge A$ make both clocks
nondecreasing. Their inequalities survive the closed transitive
enlargement. The difference $V-v_{\rm edge}(U)$ is negative in
the dust interior, zero at the edge and positive in the open vacuum.
In the dust $U,V$ determine $h,t$ and hence $a$ by strict increase
of $g$. In vacuum $V=v$ and $P$ decreases strictly with $r$.
Thus equal readings determine the radial data.

The clocks satisfy $U<P_*$ and $U<e^{-V/4}$. A region
with both clocks bounded and with uniform positive gaps in these
two inequalities has
compact closure. Indeed the clocks bound the lag away from zero
and infinity in the material sheet. In the vacuum they bound $r$
away from zero and infinity by inversion of $P$. The angular sphere
is compact and the quotient retains the seam. These bounds give
compact diamonds, since each gap is smallest at the upper endpoint.

Away from the axis take a small open rectangle of clock values
whose closure has compact preimage disjoint from the
axis. This is possible by the preceding bounds and uniqueness of
the radial data. A signal with both endpoint readings in this
rectangle remains there by monotonicity. On this compact region the
angular speed is bounded by a constant times the rate of increase
of $U+V$. In the dust one can use $R|\dot\omega|\le\dot t$ and
$dV/dt>0$. In the vacuum the cone gives
$r^2|\dot\omega|^2\le (8/r)e^{-r/2+v/4}\dot U\dot V$.
The corresponding angular distance bound passes to the closed
order. Indeed the condition that it hold whenever both endpoint
readings lie in the open rectangle is closed, and together with
clock monotonicity it is transitive. Thus comparable events with
equal readings coincide, including on the axis where the angle
is immaterial. A strictly increasing clock on distinct comparable
events is
\[
 \tau=U+V+\frac{1}{\min(P_*,e^{-V/4})-U}.
\]
A future tail with bounded $\tau$ stays in a compact clock region.
A past tail with $\tau$ bounded below does likewise. The monotone
clock limits and angular estimate give a unique endpoint in either
case. Thus $\tau$ tends to the corresponding infinity on each end
of an endless path.

For a vacuum point put $\sigma=v-v_{\rm edge}(U)$.
Use $b+\sigma$ as spatial radius in the vacuum and $a$ in the dust,
retaining the direction. At each fixed spatial label $\tau$
increases strictly from $-\infty$ to $+\infty$. Indeed in the
dust the lag decreases from infinity to zero. In the vacuum
$V=v_{\rm edge}(U)+\sigma$ increases with $U$ until the gap
$\min(P_*,e^{-V/4})-U$ vanishes. For bounded spatial labels,
$V$ is bounded above, and can tend to $-\infty$ only with
$U\to-\infty$. Thus bounded $\tau$ and bounded labels keep both
clocks bounded and the gap bounded away from zero. We obtain a
proper continuous bijection to $\R\times\R^3$, hence a homeomorphism.
This gives the claimed topological product. Smoothness of the
metric refers to the comoving and ingoing charts above.

\subsection{Escape and trapped spheres}
The future cone projects to the radial cone, and radial paths lift
with constant angle. In vacuum $r>2$ permits escape along an
outgoing ray with $v-2r-4\log(r-2)$ constant. On that ray $r$
is an affine parameter tending to infinity. In the chart with
inverse radius the ray reaches the outgoing boundary. For $r\le2$
the sign $P\ge0$ prevents escape. This also rules out a gain from
returning through the material edge.

Let $h_e$ be the unique positive lag for which $r_e(h_e)=2$.
It exists since $S(b)<2$ and $r_e$ increases without bound. Solve
the outgoing null equation backwards from the edge,
\[
 h_c'=\frac{A-X(a,g(a)-h_c)}{\Gamma},\qquad h_c(b)=h_e .
\]
By \eqref{eq:dust-lag-growth},
$-c(a)h_c\le h_c'\le0$, so
$h_e\le h_c(a)\le h_e\exp(\int_a^b c(s)\ud s)$. The solution
therefore continues to every positive label and has a positive
finite limit at zero. In comoving time the same equation is
\[
 T(a)=g(a)-h_c(a),\qquad
 T'(a)=X(a,T(a))/\Gamma(a),\qquad R(b,T(b))=2 .
\]
The central formula gives a smooth one-sided extension of this
equation at $T(0)<0$. Since $g'$ is bounded, $h_c$ is Lipschitz
on the full label interval.

A departure with $h>h_c(a)$ reaches the edge at $r>2$ by
following the outgoing null equation. Uniqueness keeps its lag
strictly above $h_c$, and the lag is nonincreasing, so the ray
continues to $b$. For the converse let $d=(h-h_c(a))_+$, where
$y_+=\max(y,0)$. On a material leg with $\dot a\ge0$ the cone gives
$\dot h\le(A-X)\dot a/\Gamma$. Wherever $d>0$, monotonicity of
$X$ in the lag gives $\dot h\le h_c'\dot a$. For $\dot a<0$
we have $\dot h\le0\le h_c'\dot a$. Thus $d$ cannot increase,
as is seen on each interval of positivity.

The function $-U_e(h_e+d)$ in the dust agrees at the edge with
$(-P)_+$ in the vacuum. It is continuous and nonincreasing along
signals, hence also for the closed transitive order. It vanishes
when $h\le h_c(a)$ and is positive at all vacuum points with
$r>2$. This proves that the visible lags are exactly $h>h_c(a)$,
whether we test for access to a ray reaching null infinity or
for access to arbitrarily large vacuum radii.

Each generator joins the vacuum horizon $r=2$.
It follows that each line of constant spatial label meets the
frontier once. The intersection time is continuous in the label,
so the frontier is homeomorphic to $\R^3$. All material points are strictly black for
$\tau\ge1/P_*$. Indeed a material event with $h\ge h_c(a)$ has
$U\le0$ and $V<0$. Conversely, the graph through a sufficiently
early central event constructed in the next section has lag
greater than $h_c(0)$ throughout the matter and radius greater
than two throughout its vacuum part.

Finally the induced metric on a round vacuum orbit is $r^2d\Omega^2$.
The endomorphism obtained by raising one index of its half variation
is $(\dot r/r)I$, of trace $2\dot r/r$. The future null directions
$-\partial_r$ and $\partial_v+\tfrac12(1-2/r)\partial_r$ both
have negative expansion for $r<2$. The edge passes inside $2$
at a negative advanced time. Hence a fixed-radius tube of strictly
trapped embedded spheres and the marginal tube at $2$ are present
for all sufficiently late advanced times.
% File: affine
\section{Past affine completeness of the dust development}\label{sec:affine}

We now prove past completeness, allowing arbitrarily many crossings
of the dust boundary. Orient each geodesic towards the future and
include zero in the causal cone. In the two Cartesian charts we
require continuous velocity and the affine Euler--Lagrange equation.
For a curve $x(\lambda)$ with $w=x'$ and a
differentiable test vector $Z(\lambda)$, the latter equation is
\[
  \frac{d}{d\lambda}[-g_x(Z,w)]
       =-\tfrac12 D_Z[g_{\bullet}(w,w)]_x-g_x(Z',w).
\]
The derivative on the right holds $w$ fixed. Equivalently, constant
tests give $p'=\frac12 D[g_{\bullet}(w,w)]_x$ for $p=g_x(w,\cdot)$,
and the product rule recovers moving tests. We write $F(x,w)$ for
this covector on the right of the momentum equation.

\begin{theorem}
Every future causal geodesic on a bounded open interval $(a,b)$
extends in its given affine parameter to $(-\infty,b)$.
\end{theorem}

\begin{proof}
First we show that the curve has a limit in the spacetime as
$\lambda\downarrow a$. In the exterior put $L=v-r$. For a dust
event of time $t$, use the value of $v-r$ at the edge particle
at the same comoving time. Thus, writing $a_e=K+2$, $h_e=g(a_e)-t$, and denoting the
edge data by $v_e,r_e$, the interior formula is
$L=v_e(h_e)-r_e(h_e)$. Differentiation gives
$1\le L_t=q(a_e,r_e)+(\Gamma(a_e)+q(a_e,r_e))^{-1}\le K+5$.
The formulas agree on the seam. The retained exterior obeys
$-L\le 2r$, by the edge bound and the defining inequalities for
retention.

Suppose there is no such limit. Then $L\to-\infty$.
Indeed a fixed later event bounds the advanced clock $V$ from
above. If the Cauchy time were bounded below, the past part of
the curve would be in a compact set. Closedness and antisymmetry of
the causal order make any two cluster points there equal. It follows by monotonicity that
the Cauchy time tends to $-\infty$. To deduce the claim, suppose $L$ is bounded below along a
sequence approaching the end. In vacuum this bounds $r=V-L$ above and $V$ below, hence bounds the
outgoing Kruskal coordinate below. In the material it bounds the
lag above by the edge formula. Either bound keeps Cauchy time
from tending to $-\infty$ on that sequence.

On a tail with $L\le-8$, measure the energy $e=-g(N,w)$ using
$N=\partial_t$ on the closed material side. In the vacuum set
\[
  q=\sqrt{(K+1)^2+2/r},\quad
  \Gamma=\sqrt{1+(K+1)^2},\quad
  A=(\Gamma+q)^{-1},\quad N=A\partial_v-q\partial_r .
\]
The derivative of the chart transition takes the edge observer to
this vector. Thus $e$ is continuous across the seam. In the dust,
$e=t'\ge0$. Since $X_t,R_t\le0$, the comoving expression gives
$e'=-\tfrac12\partial_t g(w,w)\ge0$.
In vacuum $r\ge4$. For $w_\perp$ the Euclidean component of the
spatial velocity perpendicular to the radius, the moving test gives
\[
   e'=\frac q r\lVert w_\perp\rVert^2
       -\frac{(qv'+Ar')^2}{q r^2}\ge -\frac{e^2}{r^2}.
\]
Indeed $qv'+Ar'$ is the radial component in the observer frame,
with absolute value at most $e$. Writing $D_0=4(K+5)$, the vacuum
cone inequalities and $\Gamma^2-q^2=1-2/r$ give
$0\le L'\le D_0 e$ and $0\le e\le D_0 L'$. Hence on both pieces,
for $C=4D_0$,
\[
  L'\le D_0 e,\qquad e'+ C e L'/L^2\ge0.
\]

At a crossing we use the derivatives of the smooth comoving
expressions. We explain why the comparison remains valid even when
the crossing times accumulate. In fact, a continuous
scalar function with nonnegative derivative off a closed set, and
with a differentiable local extension of its restriction having
nonnegative derivative at each point of the set, is nondecreasing.
Add $\epsilon\lambda$ for $\epsilon>0$. At a point in the set the
extension increases relative to that point for all sufficiently close
points on the right in the set. To reach a nearby complementary
point, use the last closed-set point before it and ordinary
monotonicity on the intervening gap. Continuity extends this right-hand comparison up to the
supremum of the interval on which it holds, and hence to the whole
interval. Let $\epsilon\downarrow0$. Apply the result first to
$e\exp(-C/L)$ and next to $D_0B\lambda-L$, where
$B=e(u)\exp(-C/L(u))$ for a fixed later parameter $u$ on the tail.
For $a<s<u$ we obtain
\[
  e(s)\le B,\qquad L(u)-L(s)\le D_0B(u-s).
\]
The second inequality contradicts $L(s)\to-\infty$ as $s\downarrow a$.
Consequently the curve has a limit $x_0$
in the region.

Choose a regular chart about $x_0$ and freeze its future timelike
field at $T_0=T(x_0)$. For $\ell=-g_{x_0}(T_0,\cdot)$ and
$E=-g_x(T_0,w)$, compactness of the unit directions in the future
cone and homogeneity give, near $x_0$,
\[
   \lVert w\rVert\le C_1 E,\qquad
   \lVert F(x,w)\rVert\le C_1\ell(w)E.
\]
The strict positivity on unit future directions follows from a
Lorentz frame at $x_0$. With $E'=-F(x,w)(T_0)$ the integrating
factor $\exp(C_1\lVert T_0\rVert\ell(x))$ bounds $E$ towards the
past. The bound on $p'$ now gives a limit for $p$. Raising its index
gives the velocity limit.

The smooth phase system $x'=g_x^{-1}p$, $p'=F(x,g_x^{-1}p)$ now
continues from the limiting state by local existence. The one-sided
derivatives agree at the join. Metric speed is constant, and a
zero velocity at one point forces the stationary solution by local
uniqueness. This preserves the future cone. The chart transition
transports the Euler equations on overlaps. Finally a chain of
agreeing extensions has the union of its graphs as an upper bound.
A maximal extension with a finite left endpoint would admit the
continuation just proved, a contradiction.
\end{proof}
% File: slices
\section{A spacelike graph through an arbitrary event}\label{sec:slices}
Fix $p=(t_p,a_p,n)$ in the closed support, choosing any direction
if $a_p=0$. Let $h_0=g(a_p)-t_p>0$ and $u=1-n\cdot\omega$.
Consider first the graph
\[
 t=(1-u/100)g(a)-h_0.
\]
It passes through $p$. At other angles the lag increases by
$ug(a)/100$, and on the outer shells this small increase produces
a large areal radius. The radial weight used in \cite{dust} is
unnecessary for this graph. We introduce a weight instead in the
function used to estimate particle collections in
Section~\ref{sec:particles}.

\subsection{The induced form}
Write $A_0=A/\Gamma$, $B=X/\Gamma$, and let $v\perp\omega$ be
the velocity on the unit sphere. The squared speed in graph
coordinates is
\[
 B^2\dot a^2+R^2|v|^2-
 \big((1-u/100)A_0\dot a+g\,n\cdot v/100\big)^2.
\]
Here and below $R,X$ are evaluated on the graph. We have
$0\le u\le2$, $|n\cdot v|^2\le 2u|v|^2$ and $g\le2S\le2R$.
With $q_0=u/100$ the square of the angular contribution is
at most $q_0(8/100)R^2|v|^2$. The inequality
$((1-q_0)x+y)^2\le(1-q_0)x^2+z$ for $y^2\le q_0z$, $z\ge0$
therefore gives
\begin{equation}\label{eq:positive}
 h_\Sigma(\dot a,v)\ \ge (B^2-A_0^2)\dot a^2+\frac u{100}(A_0\dot a)^2
       +\frac{92}{100}R^2|v|^2 .
\end{equation}
The strict inequality $X>A$ gives positivity even on the ray $u=0$.

At the centre replace $g(a)$ in the graph by
$\chi(a/\eta-1)g(a)$. Choose $2\eta<1$, $8\eta\le h_0$ and
$2\eta<a_p$ if $a_p>0$. The estimates $g\le2a^2$, $A\le3a$
near zero and the bounded derivative of $\chi$ let us take $\eta$
so small that the derivative of the cut product is at most
$\frac12(\nu h_0/2)^{2/3}$. The core formula bounds both $X$
and $R/a$ below by $(\nu h_0/2)^{2/3}$ there.
The capped form has lower bound
$\tfrac34 B^2\dot a^2+\tfrac{92}{100}R^2|v|^2$ on the modified
zone. In Cartesian labels the graph is a constant-time graph in
a neighbourhood of zero. It still passes through $p$.

We next make the graph static near infinity. Put $r_*=r+2\log(r/2-1)$
and $T=v-r_*$ in the region $r>2$. Along the original graph
$r\ge S+(a-1)h_0$ for $a\ge2$. In the vacuum $m'=0$, $k'=1$,
so \eqref{eq:dust-lag-growth} gives $X\le A+h$. The lag
$h=h_0+ug(a)/100$ is bounded uniformly in angle. Thus on each ray
\[
 \frac{dv}{da}
 =\frac{X+(1-u/100)A}{\Gamma(\Gamma+q)}=O(a^{-2}).
\]
Hence $v$ remains bounded and $T\to-\infty$ uniformly in direction.
Choose a remote annulus of
labels $[a_*,a_*+1]$ in $r>2$ and $L$ so that $T\ge L+1$
throughout the annulus. Beyond its midpoint replace $T$ by
\[
 \tau_L(T)=L+1+\int_{L+1}^T\chi(z-L)\ud z .
\]
This leaves the overlap unchanged and sets $T$ to a constant
sufficiently far out. Since $0\le\tau_L'\le1$, the negative term
$-(1-2/r)dT^2$ can only increase as a quadratic form. The other
terms are unchanged. The tail remains in the retained vacuum.
The two chart expressions agree on the overlap, so the resulting
map is smooth and spacelike.

\subsection{The Cauchy property}
Along each vacuum graph ray $v$ increases strictly and $P$
decreases strictly. Before the static modification this follows
from the formula for $dv/da$ and
\[
 \frac{dr}{da}-\tfrac12(1-2/r)\frac{dv}{da}
 =\frac{\Gamma+q}{2\Gamma}\big(X-(1-u/100)A\big)>0 .
\]
In $r>2$ the two signs are equivalent to $dr_*/da>|dT/da|$,
which the modification preserves. The spatial parameter $\sigma$ therefore
increases from zero to infinity. Its continuous inverse identifies
the graph point at any given $(\sigma,\omega)$. Project to this
point in the vacuum and to the corresponding comoving label in
the dust. These projections agree at the join and yield a continuous
left inverse in Cartesian parameters. To prove that the image is closed, define a continuous function
$w$ whose zero set is the graph. In the dust, with graph time
$t_\Sigma$, take
\[
 v_e(h)-v_e(g(a)-t_\Sigma(a,\omega)).
\]
In the vacuum take $w$ to be $v$ minus the advanced time at the projected graph
point. This proves closed embedding and identifies the two sides.

We show that an ordered path can cross the graph only from
$w<0$ to $w>0$, allowing a pause at the crossing. First consider
the polar signals used above.
Near each zero, the strict spacelike inequality bounds the
increase in $w$ on a signal from below by a positive multiple
of the increase in $U+V$. Indeed, on either side of the join the
differential of $w$ is positive on the compact set of unit future
causal vectors at the zero, and the derivatives of the clocks are
locally bounded. We may thus take an open neighbourhood $N$ of the
zero and $d>0$ such that $F=w-d(U+V)$ is nondecreasing on signals
in $N$.

The condition $[x,y]_{\preceq}\subset N$ is open in $(x,y)$.
Indeed for nearby endpoints the clock bounds keep the intervals in
a common compact set. A limiting point outside $N$ would still belong
to the limiting interval by closedness. Now impose on $x\preceq y$
the additional implication
\[
 [x,y]_{\preceq}\subset N\ \Longrightarrow\ F(x)\le F(y).
\]
This defines a closed relation. It is transitive by inclusion of
subintervals and contains all signals. Minimality proves the implication
for the whole order. Near the diagonal the interval condition holds
automatically, so the inequality for $w$ is strict for distinct comparable points.

To see that this local comparison suffices, parametrize a signal
by $U+V$, extending it constantly at both ends. Pauses cause no
ambiguity since comparable events with equal $U+V$ coincide.
Existence of an ordered interpolation with these prescribed values
of $U+V$ is a closed condition. Indeed, for nearby endpoints all
images lie in a common compact set. In the product of copies of
this set indexed by the parameter, the order and clock conditions
are closed. Existence also passes to concatenations and hence holds
for every comparable pair. Such an interpolation is continuous,
since any cluster point as the parameter tends to $s$ is comparable
with the value at $s$ and has the same clock reading. The local
comparison at each zero now gives the claimed crossing direction.
In particular two distinct graph points cannot be comparable.

Finally $V\to+\infty$ and $U\to-\infty$ uniformly on the static
end. A future tail staying below the graph is bounded above in
both clocks by points of the graph. Their $U$ is bounded below
by the initial reading on the tail, so these comparison points
lie in a compact part of the graph. The tail lies between compact
clock sets and has an endpoint. The past argument uses the upper
bound on $V$. An endless path must therefore intersect the graph,
and acausality makes the intersection unique.

\subsection{Mass at the static end}
Use areal Cartesian coordinates $x=r\omega$. The spatial metric
is $\delta_{ij}+2x_ix_j/(r^2(r-2))$ and the extrinsic curvature
on the static tail vanishes. The ADM surface integral in this
chart at radius $r$ equals $r/(r-2)$, with limit one. The three
momentum components are zero. An independent check uses the lapse
$N=\sqrt{1-2/r}$ and outward spatial unit normal $N\partial_r$.
The normal derivative is $N\partial_rN=1/r^2$. The normalized
Komar integral~\cite{komar} is exactly one at every static radius. Both mass
calculations refer to the end coordinates just specified.

\section{An extension criterion}\label{sec:extension}
\begin{proposition}
Let $i$ be an open embedding of the dust development into a connected,
locally compact, $\sigma$-compact Hausdorff space $Y$ with a closed
partial order, compact diamonds and continuous ordered paths joining
comparable points. Suppose the following conditions hold.
\begin{enumerate}
\item Through each $x\in Y$ there is an endless ordered path $c$
with $c(0)=x$ and $c(t)\ne x$ for $t\ne0$. For every $t>0$,
$c(t)$ lies to the future of a neighbourhood of $x$, and for every
$t<0$ it lies to the past of a neighbourhood of $x$.
\item The map $i$ preserves the order of future causal curve
segments, and the image of the selected graph is Cauchy in $Y$.
\item Two continuous functions on $Y$ restrict respectively to
$4/(3t^2)$ on the central line and $48/r^6$ in the exterior.
\end{enumerate}
Then $i$ is onto.
\end{proposition}

\begin{proof}
Closedness and transitivity of the ambient order imply that $i$
preserves $\preceq$. For a compact $C\subset Y$, the second function
bounds $r$ away from zero on its vacuum preimage. The first function
bounds $U$ strictly below $P_*$ on the whole preimage. To see the
latter, approach to the outgoing front would allow causal access
from axis events with $t\uparrow0$. Indeed, to reach a material
event of lag $h$ at label $a$, follow the outgoing path with lag
$h\exp(\int_s^a c(y)\ud y)$ at label $s\le a$. The cone inequality
follows from \eqref{eq:dust-lag-growth}, and integrability of $c$
implies that the starting lag tends to zero with $h$. For a vacuum
target first reach the edge at the same $U$, then follow the
outgoing ray. The relevant axis events lie between one fixed
earlier axis point and $C$. Each point of $C$ has a neighbourhood
preceding a fixed later point on its comparison path. A finite
subcover therefore puts the axis events in finitely many compact
diamonds, contradicting scalar blow-up.

The part of the ambient Cauchy graph comparable with some point
of $C$ is compact. Here are details of this assertion. The local
comparison paths imply that the future and past of the graph are
closed. For example, at a point outside the future, the path meets
the graph strictly later, and a neighbourhood of the point still
precedes that intersection and avoids it. Acausality excludes
this neighbourhood from the future.

Call a point bad if no neighbourhood has its past intersections
with the graph contained in a compact set. A bad point has a bad
predecessor on the boundary of each compact neighbourhood. Otherwise
the good boundary points comparable with it would give a finite
cover with compact bounds. Closedness of the order excludes the
remaining boundary points for all sufficiently close endpoints.
Every ordered path from outside to such an endpoint crosses the
boundary, so these bounds and the compact neighbourhood itself
would suffice. Using a compact exhaustion, we could therefore
construct a strictly decreasing chain of bad points escaping
every compact set. All lie in the closed future of the graph.
Join successive points by ordered paths and continue to the
future along an endless line. The resulting endless path cannot
meet the graph by acausality, a contradiction. A finite cover
of $C$ now bounds the past intersections. Reversing time bounds
the future intersections, and closedness gives compactness.

Pull this compact part of the graph back by $i$. Comparison along
lines of fixed spatial label bounds the label norm on $i^{-1}(C)$
by some $L>K+2$. Let $u_0$ be the minimum of $U$ on the graph at
label norm $L+1$. From any event of label norm at most $L$ with
$U$ sufficiently negative, one can reach label norm $L+1$ with
$U<u_0$. Indeed in the dust one can wait and then follow a lag
$M\exp(\int_a^b c(y)\ud y)$ to the edge, with $M$ arbitrarily
large, using \eqref{eq:dust-lag-growth} again. In
vacuum follow the ray of constant $U$. Continuing forward along
the new label to the graph would put a point of norm $L+1$ in the
compact part just bounded, a contradiction.

Thus on $i^{-1}(C)$ we have $u_-\le U\le u_+<P_*$
for suitable constants $u_-,u_+$. In vacuum $V=v_{\rm edge}(U)+\sigma$
is bounded since the label norm bounds $\sigma$. The lower bound
on $r$ keeps $U$ uniformly below $e^{-V/4}$. In the dust the
bounds on $U$ bound the lag away from zero and infinity.
Consequently $i^{-1}(C)$ is closed in a compact clock region.
The image of $i$ is therefore closed as well as open, proving
surjectivity.
\end{proof}
The dust spacetime itself satisfies these hypotheses. To apply
this criterion to a class of smooth Einstein extensions one must
verify the order, Cauchy and curvature hypotheses for that class.
% File: diameter
\section{From occupied labels to intrinsic diameter}\label{sec:particles}

\subsection{The energy of a collection}
A collection $P$ is a measurable set of material labels. Let
$d\lambda=d\Omega/(4\pi)$ on the unit sphere. On $(0,b]\times\Sph$ define the
energy and rest mass by
\[
 d\calE=m'(a)\ud a\,d\lambda,\qquad
 dM_0=\frac{m'(a)}{\Gamma(a)}\ud a\,d\lambda .
\]
Each shell has zero measure, and we give the centre zero measure
as well. The total energy is $m(b)-m(0)=1$. A ball of radius label
$a$ has energy $m(a)$, which equals $R(1+R_t^2-\Gamma^2)/2$ on the
corresponding orbit. Hence $\calE$ agrees there with the
Misner--Sharp expression. Also $M_0\le\calE$ since $\Gamma\ge1$.

These measures have a flux interpretation. In a unit angular
frame the spacetime density factor is $BR^2$. The rest current is
$\rho\partial_t$, and the negative stress contraction with the
Kodama vector gives $\Gamma\rho\partial_t$. Contracting the
volume form with either current and pulling back to a graph
cancels every derivative of the graph height. Thus the densities
against $da\,d\Omega$ are $\rho BR^2$ and $\Gamma\rho BR^2$,
respectively. Equation~\eqref{eq:dust} gives the two displayed
measures at every height. Each material line meets a Cauchy set
once. Evaluating the two densities at those intersections gives
the stated integrals for every measurable collection. Since the
slope terms cancel identically, the resulting label integrals
require no differentiability of the intersection times.

\subsection{A Lipschitz bound for a weighted angular coordinate}
We need a function with two properties. Its oscillation on an
enclosure must bound the energy inside, and its rate of change
along the boundary must be controlled by arclength. Set
$z_+=\max(z,0)$ and define
\[
 j(a)=\tfrac14\log(1+(a-2)_+^2),\qquad
 W(a)=g(a)+j(a),\qquad F(a\omega)=W(a)(1-n\cdot\omega).
\]
Set $F(0)=0$. Both $W$ and $F$ along each ray are nondecreasing.
Near zero $|F(y)|\le4|y|^2$, which makes the derivative along
any differentiable path through the centre $y=0$ vanish at that instant.
\begin{lemma}
On every graph $s_p$ we have $|dF|\le 10^5\,ds_\Sigma$ along
differentiable arcs.
\end{lemma}
\begin{proof}
By \eqref{eq:positive} and the estimates for the central cap
and the static end, the squared speed is at least
\[
 \tfrac12(B^2-A_0^2)\dot a^2+\tfrac{u}{100}(A_0\dot a)^2
            +\tfrac9{10}R^2|v|^2 .
\]
Here we evaluate the right-hand side before the change of time
on the exterior end. On $a\ge2$, $h\ge9u/1000$, $k\ge a/2$ and
$\Gamma\le a$. The shell bounds give
\[
 R\ge9/10+au/250,\qquad u/a\le1000(B-A_0).
\]
The derivative $j'$ lies between zero and $1/a$ there, and
$j^2u\le1000R^2$ follows from $j\le\log a\le2\sqrt a$ and the
radius bound. On $a\le2$ both correction terms vanish. Now
\[
 dF=(A_0+j')u\dot a-(g+j)n\cdot v.
\]
The four summands are controlled by the three terms of the
displayed lower bound. In detail $u^2\le2u$ controls the first,
$(j'u)^2\le10^6(B^2-A_0^2)$ controls the second,
and $g\le2R$, $|n\cdot v|^2\le2u|v|^2$ control the angular
terms. Applying $(\sum_{i=1}^4 x_i)^2\le4\sum_i x_i^2$ gives
the stated constant. The same bound in Cartesian coordinates
includes all zero crossings by the quadratic estimate above.
\end{proof}

Let $Q$ denote the compact preimage of an enclosure. On
$\partial Q$ write $l=\min F$ and $b'=\max F$. Each occupied
positive label lies on a ray with a last point of $Q$ farther out,
possibly the point itself. That point is on $\partial Q$.
If $0\notin Q$, the first point on the occupied ray gives
the opposite bound. If $0\in Q$, the last point on the distinguished
ray $n$ has value zero. Thus every occupied label satisfies
$l\le F\le b'$. This argument allows disconnected boundaries and arbitrarily many
components on a ray.

On an elementary boundary arc the derivative estimate and the
mean value theorem bound the change of $F$ by $10^5$ times the
length. Joining arcs and taking the infimum gives
\[
 2\diam(\partial Q)\ge (b'-l)/50000.
\]
At fixed $a$, $1-n\cdot\omega$ is uniform on $[0,2]$ for the
normalized spherical measure. Fubini gives
\[
 \calE(P)\le(b'-l)\int_0^b\frac{m'(a)}{2W(a)}\ud a
             \le \frac{2(b'-l)}{\log K}.
\]
For the last inequality split at $1$ and $K+1$. The first
integrand is bounded by $3K^{-6}a^{-1/3}$ since
$W\ge a^{7/3}/2$. On the middle interval $W\ge1/2$ and the mass
is bounded by $(K+1)^3/K^6$. These two contributions fit into
$1/\log K$. On the last unit interval $W\ge(\log K)/2$ and
the mass is at most one. For every $\calE(P)>0$ we obtain
\begin{equation}\label{eq:ratio}
 \frac{2\diam(\partial Q)}{\calE(P)}\ge\frac{\log K}{10^5}>D .
\end{equation}
This estimate is uniform even if the collection depends on the
graph. In particular, if $I$ denotes the infimum of the left-hand
side over $p$, measurable positive-energy $P$ and compact
enclosures $Q$ on $s_p$, then
\[
             D<(\log K)/10^5\le I<\infty .
\]
For finiteness take all the particles on one graph and enclose
them by the image of the label ball $|y|\le b+1$. The matter
lies in its interior. The boundary has finite intrinsic diameter
since the pullback metric is smooth on this compact sphere.

\subsection{A linear bound for the whole body}
For an enclosure of the full closed ball every boundary point has
$a\ge K+2$.
Hence $R\ge9Ku/1000$. The function
$F_0=(17/4000)Ku^2$ has differential bounded by
$(17/2000)Ku|v|$, at most the graph speed by
\eqref{eq:positive}. The last boundary points on the rays $n$ and $-n$ give a
difference $17K/1000$. Thus $C_2\ge17K/500$.
For a based sweep of $S=\partial Q$ at $x\in S$, take a
continuous surjection $c\colon[0,1]^2\to S$ with
$c(t,0)=c(t,1)=x$ for every $t$. Write $c_t(u)=c(t,u)$ and put
\[
 C_3=\sup_{x\in S}\inf_c\sup_{0\le t\le1}\ell(c_t),
\]
where $\ell$ is intrinsic partition length as defined below.
For any base point and any point visited by a based sweep,
the two parts of the visiting loop each have length at least the
distance between those points. Taking the worst base point gives
$C_3\ge C_2$. The same lower bound holds for jointly smooth sweeps with
collapsed end loops and simple regular intermediate loops,
disjoint off the base point. It also holds with the usual integral
length, which dominates partition length. To see finiteness on a round label
sphere, rotate a plane about a tangent line through the base point.
On the unit sphere with base point $(1,0,0)$ we may take
\[
 c_t(u)=\bigl(1-d\sin(\pi t),d\cos(\pi t),
                  \sin(\pi t)\sin(2\pi u)\bigr),\qquad
 d=\sin(\pi t)(1-\cos(2\pi u)).
\]
Each point other than the base point lies in just one of these
planes for $0<t<1$. The Euclidean speed is $2\pi\sin(\pi t)$.
Rotation and dilation give the family for any base point and
radius. The metric on a fixed label sphere is bounded above by
a constant times the round metric, uniformly in the base point.

The lower bound holds on every selected graph. At $K=10^4$ the
whole-body bound is already $340$, independently of the larger
scale needed for \eqref{eq:ratio}. The finite upper bounds for
this selected family give no upper bound for a supremum over
all slices through an event.

For comparison, take any $r>0$ and choose $v>0$ so large that
$e^{-v/4}<P_*$. The orbit at $(r,v)$ lies in the open vacuum.
It bounds a ball in the $\tau$-level through it, since
$\tau$ is constant on the orbit and this level is parametrized
by the spatial labels. The label radius $b+\sigma>b$ puts the
entire closed support on that level in the interior of the ball.
The orbit has metric $r^2d\Omega^2$, so both $C_2$ and $C_3$
are at most $2\pi r$. The same bound holds for the free width.
The circles of latitude sweep out the sphere with degree one,
and their lengths are at most $2\pi r$. Sending $r$ to zero gives
$H_{\rm any}=0$
for these tests when such levels are allowed. The levels are
topological Cauchy surfaces. Smoothness and asymptotic flatness
of the entire level, as in \cite{dust}, would require more.
% File: free
\section{Spherical enclosures and free sweeps}\label{sec:free}

The based sweep bound used the freedom to choose the base point.
For a free sweep the base point can move, so a different argument
is needed. We shall map the boundary to a unit sphere with Lipschitz
constant $200/K$ and show that the image of some loop contains two
antipodal points.

Fix one of the constructed graphs with $K\ge10^4$. Its Cartesian
labels identify the closed support on the graph with
$\overline B(0,K+2)$. A compact enclosure pulls back to a compact
set $B\subset\mathbb R^3$ containing this ball. Thus $S=\partial B$
lies in $|y|\ge K+2$ and has a continuous radial projection
$\rho(y)=y/|y|$. The boundary need not be star-shaped.

Write $d_S$ for the infimum of lengths of finite concatenations and
reversals of arcs in $S$. An elementary arc is continuous on $[0,1]$,
differentiable inside, with a continuous length primitive whose
interior derivative is its speed in the Cartesian induced metric.
This includes $C^1$ paths with their integral lengths. For an
arbitrary continuous loop $c$ use
\[
  \ell(c)=\sup_{0\le u_0\le\cdots\le u_m\le1}
       \sum_{i<m}d_S(c(u_i),c(u_{i+1})).
\]
All these quantities can take the value $+\infty$. A free sweep is
a continuous $F:S^2\to S$ viewed as a family of latitude loops
$c_t(\xi)=F(\lambda(t,\xi))$, with colatitude $\pi t$ and longitude
$2\pi\xi-\pi$, for $t,\xi\in[0,1]$. Each end latitude collapses to a
point. The points $c_t(0)$ may move with $t$.

\begin{theorem}
Assume $S$ is homeomorphic to $S^2$ and $F$ is not homotopic to
a constant. Then for some $t$,
\[
                    \ell(c_t)\ge 2\pi K/200 .
\]
The same bound holds without the sphere assumption if
$\rho\circ F:S^2\to S^2$ is not homotopic to a constant.
\end{theorem}

\subsection{The topological obstruction}

Call a map \emph{essential} if it is not nullhomotopic. We first
show that $\rho\circ F$ is essential under the sphere hypothesis.
We give the degree argument since $S$ may be a topological sphere
with no regularity as an embedded surface.

For $w=(w_0,w_1,w_2)\in S^2$, put $z=w_1+iw_2$ and
\[
    M(w)=\begin{pmatrix}w_0&\overline z\\ z&-w_0\end{pmatrix}.
\]
A lift of a map into $S^2$ is a continuous nonzero vector in the
$+1$ eigenspace at each image point. Since $M(x)^2=|x|^2 I$,
$I+M(v)$ carries a lift at $w$ to a nonzero lift at $v$ whenever
$v\ne-w$. Indeed, annihilation would imply $M(v+w)p=0$ for a
nonzero $p$. Compactness therefore transports a lift along a
homotopy by finitely many sufficiently short steps.

Suppose a sphere-valued map on a nonempty compact
$D\subset\mathbb R^3$ has a lift. Then the map extends over
$\mathbb R^3$. First extend the spinor to a continuous
$g:\mathbb R^3\to\mathbb C^2$ by Tietze. Smoothly approximate $g$
on $D$ and subtract a small vector outside the smooth map's range,
possible because the image of a smooth map from $\R^3$ to $\R^4$
has measure zero. The resulting nowhere-zero $q$ can satisfy
$\lVert q-g\rVert<\frac12\min_D\lVert g\rVert$ on $D$. Interpolate
back to $g$ with a cutoff equal to one on $D$ and zero wherever
$\lVert q\rVert\le\lVert q-g\rVert$. This preserves nonvanishing.
For the resulting spinor $(a,b)$ project by normalizing the vector
$(|a|^2-|b|^2,2\overline a b)\in\mathbb R\times\mathbb C$.
The eigenvector identity gives the prescribed values on $D$.
For $D=S^2$ the extension contracts by shrinking the sphere to
the origin. Conversely, a constant map lifts and a homotopy
transports the lift. A sphere map therefore lifts precisely when
it is nullhomotopic.

To check composition, choose nonvanishing lifts $n,s$ of a map
$S^2\to S^2$ over the northern and southern
hemispheres, which are contractible. Along the equator their ratio
is a loop in $\mathbb C^\times$. A logarithm on the parameter
interval changes by $2\pi i k$, $k\in\mathbb Z$. Removing the
factor $z^k$ leaves a loop with a periodic logarithm. Extend that
logarithm and rescale the southern lift by its exponential to obtain
$n=z^k s$ on the equator. For $k=0$ the two lifts glue. Conversely
a global lift would express the transition as the quotient of two
loops extending across disks, so its logarithm could be chosen
periodic. This forces $k=0$. In particular the identity is
essential since on its Hopf line $b/a=z$ at the equator, while $a$ on
the northern and $b$ on the southern hemisphere are nonzero.

The resulting integers multiply under composition. For the map with frames
$n,s$ and power $k$, send the nonzero Hopf vector $(a,b)$ at $w$
to $a^k n(w)$ in the north and $b^k s(w)$ in the south. The
formulas coincide on the equator and scale by $c^k$ under
multiplication by $c\ne0$. Applying this operation to the frames
of a second map of power $l$ yields power $kl$. Thus the composition of essential
sphere maps is essential.

If $\rho$ lifted on $S$, its extension restricted to $B$ would glue
to the radial projection outside $B$. Restricting to a large
sphere and shrinking that sphere to the origin would contract the
identity. Consequently, for any homeomorphism $e:S^2\to S$,
$\rho\circ e$ is essential. So is $e^{-1}\circ F$ under the
theorem's hypothesis. This proves the required assertion by
composition.

\subsection{The metric estimate}

\begin{proof}[Proof of the theorem]
Let $n$ be the graph's designated direction, $w=\rho(y)$,
$u=1-\langle n,w\rangle$ and
\[
    h=n+\tfrac12u^2 w,\qquad f(y)=h/|h|.
\]
We have $|h|^2=1+u^2(1-u/2)^2$ and
$\langle w,h\rangle=1-u+u^2/2>0$. Normalized straight interpolation
therefore gives $f\simeq\rho$. For a tangent velocity $v$ of $w$,
differentiation gives
$|f'|^2\le |h'|^2=u^2\langle n,v\rangle^2+u^4|v|^2/4
\le2u^2|v|^2$.
On $S$ the graph estimate bounds the squared speed below by
$0.92 R^2|v|^2$, with $R\ge0.009 K u$. Thus the graph speed
dominates $(K/200)|f'|$. For $b\in S^2$ and $0<\eta<1$, the derivative
of $\arccos(\eta\langle b,f\rangle)$ has absolute value at most
$|f'|$ since $f'\perp f$. Its variation on each arc is therefore
bounded by $200/K$ times the length. Take $b=f(x)$, let $\eta\uparrow1$, join arcs and take infima to get
\[
 d_S(x,y)\ge(K/200)\arccos\langle f(x),f(y)\rangle.
\]

The map $f\circ F$ is essential. On each latitude choose the
point $c_t(0)$ at the fixed longitude. If no $f(c_t(\xi))$ were
antipodal to $f(c_t(0))$, normalized straight interpolation
would deform $f\circ F$ to the map sending that entire latitude
to $f(c_t(0))$. This factors through an interval, a contradiction.
Choose $t,\xi$ with $f(c_t(\xi))=-f(c_t(0))$. In the
partition $0,\xi,1$ of this loop, each of the two distances is
at least $\pi K/200$.
\end{proof}

The infimum over these sweeps satisfies the same inequality.
For a round label sphere of radius at least $K+2$, dilation of
the identity gives an admissible sweep. The lengths are uniformly
bounded by smoothness and compactness. This proves finiteness of
the infimum as well as the lower bound for free sweeps.
% File: axis
\section{Prescribing the rotation axis}\label{sec:axis}

The slice constructed so far is invariant under rotations about
the event direction $n$. We now prescribe an arbitrary unit axis
$N$. The new graph must still pass through the event, so its
height there must be constant on the entire parallel through $n$.
Choose a unit $e\perp n$. For
$z=N\cdot\omega$ and $z_0=N\cdot n$ define
\[
 \lambda=(z-z_0)/4,\qquad
 \Phi(\omega)=\sqrt{1-\lambda^2}\,n+\lambda e.
\]
The map $\Phi$ takes values on the unit sphere, depends only
on the latitude and fixes $n$.
Because $|\lambda|\le1/2$ we have
\begin{equation}\label{eq:bend}
 |D\Phi(v)|\le |v|/2,\qquad
 1-n\cdot\Phi(\omega)\ge (z-z_0)^2/32.
\end{equation}
The first inequality follows by squaring the two orthogonal
components. The second follows from
$1-\sqrt{1-\lambda^2}\ge\lambda^2/2$.

\subsection{The embedding}
Replace the angular argument in the graph's time and radius
functions by $\Phi(\omega)$, retaining the direction
$\omega$ of the graph point. In spacetime the corresponding angular
projection $\Pi$ keeps the radial and time variables fixed and
replaces $\omega$ by $\Phi(\omega)$. It is continuous on the
quotient and preserves each clock. On each polar leg of a signal the radial
and time derivatives are unchanged, and \eqref{eq:bend} decreases
the angular speed. Changes of direction at the centre remain
admissible. Thus $\Pi$ sends signals to signals. The inverse image of the closed order
under $\Pi\times\Pi$ is closed and transitive and contains the
signals, hence the projection is order preserving.

The new slice is exactly $\Pi^{-1}(\Sigma)$. An endless path
projects to an endless path because its Cauchy time is unchanged.
Comparable points of the new slice project to the same point,
so their Cauchy times agree, forcing equality. This proves the
Cauchy property even though the projection collapses parallels.
The inverse graph coordinate in the outer chart is obtained at
the projected direction using $\sigma$, restoring the original
angle afterward. The cap gives smoothness at the origin and the
two chart formulas agree across the seam. Away from the origin,
with $v$ angular and $R$ evaluated at the projected direction,
the first fundamental form satisfies the exact identity
\[
 h_{\rm ax}(\dot a,v)=h_\Sigma(\dot a,D\Phi(v))
             +R^2\bigl(|v|^2-|D\Phi(v)|^2\bigr).
\]
Indeed the time and radial derivatives are those of the original
graph along the projected curve. Only the angular squared speed
changes. The correction is positive for $v\ne0$ and the original
radial bound handles $v=0$. At the centre the new embedding agrees
locally with the old one. We have obtained a smooth closed spacelike embedding.
Two directions at equal latitude and label give the same radial
and time coordinates, as required for invariance about $N$.

\subsection{An orbit for every positive-energy collection}
For fixed positive label and $|z|<1$ the orbit has length
$2\pi R\sqrt{1-z^2}$. Indeed its angular velocity has norm
$\sqrt{1-z^2}$ and maps to zero under $D\Phi$. A chosen orthonormal
basis $e_1,e_2$ of $N^\perp$ gives the simple parametrization
\[
 zN+\sqrt{1-z^2}(\cos t\,e_1+\sin t\,e_2),\quad 0\le t\le2\pi .
\]
The speed in the induced metric is constant, equal to
$R\sqrt{1-z^2}$.

Let
\[
 s(z)=\min\{1-z,1+z,|z-z_0|\},\qquad J(a,z)=W(a)s(z).
\]
We claim $J(a,z)\le 10^4R\sqrt{1-z^2}$. For $a\le2$ use
$W=g\le2R$ and $s\le 1-z^2$. For $a>2$ the estimate $R\ge9/10+a(1-n\cdot\Phi(\omega))/250$
and \eqref{eq:bend} imply $a(z-z_0)^2\le10^4R$.
Also $W^4\le256a$, by $\log a\le4(a^{1/4}-1)$ and the bound on
$g$. Hence
\[
 (W\sqrt s)^4\le256a(z-z_0)^2\le256\cdot10^4R
      \le (10^4R)^4,
\]
where $R\ge9/20$. Multiplication by $\sqrt s\le\sqrt{1-z^2}$
proves the claim.

Let $P$ have positive energy and suppose every nondegenerate
orbit on an invariant enclosing boundary has length at most
$D\calE(P)$. On each occupied ray take the last point of the
enclosure. This point belongs to the boundary, and invariance
puts its entire orbit there. By monotonicity of $J$ in the label, every occupied
point has $J\le L=10^4D\calE(P)$. The axial coordinate $z$ is
uniform on $[-1,1]$. At fixed $a$, two end intervals of lengths
at most $L/W$ and one interior interval of length at most $2L/W$
cover the allowed latitudes. Therefore
\[
 \calE(P)\le4L\int_0^b\frac{m'}{2W}\ud a
        \le\frac{8L}{\log K}
        =\frac{80000D}{\log K}\calE(P)<\calE(P).
\]
The contradiction gives a nondegenerate parallel of the required
length, including when the prescribed event lies on the axis.
This proves Theorem~\ref{thm:dust}.
% File: histories
\section{Two metrics with identical slice records}\label{sec:histories}

We turn to Theorem~\ref{thm:histories}. The idea is to change
the lapse on a fixed annulus so that the greatest possible outward
speed is integrable in time in one metric and has divergent integral
in the other. The change must leave both fundamental forms unchanged
on every time level. We use the matching argument of \cite{spatial}
with round spheres and a short transition to a Schwarzschild end
of mass one. The short transition forces a violation of the dominant
energy condition. In Section~\ref{sec:long} we avoid this violation
by allowing a larger final mass.

All variables in this part are independent of the dust construction.

\subsection{The common radial coefficients}
Take $r=|x|$ on $\R^3$. For $i\in\{1,3,4,5,6\}$ put
$p_i(r)=\chi(r-i)$, using the smooth step from the dust construction.
Write $p=p_3$ and $Q=p'$. Fix a bound $R_0>\max(1,\sup Q)$.
Choose $d_0>0$ small enough
that $d_0\le1/20$ and $R_0 d_0^{1/4}\le1/20$. Define
\begin{align*}
 \varepsilon&=d_0^{3/4}, & L&=1+\log(1+e^{\varepsilon t}),
 & d&=d_0/L,\\
 a&=L^{-1/4}, & b&=1-a,& m&=(1+b)^{-1},\qquad \sigma=mb.
\end{align*}
Here $L,d,a,b,m,\sigma$ depend on time. For $0\le q<R_0$ solve
\begin{equation}\label{eq:growth}
 \partial_t g_q=2\sigma q\sqrt{1-dg_q},\qquad
 \lim_{t\to-\infty}g_q(t)=1.
\end{equation}

\begin{lemma}
The solution is unique, jointly smooth in $t,q$ through $q=0$,
and $1\le g_q$ with $d g_q\le d_0+2q d_0/\varepsilon$.
\end{lemma}
\begin{proof}
For bounded continuous $y$ on the whole line let
$Wy(t)=d(t)\int_{-\infty}^t\sigma(s)y(s)\ud s$.
Write $S=e^{\varepsilon t}/(1+e^{\varepsilon t})$. Since
$a\ge (1+e^{\varepsilon t})^{-1}$, we have $\sigma\le b\le S$.
Now $L'=\varepsilon S$, hence $\|W\|\le d_0/\varepsilon$. Set $Y=1-\sqrt{1-dg_q}$ and solve
\[
 Y=\tfrac12(d+Y^2)+q W(1-Y).
\]
On the ball $\|Y\|_\infty\le1/10$ the right side has norm at
most $3/100+11/200<1/10$ and Lipschitz constant at most $3/20$.
These bounds also hold for $-R_0<q<0$. The map is
polynomial on the Banach space. Its fixed point depends smoothly
on $q$ since the identity minus its derivative in $Y$ is invertible
by the contraction bound. Recover
$g_q=1+2q\int_{-\infty}^t\sigma(1-Y)\ud s$.
The positive root is selected by $1-Y>0$. Differentiation gives
\eqref{eq:growth}, and the past limit follows from integrability
at the past end. For $q\ge0$ the solution is nondecreasing. Thus $g_q\ge1$,
the square root is at most one, and integrating
$g_q'\le 2qS$ gives the stated bound. Parameter differentiation
and the evolution equation give joint regularity. For uniqueness,
the square of the difference of two solutions is nonincreasing
and has zero past limit.
\end{proof}

Set $G_*=g_{Q(r)}(t)$ and define
\begin{align*}
 f_0&=d+p_4(1-2/r-d), &
 f&=1-p_1^2(1-f_0),\\
 z&=p_1(1-p_5)\sqrt{1-G_* f_0},&
 A&=(1-z)/f,\qquad M=\sqrt{f_0/f},\\
 \mu_+&=m(1+b p_3)M,&
 \mu_-&=m\bigl(a+b(p_3+p_6)\bigr)M .
\end{align*}
Interpret the cutoff expression for $f_0$ as $d$ near zero.
We call the $+$ and $-$ histories bright and dim respectively.
For the two values of $\mu$ take
\begin{equation}\label{eq:history}
 g_\mu=-f(\mu\,dt+A\,dr)^2+2(\mu\,dt+A\,dr)\,dr+r^2d\Omega^2 .
\end{equation}
On the support of $Q$ we have $f_0=d$ and $dG_*\le3/20$
by the lemma. Elsewhere $G_*=1$ and $f_0<1$. Thus the square root
in $z$ is everywhere positive. For $r\le1$ the form is
$-\mu(t)^2dt^2+|dx|^2$. This gives a smooth Cartesian centre.
For $r\ge7$ both $\mu$'s are one, $f=1-2/r$, $A=1/f$.
The radial block has determinant $-\mu^2$ and the induced
radial coefficient is $G=A(2-Af)=(1-z^2)/f$. It is at least one since $f_0\le f\le1$ and
$z^2\le p_1^2(1-f_0)=1-f$. The metrics are therefore Lorentzian
and their time levels spacelike.

\subsection{Why the second forms coincide}
The lapse and radial shift are $N=\mu/\sqrt G$ and
$\beta^r=\mu z/G$. In comparing the two histories we use
$K=(\partial_t\gamma-\mathcal L_\beta\gamma)/(2N)$,
with the opposite sign from Section~\ref{sec:incoming}.
For example, the angular part is $-rz\,d\Omega^2/\sqrt G$,
independent of $\mu$. The possible discrepancy in the radial term
comes from $(G_t-2z\mu_r)/\mu$. In both cases
\[
 G_t=2z(\partial_r\mu-W_0\mu),\qquad W_0=M_r/M.
\]
Indeed $G=G_*$ on the annulus $3<r<4$, with $M=1$ there,
so the equation is exactly \eqref{eq:growth}. Where $p_6$ changes, $z=0$ and $G_t=0$. Elsewhere
$G_t=0$ and $\mu_r=W_0\mu$. The second forms consequently agree
on $r>0$, and also at the centre by smoothness in Cartesian
coordinates. Below we give the general calculation and show how
the same identity gives equality of the normal projections of the
Einstein tensor.

\section{The escape calculation}\label{sec:histories-2}
For $r>0$ and $dt>0$, divide the causal inequality by $dt^2$. The angular
term is nonnegative. Factoring the radial quadratic yields
\[
 -\mu/A\le dr/dt\le \frac{\mu f}{1+z}.
\]
Each value in the interval is feasible by following a radial path.
At zero time velocity the spatial velocity must vanish. In fact $G\ge1$, $\mu\le1$ and $0\le z<1$ give
\[
 |\dot x|^2\le \dot t^2+2\dot t|\dot x|,
 \qquad |\dot x|\le3\dot t,
\]
also at the centre.
The resulting displacement inequality survives concatenation and
closed transitive enlargement. Consequently time is strictly
increasing on distinct comparable events, diamonds are closed
and bounded, and an ordered path with bounded time at either end
has an endpoint there. Time levels are Cauchy. As in the first
construction, compactness of the product of the intervening
diamonds gives continuous ordered interpolations.

For the bright choice the allowed outward speed is at least $d/4$
everywhere, since $Mf\ge d$ and $m\ge1/2$. Since $(\log L)'=\varepsilon S/L\le\varepsilon d/d_0$,
the time integral of this lower bound diverges. Thus every event can
reach arbitrarily large radii. Upon reaching $r\ge7$ the trajectory
can continue on the exact future null ray
$t=u+r+2\log(r-2)$, where $r$ is affine.

On $2\le r\le3$ the greatest outward speed in the dim history
is independent of radius and equals
\[
 v_-(t)=\frac{mad}{1+\sqrt{1-d}},\qquad
 H(t)=3-\int_t^\infty v_-(s)\ud s.
\]
The bright speed on that annulus is $v_-/a$. Since $L(t)\sim\varepsilon t$ as $t\to\infty$,
the extra factor $a=L^{-1/4}$ gives $v_-(t)=O(t^{-5/4})$.
Its past limit is $d_0/(1+\sqrt{1-d_0})>0$. Hence $H'=v_->0$,
$H\to3$ at the future end and $H\to-\infty$ at the past end.

\begin{proposition}
If $H(t)>2$, a point of the dim history at time $t$ escapes exactly
when $r>H(t)$. The sphere $r=H(t)$ is the intersection with the
spacetime escape frontier. Sufficiently early levels are entirely
visible.
\end{proposition}
\begin{proof}
In the open annulus $2<r<3$, $r-H(t)$ is nonincreasing along
future causal pieces. More generally, writing
$C(r)=\min(3,\max(2,r))$, one has the barrier
\[
 C(r_2)-C(r_1)\le H(t_2)-H(t_1)
\]
for ordered endpoints. One may prove it first on each piece by
comparison with translates of $H$ in the open annulus and then
pass to the endpoints. This continuous inequality is transitive
and survives joint limits. No derivative of the radius at a visit
to zero is involved. If $r\le H(t)$ and $H(t)>2$, the barrier
forbids reaching $3$ in finite time, also for a path with returns.

From $H(t)<r<3$, following the maximum speed reaches $3$ in
finite time since the remaining travel integral exceeds $3-r$.
At $3$ a positive advance into $r>3$ is possible by using
$v_-/2$, an admissible speed throughout $[0,4]$. From a fixed
radius $r_0>3$, the inequality $p_3(r)\ge p_3(r_0)>0$ for $r\ge r_0$
gives a lower bound for the maximum speed by a positive multiple
of $d$, since $a+bp_3\ge p_3$. This gives escape as before. If the remaining integral
exceeds six, $v_-/2$ already suffices to reach three from the
centre, which proves the early assertion. Continuity and small
radial perturbations on both sides identify the spacetime frontier.
The curve $x(t)=H(t)\omega$ is null in the stated time range.
\end{proof}

\subsection{Which additional data would distinguish the pair?}
The record consists of the two fundamental forms evaluated on
every pair of spatial vectors at every $(t,x)$, together with the
normal projections specified in Theorem~\ref{thm:histories} at
positive radius. In fact these projections match for any common
smooth conformal factor depending only on the two angular coordinates,
as we show below. The round factor gives the Cartesian pair.

Any rule based on the record must give the same answer for both
metrics. Yet at late times the centre is visible in exactly one,
and only that metric has universal escape. This rules out both
a decision for an individual event and a decision whether the black
region is nonempty. The argument imposes no computability assumption
on the rule.

The null cone supplies additional local information. For one of
the Lorentz forms choose a unit timelike vector $T$ and use its
orthogonal complement as the spatial subspace. Suppose for every spatial
$X$ the vectors $X\pm|X|T$ are null for a second form $k$. Subtraction gives
$k(X,T)=0$ for $X\ne0$ and addition gives
$k(X,X)=-|X|^2 k(T,T)$. Polarization makes $k$ a scalar multiple
of the original form. A common non-null length fixes the scalar.
Here the common induced metric supplies that length. Thus
inclusion of one null cone in the other would force equality of
the metrics at that point. On the common annulus the outgoing
null speeds differ at every finite time.
% File: motion
\section{Geodesic completeness for the round pair}\label{sec:round-complete}

In the bright history an energy bound suffices to control the
time coordinate along a causal geodesic. In the dim history the
lapse at the centre decays too quickly for this argument. We shall
need a second estimate, valid even for infinitely many returns to
a neighbourhood of the centre.

Use the coefficients of \eqref{eq:history}. Recall that the cutoff
$p$ rises from zero to one on $[3,4]$. We write $R=R_0$, so that
$0\le Q=p'<R$, $R\ge1$, $0<d_0\le1/20$, $\varepsilon>0$ and
$R d_0/\varepsilon\le1/20$.
As above $S=L_t/\varepsilon=e^{\varepsilon t}/(1+e^{\varepsilon t})$.
Primes on a trajectory denote affine derivatives.
Write $w=(t',x')$ for velocity and $r=\lVert x\rVert$ for radius.

\begin{theorem}
For either choice of $\mu$, every initial point and velocity with
$t'>0$ and $g(w,w)\le0$ determine a unique future causal affine
geodesic on $\mathbb R$. Every such geodesic on a nonempty bounded
open interval extends, in its given parameter, to the whole line.
\end{theorem}

\begin{proof}
Put $F=\sqrt f$, $\nu=\mu F$, $j=AF$, and $z=1-jF$. Define
\[
 Y=\nu t'+j r',\qquad U=Y-r'/F,\qquad E=\nu U,\qquad
 J^2=r^2\lVert x'\rVert^2-\langle x,x'\rangle^2 .
\]
Here $r'$ denotes $\langle x,x'\rangle/r$ for $r>0$ and has
the assigned value zero at $r=0$. No differentiability of the norm at
the origin is needed. The Cartesian Euler equations
conserve $-g(w,w)=\delta\ge0$ and $J^2$. Indeed the tangential Euler equation gives
$\langle v,x''\rangle=0$ for $v\perp x$ away from the origin.
Taking $v=r^2x'-\langle x,x'\rangle x$ gives $(J^2)'=0$, which
also follows directly from the polynomial expression at $x=0$. At $r>0$ the identities are
\[
 U^2=(Y-U)^2+\delta+J^2/r^2,\qquad
 \nu t'=zY+(1-z)U,\qquad 0\le Y\le2U,\quad U>0.
\]
The time and radial momenta are $-E$ and $Y/F-jU$. Differentiating
them gives, with $h=\varepsilon S/(2L)$ and $h_F=-F_t/F$,
\begin{align*}
 E'&=(\nu_t+h_F\nu)t'U+A_t F r'U-h_FY^2,\\
 Y'&=-(\nu_r-j_t)FYU/\nu+F_tY^2/(F\nu)+FJ^2/r^3 .
\end{align*}
On each open core interval $r<1$, $U=\nu t'$ is constant, and the time equation holds
through $x=0$.

\paragraph{Energy and the time coordinate.}

Differentiating the cutoffs and the equation for $A(2-Af)$ yields
\[
 0\le h_F\le h,\quad -2h\nu\le \nu_t+h_F\nu\le0,
 \quad -3hd\le A_t\le\sigma Q,\quad \sigma Q F^2\le h_F .
\]
For example, the only interval contributing the term $\sigma Q$
to $A_t$ is $3<r<4$. Differentiation of $G=A(2-Af)$ gives
$A_t=\sigma Q-A^2hd/z$ there. The inequalities $S/16\le\sigma\le S/2$
follow from $a=L^{-1/4}$ and $\sigma=(1-a)/(2-a)$.
Integrating $G_t\le SQ$ on this annulus gives
$A\le G\le1+QL/\varepsilon$. Thus on $3<r<4$ we have
$Gd\le1/10$ and $z\ge4/5$. We obtain
\[
 A^2hd\le2hd+S(d_0Q/\varepsilon)Q\le2hd+\tfrac45\sigma Q,
\]
so $A_t\ge-3hd$. The cone gives
$|Fr'|\le2\nu t'$ and $Y\le2\nu t'$. For $r'\ge0$ we have
$U\le Y$ and $r'\le FY$, so the positive contribution of $A_t$
is at most $h_F Y^2$. For $r'\le0$ the lower bound on $A_t$
bounds the same contribution by $6hd\,t'E$. For the reverse inequality use
$|Fr'|\le2\nu t'$, $A_t\le\sigma Q$ when $r'\le0$, and
$Y^2\le4t'E$. Thus
\[
 -(12h+2\sigma R)t'E\le E'\le6hd\,t'E .
\]
Since $L_t=\varepsilon S$ and $d_t=-2hd$,
$E\exp((6+R/\varepsilon)L)$ is nondecreasing and $E\exp(3d)$
nonincreasing. These give past and future bounds
for $E$ from any interior parameter. Since $\nu^2t'\le2E$ and
$\nu\ge a\sqrt d/2$, the time cannot tend to $-\infty$ at a
finite past endpoint. For the bright choice $\nu\ge\sqrt d/2$,
so $(\log L/\varepsilon)'\le8E/d_0$ excludes $t\to+\infty$
at a finite future endpoint as well.

\paragraph{Repeated visits to the core in the dim history.}

Set $T=L^{1/4}$, $k=4\varepsilon/\sqrt{d_0}$ and
\[
  P=T+3T^2p(r)+2k\sqrt{1+r^2}.
\]
This smooth comparison function obeys $P\ge T$, $P_t\le k\nu$,
and for $r\ge1$,
$kj\le P_r$ and $FP_r\le3\sqrt{d_0}R+2k$.
For the time derivative use
$P_t=\varepsilon S a^2(a+6p)/4$ and $\nu\ge(a+bp)\sqrt d/2$,
where $b=1-a$. For the radial derivative use
$kj\le4k/3+3T^2 Q$ by the radial growth estimate, and
$T^2 F=\sqrt{d_0}$ on the support of $Q$. Therefore for $r\ge1$,
\[
 P'\le kY+(P_r-kj)r'\le (k+FP_r)Y\le C Y.
\]
We used $r'\le FY$ and $P_r-kj\ge0$. In the core,
$P'\le C U$.
Throughout, $C$ may increase between inequalities. Since
$\nu_r\ge F\sigma Q\ge j_t$ and $F_t\le0$, we have
$Y'\le J^2$ for $r\ge1$. If $r\ge1$ on a tail of finite affine length, then $Y$
is bounded above on it. The estimate for $P'$ bounds $P$, hence
$T$, ruling out $t\to\infty$ there.

It remains to exclude $t\to\infty$ at a finite future endpoint
approached by visits to $r\le1$. Start a tail of affine length at
most one at such a visit with $2<H(t)<3$, where $H$ is the outgoing
barrier. The radial
cone comparison on $2<r<3$ keeps $r<3$ thereafter. On $1<r<3$,
$\nu_r=0$ and $z j_t=A F_t$. Hence
\[
 Y'=\frac{F_t}{Fz}Yt'+FJ^2/r^3,\qquad
 -F_t/(Fz)\le h(1+2d).
\]
Indeed $z=p_1\sqrt{1-d}$ and $FF_t=-hdp_1^2$, with $F^2\ge d$.
Thus $T^2e^{-d}Y$ is nondecreasing there. For an excursion from
$r=1$ back to $r=1$ through $r>1$, denote exit and return by
subscripts $o,i$. At a strictly inward return, with $D=\delta+J^2$,
\[
  0<Y_o,\quad D\le Y_o^2,\quad Y_i U_i\le D,\qquad
  T_o^2Y_o\le C T_i^2 Y_i,\qquad T_i\le C(T_o+Y_o).
\]
The first three follow from $Y=U+r'$ and $U^2=(r')^2+D$
at the boundary. The fourth follows from the weighted monotonicity
of $Y$ and $0<d\le1/20$. The last uses $P_o\le C T_o$, $P'\le CY$ and $Y'\le J^2$. Since
$D\le C T_o$ and $D\le C T_oY_o$ (split at $Y_o=1$), these
inequalities give $T_iD\le C T_o^2Y_o$ and hence $U_i\le C T_i$.

For any point of the closed core, consider all parameters from the
start of the tail up to that point with $r\le1$ and the same value of
$U$. This compact set has a first point even if crossings accumulate.
It is the initial point, a tangency with $U^2=D$, or a strictly
inward return from the last preceding contact. Indeed $U'=0$ in
the open core. Hence $U\le C T$ throughout the core. On any
remaining excursion the last exit and $Y'\le J^2$ give $Y\le C T$.
Now $P'\le C T\le C P$, so $P$ and hence $T$ are bounded
on the entire tail.

\paragraph{Continuation.}

On a finite interval, $t$ is monotone and can diverge at neither end.
The energy estimates then bound $t'$ and $\lVert x'\rVert\le3t'$.
Position and velocity stay in a compact ball, so the smooth phase
field is bounded along the solution. A finite endpoint has a limiting
phase state, and local existence extends across it. Conservation of
speed and uniqueness at zero velocity preserve the strict future
direction. Gluing the agreeing solutions on symmetric intervals
gives a global solution, since any finite supremum of the radii
would admit extension at both ends. Local uniqueness makes the global solution agree with any
solution from the same data on its original interval.
The proof uses spherical symmetry through conservation of $J^2$.
\end{proof}
% File: energy
\section{Matched forms, Einstein projections and energy bounds}\label{sec:matched}

We first compute which components of the Einstein tensor are
determined by the two forms. We then vary the radial interpolation
in \eqref{eq:history} to obtain the three energy conditions through
radius four. For both interpolations the mass at radius four exceeds
the final mass. We shall see why this obstructs the dominant energy
condition in the exterior.

\subsection{The two forms}\label{sec:matched-forms}

Write $\alpha=\mu\,dt+A\,dr$ and
\[
  g=-f\alpha^2+2\alpha\,dr+r^2 h_r,\qquad
  G=A(2-Af),\qquad z=1-Af .
\]
Here $h_r$ is a time-independent family of angular metrics.
The smooth coefficients $f,A,\mu$ depend only on $t,r$, with
$f,\mu,G>0$. We have
$z^2=1-Gf$. The lapse is $N=\mu/\sqrt G$, the radial component
of the future unit normal $n$ is $v=-z/\sqrt G$, and the radial
shift is $-Nv$.

\begin{lemma}
Suppose two positive coefficients $\mu_i$ share $f,A$ and a function
$W(t,r)$ satisfying
\[
  G_t=2z(\partial_r\mu_i-W\mu_i).
\]
Then the first and second forms agree on every time level.
\end{lemma}

\begin{proof}
Restriction gives $\gamma=G\,dr^2+r^2h_r$. Compute the second form
from $(\partial_t\gamma-\mathcal L_{-Nv\partial_r}\gamma)/(2N)$.
The mixed entries vanish and the angular block is
$v\partial_r(r^2h_r)/2$. For the unit radial vector $s$,
\[
  K(s,s)=v_r+\frac{G_t/(2\sqrt G)+v\partial_r\mu_i}{\mu_i}
        =v_r+vW .
\]
No division by $z$ is needed, and $h_r$ may vary with radius.
Since the forms agree as functions of the common time, all their
time derivatives agree as well.
\end{proof}

\subsection{The source from the metric}

For the curvature calculation take an angular chart
$h=e^{2\psi(x,y)}(dx^2+dy^2)$ independent of $r,t$, with curvature
$k=-e^{-2\psi}(\psi_{xx}+\psi_{yy})$. We use $r>0$.
Put
\[
 X=\mu^{-1}\partial_t,\quad D=\partial_r-AX,\quad
 B=(\mu_r-A_t)/\mu,\quad e=Xf,\quad c=Df/2+fB .
\]
In the frame $(X,D,\partial_x,\partial_y)$ the radial metric has
entries $(-f,1,0)$ and $[X,D]=BX$. In particular the connection
coefficients must include the frame bracket in the torsion equation.
The radial connection is
\begin{align*}
 \nabla_X X&=cX+(fc-e/2)D,&\nabla_X D&=-cD,\\
 \nabla_D X&=-BX-cD,&\nabla_D D&=BD .
\end{align*}
For angular coordinate fields $U,V$, $\nabla_X U=0$,
$\nabla_D U=U/r$, and
$\nabla_U V=\nabla^h_U V-rh(U,V)(X+fD)$.
These formulas give a metric connection with zero torsion.
We use the curvature convention
\[
 R(U,V)W=\nabla_U\nabla_V W-\nabla_V\nabla_U W-\nabla_{[U,V]}W.
\]
In this section write $\mathcal T=8\pi T$ for the Einstein
tensor. In the round case $X$ is the Kodama vector.

\begin{proposition}
In the orthonormal frame with timelike and radial vectors
$X/\sqrt f$ and $X/\sqrt f+\sqrt f D$, one has
\[
 \mathcal T(u,u)=\rho u_0^2+(-\rho+2\kappa)u_1^2
    +p_T(u_2^2+u_3^2)+\tau(u_0+u_1)^2,
\]
where
\[
 \rho=\frac{k-f-rDf}{r^2},\qquad
 \kappa=\frac{fB}{r},\qquad \tau=-\frac e{rf},\qquad
 p_T=Dc+Bc+XB+\frac{Df+fB}{r}.
\]
Under the balance hypothesis of the lemma the two histories
give equal values of $\mathcal T(n,n)$, $\mathcal T(n,V)$ for
every spatial $V$, and $\mathcal T(n,X)$.
\end{proposition}

\begin{proof}
Put $K_0=-(Dc+XB+Bc)$. Substituting the connection above gives
\begin{align*}
 \operatorname{Ric}(X,X)&=-fK_0+(2fc-e)/r,&
 \operatorname{Ric}(X,D)&=K_0-2c/r,\\
 \operatorname{Ric}(D,D)&=2B/r,&
 \operatorname{Ric}(U,V)&=(k-f-r(2c-fB))h(U,V).
\end{align*}
The mixed radial-angular terms vanish. Taking the trace and
changing to the indicated orthonormal frame gives the formula.
In this frame
$n=(1,-z,0,0)/\sqrt{Gf}$ and $s=(-z,1,0,0)/\sqrt{Gf}$.
Use $G_t=2z A_t-A^2 f_t$ and the balance equation to obtain
\[
  2zB+A^2e=2zW,\qquad
  \mathcal T(n,s)=-\frac{2zW}{rG},\qquad
  \mathcal T(n,X)=\frac{k-f-rf_r}{r^2\sqrt G}.
\]
The angular components of $\mathcal T(n,\cdot)$ vanish. Since
$X=(n+zs)/\sqrt G$, the density also agrees. Taking $W=W_0$ gives
the normal projections claimed for \eqref{eq:history}. Here the
angular metric must be independent of $r$, a restriction we did
not need for the matching of the two forms.
\end{proof}

\subsection{Energy control on the changing band}\label{sec:changing-band}

\begin{theorem}
There is a second smooth pair of radial coefficient triples with a
flat central neighbourhood up to time reparametrization, matched forms
for all times and a common exact Schwarzschild end for $r\ge9$.
In a round angular chart their Einstein tensors satisfy the dominant,
strong and weak energy conditions for every $0<r\le4$ and vanish for
$r>9$. In the first metric a radial path can escape from every radius
at every time. In the second this holds at sufficiently early
times, while the late visibility threshold lies strictly between
two and three.
\end{theorem}

\begin{proof}
In this assertion escape means radial reachability of arbitrarily
large radii. We first give a sufficient condition for the stress
bounds and then choose the coefficients.

It suffices to prove
\[
  0\le\kappa\le\rho,\qquad |p_T|\le\rho,\qquad
  p_T+\kappa\ge0,\qquad \tau\ge0 .
\]
Indeed, for the diagonal part each principal pressure has
absolute value at most $\rho$. Thus the negative stress
endomorphism takes every future causal vector into the future
cone. The extra term
contributes a nonnegative multiple of a future null vector. For the
strong condition evaluate the trace reversal on a causal vector,
using $\rho+(-\rho+2\kappa)+2p_T=2(\kappa+p_T)$ and
$\rho+p_i\ge0$ for all three principal pressures. The null term is trace free and nonnegative on the diagonal.

Let $L=1+\log(1+\exp(\varepsilon t))$, $d=d_0/L$, $a=L^{-1/4}$,
$b=1-a$, $m=(1+bp_0)^{-1}$ and $\sigma=mb$. We now allow
$p_0\ge4$ in place of the earlier value one. Again write
$S=L_t/\varepsilon$. Take $\lambda=1$ for the bright metric and
$\lambda=a$ for the dim one. On $[1,3]$ set
\[
 f=\tfrac12-(\tfrac12-d)P,\qquad G=1,\qquad
 \mu=m\lambda\sqrt{d/f}.
\]
For a smooth step $H$ from zero to one on $[1,2]$, choose
$P=1-(1-H)^2$. Thus $P'\le J\sqrt f$ for a fixed $J$.
On $[3,4]$ use $f=d$, $\mu=Mm(\lambda+bp)$ and
\[
 Q=Mp',\qquad G_t=2\sigma Q\sqrt{1-dG},\qquad G(-\infty,r)=1 .
\]
Here $M,p$ are the smooth profiles chosen below. Since
$\sigma\le S$, the contraction proof for \eqref{eq:growth}
applies with $Q=Mp'$ once $R>\sup Q$, $d_0\le1/20$ and
$Rd_0/\varepsilon\le1/20$. Now $W=M'/M$ and $\mu_r=W\mu+\sigma Q$, giving the required
balance. On both bands $z=\sqrt{1-Gf}$ and $A=G/(1+z)$.

Where $z>0$, set $C=-Ae/(2z)$ and $c_0=f_r/2+fW$, taking $W=-f_r/(2f)$ on the
inner band. Combining $G_t=2zA_t-A^2 f_t$ with balance gives $B=W+AC$,
$Df=f_r+2zC$ and $c=c_0+C$. Substitution gives
\begin{align*}
 p_*&=(c_0)_r+Wc_0+(f_r+fW)/r,\\
 p_T&=p_*+\frac{(\mu C)_r}{\mu}+XW-AXc_0
                      +ACc_0+(1+z)C/r .
\end{align*}
In this calculation the terms $-AXC$ and $AXC$ from $Dc$ and
$XB$ cancel.

On the inner band
$c_0=0$ and $p_*=f_r/(2r)$. Here $\mu C=-Af_t/(2z)$ and $XW=-d_tP'/(4\mu f^2)$. Using
$z\ge 7/10$ and $0<f\le1/2$ gives
\[
 0\le \frac{(\mu C)_r}{\mu}+XW\le2XW,\qquad
 \frac{|d_t|}{\mu}\le\frac{(1+p_0)\varepsilon}{\sqrt{d_0}} f^{3/2}.
\]
Indeed $A/z=1/(z(1+z))$ and its derivative with respect to $f$ lies
between zero and two. The time bound uses $d=d_0a^4\le f$ and
$\lambda\ge a$. Multiplying by $P'\le J\sqrt f$ cancels the last
small denominator in $XW$. The required bounds follow if
$(1+p_0)\varepsilon/\sqrt{d_0}\le1/200$ and
$J(1+p_0)\varepsilon/\sqrt{d_0}\le1/50$. In fact these give
$0\le C\le1/200$ and $0\le2XW\le1/100$. Hence for $k\ge3/4$
and $1\le r\le3$,
\begin{align*}
 r^2\rho&\ge 1/4-rf_r-3/100,\\
 0\le r^2\kappa+rf_r/2&\le3/200,\qquad
 0\le r^2p_T-rf_r/2\le12/100.
\end{align*}
Since $f_r\le0$, these imply all the desired inequalities.

On the plateau $p_*=d(W'+W^2+W/r)$. Write $G_Q$ for the
derivative of the solution with respect to the parameter $Q$.
Since $\mu C=-d_t(z^{-1}-1)/(2d)$ and $c_0=dW$, we obtain
\[
 p_T=p_*+\frac{-d_t G_Q}{4\mu z^3}Q'
                 +(1+z)C(W+1/r).
\]
Differentiation of the evolution equation gives
$(G_Q)_t=2\sigma z-\sigma QdG_Q/z$ with zero past limit.
Hence $0\le G_Q\le2\int_{-\infty}^t\sigma\ud s$ and
$0\le-d_tG_Q/(4z^3)\le d$ by $\sigma\le S$, $-d_t=\varepsilon S d/L$
and $z\ge4/5$. For $W,W'\ge0$ a loss is possible only when $Q'<0$.

To control it, take the symmetric positive bump $\exp(-1/((r-3)(4-r)))$ on $(3,4)$, extended by
zero. It increases up to $3.5$. Normalize its integral $p$ to rise
from zero to $p_0$. With $J_1\ge\sup|p''|$ put
\[
 W(r)=4J_1\bigl(1-\chi(10(r-4.1))\bigr)
             \int_3^r\chi(2(y-3))\ud y,\qquad
 M(r)=\exp\left(\int_3^r W(y)\ud y\right).
\]
Thus $M=1$ through radius three, $W,W'\ge0$ on $[3,4]$,
and $W'\ge4\sup|p''|$ on $[3.5,4]$. If $Q'<0$, then $p''<0$,
so $r>3.5$ and $p\ge p_0/2$ by symmetry. Thus $-Q'\le M|p''|$
and $M/\mu=(1+bp_0)/(\lambda+bp)\le4$. The loss in $p_T$ is
at most $dW'$.

Take $R>\sup Q$, $R\ge1$. Even for the dim lapse we have
$\mu\ge a/(1+p_0)$ and $d/\mu\le(1+p_0)d_0$ since $d=d_0a^4$.
Integrating $G_t\le2RS$ gives $A\le G\le1+2RL/\varepsilon$.
Consequently $C=-Ad_t/(2z\mu)\le(\varepsilon+2R)(1+p_0)d_0$.
The three upper estimates now have the common bound
\[
 dW,\ C,\ p_T\ \le\
 d_0\big[W'+W^2+W+(1+p_0)(|Q'|+3(W+1)(\varepsilon+2R))\big].
\]
On the compact plateau the right hand side is at most $1/100$ after
fixing the profiles, then setting $d_0=\delta^4$ and
$\varepsilon=\delta^3$ for sufficiently small $\delta>0$.
Since $\varepsilon/\sqrt{d_0}=\delta$, the two inner bounds hold
for the same choice. With $k\ge3/4$ this gives
$r^2\rho\ge 3/4-1/20-8/100$, $0\le r^2\kappa\le8/100$ and
$0\le r^2p_T\le16/100$ on $[3,4]$.

In the cap put $z=H_c/\sqrt2$ for a smooth step on $[1/4,1/2]$,
$f=1-z^2$, $A=1/(1+z)$ and $\mu=m\lambda\sqrt{d/f}$.
Here $p_T=-\kappa=f_r/(2r)$, $\tau=0$ and $f_r\le0$.
The formulas coincide on open overlaps or agree to all orders
at a flat cutoff.
The angular factor $\psi=\log 2-\log(1+x^2+y^2)$ gives $k=1$.
For $1\le r\le4$ the estimates in fact require only $k\ge3/4$.
The outer interpolation takes $f$ from $d$ to $1-2/r$ on $[5,6]$
with $G=1$. Then $z$ drops to zero on $[6,7]$ while $f$ is
stationary. On $[4,8]$ take $\mu=Mm(\lambda+bp_0)$, so that
$\mu_2/\mu_1$ depends only on time. On $[8,9]$ interpolate both
coefficients to one with $\chi(r-8)$, preserving balance since
$z=G_t=0$. This specifies both triples on the entire half-line.
The greatest outward speed on $[2,3]$ is
$m\lambda d/(1+\sqrt{1-d})$. As before, its time integral diverges
for $\lambda=1$ and converges at the future end for $\lambda=a$.
With the new value of $m$ the late visibility threshold is
\[
 H_{p_0}(t)=3-\int_t^\infty
 \frac{a(s)d(s)}{(1+b(s)p_0)(1+\sqrt{1-d(s)})}\ud s .
\]
The earlier $H$ is $H_1$ for the original time parameters. From any fixed
$r_0>3$, $p(r_0)>0$ supplies a positive multiple of $d$ as an
admissible speed out to the static region. The same annular
comparison as for \eqref{eq:history} proves the assertion.
\end{proof}

\subsection{The short exterior and the mass obstruction}

\begin{proposition}
On every time level the round Einstein tensor violates dominant
energy at some radius in $(4,7)$ for the pair \eqref{eq:history} and in
$(4,9)$ for the pair with the modified centre. The two members of each pair fail at
the same radius.
\end{proposition}

\begin{proof}
With $k=1$ the mass aspect $\mathfrak m=r(1-f)/2$ satisfies
\[
  \partial_r\mathfrak m=\tfrac12 r^2\sqrt G\, \mathcal T(n,X).
\]
Both vectors are future timelike. Dominant energy would make the
right hand side nonnegative. At four the mass is $2(1-d)>1$,
whereas at the exact end it is one. Thus the derivative is negative
somewhere between these radii. Its sign is independent of $\mu$.
\end{proof}

\subsection{Estimates for a longer exterior}

To avoid the obstruction we allow the final mass to increase.
We record two estimates for use in Section~\ref{sec:long}.
First take $0<f=F(r)+d(t)q(r)<1$ with $G=1$,
$\mu=M(r)\ell(t)\ge m_0>0$ and $q,W=M'/M\ge0$. Put
$H(f)=1/(z(1+z))$ with $z=\sqrt{1-f}$. Then
\begin{align*}
 C&=\frac{-d_t}{2\mu}Hq,\qquad
 p_T=p_*+\frac{-d_t}{\mu}U,\\
 U&=\tfrac12 H'(f) f_r q
    +\tfrac12(1+z)H(q'+q/r)+AqW+\tfrac12 AHq c_0 .
\end{align*}
Since $|d_t|\le\varepsilon d_0$, the error
$r^2|p_T-p_*|+2rC$ is bounded by
$E=(\varepsilon d_0/m_0)(r^2|U|+rHq)$. If $p_*,f_r\ge0$ and
$q'\ge-q/r$, all terms in $U$ are nonnegative. Otherwise impose $E\le r^2p_*$. Either way $p_T\ge0$.
Since $r^2\rho=k-f-rf_r-2rzC$ and
$r^2\kappa=rfW+r(1-z)C$, the three energy conditions hold if
\[
  \max\{rfW,r^2p_*\}+E\le k-f-rf_r.
\]

For a round static continuation with $A=1/f$ and $0<f\le1$,
take $rf'=\beta(1-f)$ and $2rf\mu'/\mu=(1-\xi)(1-\beta)(1-f)$,
where $0\le\beta,\xi\le1$, $\beta'\ge0$ and $\xi'\le0$.
Put $\nu=r(\log(\mu\sqrt f))'$. Then $\rho=(1-\beta)(1-f)/r^2$,
$p_r=-\xi\rho$, and
\[
 2p_T=\rho(-r\xi'+\xi\beta+(1-\xi)\nu)+\xi\beta'(1-f)/r .
\]
This also holds in vacuum. Each summand on the right is
nonnegative, so it suffices to bound the sum by $2\rho$.

We shall also need to multiply the lapse by $c=1-\sigma\zeta$ on
a round static band with $\beta=1/4$, $\xi=\xi'=0$ and
$s=1-f\in[1/20,1/10]$. Assume
$0\le\zeta\le1$, $|r\zeta'|,|r^2\zeta''|\le J$ and
$p_0\ge\max(2,2000J)$. Since $\sigma\le1/p_0$, we have $c\ge1/2$
and $|rc'/c|,|r^2c''/c|\le1/1000$, with primes denoting radial
derivatives. The density is unchanged, with $r^2\rho=3s/4$.
Substitution gives
\begin{align*}
 r^2\kappa&=3s/8+(1-s)rc'/c,\\
 r^2p_T&=\frac{3s^2}{16(1-s)}
           +(1+s/8)rc'/c+(1-s)r^2c''/c .
\end{align*}
The two derivative bounds give $0\le\kappa\le\rho$,
$|p_T|\le\rho$ and $\kappa+p_T\ge0$ throughout the band.
Thus the lapse can be changed there while retaining all three
energy conditions.

\subsection{How far out must the slow continuation extend?}
The outer profile of \cite{spatial} has a different normalization.
Its limiting function $s=s_\infty$ satisfies $rs'=-\beta s$.
Consider a continuous solution on $[4,B]$, differentiable in the
interior, with $s(4)=1$. Suppose $s(R)=1/5$ for some $4\le R\le B$,
$\beta\le1/4$ before $R$, and $s\ge0$, $\beta\le1$ thereafter.
At the final matching radius let $M=Bs(B)/2$.

\begin{proposition}
Under these assumptions $R\ge2500$, $M\ge250$, and the original
radius four becomes at most $2/125$ when mass is normalized to one.
\end{proposition}
\begin{proof}
Before $R$ we have $(rs^4)'=s^4(1-4\beta)\ge0$. Consequently
$R/625\ge4$. Between $R$ and $B$ we have $(rs)'=s(1-\beta)\ge0$,
giving $M\ge R/10\ge250$. The rescaled radius is $4/M$.
\end{proof}
This calculation concerns the limiting profile. It explains the
different mass scales without assuming monotonicity of the
time-dependent source in the transition region.
% File: long
\section{Matched histories with all three energy conditions}\label{sec:long}

We now let the common exterior mass be determined by the
continuation. We keep the round angular metric. This permits a
much longer transition, during which the mass increases to its
final value.

\begin{theorem}\label{thm:long}
There are two smooth spherically symmetric Lorentzian metrics
on $\R\times\R^3$ with a flat central tube, a common Schwarzschild
end and Cauchy time levels. Every causal geodesic extends in both
affine directions. The Einstein sources satisfy the dominant,
weak and strong energy conditions.
At every time they give identical first and second forms and identical
normal projections as in Theorem~\ref{thm:histories}. Every event can
escape in one metric. In the other all sufficiently early levels are
visible, and on sufficiently late levels escape holds precisely for
$r>H_{p_0}(t)$, with the frontier at $2<H_{p_0}(t)<3$ for the
parameters chosen below. In particular the full common record does not determine
whether the black region is empty, even under these energy
conditions.
\end{theorem}

\begin{proof}
Use the preceding construction with the modified centre through
$r=4$. We shall choose $p_0$ large enough for the final lapse
interpolation, then fix the spatial profiles on $[0,4]$, and only
then choose the time parameters. We describe the two joins that
give the energy conditions throughout the exterior.

\paragraph{The time-dependent join.}
Use the continuation of $W=M'/M$ chosen above and put
$B_0=W'+W^2+W/r$. It can be negative only on $[4.1,4.2]$ in the
joining interval. Choose $k>0$ with $B_0\ge-k/1000$ there. Put $p_{\rm out}=0$ up to $4.05$ and, for $r>4.05$, put
\[
 p_{\rm out}(r)=1-\bigl(1-\chi(r-4.3)\bigr)
              \bigl(1-\exp(-k/(r-4.05))\bigr).
\]
This auxiliary function is smooth and nondecreasing. It equals
one from $5.3$ on and satisfies $p_{\rm out}'\ge kp_{\rm out}$
where $B_0$ may be negative. Set
\[
 \beta=\alpha p_{\rm out},\qquad
 s(r)=\exp\left(-\int_4^r\frac{\beta(y)}{y}\ud y\right),
 \quad F=1-s,\qquad f=F+d(t)q(r),
\]
where $q(r)=1-\chi(r-5)$ vanishes from $6$ on. For $4\le r\le9$ take
$\mu=Mm(\lambda+bp_0)$, which equals $M$ or $M(1-\sigma)$.
In particular $\mu\ge1/(1+p_0)$.
For $0<\alpha\le1/8$ we have $0\le F\le2\beta$ and $s\ge1/2$
on $[4,9]$. The limiting transverse pressure there is
\[
 p_*^0=\tfrac12 F''+F'/r+\tfrac32 W F'+FB_0
       =\frac{s}{2r^2}\big(r\beta'+\beta(1-\beta)\big)
         +\tfrac32 W F'+FB_0 .
\]
On the interval where $B_0$ may be negative the first derivative
term $s\beta'/(2r)$ is at least $k\beta/200$, whereas $FB_0$ is at
least $-2k\beta/1000$. Hence $p_*^0\ge s\beta(1-\beta)/(2r^2)$
on the entire band. It is strictly positive wherever $r>4.05$.
Take $\alpha>0$ small enough that $\alpha\le1/8$ and each of
$F+rF'$, $rFW$, $r^2p_*^0$ is less than $1/4$ on $[4,9]$.
This is possible by continuity at $\alpha=0$ on a compact interval.
Now take $\varepsilon=\delta^3$ and $d_0=\delta^4$ with $\delta>0$
small, requiring also $d_0<F(5)$. The preceding error estimate
is uniform in time because $0<d\le\delta^4$ and $|d_t|\le\delta^7$.
On $[4.1,9]$ the minimum of $p_*^0$ is positive, while
$p_*\to p_*^0$ and $E\to0$ uniformly as $\delta\downarrow0$.
We may therefore arrange $E<r^2p_*$ and
\[
 f+rf_r<1/2,\qquad rfW+E<1/2,\qquad r^2p_*+E<1/2.
\]
To the left of $4.1$ the same upper estimates hold and the
correction to $p_*$ is nonnegative since $q=1$, $f_r\ge0$
and $B_0\ge0$. This gives the stress bounds for both lapse choices. The inner
estimates also hold for all sufficiently small $\delta>0$.

Use $z=(1-\chi(r-25/4))\sqrt{1-f}$ and $A=(1-z)/f$.
The change of tilt takes place only where $f$ is already independent
of time, with $\mu$ a spatial function times a function of time.
There $e=0$, $B=(\mu_r-A_t)/\mu=W$ in the curvature
calculation, and $c=f_r/2+fW$. Thus the stress components in
the orthonormal frame are independent of this stationary tilt.
The two forms still agree. Near $r=8$ we have $z=0$ and
$1-f=s(8)(r/8)^{-\alpha}$.

\paragraph{The long static end.}
Use $u=\log(r/8)$, start with $s_0=s(8)$ and set
\[
 s=s_0\exp\left(-\int_0^u\beta(v)\ud v\right),\quad f=1-s,\quad
 \frac{\ud\log M}{\ud u}=\frac{(1-\xi)(1-\beta)s}{2(1-s)} .
\]
Continue $M$ from its value at $r=8$. Hold $\beta=\alpha$,
$\xi=1$ until $s=1/3$. This agrees with the preceding formulas
on $8\le r\le9$, since there $s\ge1/2$, $\beta=\alpha$ and $M$
is constant. Over the next two
units of $u$ decrease $\xi$ smoothly to zero with $-1\le\xi_u\le0$.
This can be done by averaging a unit smooth step over an interval
of length one. Next raise $\beta$ to $1/4$ in one unit.
Thus $\xi\beta'=0$. Initially $2p_T=\beta\rho$. Once $s\le1/3$, the bound
$\nu=r(\log(M\sqrt f))'\le1$ gives
$-\xi_u+\xi\beta+(1-\xi)\nu\le2$. The preceding static stress
identity applies even during the change of $\beta$.
At $s=1/10$ begin a unit logarithmic interval tapering $\zeta$
from one to zero in the second clock factor $1-\sigma\zeta$.
The whole interval has $1/20\le s\le1/10$, $\xi=0$ and
$\beta=1/4$. If $\zeta=1-\chi(u-u_0)$, then
$r\zeta'=\zeta_u$ and $r^2\zeta''=\zeta_{uu}-\zeta_u$.
A bound $J$ for both is independent of the starting value $u_0$.
We could therefore choose $p_0\ge\max(4,2000J)$ at the outset.
The preceding lapse estimate applies. On the following constant-slope
interval the two clocks agree. Raise $\beta$ to one with one last
smooth step, starting two logarithmic units after the start of the
taper. Thereafter $rs$ and the lapse factor $M$ are constant.
The result is the exact Schwarzschild exterior of mass $rs/2$,
with a common constant normalization of time. Its stress vanishes.
The radial mass has nonnegative derivative and the final mass is
at least $4s_0$. Since $s_0\ge1/2$, the common exterior mass is at least two
in the original radial coordinates.

\paragraph{Completeness and the record.}
The formulas agree on open overlaps. The central tube is flat by
the change of time $T'(t)=\mu(t,0)>0$. In the outer region the
time-dependent part of the second clock changes only the lapse
where $z=0$ and the spatial metric is time independent. The
balance equation on the inner part therefore suffices everywhere.
The formulas for the normal projections also hold at zero tilt.
Moreover $G\ge1$ throughout, and both functions $\mu$ have a common
finite upper bound $\mu_*$. As in the short construction,
$|\dot x|\le3\mu_*\dot t$ on causal curves. This gives compact
diamonds and the Cauchy property of the time levels. The comparison
inside $r=4$ still gives the threshold $H_{p_0}$ for the dim history.
For $r\ge4$ we have $f\ge d$ and $\mu\ge1/(1+p_0)$,
so either metric permits the outward speed $d/(2(1+p_0))$. Once the common exterior is reached, the outgoing radial
null rays reach the common future null end.

We give the changes needed in the geodesic proof. Return to the
notation $F=\sqrt f$, $\nu=\mu F$, $j=AF$, $h_F=-F_t/F$,
$T=L^{1/4}$, and write $\mathcal R=\varepsilon S/(2L)$. Let
$R_0\ge1$ bound $Q=Mp'$ from the inner construction, extended
by zero outside $[3,4]$. We have
\[
 0\le h_F\le\mathcal R,\qquad
 -(p_0+2)\mathcal R\nu\le\nu_t+h_F\nu\le0,\qquad
 -C\mathcal R d\le A_t\le\sigma Q
\]
for a constant $C\ge1$. For the first estimate use
$-2\mathcal R d\le f_t\le0$ and $f\ge d$. For the second,
at fixed radius $\nu$ is a product of $1-\sigma c$,
$0\le c\le1+p_0$, and a positive factor whose logarithmic decay
rate lies between $h_F$ and $\mathcal R$. Use
$\sigma_t=m^2a\mathcal R/2$ and $1-(1+p_0)\sigma=ma$.
For the third estimate, on $[3,4]$ put
$A_0=1+2R_0\int_{-\infty}^0\sigma(s)\ud s$. Then
$A\le A_0+2\sigma QL/\varepsilon$ by monotonicity of $\sigma$.
As $R_0d_0/\varepsilon\le1/20$, we get
\[
 A^2\mathcal R d
 \le 2A_0^2\mathcal R d+\sigma Q/5 .
\]
Use $A_t=\sigma Q-A^2\mathcal R d/z$ there, with $z\ge4/5$.
Outside this annulus we have $A_t=0$ wherever the coefficients
$f,z$ are stationary. In the remaining regions $G=1$ and
$z=\sqrt{1-f}$ is bounded away from zero. The estimate follows
by differentiating $A=1/(1+z)$.

The energy equation now gives
\[
 -((p_0+6+2C)\mathcal R+2S R_0)t'E
 \ \le E'\le\ 2C\mathcal R\,d\,t'E .
\]
Indeed $\sigma Q F^2\le h_F$ wherever $Q$ is nonzero.
Thus $E\exp(((p_0+6+2C)/2+2R_0/\varepsilon)L)$ is nondecreasing
and $E\exp(Cd)$ nonincreasing. Bounded time gives compact phase
bounds, and $\nu\ge a\sqrt d/(1+p_0)$ rules out a finite past
endpoint. Wherever $\nu\ge\sqrt d/(1+p_0)$, the bound for $E$
bounds $(\log L)'$. This applies everywhere in the bright history
and for $r\ge7/2$ in the dim one. A finite future endpoint with
$t\to\infty$ would therefore require arbitrarily late visits to
$r<7/2$. Since $r'\le FU=E/\mu\le (1+p_0)E$ on $[7/2,4]$,
a sufficiently late such visit forces $r<4$ thereafter.

For $t\ge0$ set
\[
 I(t)=\int_0^t\sigma(s)\sqrt{d(s)}\ud s,\qquad
 J_0(r)=\int_0^r Q(y)\ud y,\qquad k_0=(1+p_0)\varepsilon/\sqrt{d_0}.
\]
In place of the earlier comparison function take
\[
 P=T+k_0I(t)J_0(r)+2k_0A_0\sqrt{1+r^2}.
\]
On $1\le r<4$ we have $j_t\le F\sigma Q\le\nu_r$, hence
$Y'\le J^2$ and $j\le A_0+I Q$. Here $J^2$ denotes squared
angular momentum as before. Since $M$ is nondecreasing we have
$J_0\le Mp$. Integrating $\sigma\sqrt d\le S\sqrt d$ gives
$I\sqrt d\le2d_0/\varepsilon$. Since
$T_t=k_0\sqrt d\,aS/(4(1+p_0))$, $m\ge1/(1+p_0)$ and
$\sigma=mb$, it follows that
\[
 P_t=T_t+k_0\sigma\sqrt d\,J_0
 \le k_0\sqrt d\,m(a+bMp)\le k_0\nu .
\]
For the last inequality use $p=0$ on $[1,3]$ and $M\ge1$ on
$[3,4]$. Also $P_r\ge k_0j$ and $FP_r\le C_1$ there for a
fixed $C_1$. Thus $P'\le C_2Y$ outside the cap, and
$P'\le C_2U$ on $r\le1$. If there are no further visits to the
cap, these inequalities bound $T$.

A sufficiently late return to the cap traps the rest of the
trajectory below three by the annular barrier. At $r=1$ we now
have $F=\sqrt{1/2}$. Putting $w_r=r'/\sqrt{1/2}$ gives
\[
 Y=U+w_r,\qquad U^2=w_r^2+\delta_{\rm geo}+J^2,
\]
where $\delta_{\rm geo}=-g(w,w)$ for the geodesic velocity $w$.
These are the identities used at exit and return, since $w_r$ has
the sign of $r'$. Inside the cap
$\nu=m\lambda\sqrt d$ depends only on time. In the time coordinate
with differential $\nu\ud t$ the metric is stationary, so
$\nu^{-1}\partial_t$ is Killing and its geodesic energy $U$ is
constant. On $1<r<3$ the same estimate
$-F_t/(Fz)\le\mathcal R(1+2d)$ makes $T^2 e^{-d}Y$ nondecreasing.
The return argument thus applies even for accumulating crossings,
excluding the remaining finite endpoint. Local existence and
uniqueness give a global affine geodesic for every future causal
initial velocity. The bright and dim histories give opposite answers to
the escape question with the same record.
\end{proof}

The spatial stresses in Theorem~\ref{thm:long} may differ.
The theorem concerns recovery of causal information from the
specified record. It leaves open what can be recovered when one
also prescribes a common matter law.
% File: markings
\section{Equal lengths on a nonround leaf}\label{sec:leaf}

Can every great circle of a marked sphere have the same length
even when the metric has no continuous symmetry? The following
construction from \cite{spatial} gives such a sphere. We give an
explicit change of coordinates fixing the area form, and prove
rigidity using two curvature invariants. A marking here is a smooth
diffeomorphism from the standard unit sphere to the surface. The
curves we measure are the images of the great circles under this
map.

Write $(z,x,y)$ for the coordinates on the unit sphere, $\gamma$ for
its metric and $d\omega$ for its area form. Put
\[
 P=zxy,\qquad B=z^2x^2+x^2y^2+y^2z^2,\qquad
 N_\eta=1+\eta^2/105,\qquad
 k_\eta=\frac{(1+\eta P)^2}{N_\eta}\,\gamma .
\]

\begin{theorem}\label{thm:leaf}
For every sufficiently small $\delta>0$ there is a smooth family
$h_s$, $0\le s\le1$, with $h_0=\gamma$ and area form $d\omega$.
For $r>0$ the metric $r^2h_1$ has positive nonconstant Gauss
curvature. Let a connected space parametrize maps smooth near the
sphere that send it to itself and preserve the metric on tangent
pairs. If the image of each point on the sphere depends continuously
on the parameter, all the maps agree on the sphere.
Under a single smooth marking all great
circles have length
$\ell=2\pi r/\sqrt{N_\delta}$. On each great circle through the
poles the two pole-to-pole arcs have length $\ell/2$. A second
smooth marking gives constant speed on these meridians.
\end{theorem}

\begin{proof}
Each coordinate has uniform law on $[-1,1]$ for normalized area.
With $p_j=z^j+x^j+y^j$, the identity $6P^2=1-3p_4+2p_6$
gives $\operatorname{avg}P^2=1/105$. Antipodal oddness gives zero average of
$P$ on the sphere and on every great circle parametrized by
round arclength. Thus
$k_\delta$ has area $4\pi$ and the asserted lengths follow by
integrating $r(1+\delta P)/\sqrt{N_\delta}$.

For the area correction put $\eta=\delta s$ and
$D=1+\eta^2 z^2(1-z^2)^2/8$. Define a map $\Phi_\eta$ by
\[
 Z=\frac{z+\eta^2(z^3/24-z^5/20+z^7/56)}{N_\eta},\qquad
 \phi'=\phi-\frac{(x^2-y^2)(\eta z/2+\eta^2z^2xy/8)}{D}.
\]
Here $x+iy=\sqrt{1-z^2}\,e^{i\phi}$. Direct differentiation gives
$Z'=D/N_\eta$ and $\partial_\phi\phi'=(1+\eta P)^2/D$.
In Cartesian coordinates the equatorial scale is the positive
square root of $(1-Z^2)/(1-z^2)$, with smooth positive factors
after cancellation at the poles. The map and its inverse are
smooth for small $\delta$ by the inverse function theorem and
uniform smallness of the derivative of the displacement. Thus
$h_s=(\Phi_\eta^{-1})^*k_\eta$ has the required area form, and $\Phi_\delta$ is the first marking.

Along a meridian put $z=\cos\theta$,
$x=\sin\theta\cos\phi$ and $y=\sin\theta\sin\phi$ with $\phi$ fixed.
The normalized arclength parameter is
$\theta+\delta\cos\phi\sin\phi\,\sin^3\theta/3$.
It fixes $0,\pi,2\pi$. Identifying $(z,x,y)$ with the quaternion
$q=z+xi+yj$, this change is $q\mapsto
\exp((\delta xy/3)\operatorname{Im}q)\,q$ on the sphere.
Its smooth inverse followed by $\Phi_\delta$ gives the second marking
even at the poles. The assertion about all great circles refers
to the first marking.

In isothermal coordinates with metric factor $L^2$, curvature
is $-L^{-2}\Delta\log L$. Using $\Delta_\gamma P=-12P$ and
$|dP|_\gamma^2=B-9P^2$, the curvature
pulled back by the first marking is
\[
 K=\frac{N_\delta(1+14\delta P+\delta^2(4P^2+B))}
          {r^2(1+\delta P)^4}.
\]
This is positive for $0<\delta<1/100$ and varies even on $P=0$.
Put $U=(r^2K/N_\delta-1)/\delta$ and
$V=(r^2/N_\delta)|dU|_{r^2 k_\delta}^2$.
In addition to the formula for $|dP|_\gamma^2$, we have
\[
 \langle dP,dB\rangle_\gamma=4P-12PB,\qquad
 |dB|_\gamma^2=4(B+3P^2)-16B^2.
\]
These follow by projecting the Euclidean gradients onto the
tangent plane. Thus $U$ and $V$ are smooth functions of $P,B$
for small $\delta$, including at $\delta=0$, where they become
$10P$ and $100(B-9P^2)$. The map
\[
 (P,B)\longmapsto (U/10,(V+9U^2)/100)
\]
is the identity at $\delta=0$. On a compact rectangle containing
the range of $(P,B)$ the derivative of its difference from the
identity therefore has norm less than one for sufficiently small
$\delta$. The mean value bound gives injectivity.
Isometries therefore preserve $(P,B)$. Each squared coordinate
is a root of $T^3-T^2+BT-P^2$, so an orbit lies in a finite set.
A continuous map from a connected parameter space into this set
is constant. Conjugating by $\Phi_\delta$ proves rigidity for
$r^2h_1$.
\end{proof}

\subsection{Area and a late charge comparison}\label{sec:leaf-charge}

Consider the form $A\,da^2+a^2h_s$, where $A\ge0$ and
$0\le s\le1$ are continuous. Let a smooth surface have radius $a\ge r>0$
and angular map $X$ in polar parameters.
Write $J=\det(X,X_\theta,X_\phi)$ for the signed angular Jacobian,
using colatitude $\theta$ and longitude $\phi$. We use parametrized
area, counting multiplicity. Expanding the induced Gram determinant gives
\[
 a^4J^2 + A a^2
 \big|a_\phi X_\theta-a_\theta X_\phi\big|_{h_s}^2.
\]
Suppose $X$ is homotopic to the standard angular map by a
smooth homotopy in all three parameters, with collapsed polar
edges and periodic azimuth. Then $\int J=4\pi$.
Indeed the three cyclic components
$\det(X,\partial_i X,\partial_j X)$ have zero divergence by
commutation of mixed derivatives and tangency. The divergence
theorem on the parameter box cancels the side terms. The area density is at least $a^2|J|\ge r^2J$, giving
area at least $4\pi r^2$. The inequality is strict if at some
interior parameter point $a>r$ and the area density is positive.
Indeed the comparison is then strict even when $J=0$, and persists
on a neighbourhood. The proof covers radial graphs
and allows folds in the angular projection under this homotopy
hypothesis.

We finish with a local comparison on a ball. Fix $2<r<3$ and let $d=d_0/[1+\log(1+e^{\varepsilon t})]$ with
$d_0,\varepsilon>0$. Use $h(a)=h_{W(a/\rho)}$ where $W$ is a
smooth step from zero to one on $[1/2,4/5]$. With $\chi$ the
standard smooth step on $[0,1]$, put $u=a/\rho$, $c=\chi(100u-81)$
and
\[
 f(a)=1-\tfrac12\chi(5u-1)\big[u(1-c)+c\big]
           -(\tfrac12-d)\chi(a-1).
\]
For $0<\rho<1$ this equals one near zero, has slope $-1/(2\rho)$
on the angular transition and equals $d$ for $a\ge2$. At late
times $0<f\le1$. Define
\[
 m=\frac r2(1-d),\qquad
 Q=m-\frac1{64\pi}\int_0^r\!\int_{S^2}
       f(a)a^2|\partial_a h|_h^2\,d\omega\,da .
\]
To compute
the squared tensor norm, project the three Cartesian basis vectors
onto the round tangent plane, transport by $\Phi_{\delta s}$ and
rescale to a Parseval frame for $h_s$. Compactness bounds
$\int_{S^2}|\partial_s h_s|_{h_s}^2\ud\omega$ uniformly in $s$. Substitution
$a=\rho u$ and the factor $W'(u)/\rho$ in $\partial_a h$ give
$0\le m-Q\le C_\delta\rho$. Choose $\rho$ once so that this is at
most $r\delta^2/(16\cdot105)$. Eventually $d\le\delta^2/(8\cdot105)$.
To see the strict gap, write $\xi=\delta^2/105$. Dividing the
two loss estimates by $r/2$ gives
\[
  \frac{2Q}{r}=1-d-\frac{2(m-Q)}r\ \ge 1-\frac{\xi}{4}.
\]
The bound $(1+\xi)^{-1/2}\le1-\xi/3$ follows by squaring for
the small amplitudes in use. Consequently
\[
 \frac{\ell}{2\pi r}\le 1-\frac{\xi}{3}
  < 1-\frac{\xi}{4}\le\frac{2Q}{r}\le\frac{2m}{r}.
\]
In particular $Q>0$ and $\ell<4\pi\min(m,Q)$. The same choice of
$\rho$ works for all sufficiently late times and every great circle.

At the leaf use the radial block of \eqref{eq:history} with
$f=d$ and $A=b$ for any spacelike radial slope $b>0$ with
$b(2-bd)>0$. The radial components of the future unit normal $n$
and outward unit spatial normal $s$ are respectively
$-(1-bd)/\sqrt{b(2-bd)}$ and $1/\sqrt{b(2-bd)}$. Since $h(a)$
has fixed area form, only the factor $a^2$ contributes to the
logarithmic area derivatives along $n\pm s$. Thus
\[
 \theta_\pm=\frac{2[-(1-bd)\pm1]}{r\sqrt{b(2-bd)}} .
\]
Since $0<bd<2$, these have opposite strict signs. Multiplying gives
$\theta_+\theta_-=-4d/r^2$. The expansion expression for the
Hawking mass is therefore
$r(1+r^2\theta_+\theta_-/4)/2=m$, independent of the slope.

This comparison uses only the ball and its distinguished leaf.
The global histories of Theorem~\ref{thm:long} retain their round
leaves. In Section~\ref{sec:leaf-flux} we let the angular metric
vary with radius and identify $Q$ with a stress-energy flux for
the family with fixed area form. That identification lies beyond
the formal proof of the local comparison.
% File: turn
\section{Turning a material hoop about a diameter}\label{sec:turn}

In Sections~\ref{sec:short} and~\ref{sec:fixed} we measured curves
on a single surface. To turn a ring we must also prescribe the
motion of its material points. We begin with the collapsing dust
of Theorem~\ref{thm:unified} and the late Cauchy slice of
Section~\ref{sec:late-slice}. The arguments from here through
Section~\ref{sec:pair-extension} have not been verified in Lean.

Write $M$ for the ADM mass in physical units. The whole
body enters the black region. We ask whether a circular hoop of
proper circumference at most $4\pi M$ can make a half-turn in the
vacuum around it. We treat the hoop as a test body and allow
external forces.

Use the ingoing Schwarzschild chart and put
\[
 f(r)=1-2M/r,\qquad
 g=-f(r)\ud v^2+2\ud v\ud r+r^2\ud\Omega^2 .
\]
To specify simultaneity even at the horizon, use the ingoing
Painlev\'e--Gullstrand time $\tau$ given by
\[
 \ud\tau=\ud v-\frac{\ud r}{1+\sqrt{2M/r}},\qquad
 g=-\ud\tau^2+(\ud r+\sqrt{2M/r}\ud\tau)^2+r^2\ud\Omega^2 .
\]
The spatial position is $r\omega\in\R^3$, with $\omega\in\Sph$.

A material ring traces a smooth world sheet $X(\tau,\theta)$,
with $\theta\in\R/(2\pi\mathbb Z)$ a material label and $\tau$
ranging over a compact interval of positive duration. We require
future timelike material lines and embedded loops at each time.
We allow arbitrary shapes in the lower bound. If $U$ is the
unit material velocity, the local rest length element is
\[
 B(\tau,\theta)\ud\theta,\qquad
 B^2=g(X_\theta,X_\theta)+g(U,X_\theta)^2 .
\]
Born rigidity~\cite{born} along the ring means that $B$ is independent of
$\tau$. Its proper circumference is then $C=\int_0^{2\pi}B\ud\theta$.
This is a one-dimensional rigidity condition. It makes no
assumption about the motion of a solid disk spanning the hoop.

Call the turn closed if the initial and final sets of spatial
positions agree, allowing a permutation of the material points.
We use either of two conditions on the angular projection.
The first requires all the loops to pass through a common
direction and together cover $\Sph$. Alternatively, glue the end circles of
the parameter cylinder by the diffeomorphism matching their
spatial positions. Require the induced angular map of this closed
surface to $\Sph$ to have nonzero degree modulo two. This second
condition needs no fixed pole and allows an orientation-reversing
identification.

\begin{theorem}[A timelike turn]\label{thm:turn}
Every closed Born-rigid turn satisfying either angular condition
in the Schwarzschild vacuum of the collapsing solution has
$C>4\pi M$. The vacuum here includes its part at $r\le2M$.
In the collapsing solution the attainable circumferences are
exactly $(4\pi M,\infty)$, even for round hoops turned about a
fixed diameter of a centred sphere. In particular the infimum
is $4\pi M$ and no such hoop attains it.
\end{theorem}

\begin{proof}
Let $r_0$ be the minimum radius on the world sheet. If it is
attained at the last time, it is also attained at the first time.
Thus some material point at the minimum has $\ud r/\ud\tau\ge0$.
But the timelike inequality gives
\[
 \frac{\ud r}{\ud\tau}<1-\sqrt{2M/r}.
\]
Hence $r_0>2M$. On each simultaneous loop,
\[
 B^2\ge r_\theta^2+r^2|\omega_\theta|^2
       \ge r_0^2|\omega_\theta|^2 .
\]
Under the first angular condition one loop visits the antipode
of the common direction. Under the second, select a continuous
base point on each parameter circle with matching endpoints
under the gluing. This is possible by joining the two endpoint
labels by a path. If no loop contains antipodes, the shorter
great-circle arcs contract each projected loop to its selected
point, continuously across the gluing. The resulting map factors
through a circle and has degree zero modulo two. Thus in either
case some angular loop has length at least $2\pi$, by measuring
both arcs between antipodes. This proves $C\ge2\pi r_0>4\pi M$.

Conversely, fix $R>2M$. After the edge passes $R$, the cylinder
$r=R$ remains in vacuum for all later advanced times. Put
$s=\sqrt{f(R)}\,v$, the time of a static observer there.
Rotate a great circle by writing
\[
 \omega(s,\theta)=
 (\sin\theta\cos\alpha(s),\,\sin\theta\sin\alpha(s),\,\cos\theta).
\]
The induced metric of the ring is
\[
 -(1-R^2\sin^2\theta\,\alpha'(s)^2)\ud s^2+R^2\ud\theta^2 .
\]
Consequently $B=R$ and the motion is timelike precisely when
$R|\alpha'|<1$. A change of angle from zero to $\pi$ takes
$\Delta s>\pi R$, and any such duration suffices, even starting
and ending at rest. Indeed choose a smooth nonnegative angular
speed of integral $\pi$ supported inside the interval with
maximum less than $1/R$. It may be taken positive throughout
the turn apart from the two rest intervals. This turn fixes
both poles and ends at the original circle with
$\theta\mapsto-\theta$. A direction off the initial circle has one
regular preimage, so the degree modulo two is also one.
At constant speed this motion even extends to a rigid open
neighbourhood of the ring. The generator is a timelike Killing
field there, the sum of time translation and a constant multiple
of rotation. Normalizing this field preserves the vanishing
of its spatially projected symmetrized derivative.
The speed bound cannot be improved by sliding material along
the circle, since at the equator the component transverse to the
circle already has magnitude $R|\alpha'|$.
\end{proof}

The lower bound also holds with any spherically symmetric
spacelike slicing used to define the simultaneous loops. Indeed
$\tau$ still increases along each material line, so the minimum
argument is unchanged. The radial part of the induced spatial
metric is positive and the angular part is still $r^2\ud\Omega^2$.

The round spheres in this construction can enclose the entire
material section on smooth Cauchy slices. To see this, take the
late slice of Section~\ref{sec:late-slice} with edge radius $r_e<2M$ and exterior
$v=V(r)$, where $V'>0$, $fV'<2$ and $V'=1/f$ near infinity.
For any finite $A>0$ use
\[
                  v=V(r)+a\chi(r),\qquad 0\le a\le A .
\]
Let $\chi$ rise smoothly from zero to one inside $(r_e,2M)$,
stay one through $R$, and fall to zero where $V'=1/f$, so slowly
that $A|\chi'|<1/2$ on the falling part. The inequalities for
the slope persist, and increasing $v$ at fixed $r$ preserves
membership in the exterior. These slices agree on the dust and
near infinity. They remain Cauchy since the deformation is
spacelike and supported in a common compact set. Indeed an
inextendible causal curve crosses each graph locally from the
past side to the future side. Crossings persist under small
changes of $a$ and cannot accumulate or disappear at infinity,
since strong causality excludes repeated returns to a compact
set along an inextendible end and the graphs agree off that set. The crossing number is therefore
one throughout. We may start the turn at $v=V(R)$ and choose $A$
to cover its duration.

\paragraph{A deadline for the turn.}
One can further require that every event of the turn can send
a signal to the material edge before that edge crosses the event
horizon. This is a causal restriction. Let $v_R$ and $v_H$ be
the advanced times when the collapsing edge passes $R$ and
$2M$, respectively. The second passage is the horizon crossing.
An outgoing radial light ray from the edge escapes for $r>2M$.
From $r\le2M$ a future causal path in vacuum cannot cross
outwards through $2M$, and a return to the dust cannot help.
Successive edge contacts have nonincreasing radius, since the
edge contracts. Indeed the comoving time is temporal in a
collar of the edge. Across a vacuum excursion the order of the
two contacts follows from monotonicity of $v$, which increases
strictly with proper time on the edge. Compact subdivision gives
the same order even with accumulating contacts. At $r=R$ in the exterior
the signal condition is exactly $v<v_H$, since $v$ is nondecreasing
up to first contact and the ingoing radial light ray has constant $v$.

Let $b$ be the comoving edge label of Section~\ref{sec:delay-construction},
unchanged by the rescaling, and let $E=\Gamma(b)$ be the conserved
energy per unit mass of the
edge and $q(r)=\sqrt{E^2-1+2M/r}$. With a dot denoting edge
proper time differentiation, the edge equations in Section~\ref{sec:edge-clock} give
$\dot r=-q$ and $\dot v=1/(E+q)$. Hence the necessary and
sufficient condition for a centred half-turn of radius $R$ with
this deadline is
\[
 \frac{\sqrt{f(R)}}{R}(v_H-v_R)
 =\frac{\sqrt{f(R)}}{R}
    \int_{2M}^R\frac{\ud r}{q(r)(E+q(r))}>\pi .
\]
For $E\ge1$ the left hand side increases strictly from zero.
Indeed it is $f(R)^{3/2}$ times the mean of an increasing
positive integrand. For an edge falling from arbitrarily large
radius its limit is $1/(k(E+k))$ with $k=\sqrt{E^2-1}$, or
$+\infty$ when $k=0$. In the delayed collapse $k=b-1>1$.
Thus no centred diameter turn of any radius can meet this
additional deadline, despite the unlimited time available on
each exterior cylinder afterwards.
% File: deadline
\paragraph{A deadline for arbitrary shapes.}
There is also a quantitative obstruction when the ring can
move off centre and change shape. Use Painlev\'e--Gullstrand
time for the closing condition. If every point of a closed
turn satisfying either angular condition of
Theorem~\ref{thm:turn} can signal to the edge before its
horizon crossing, then
\[
  \frac{C}{4\pi M}>
       2\left(\sqrt{k(E+k)-2/3}+\sqrt2 E\right)^2>22
\]
for the delayed example. This does not exclude long rings.

Indeed let $a$ be the least radius of the initial loop, also
the least radius of the final loop. Write $T$ for the duration.
At radius $a$ the differences of advanced time and of
Painlev\'e--Gullstrand time agree. The initial event there is
in vacuum and the final one must have $v<v_H$, whence
\[
 T<v_H-v_a
 \le\frac{a-2M}{K_a},\qquad K_a=q(a)(E+q(a)).
\]
Here the edge passes $a$ because the initial event at that
radius is in the contracting exterior. With $\kappa=k(E+k)$,
concavity of $k^2+x+E\sqrt{k^2+x}$ on $0\le x\le1$ gives
$K_a\ge\kappa+(2E^2-\kappa)2M/a$.

Along every particle $-2<r_\tau<1$ and
$|\omega_\tau|<1/r$. Thus, measuring time from the start,
\[
 r\ge a-\min(2\tau,T-\tau)\ge a-2T/3>0.
\]
The angular map covers the sphere. Integrate its unsigned
area element using $|\omega_\theta|\le B/r$ to obtain
\[
 4\pi<C\int_0^T
          \frac{\ud\tau}{(a-\min(2\tau,T-\tau))^2}
                       =\frac{CT}{a(a-2T/3)}.
\]
For $x=a/(2M)>1$ this gives
\[
 \frac{C}{4\pi M}>
 2x\left(\kappa-\frac23+\frac{2E^2}{x-1}\right).
\]
Minimizing over $x$ gives the assertion since $k>1$ and
$E=\sqrt{1+k^2}$.
% File: force
\subsection{A bound on the acceleration}
\label{sec:force}

The closer the circumference comes to $4\pi M$, the greater the
force per unit mass needed to perform the experiment. To rule out
closing the turn with an inward radial velocity after launching
the ring outwards, require the particles to be at rest relative
to the static observers at the two ends. We still allow arbitrary
shapes, sliding and either angular condition of
Theorem~\ref{thm:turn}.

\begin{proposition}\label{prop:force}
Put $R_C=C/(2\pi)$. For $2M<R_C\le3M$ the infimum of the
largest proper acceleration in such a turn is
\[
        A_C=\frac{M}{R_C^2\sqrt{1-2M/R_C}} .
\]
No turn attains it.
\end{proposition}

\begin{proof}
Along a particle with proper time $s$, four-velocity $U$ and
acceleration $a=\nabla_U U$, the radial equation is
\[
 \ddot r=-\frac M{r^2}+(r-3M)|\dot\omega|^2
                         +g(a,\nabla r).
\]
Indeed in static Schwarzschild coordinates substitute
$f\dot t^2=1+\dot r^2/f+r^2|\dot\omega|^2$ in the radial
component of $\nabla_U U$. Since $a$ is perpendicular to $U$,
\[
               g(a,\nabla r)\le |a|\sqrt{f+\dot r^2}.
\]
At a minimum $r_0$ on the whole sheet, $\dot r=0$ and
$\ddot r\ge0$, also at an endpoint by the rest condition.
By Theorem~\ref{thm:turn}, $2M<r_0\le R_C$. Thus
\[
          \max |a|\ge\frac{M}{r_0^2\sqrt{f(r_0)}}\ge A_C .
\]

Suppose $\max |a|\le A_C$. Then $r_0=R_C$, and a loop of
projected length at least $2\pi$ must lie entirely at $r_0$.
Indeed $B\ge r|\omega_\theta|\ge r_0|\omega_\theta|$
is then equality everywhere on that loop, with $B>0$.
Every particle therefore has a minimum there.
Writing $y=r-r_0\ge0$, the radial equation on each compact
particle arc gives
\[
                         \ddot y\le K(y+\dot y^2)
\]
for a finite $K>0$. This uses $r-3M\le y$ and smoothness
of $\sqrt{f+\dot y^2}$ away from the horizon. Hence
$z=1-\exp(-Ky)$ satisfies $\ddot z\le K^2z$ and vanishes
with its derivative at the minimum. Integrating twice on
short intervals in either direction gives $z=0$ throughout.
All the particles stay at $R_C$. Equality in the acceleration
estimate forces their angular velocities to vanish if $R_C<3M$,
and forces their initial angular velocities to remain zero also
when $R_C=3M$. Indeed equality in the scalar product bound
makes $a$ purely radial, so the particles are geodesics of
the static cylinder. This contradicts the angular coverage.

Conversely slow the fixed-radius motion of
Theorem~\ref{thm:turn} by stretching its time interval. The
angular speeds and their derivatives tend uniformly to zero,
so the proper accelerations converge uniformly to the static
value $A_C$.
\end{proof}

In particular the least possible peak acceleration is asymptotic
to $(4M\sqrt{\delta})^{-1}$ for $C=4\pi M(1+\delta)$ as
$\delta\downarrow0$. This is an accelerometer reading in
spacetime. The corresponding static trajectory is a geodesic
of the tube itself.
% File: charged
\section{A contracting charged body with a round exterior}
\label{sec:charged}

The charged examples of Bonnor~\cite{bonnor} and
Ponce de Le\'on~\cite{deleon} make the choice of mass particularly
important. We now pass from the static example of
Theorem~\ref{thm:charged} to a time-dependent one. The initial and final static
states have the Majumdar--Papapetrou form~\cite{majumdar,papapetrou}.
In between, we allow material stresses. The motion of the body
will mean the motion of its charge, which has one sign.

\begin{theorem}\label{thm:charge-motion}
There is a smooth asymptotically flat Einstein--Maxwell spacetime
with a charged material source of compact spatial support, total
charge one and ADM mass $M=1$. The material tensor satisfies the
dominant, weak and strong energy conditions. The spacetime is
globally hyperbolic and causally geodesically complete. Every
event can send a signal to future null infinity.

During an interval the body has a nonround boundary with three
different axes. Lengths of all nonconstant rectifiable material curves decrease, both on
the indicated time slices and as measured locally in the rest
frames of the charge. The intrinsic distances through the body
between opposite boundary labels start above $4M$ and end
below $4M$, in every direction. While the contraction is still
strict, an enclosing circular hoop of proper circumference
$5\pi M/2$ can make a timelike rigid half-turn about a diameter
with two fixed hoop particles in the electrovacuum exterior.
\end{theorem}

The material source is specified by its stress tensor and conserved
current. We impose no equation of state. In particular the moving
matter is not charged dust. The electromagnetic field extends
outside the hoop.

\begin{proof}
We first construct a smooth potential $\Phi$ on $\R^3$. For a
small $\eta>0$ put
\[
 q(y)=y_1^2+(1+\eta)y_2^2+(1+2\eta)y_3^2,\quad
 f=-\frac{\Delta\Phi}{4\pi},\quad
 H=\Phi+y\cdot\nabla\Phi .
\]
We require $f>0$ for $q<1$, $\Phi=1/|y|$ for $q\ge1$ and
$0<\Phi<1.13$ everywhere. We shall also need the vector field
\[
                        W=-\frac{\nabla H}{4\pi f}
\]
to be smooth up to the boundary from within.

\paragraph{The edge of the body.}
Write $B(s)=\exp(-1/(1-s))$ for $s<1$ and $B(s)=0$ otherwise.
Start with a smooth radial density $f_0$ of integral one, positive
in $|y|<1$ and zero outside, with
\[
                  4\pi f_0=c\Delta B(|y|^2)
\]
in a thin collar of the unit sphere. This Laplacian is positive
just inside the sphere. Choose $c>0$ small, cut off the collar
density smoothly towards the inside, and add a small smooth
positive core overlapping it. Put the remaining mass in a smooth
shell in $0.95<|y|<0.97$. The Newton potential $\Phi_0$ has
maximum $\int f_0(y)/|y|\ud y$ at zero, which can thus be made
less than $1.12$. By the spherical shell formula $\Phi_0=1/|y|$
outside. On the collar $\Phi_0=1/|y|-c B(|y|^2)$, since the
difference is radial harmonic with zero value and derivative at
the outer edge.

Replace $\Phi_0$ by
\[
 \Phi=\Phi_0+c\zeta(|y|)\big(B(|y|^2)-B(q)\big),
\]
where $\zeta$ rises from zero to one in a compact subinterval
of the inner part of the collar and stays one further out.
For small $\eta$, the surface $q=1$ lies beyond this transition.
Positivity of $f$ persists on the compact transition region.
Near $q=1$, putting $k=1-q$ gives on the inside
\[
 \begin{split}
 4\pi f&=c B(q)k^{-4}
   \big((1-2k)|\nabla q|^2-k^2\Delta q\big),\\
 W&=\frac{[2q(1-2k)-3k^2]\nabla q}
               {(1-2k)|\nabla q|^2-k^2\Delta q}.
 \end{split}
\]
These formulas follow by differentiating $1/|y|-cB(q)$.
They prove the remaining positivity, the asserted smoothness,
$W\cdot\nabla q=2$ on the edge and $H/f=O(k^2)$ there. The bound
on $\Phi$ follows by continuity and $\int f\ud y=1$ by the flux
at infinity. When $\eta=0$ the radial equation gives
$\nabla H=y\Delta\Phi$, so $W=y$. The formulas on the collar
and compactness away from it give
\[
                   \|W-y\|_{C^1(q\le1)}=O(\eta).
\]

\paragraph{The fields and their sources.}
Let $\chi$ be a smooth step from zero to one on $[0,1]$,
constant off this interval with strictly positive derivative
inside. For large $T$ put
\[
 a(t)=2.2-2.1\chi(t/T),\quad y=x/a(t),\quad
 U=1+a^{-1}\Phi(y),
\]
\[
 g=-U^{-2}\ud t^2+U^2\delta_{ij}\ud x^i\ud x^j,\qquad
 F=\mathrm d(U^{-1}\ud t).
\]
Here and below $\partial_t$ on $U$ is taken at fixed $x$. Outside
the body $U=1+1/|x|$, so this is part of the exterior of an extreme
Reissner--Nordstr\"om metric with areal radius $R=1+|x|$.
In particular its ADM mass is one.

Use $\nabla_b F^{ab}=4\pi I^a$ and write $n=U\partial_t$ and
$h=U^2\delta$. Subtract the Maxwell stress tensor from the
Einstein tensor divided by $8\pi$ to define $T_m$. With
$\rho_m=T_m(n,n)$ and $j_i=-T_m(n,\partial_i)$ one obtains
\begin{equation}\label{eq:moving-source}
\begin{aligned}
 \rho_e&=\frac{f(y)}{a^3 U^3},&
 I&=\rho_e n+j^{\sharp_h},\\
 8\pi\rho_m&=8\pi\rho_e+3 U_t^2,&
 8\pi j_i&=2\partial_i U_t,\\
 (T_m)_{ij}&=p h_{ij},&
 8\pi p&=-3U_t^2-2U U_{tt}.
\end{aligned}
\end{equation}
Indeed $\sqrt{|\det g|}=U^2$ and $U^2 F^{ti}=-\partial_i U$,
which gives $I$. For the constraints use $K=-U_t h$ and
$R(h)=-4U^{-3}\Delta_x U+2U^{-4}|\nabla_x U|^2$.
The gradient squared term is cancelled by the electric energy.
For the spatial components, the part of $G_{ij}$ with time
derivatives suppressed is
\[
 U^{-2}(\delta_{ij}|\nabla_x U|^2-2\partial_i U\partial_j U),
\]
exactly $8\pi$ times the Maxwell stress. The time terms in the
spatial Ricci tensor are $(U U_{tt}+3U_t^2)h_{ij}$, and those in
the scalar curvature are $6U U_{tt}+12U_t^2$. These follow from
$\Gamma^t_{ij}=U U_t h_{ij}$, $\Gamma^i_{tj}=(U_t/U)\delta^i_j$
and $\Gamma^t_{tt}=-U_t/U$. This yields the last line of
\eqref{eq:moving-source}. The Maxwell equations and the contracted
Bianchi identity give charge conservation and the material
force equation. Integrating $\rho_e$ in the spatial volume gives
one, and integrating $\rho_m$ gives at least one.

Now
\[
 U_t=-\frac{\dot a}{a^2}H,\qquad
 U_{tt}=-\frac{\ddot a}{a^2}H+
         \frac{\dot a^2}{a^3}(2H+y\cdot\nabla H).
\]
Since $a$ stays in $[0.1,2.2]$ and both $H/f$ and $\nabla H/f$
are bounded, we have uniformly up to the edge
\[
 \frac{|j|_h}{\rho_e}=|\dot a|U^2|W|=O(T^{-1}),\qquad
 \frac{|p|}{\rho_e}=O(T^{-2}),\qquad \rho_m\ge\rho_e .
\]
Thus $I$ is timelike inside. For future causal vectors $n+v,n+w$
with $v,w$ spatial of norm at most one, the material tensor on
this pair is at least $\rho_m-2|j|_h-|p|$. Its trace reversal on
two copies of $n+v$ is at least
$\rho_m/2-2|j|_h-2|p|$, by \eqref{eq:moving-source}.
Both bounds are positive for large $T$ and the tensor vanishes
outside. This proves the three energy conditions, which also
hold for the Maxwell tensor.

There is a distinction here between the ordinary dominant energy
condition and an inequality involving charge. In fact
$\rho_m\ge\sqrt{\rho_e^2+|j|_h^2}$ fails near the moving edge.
At fixed $\dot a\ne0$, $\rho_m/\rho_e$ tends to one there while
$|j|_h/\rho_e$ has a strictly positive limit along each radius.

\paragraph{Contraction in all directions.}
Dividing the spatial components of $I$ by $I^t$ gives the equations
of the charge paths,
\[
       \frac{\ud x}{\ud t}=\dot a W(y),\qquad
       \frac{\ud y}{\ud t}=V=\frac{\dot a}{a}(W-y).
\]
Since $y\cdot\nabla q=2q$, the field $V$ is tangent to the edge.
Thus the flow extends to diffeomorphisms of the closed ellipsoid.
At the edge, where the current vanishes, these paths are the
limits of interior charge paths. The flow preserves opposite
points by reflection symmetry. On this
fixed ellipsoid the spatial metric is $\widehat h=(a+\Phi)^2\delta$.
Along the flow its derivative is
\[
  \partial_t\widehat h+\mathcal L_V\widehat h
    =\dot a\left[2(a+\Phi)\delta+
                   a^{-1}\mathcal L_{W-y}\widehat h\right].
\]
The term in brackets is uniformly positive definite for small
$\eta$, since the Lie derivative is $O(\eta)$. We may take
$\eta$ small first and then take $T$ large.

For the local rest lengths put
$\Gamma=(1-U^4\dot a^2|W|^2)^{-1/2}$ and let $W^\flat$ denote
the Euclidean dual. Projection perpendicular to the charge
four-velocity replaces $\widehat h$ by
\[
  (a+\Phi)^2\big(\delta+
         \Gamma^2 U^4\dot a^2 W^\flat\otimes W^\flat\big).
\]
The extra tensor is $\dot a^2$ times a smooth function of
$(a,\dot a,y)$, with uniformly bounded first derivatives.
Its derivative along the flow is therefore
$O(|\dot a|(|\ddot a|+\dot a^2))$. Both length elements
strictly decrease for $0<t<T$. The comparison between any two
distinct times is uniform over the body by compactness, so
taking the infimum over curves joining two transported points
preserves strict decrease of their distance.

Put $l(e)=q(e)^{-1/2}$ for $|e|=1$. At first the distance
between opposite edge points is at least
$2a l(e)\ge4.4/\sqrt{1+2\eta}>4$. In the final static state
the segment through the centre has length
\[
           2\int_0^{l(e)}(a+\Phi(se))\ud s
                 \le 2(0.1+1.13)<4 .
\]
These strict bounds persist just inside the time interval.
The axis endpoints remain on their axes, and at fixed $a$ their
areal coordinates in the exterior are $1+a l(\mathbf e_i)$,
where $\mathbf e_i$ are the standard basis vectors. These three
radii are distinct.
The intrinsic metric of the material boundary is
\[
       (1+a l)^2\big(\gamma+\mathrm d\log l\otimes\mathrm d\log l\big),
\]
where $\gamma$ is the unit round metric. If $P=\partial_\eta l|_0
=-(e_2^2+2e_3^2)/2$, the first variation of its Gauss curvature
is $-a(1+a)^{-3}(\Delta_\gamma+2)P$. The nonzero degree-two
component distinguishes the three axes, uniformly for the
indicated $a$. Thus the boundary is intrinsically nonround.

\paragraph{The hoop and the null end.}
For a fixed positive fraction of the interval just before $T$,
$a<0.2$. The cylinder $|x|=1/4$ encloses the charge and has metric
$-\ud s^2+R^2\ud\omega^2$ with $s=t/5$ and $R=5/4$.
Its available proper time is greater than $\pi R$ for large $T$.
The half-turn of Theorem~\ref{thm:turn} therefore works unchanged.
The rest circumference is $2\pi R=5\pi/2$. Taking $|x|=1$
instead tests equality at $4\pi$.

Finally $1\le U\le C$ everywhere. A causal curve parametrized by
$t$ has spatial speed at most one. A finite endpoint of the range
of $t$ would therefore give a limit point and an extension. Thus
each slice is Cauchy. On any bounded interval of $t$, an affinely
parametrized causal geodesic satisfies
$|\mathrm d\log(\mathrm dt/\mathrm d\lambda)/\mathrm dt|\le C$
by the geodesic equation and the bounded Christoffel symbols.
In the static ends $U^{-2}\mathrm dt/\mathrm d\lambda$ is constant.
This proves completeness in both directions. Any event can wait
until the future static state, move radially out at coordinate
speed less than $C^{-2}$ to the exterior, and then follow an
outgoing radial null geodesic to the usual future null infinity.
\end{proof}

The Hawking mass of a round exterior sphere is
$m_H=R(1-(1-1/R)^2)/2=1-1/(2R)$. In particular
\[
                    R-2m_H=\frac{(R-1)^2}{R}>0 .
\]
The very hoop which is short for the ADM mass is long for this
local mass. This is the issue with the exterior electric field
discussed in~\cite{hod}.

% File: neutral
\section{A neutral body with all the matter inside the hoop}
\label{sec:neutral-body}

An electric field carries energy outside the hoop, and the charge
paths need not be the rest lines of the material stress tensor.
The neutral data of Theorem~\ref{thm:neutral} concern a single
initial slice. Here we construct a spacetime with an exact Schwarzschild vacuum immediately
outside a moving triaxial boundary. We follow the unique timelike
eigenline of the stress tensor in the interior.

Write $n$ for the unit normal to the indicated slices,
$U$ for the future unit vector along the eigenline and
$e=T(U,U)$. We use three integrals over the occupied region,
\[
 E_n=\int T(n,n)\ud V_h,\qquad
 E_U=\int e\,(-g(U,n))\ud V_h,\qquad
 \mathcal B=\int b\,(-g(U,n))\ud V_h.
\]
Here $bU$ is the conserved current obtained by transporting the
energy of the initial static state with the matter. In particular
$b=e$ initially. This fixes the normalization without choosing
a scale for individual particles. Only $\mathcal B$ is held
constant by definition. We prove $0<b\le e$ in the interior.

\begin{theorem}\label{thm:neutral-body}
There is a smooth globally hyperbolic, causally geodesically
complete spacetime of ADM mass one with a neutral source of
compact spatial support satisfying the dominant, weak and strong
energy conditions. All events can signal to future null infinity.
The body is solid and has a nonround boundary with three unequal
axes. During a common interval every length element of the
energy flow contracts strictly, both on the indicated spacelike
slices and in the local rest frames.

On these same slices, for each of the three masses $\mathcal M=E_n,E_U,\mathcal B$,
the distances between opposite boundary labels and the widths defined by signed distances
to central geodesic disks start above
$4\mathcal M$ in every direction. Later, while contraction is
still strict, the whole body has diameter less than $4\mathcal M$.
A circular test ring in the exterior vacuum can then make a
timelike rigid half-turn about a diameter with two fixed material
poles and with proper circumference less than $4\pi\mathcal M$.
One and the same ring works for all three comparisons. A second
ring can make the turn with circumference exactly $4\pi\mathcal B$.
\end{theorem}

We specify the source by the Einstein tensor, with no prescribed
constitutive law. The motion in this statement is determined by
that tensor, independently of the conserved current. The body
settles into a second static state. We will also compute the
mass from the geometry of the enclosing sphere.

\subsection{The potential and the metric}

For the spatial dependence we use the isotropic form of the
Schwarzschild metric employed by Vogt and Letelier for static
models of galaxies and shells~\cite{vogt,shell}. Let
\[
 a=2-\tfrac65\chi(t/T_0),\quad y=x/a,\quad
 v=\frac{\Phi(y)}{2a},\qquad \psi=1+v,\quad N=\frac{1-v}{1+v},
 \qquad g=-N^2\ud t^2+\psi^4\delta .
\]
The smooth step $\chi$ is as in Section~\ref{sec:charged}.
The duration $T_0$ will be large. In that section's construction
of $\Phi$ take a thinner shell, so that
\[
     0.99<\Phi<1.01\quad(q\le1),\qquad
     0<\Phi<1.01\quad\text{everywhere}.
\]
Thus $v<2/3$ everywhere. We use $q,f,H,W$ from that construction,
in particular $H=\Phi+y\cdot\nabla_y\Phi$.

We require the radial seed $f_0$ to be nondecreasing up to
some $s_*>0.99$ and nonincreasing thereafter. To obtain it,
start with a small constant positive core and join it near one
to the decreasing tail $c\Delta B(|y|^2)/(4\pi)$ by a smooth
step. On the joining interval take $c$ small enough that the
tail is below the constant. Supply the remaining mass by a
smooth bump increasing to one peak and then decreasing,
supported in $0.996<|y|<0.998$, before the joining interval.
The bound at the centre follows from the shell formula, and
the minimum on the unit ball is one before the deformation.
The same construction allows any specified positive error
in place of $0.01$ by moving the bump and collar closer to one.
Choose the radial profile first, then take the triaxial parameter
$\eta>0$ small.

The support will be $q(x/a)\le1$. In its complement
$v=1/(2|x|)$ and $g$ is exactly Schwarzschild. Its areal radius,
as a function of $r=|x|$, is
\begin{equation}\label{eq:iso-radius}
                 \mathcal R(r)=r+1+\frac1{4r}.
\end{equation}
All exterior points have $r>1/2$. No surface layer is used.

\subsection{The stress tensor at the moving boundary}

Define $T=G/(8\pi)$ with $G$ the Einstein tensor, and use the
orthonormal frame $n=N^{-1}\partial_t$, $e_i=\psi^{-2}\partial_i$.
Write $\rho=T(n,n)$, $j_i=-T(n,e_i)$ and $S_{ij}=T(e_i,e_j)$.
Set
\[
 D=-\Delta_x v,\quad \rho_*=\frac{D}{2\pi\psi^5}
        =\frac{f(y)}{a^3\psi^5},\quad
 k=\frac{2v_t}{1-v},\qquad C=\frac{\psi^2}{N}.
\]
Time derivatives on $v,k$ are taken at fixed $x$. With subscripts
on $v$ denoting Cartesian derivatives, the equations are
\begin{equation}\label{eq:neutral-stress}
\begin{aligned}
 8\pi\rho&=8\pi\rho_*+3k^2,\qquad
 8\pi j_i=2\psi^{-2}\partial_i k,\\
 8\pi S_{ij}&=8\pi\rho_* P_{ij}
                 -(2k_t/N+3k^2)\delta_{ij},\\
 8\pi\rho_* P_{ij}
 &=\frac{2}{\psi^5(1-v)}
     \left[v v_{ij}-3v_i v_j+(vD+|\nabla_x v|^2)\delta_{ij}\right].
\end{aligned}
\end{equation}
Indeed $K=-k h$, $h=\psi^4\delta$ and $R(h)=8D/\psi^5$
give the first line by the constraints. For the other lines the
terms with time derivatives in the spatial Ricci tensor are
$(k_t/N+3k^2)h$ and in scalar curvature they are
$6k_t/N+12k^2$. The remaining spatial Einstein tensor is
\[
 \operatorname{Ric}_h-N^{-1}\nabla_h^2 N
            -\big(\tfrac12 R(h)-N^{-1}\Delta_h N\big)h .
\]
In coordinate components
$(\nabla_h^2 N)_{ij}=-2\psi^{-2}v_{ij}
+12\psi^{-3}v_iv_j-4\psi^{-3}|\nabla_x v|^2\delta_{ij}$ and
\[
 (\operatorname{Ric}_h)_{ij}
 =-2\psi^{-1}(v_{ij}-D\delta_{ij})
         +2\psi^{-2}(3v_iv_j-|\nabla_x v|^2\delta_{ij}).
\]
Insertion and the change to the orthonormal frame give
\eqref{eq:neutral-stress}.

\paragraph{Division by the density.}
With derivatives on $\Phi,H$ taken in $y$, put
$\mathcal D=\rho/\rho_*$ and $\mathcal S=S/\rho_*$. Direct
substitution gives
\begin{align*}
 P_{ij}&=\frac{v}{2(1-v)}\delta_{ij}
 +\frac{\Phi\Phi_{ij}-3\Phi_i\Phi_j+|\nabla\Phi|^2\delta_{ij}}
                 {16\pi a(1-v) f},\\
 \frac{j_i}{\rho_*}&=\dot a C\,A_i,\qquad
 A_i=W_i-\frac{H\Phi_i}{8\pi a(1-v)f}.
\end{align*}
Indeed $K=-k h$, with
\begin{align*}
 k&=-\frac{\dot a H}{a^2(1-v)},\\
 k_t&=-\frac{\ddot a H}{a^2(1-v)}
       +\frac{\dot a^2(2H+y\cdot\nabla H)}{a^3(1-v)}
       +\frac{\dot a^2H^2}{2a^4(1-v)^2}.
\end{align*}
\paragraph{The moving edge.}
Use the collar in the charged example, $\Phi=g_0-c_*B(q)$ with
$g_0=1/|y|$ and $c_*>0$. Put $h_0=1-q$ and
$L=(1-2h_0)|\nabla q|^2-h_0^2\Delta q$. On the inner side,
$4\pi f=c_* B(q)h_0^{-4}L$. For $d=\Phi-g_0$,
\[
 \frac{(d,d_i,d_{ij})}{4\pi f}
 =\frac{1}{L}\bigl(-h_0^4,\ h_0^2 q_i,\,
        -(1-2h_0)q_iq_j+h_0^2 q_{ij}\bigr).
\]
These quotients are smooth up to the edge, jointly in $y,\eta$,
since $L>0$ in a common collar. The numerator of the second term
of $P$ vanishes for $g_0$ alone. The same holds for
$H=\Phi+y\cdot\nabla\Phi$ and $H_i$. Expanding in $d$ proves
smoothness of every normalized entry above, including the terms
with $H^2/f$. Thus
\[
  \mathcal D-1=O(\dot a^2),\qquad
  \mathcal S-P=O(|\ddot a|+\dot a^2)
\]
in every fixed spatial $C^j$ norm, uniformly on $4/5\le a\le2$.
Away from the collar use compactness and positivity of the seed
density. To compare the closed ellipsoids for different $\eta$
one can identify them by their diagonal linear maps.

At $q=1$ write $\xi=\nabla q/|\nabla q|$ and
$l=2/|\nabla q|=y\cdot\xi$. Then $H/f\to0$,
$W\to l\xi$, $y\cdot\nabla H/f\to-4\pi l^2$. Thus, with
$u=\dot a Cl$ and $p=v/(2(1-v))$,
\[
             \mathcal D=1,\qquad j/\rho_*=u\xi,\qquad
             \mathcal S=p(I-\xi\otimes\xi)+u^2 I .
\]
In particular the time correction to $\mathcal S$ need not vanish at the
edge. Its limiting value $u^2 I$ is needed for exact tangency.
The normalized stress has timelike rest direction $n+u\xi$
with rest density $1-u^2$ in these units for $|u|<1$.
The corresponding coordinate velocity is $\dot a l\xi$.
Consequently $\dot y=(\dot a/a)(l\xi-y)$ and $\dot q=0$ on $q=1$.
This proves tangency without differentiating a quotient by a flat
function at the edge. The unnormalized stress vanishes there.

\paragraph{The energy conditions.}
For $\eta=0$ write $r=|x|$, $z=-v_r/r$ and $H_x=v+rv_r$,
where $H_x$ denotes the radial expression $H/(2a)$.
Since $H_x'=-rD$ and $H_x(a)=0$, it is nonnegative.
The radial and transverse eigenvalues of $P$ are
\[
 P_r=\frac{zH_x}{(1-v)D},\qquad
 P_T=\frac{1}{2}\left(\frac{v}{1-v}-P_r\right).
\]
On the rising part of the density,
$z=r^{-3}\int_0^r s^2D(s)\ud s\le D/3$. On the falling part
$r\ge as_*$, use $H_x\le(a^2-r^2)D/2$ and $z\le v/r^2$.
Since $(s_*^{-2}-1)/2<1/3$, both estimates give
\[
          0\le P_r\le\frac{v}{3(1-v)},\qquad
          0\le P_T\le\frac{v}{2(1-v)}<1.
\]
At the centre and at the edge use the continuous limits.
Thus in the static radial case the normalized tensor on two
future causal vectors $(1,w),(1,\tilde w)$ is bounded below
by $1-\|P\|>0$. Its trace reversal on two copies of $(1,w)$ is
\[
 \tfrac12(1+\operatorname{tr}P)(1-|w|^2)
                       +|w|^2+w\cdot Pw\ge\tfrac12 .
\]
The bounds have uniform positive margins. First decrease $\eta$
and then increase $T_0$. Continuity up to the edge gives all
three energy conditions. Equation~\eqref{eq:neutral-stress}
gives $\rho>0$ wherever $q<1$, so the support is exactly the
claimed solid.

\subsection{Contraction of the energy flow}
For an orthonormal velocity $z$ the timelike eigenvector
equation for $n+z$ reads
\[
            (\mathcal S+(\mathcal D-\dot a C A\cdot z)I)z=\dot a C A .
\]
Solve instead for $Z$ by
\[
            (\mathcal S+(\mathcal D-\dot a^2 C^2 A\cdot Z)I)Z=A,\qquad z=\dot a C Z .
\]
All coefficients are smooth in $(a,\dot a^2,\ddot a,\eta,y)$ on the
closed body. At $(\dot a^2,\ddot a,\eta)=(0,0,0)$, $A=(1+P_r)y$ and the
solution is $Z=y$, since $W=y$ in the radial case. The derivative
in $Z$ is $I+P$, uniformly positive. The implicit function
theorem and compactness give a unique nearby smooth solution with
\[
       \|Z-y\|_{C^1_y}\le C_0(\eta+\dot a^2+|\ddot a|).
\]
The rest direction is timelike, agrees with the edge formula
by uniqueness and is the unique timelike eigendirection since
the induced spatial spectral gap persists. At $\dot a=0$ the equation
for $Z$ itself still holds, with no division by $\dot a$.
The corresponding coordinate velocities are
\[
        \dot x=\dot a Z,\qquad \dot y=V=(\dot a/a)(Z-y).
\]
The flow preserves the closed ellipsoid by edge tangency and
commutes with coordinate reflections. Since $Z(0)=0$, the $C^1$ estimate gives $|Z-y|\le o(1)|y|$ as the perturbations decrease. Hence the flow moves
strictly inward in $|x|$ and in $q(x)$ off the centre when $\dot a<0$.

In scaled coordinates the spatial metric is
$\widehat h=a^2\psi^4\delta$. Hence
\[
 (\partial_t+\mathcal L_V)\widehat h
   =\dot a\left[2a\psi^3(1-v)\delta+
             a^{-1}\mathcal L_{Z-y}\widehat h\right].
\]
The bracket is uniformly positive for small $\eta$ and sufficiently
slow motion. For local rest lengths use
\[
 \widehat h_U
     = a^2\psi^4\left(\delta+
          \frac{\dot a^2 C^2 Z^\flat\otimes Z^\flat}
               {1-\dot a^2 C^2 |Z|^2}\right),
\]
with Euclidean duals. The correction is $\dot a^2$ times a smooth
tensor of $(a,\dot a^2,\ddot a,\eta,y)$ with bounded first derivatives.
Its derivative under $\partial_t+\mathcal L_V$ is
$O(|\dot a|(|\ddot a|+\dot a^2+|\dot a|\,|\dddot a|))$. For a fixed smooth profile
stretched in time this is uniformly $o(|\dot a|)$, including near
the two static eras. Thus both length elements strictly decrease
throughout the open contracting interval. Between any two distinct
times of the closed transition interval there is a uniform strict
contraction on the compact body.
This gives the same strict decrease for lengths of transported
nonconstant rectifiable curves and for intrinsic distances in the
body between distinct transported labels.

\subsection{Three measures of interior energy}

Write $\Pi=T-e\,U^\flat\otimes U^\flat$ for the rest stress
and $\Theta$ for the restriction of $\frac12\mathcal L_U g$ to
the rest spaces. The Bianchi identity gives
\[
             \nabla_\alpha(eU^\alpha)=-\Pi:\Theta .
\]
We check the sign on the right, since the current used for
$\mathcal B$ must not require more energy than is present.

In material labels the time derivative of the rest metric
computed above represents $2\Theta/U^t$. Indeed, for
$P_g=g+U^\flat\otimes U^\flat$, the identity
$\mathcal L_{U/U^t}P_g=(\mathcal L_U P_g)/U^t$ follows from
$P_g(U,\cdot)=0$. Both sides annihilate $U$, and on its
orthogonal complement $\mathcal L_U P_g=2\Theta$.
Thus in orthonormal rest frames $\Theta/\dot a$ tends uniformly
to $I/a$ as $\eta\to0$, $T_0\to\infty$. To see the coefficient,
divide the leading metric derivative by $2a^2\psi^4$ and multiply
by the limiting $U^t=1/N$. The limits are uniform also
when $\dot a$ tends to zero during contraction.
The trace of $\Pi/\rho_*$ tends to $P_r+2P_T=v/(1-v)$ in
the radial limit, bounded away from zero throughout the body.
Consequently $-\Pi:\Theta>0$ in the moving interior.

Solve $\nabla_\alpha(bU^\alpha)=0$ along the paths with $b=e$
on the initial static slice. The normalized eigenfield is smooth
up to the boundary. The initial density is flat there, so
extension by zero gives a smooth conserved current. Along each
interior path
\[
                    U(e/b)=-\Pi:\Theta/b\ge0.
\]
This proves $0<b\le e$. It also shows why the choice of initial
normalization is relevant. We have specified a conserved material
measure, without assuming a particle model for the substance.

For both $E=E_n$ and $E=E_U$ there is a smooth bounded function
$F$, possibly different for the two integrals, such that
\begin{equation}\label{eq:integrated}
 E=1+\frac{I_0}{2a}+\dot a^2 F(a,\dot a^2,\ddot a,\eta),
 \qquad I_0=\int f(y)\Phi(y)\ud^3y,\qquad 0.99<I_0<1.01 .
\end{equation}
Indeed $\rho_*\ud V_h=f\psi\ud^3y$. The two normalized integrands
are $\mathcal D$ and $(\mathcal D-\dot a C A\cdot z)/
\sqrt{1-|z|^2}$, respectively. Their differences from one are
smooth multiples of $\dot a^2$. The derivatives of $F$ are
bounded on the compact parameter set. Since the derivative of
the last term in \eqref{eq:integrated} is $o(|\dot a|)$ uniformly
as $T_0$ increases, both integrals increase during contraction.
Initially they equal $\mathcal B=1+I_0/4$. In particular
\[
         1.2475<\mathcal B<1.2525,\qquad
                   E_n,E_U\ge\mathcal B .
\]

The lower bound admits a useful extension. All principal rest
pressures are at least $-e/2$ by the radial limits and the
uniform stress estimates. On any other spacelike Cauchy cut
with normal $n'$ put $\Gamma=-g(U,n')$. In the rest frame
\[
  T(n',n')\ge e\Gamma^2-\tfrac12 e(\Gamma^2-1)
                       \ge e\Gamma\ge b\Gamma .
\]
Integrating gives $E_{n'}\ge E_{U}'\ge\mathcal B$, where
$E_{U}'$ denotes the rest integral on that cut. The current
has the same flux there since each material line is crossed
once. This comparison does not extend the width estimates to
arbitrary cuts.

\subsection{Widths in every physical direction}

For a unit direction $e$ in the central observer's frame, take
the spatial geodesic disk through the centre perpendicular to $e$.
Define the width to be the sum of the greatest distances from
the body to the disk on its two sides. Equivalently, it is the
oscillation of the signed distance on the body. The two sides
are those of the central plane in the comparison chart below.
Only this neighbourhood needs a choice of sign.

We prove strict decrease of all these widths. Fix the orthonormal directions at the centre by
the coordinate axes. Their normalized frame is parallel along
the central world line by the diagonal metric and vanishing
spatial gradient of $N$ there. Write
\[
  \ell_a(s)=\int_0^s a(1+\Phi_0(u)/(2a))^2\ud u .
\]
In the $y$ chart define $F_a(s\omega)$ to be the spatial
exponential of the vector $\ell_a(s)\omega$ in the central frame
of $\widehat h$. At $\eta=0$ this is the identity by radial
symmetry. The map is smooth at the origin since $\ell_a(s)/s$
is smooth and even. On $s\le20$ it is $C^2$ close to the identity
jointly in $(a,y)$ by smooth dependence of the geodesic equation.
It is thus injective there. The preimage of $q\le1$ has radial
boundary $s=\sigma_a(\omega)$ near one by the implicit function
theorem. Precompose $F_a$ with the radial map
\[
      s\omega\mapsto
      s(1+\chi_1(s)(\sigma_a(\omega)-1))\omega ,
\]
where $\chi_1$ is a smooth cutoff supported in $(1/2,2)$ and equal
to one near one. The new map identifies the unit ball with the
body, and every disk $y\cdot e=0$, $|y|\le10$, with the prescribed
central geodesic disk of radius $\ell_a(10)$. The images of radial
segments remain geodesic segments, possibly reparametrized.

In these fixed coordinates the metric has uniformly positive
$a$ derivative for sufficiently small $\eta$, by compactness
and the formula $2a\psi^3(1-v)\delta$ at $\eta=0$.
All the relevant distances to the disks can be computed inside
$|y|\le20$. Indeed a path to the origin costs less than $3a$
from any point of the unit ball, whereas leaving $|y|\le20$
costs more than $10a$ by the lower metric bound. Foot points
at the edge of a disk are likewise excluded. Uniform comparison
of the metrics now gives strict decrease of signed widths in every
direction as $a$ decreases, applying the distance bound separately
on the two fixed sides of each plane.

For the initial lower bound take the points $\pm e$ in the fixed
unit ball. At $\eta=0$ radial projection onto that ball is length
nonincreasing, because the angular radius
$as(1+\Phi_0/(2a))^2$ has derivative
$a\psi(1-v+H/a)>0$ in the radial case. Projection preserves the central plane.
The two distances to the plane are therefore each at least
$a(1+1/(2a))^2$ initially. The strict comparison with $4\mathcal M$
persists for small $\eta$ by uniform convergence on the compact
comparison ball. For the final upper bound use the paths to the
origin, of lengths at most $a(1+1.01/(2a))^2$ in the original
$y$ coordinates.

\Needspace{5\baselineskip}
\paragraph{The moving surface.}
For a Euclidean unit direction $\omega$ set
$l(\omega)=q(\omega)^{-1/2}$. The boundary has metric
\[
  \mathcal R(al)^2\big(\gamma+\mathrm d\log l\otimes\mathrm d\log l\big).
\]
Since $\mathcal R'>0$ here, every length element at fixed
angular labels decreases as well. At $\eta=0$ the variation of
its Gauss curvature is
\[
 -\frac{a\mathcal R'(a)}{\mathcal R(a)^3}
              (\Delta_\gamma+2)P,\qquad
       P=-(\omega_2^2+2\omega_3^2)/2 .
\]
This follows from the conformal curvature formula, since the
derivative of the last tensor square vanishes. The variation
distinguishes all three coordinate axes, uniformly in $a$.
The areal coordinates of the three axis endpoints also differ.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:neutral-body}]
Take $\eta$ so small that $l\ge0.999$. Initially every curve
in the body connecting opposite edge points has length at least
\[
       2(0.999)a(1+0.99/(2a))^2>6.2\qquad (a=2).
\]
The same bound for ambient paths follows from the projection
in Proposition~\ref{prop:all-shapes} below. For the widths, the
two lower bounds at $\eta=0$ sum to $6.25$ initially. Hence all
these lengths start above $4\mathcal M\le 5.01$ for small $\eta$.
At the other end any two points in the solid can be joined
through zero at cost at most
\[
       2a(1+1.01/(2a))^2<4.27\qquad(a=4/5).
\]
The same upper bound holds for every width. This is less
than $4\mathcal B$ and thus less than $4\mathcal M$. The
static end metrics agree with the corresponding local rest
metrics. All strict inequalities persist on adjoining open
time intervals. The late estimates hold, for example, on
$0.81<a<0.85$, with $4.4$ replacing $4.27$.

Use the vacuum tube $r=1$, with areal radius $R=9/4$.
Its proper time is $s=t/3$ and its metric is
$-\ud s^2+R^2\ud\omega^2$. The available time during
$0.81<a<0.85$ exceeds $\pi R$ for large $T_0$.
The turn from Theorem~\ref{thm:turn} has proper circumference
$9\pi/2<4\pi\mathcal B$. For exact equality use the larger
fixed tube with $\mathcal R(r)=2\mathcal B$. Its static
proper time runs faster, and increasing $T_0$ once suffices
for both turns. Each ring can start and end at rest.

Finally $\psi$ and $N$ are bounded above and bounded away
from zero. The cone and affine estimates at the end of
Section~\ref{sec:charged} apply, with the conserved energy
$N^2\mathrm dt/\mathrm d\lambda$ in both static eras.
Thus the slices are Cauchy and causal geodesics are complete.
Every event can wait until the final state, move outwards at a
positive speed below $\inf N/\psi^2$ and then follow an exterior
outgoing light ray to Schwarzschild future null infinity.
\end{proof}

% File: localmass
\section{The mass of the enclosing surface}\label{sec:localmass}

We compare the material energies with two measurements at the
surface itself. With outward spatial mean curvature $k$, spacetime
mean curvature vector $\mathbf H$ and reference mean curvature $k_0$
in the convex Euclidean isometric embedding, use
\[
 E_{\rm BY}=\frac1{8\pi}\int(k_0-k)\ud A,\qquad
 m_{\rm LY}=\frac1{8\pi}\int(k_0-|\mathbf H|)\ud A .
\]
These are the Brown--York energy on the chosen slice and the
Liu--Yau mass~\cite{brown,liu}. Here the mean curvature is the
trace and $\mathbf H$ is spacelike. In a static spherical region
\[
        g=-F(R)\ud t_s^2+F(R)^{-1}\ud R^2+R^2\gamma
\]
a round static cut has $k_0=2/R$, $k=|\mathbf H|=2\sqrt F/R$
on the static section. In particular
\begin{equation}\label{eq:local-round}
 E_{\rm BY}=m_{\rm LY}=R(1-\sqrt F),\qquad
                m_H=\frac R2(1-F).
\end{equation}
The first identity for Schwarzschild and the comparison with a
static thin shell appear in \'O~Murchadha, Tung, Xie and
Malec~\cite[eqs.~(11)--(12)]{omtx}. Their spherical criterion
uses $C<2\pi E_{\rm BY}$. Our tests here use $4\pi$.
For other comparisons between Brown--York energy and interior
matter in nonspherical systems see Malec and Xie~\cite{mx}.

\begin{corollary}\label{cor:by}
The same neutral body and the same turning ring of radius $9/4$
in Theorem~\ref{thm:neutral-body} satisfy
\[
        4\pi M_{\rm ADM}=4\pi m_H
             < C <4\pi E_{\rm BY}=4\pi m_{\rm LY}.
\]
All the matter is inside the sphere. The exterior is vacuum.
There is also a turn at equality with the last two bounds.
\end{corollary}

\begin{proof}
With $r$ the isotropic radius, \eqref{eq:iso-radius} gives
\[
 E_{\rm BY}=m_{\rm LY}=1+\frac1{2r},\qquad
         \frac{2\pi\mathcal R(r)}{2\pi E_{\rm BY}}=r+\tfrac12 .
\]
At $r=1$ the two masses are $3/2$, and the circumference is
$9\pi/2$. For equality take $r=3/2$ and $\mathcal R=8/3$.
Both static tubes are available throughout $0.81<a<0.85$.
At the start one may instead take $r=2.1$, for which the
circumference exceeds both bounds. More explicitly the round
vacuum spheres $r=a+0.1$ enclose the entire body throughout
and pass continuously through equality at $a=1.4$. The moving
family describes successive measurements. Each physical turn
takes place on a fixed tube.
\end{proof}

% File: boundarymass
\subsection{Measuring the triaxial boundary itself}

The use of an enclosing round sphere is convenient for a
literal ring. We can make a separate comparison directly on
the material boundary, with no choice of enclosing surface.

\begin{proposition}\label{prop:material-boundary}
In Theorem~\ref{thm:neutral-body} let $\Sigma_a$ denote the actual
boundary of the matter on a time slice. For small positive
$\eta$, both $E_{\rm BY}(\Sigma_a)$ and $m_{\rm LY}(\Sigma_a)$
are defined, agree and increase strictly during contraction.
Take the circumference on $\Sigma_a$ to be twice the intrinsic
diameter, $\sqrt{\pi\,\mathrm{area}}$, or the length of any fixed
great circle marked by the exterior angular coordinates.
Each starts above $4\pi m_{\rm LY}$
and passes through equality exactly once. The same holds for
the supremum over all plane sections in this marking, or its
infimum over smooth markings.
\end{proposition}

\begin{proof}
Let $\sigma_{a,\eta}$ be the induced metric in the radial
parametrization. The metric $\mathcal R(a)^{-2}\sigma_{a,\eta}$
tends to $\gamma$ in every fixed $C^{k,\alpha}$ norm, $0<\alpha<1$,
uniformly on $4/5\le a\le2$. Its Gauss curvature is positive.
Use the solution of the Weyl embedding problem~\cite{nir} and
the local estimate in Miao, Shi and Tam~\cite[Lemma~5.1]{mst}.
Applied at the unit round metric, this gives convex Euclidean
isometric embeddings of the normalized metrics within $O(\eta)$
of the standard sphere in $C^{2,\alpha}$. Rescaling gives
\[
       J(\sigma_{a,\eta})=\int k_0\ud A=8\pi\mathcal R(a)+O(\eta).
\]
The same estimate holds after one $a$ derivative, with the
leading term differentiated. Indeed the variation formula
of~\cite[Proposition~3.3]{mst}, with $A_0$ the Euclidean
second form, is
\[
 \partial_a J=\tfrac12\int
   \langle k_0\sigma_{a,\eta}-A_0,\partial_a\sigma_{a,\eta}
                      \rangle_{\sigma_{a,\eta}}\ud A .
\]
The embedding estimate controls both reference tensors here
and the explicit metric controls its derivative.

The spatial second form of the time slice vanishes on the
boundary by smooth matching to the static exterior. The
outward spatial mean curvature remains positive, since for
$\eta=0$ it is $2\sqrt{1-2/\mathcal R(a)}/\mathcal R(a)$.
Thus $|\mathbf H|=k$, and the physical mean curvature integral
varies smoothly with $a,\eta$ by its exterior formula. Hence
\[
  m_{\rm LY}=E_{\rm BY}=1+\frac{1}{2a}+O(\eta),\qquad
  \partial_a m_{\rm LY}=-\frac1{2a^2}+O(\eta)<0 .
\]
The metric on the moving surface decreases strictly as $a$
decreases, uniformly over all its tangent directions between
any two different times. This comparison passes to paths,
distances, areas and the indicated extrema, including the
infimum over markings. It also gives continuity. At $\eta=0$
each circumference is $2\pi\mathcal R(a)$, including the last
infimum by the antipodal argument. The ratio to $4\pi m_{\rm LY}$
is $(a+1/2)/2$, equal to $1.25$ initially and $0.65$ finally.
The strict endpoint comparisons persist for small $\eta$,
uniformly for the marked great circles.
\end{proof}

There is a useful static precedent. Andr\'easson~\cite{static}
constructs spherical static Einstein--Vlasov shells with
$2M/R$ tending to $8/9$ at the outer edge. By
\eqref{eq:local-round}, $2\pi R<4\pi m_{\rm LY}$ already
holds for $2M/R>3/4$. Thus the static inequality follows
also for extended matter from those results. Here we have
followed the crossing on a smooth nonround moving boundary.
The argument uses a general anisotropic stress tensor.

\subsection{Allowing every enclosing shape}

\begin{proposition}\label{prop:all-shapes}
On every indicated time slice of the neutral example each smooth
connected closed surface $S$ enclosing all the matter satisfies
\[
  2\diam_S S\ge 2\pi R_*,\qquad
  \sqrt{\pi\,\mathrm{area}(S)}\ge 2\pi R_*,
        \qquad R_*=\mathcal R\big(a/\sqrt{1+2\eta}\big)>2M_{\rm ADM}.
\]
For a sphere this same lower bound holds for the supremum of
lengths of the marked great circles, for every marking.
It holds also for the longest loop in any smooth sweep of $S$
by parametrized loops, with point loops at the ends, whose
radial projection has nonzero degree modulo two.
At late times an ordinary round sphere gives the upper comparison
with the material energies.
\end{proposition}

\begin{proof}
Every point of an enclosing boundary lies outside the open body.
There $r\ge a/\sqrt{1+2\eta}>1/2$ and the angular part of the
spatial metric is $\mathcal R(r)^2\gamma$. The radial projection
onto the Euclidean sphere of radius $R_*$ therefore does not
increase lengths. It is onto since each outward ray from the
centre must leave the bounded region. This proves both estimates
by lifting antipodal endpoints and comparing areas, respectively.
The diameter statement concerns a connected enclosing component.
For a region with additional boundary components take the outer
component surrounding the body.

Given a marking, a great circle through the two preimages of
the endpoints has two arcs, each of length at least $\pi R_*$.
For a sweep, collapse the point loops at its ends to get a map
from a sphere. If no projected loop contained an antipodal pair,
one could contract each projected loop to its marked starting
point along the unique shorter arcs. The map would then factor
through the parameter interval and have degree zero.
This also gives the bound for a sweep by the levels of a
height function on a sphere with just two critical points.
At late times the tube $r=1$ gives all three upper comparisons
with the material energies by Theorem~\ref{thm:neutral-body}.

To bound ambient distances set $r_0=0.999a$ and
$D_*=r_0(1+0.99/(2a))^2$. The map
\[
 x\longmapsto (D_*/r_0)\operatorname{proj}_{\overline B(0,r_0)}(x)
\]
to Euclidean space is length nonincreasing. Within $r_0$ this
uses the lower bound on $\Phi$. Further out we only need
$r\psi^2\ge D_*$, which follows from the same estimate in the
matter and monotonicity of $\mathcal R$ in the exterior.
Opposite boundary points map to opposite points of radius $D_*$.
Thus even allowing paths to leave the body gives distance
at least $2D_*$, greater than $6.2$ initially and greater
than $4.18$ throughout.
\end{proof}

% File: sweeps
\subsection{Minimizing over enclosing surfaces}\label{sec:sweeps}

The loops in a sweep may split or merge. For a smooth connected
closed enclosing surface $S$ of any genus define
\[
  W(S)=\inf_f\ \sup_{t\ {\rm regular}}
                    \mathrm{length}\big(f^{-1}(t)\big),
\]
where $f$ runs over smooth Morse functions on $S$ and we count
the total length of all the components. On a sphere we may
also take only functions with two critical points, giving the
Birkhoff invariant in the form used by Gibbons~\cite{gibbons}.
His proposed inequality concerns an outermost apparent horizon.
Here we measure enclosures of the matter.

\begin{proposition}\label{prop:sweeps}
In Theorem~\ref{thm:neutral-body}, $W(S)\ge2\pi R_*$
for every such enclosure. Take the infimum over all enclosures
on each indicated slice. This infimum decreases strictly and
continuously during contraction and crosses $4\pi\mathcal M$
exactly once for each $\mathcal M=E_n,E_U,\mathcal B$.
It stays above $4\pi M_{\rm ADM}$.
The same assertions hold for twice the intrinsic diameter,
for $\sqrt{\pi\,\mathrm{area}}$ and, restricting to enclosing
spheres, for the Birkhoff invariant.
\end{proposition}

\begin{proof}
Orient $S$ outwards and use the radial projection $p$ onto the
unit sphere. Its degree is one since the bounded region contains
the centre, as is also seen by counting signed crossings of a
regular ray. Write $\Omega$ for the unit area form. For
$U_t=\{f\le t\}$ the signed projected area
\[
                     A(t)=\int_{U_t}p^*\Omega
\]
is continuous from zero to $4\pi$, since each level has area
zero. This is the area counted with sign under projection.
A cut bisecting the area of $S$ itself can be short at a narrow
neck.

For a regular level let $L$ be the sum of the lengths of its
projected loops, counted with multiplicity. We claim
\[
                  \operatorname{dist}(A(t),4\pi\mathbb Z)\le L.
\]
Only $L<2\pi$ needs proof. Each projected loop then lies in
an open hemisphere. Indeed for a loop $x(s)$ of positive length
$l<2\pi$ in arclength, the scalar product of
$\int_0^l x(s)\ud s$ with any point of the loop is at least
$2\int_0^{l/2}\cos s\ud s=2\sin(l/2)>0$, by measuring distances
along the two arcs. A constant loop needs no estimate.
In polar coordinates about the pole of this hemisphere the
form $(1-\cos\theta)\ud\phi$ extends smoothly through the pole,
has derivative $\Omega$ and norm $\tan(\theta/2)\le1$.
Cap each boundary loop in its own hemisphere. By Stokes' theorem
the absolute value of each signed cap area is bounded by the
length of the loop. The capped map has total integral in
$4\pi\mathbb Z$ by degree, proving the claim.

Take regular values tending to a level where $A(t)=2\pi$.
The claim gives a supremum of projected lengths at least $2\pi$.
The metric comparison in Proposition~\ref{prop:all-shapes}
multiplies this lower bound by $R_*$. On an ordinary round
sphere a height function attains the corresponding upper bound.

For the infima over shapes use $x=ay$ to identify all
admissible surfaces with the same class outside the fixed
ellipsoid. With $u=|y|$ the metric on this whole exterior is
\[
  \mathcal R(au)^2
            \left(\frac{\mathrm d u^2}{u^2}+\gamma\right).
\]
For $r=au\ge 0.999a$,
\[
 \partial_{\log a}\log\mathcal R(a|y|)
                   =\frac{2r-1}{2r+1}
\]
lies between a fixed positive number and one. The metric
comparison between any two scales is therefore uniform even
over surfaces extending arbitrarily far out. It gives continuity
and strict decrease after both extrema, since all infima are
positive. Initially $R_*>3.1$ and $2\mathcal M\le2.505$.
Later the sphere $r=1$ has $\mathcal R=9/4<2\mathcal B$.
The material energies are nondecreasing. This proves the
assertions.
\end{proof}

The same proof on the moving material boundary, using the
metric comparison in Proposition~\ref{prop:material-boundary},
includes $W$ and the Birkhoff invariant among the circumferences
in that proposition. Both equal $2\pi R$ on the round sphere of
radius $R$, so the endpoint comparisons persist.

\subsection{How close can the neutral family come?}

The number $9/4$ is convenient, but the example has a sharper
limit. We keep unit ADM mass, a regular positive lapse, a
nonincreasing scale $a$ with final static value $a_f$ and the
potential and edge profile of Section~\ref{sec:neutral-body}.
For the next result we allow the final scale and the thickness
of the shell to vary.

\begin{proposition}\label{prop:sharp-neutral}
Over this family, subject to the dominant energy condition, the
proper circumferences attainable by centred circular diameter
turns in vacuum during strict contraction form the interval
\[
                            (25\pi/6,\infty).
\]
In particular the lower endpoint divided by $4\pi M_{\rm ADM}$
is $25/24$. This is a limit for this family.
\end{proposition}

\begin{proof}
In the final static state take the boundary point on the
shortest axis, at $r_*=a_f/\sqrt{1+2\eta}$. The normalized
tangential stress at the edge is $v/(2(1-v))$ with
$v=1/(2r_*)$. The dominant condition approaching the edge
from inside bounds this limit by one, so $r_*\ge3/4$.
Every vacuum point during strict contraction therefore has
$r\ge a/\sqrt{1+2\eta}>3/4$. Its Schwarzschild area coordinate
exceeds $\mathcal R(3/4)=25/12$. The gap is uniform on the
compact interval of a completed turn. The angular length
argument in Theorem~\ref{thm:turn} gives $C>25\pi/6$ under
either sweep condition.

Conversely, fix $R>25/12$ and let $r>3/4$ have $\mathcal R(r)=R$.
Choose $3/4<a_f<\min(r,4/5)$, and make the shell sufficiently
thin that $\max\Phi<4a_f/3$. All the estimates on the stress,
its eigenline and the contraction apply unchanged on $[a_f,2]$
since $\max v<2/3$. The choice of $\eta$ and of the duration may
depend on the strict gap. The interval with $a<r$ and $\dot a<0$
has arbitrarily large length in static proper time at $r$.
This gives the required turn of circumference $2\pi R$.
\end{proof}

The corresponding limit $2M/R=24/25$ also occurs for static
thin shells with flat interior. See Frauendiener, Hoenselaers
and Konrad~\cite{fhk} and Horvat and Iliji\'c~\cite[eq.~(24)]{hi}.
Their shell pressure divided by surface energy density is
$(1-\sqrt{1-2M/R})/(4\sqrt{1-2M/R})$, the same ratio as in
the smooth edge limit above. The proposition makes no claim
of a universal compactness bound for the dominant condition.

\subsection{What can be decided on one tube?}\label{sec:one-tube}

For a centred sphere in a static spherical exterior we let an
observer use the entire induced metric of its timelike tube
during the turn. On each round cut we also allow the two second
fundamental forms of the cut in spacetime, referred to the
static future normal and the outward spatial normal, and the
connection of this normal frame along the cut. In particular
the observer can use the proper times, accelerations intrinsic
to the tube, and all the local rest lengths of a material ring.
The enclosing condition requires the whole material body to be
inside at every stage. We make two different comparisons.

\begin{theorem}\label{thm:matching-tube}
Every fixed-radius centred diameter turn in the Schwarzschild
vacuum of the collapsing dust in Theorem~\ref{thm:turn} can be
realized with identical data as above around a strictly contracting
charged triaxial body for which all events are visible.
The match holds for any finite duration. Consequently no test
based on the existence of a fixed-radius turn satisfying a condition on
these data characterizes black-hole formation in this class.

If $R>25M/12$, the comparison can be made with an uncharged
body having the same ADM mass $M$ as the collapsing dust.
In this case even the spacetime metrics on open neighbourhoods
of the two experiments can be made identical.
\end{theorem}

\begin{proof}
Here the experiments lie in the open exterior. For the dust, a centred timelike turn requires $R>2M$ by
Theorem~\ref{thm:turn}. In static proper time $s$ the induced
metric of the tube is $-\ud s^2+R^2\gamma$. Put
$\alpha=\sqrt{1-2M/R}$. The second forms of a cut are zero
in the time direction and $(\alpha/R)$ times the induced
two-metric in the outward direction. The normal connection
along the cut vanishes, by direct differentiation of the
static orthonormal normals.

Take a charged body of mass and charge
\[
                        Q_c=R(1-\alpha)>0 .
\]
This is obtained by multiplying all lengths and times in
Theorem~\ref{thm:charge-motion} by $Q_c$, with the corresponding
rescaling of the electric field. In the exterior
$F=(1-Q_c/R)^2$ has exactly the required value. The three
geometric data on the cut therefore agree. The map given by
the same $s$ and angle is a tube isometry, hence carries the
entire material motion and its metric to the new tube.

To justify the fit even for $R$ arbitrarily close to $2M$,
return to unit charged mass. The desired isotropic radius
$R/Q_c-1$ is strictly positive. In the charged construction
replace the final value $0.1$ by a fixed positive number
smaller than both $0.1$ and this radius. All estimates there
use a positive lower bound on $a$, which may now depend on
the given turn. Choose $\eta$ sufficiently small and the
duration sufficiently large. The resulting late interval of
strict contraction below the desired isotropic radius provides
any prescribed finite amount of static proper time. The matter
is entirely inside. The electric field extends outside.

If formation were equivalent to the existence of a turn passing
the proposed condition, the collapsing dust would supply one.
The matched visible example would then supply one as well.
This proves the obstruction. For the uncharged assertion rescale
Proposition~\ref{prop:sharp-neutral} to mass $M$ and choose the
turn with the same radius and duration. Both metrics are exactly
Schwarzschild in open vacuum neighbourhoods of the tube.

In fact the latter matching works for any compact collection of
observations in the open Schwarzschild exterior of the dust with
$R>25M/12$, regardless of the shapes of the observed surfaces.
Choose the final material radius below the minimum $R$ of that
collection. The Schwarzschild time span of the compact collection
is finite. By slowing the contraction, one obtains a copy of
this whole spacetime region, up to a constant translation of
Schwarzschild time. Whenever a closed surface in the collection
surrounds the entire ball out to that minimum radius it encloses
the neutral body as well.
\end{proof}

In the charged comparison neither the normal acceleration of
a static observer in the ambient spacetime nor the exterior
electromagnetic field is part of the specified data. In fact the
normal acceleration involves $F'(R)$, which can distinguish
the two exteriors. The uncharged comparison has no such
restriction on local observations, but only covers the stated
range of radii.

\begin{corollary}\label{cor:all-coefficients}
For $\mathcal M=E_{\rm BY}$ on static cuts, $m_{\rm LY}$ or
$m_H$, no coefficient $c>0$ makes black-hole formation
equivalent to the existence of an enclosing centred rigid
diameter turn at fixed radius with $C\le c\mathcal M$. This remains true with
strict inequality or with equality in place of $\le$.
\end{corollary}

\begin{proof}
All these masses are determined by the matched data. More
explicitly, for the Schwarzschild turns without sliding we have
\[
  \frac C{E_{\rm BY}}=\frac C{m_{\rm LY}}
       =\frac{2\pi}{1-\alpha},\qquad
  \frac C{m_H}=\frac{4\pi}{1-\alpha^2},
       \qquad 0<\alpha<1 .
\]
Sliding can only increase the rest length above the simultaneous
length $2\pi R$. Thus even allowing it, the attainable
ranges are $(2\pi,\infty)$ and $(4\pi,\infty)$.
Below or at the left endpoint the dust cannot pass the test.
For any larger coefficient the visible examples realize the
exact ratio, and also a strictly smaller one.
\end{proof}

% File: filling
\subsection{An obstruction from the normal acceleration}
\label{sec:filling}

Adding one accelerometer reading to the measurements on the
tube changes the comparison. The following restriction on the
interior requires no spatial symmetry. The price is a condition
on the time slices inside the tube.

Let $h$ be a member of a smooth foliation by maximal slices
with positive lapse $N$. A compact connected orientable region of this
slice has smooth boundary $S$ on which $N=N_0$ is constant.
Use the outward unit normal $\nu$ in the slice and put
\[
             A=\nu(\log N),\qquad
             Q_N=\frac1{4\pi}\int_S\nu(N)\ud A_S .
\]
Thus $A$ is the outward component of the proper acceleration
of the future unit normals to the slices. For a static metric
$-N^2\ud t^2+h$ on the static slices, $Q_N$ is the Komar mass
with this normalization of the Killing field. We use $k$ for
the outward mean curvature of $S$ in $h$.

\begin{theorem}\label{thm:fill}
Suppose $S$ is a sphere of positive Gauss curvature,
$k+A/2>0$, and the dominant energy condition holds throughout
the region. Then
\[
                     Q_N\le 4N_0 E_{\rm BY}(S) .
\]
In the static case one can replace $4$ by $1+\Omega$ and
$k+A/2>0$ by $k+2A/(1+\Omega)>0$ if
$\operatorname{tr}_h T\le\Omega\rho$ with $\Omega\ge0$,
where $\rho$ is the energy density of the unit normals.
Here the static assertion only needs this trace bound.
Both inequalities are strict for nonconstant $N$ in the region.
\end{theorem}

\begin{proof}
Write $K$ for the second fundamental form of the slice and
$P=\operatorname{tr}_h T$. The Hamiltonian constraint and the
equation preserving zero mean curvature give
\[
       R(h)=16\pi\rho+|K|^2,\qquad
       \Delta_h N=N\big(|K|^2+4\pi(\rho+P)\big).
\]
Set $c=1/4$ in the first assertion and $c=1/(1+\Omega)$ in
the second. The conformal metric $\tilde h=(N/N_0)^{2c}h$
satisfies
\[
 (N/N_0)^{2c}R(\tilde h)
  =16\pi\big((1-c)\rho-cP\big)
    +(1-4c)|K|^2+(4c-2c^2)|\nabla\log N|^2\ge0 .
\]
Indeed the dominant condition gives $P\le3\rho$ in any
orthonormal frame. In the static case $K=0$.
The boundary metric is unchanged and the new mean curvature
is $k+2cA>0$. By the Shi--Tam inequality~\cite[Theorem~1]{st},
\[
          \int_S(k+2cA)\ud A_S\le\int_S k_0\ud A_S .
\]
This gives $E_{\rm BY}(S)\ge cQ_N/N_0$. Equality requires
$\tilde h$ to be Euclidean, so the scalar curvature formula
forces $N$ to be constant.
\end{proof}

\begin{corollary}\label{cor:fill}
Suppose the slice and lapse at a round cut agree to first
order with the static Schwarzschild slice and lapse at radius
$R>2M$, $M>0$, up to constant rescaling of time. A compact
interior as in Theorem~\ref{thm:fill} requires
\[
                R>\frac{49}{24}M .
\]
In the static case with the indicated trace bound it requires
\[
      \frac{2M}{R}<1-\frac{1}{(1+2\Omega)^2} .
\]
\end{corollary}

\begin{proof}
For $\alpha=\sqrt{1-2M/R}$ we have
$k=2\alpha/R$, $A=M/(R^2\alpha)$ and
$E_{\rm BY}=R(1-\alpha)$. Thus
$Q_N/(N_0E_{\rm BY})=(1+\alpha)/(2\alpha)$.
Apply the strict inequalities of Theorem~\ref{thm:fill}.
\end{proof}

The static compactness constant is the one found by
Andr\'easson~\cite{abound} under spherical symmetry and
nonnegative density and radial pressure. Here the boundary
data take the Schwarzschild values while the filling may have
arbitrary shape and radial tension. For a static collisionless
gas $P\le\rho$ since each particle has speed at most one, so
$R>9M/4$. The first bound applies also when the interior evolves
but the specified maximal foliation agrees with the static one
on a collar. An arbitrary experiment in the Schwarzschild
exterior need not admit such an extension of its clocks.
% File: longcore
\section{An arbitrarily small hoop compared with the interior energy}
\label{sec:long-core}

There is a further distinction between the energy obtained by
integrating over the body and the mass inferred from the vacuum
outside it. We can make the former arbitrarily large while the
latter and the circumference stay bounded. The construction uses
radial tension.

Hsu and Reeb~\cite[eqs.~(7), (15)--(16)]{hsu} describe initial
data in which $1-2m/s$ is a small positive constant throughout
an annulus. For an exact static metric with radial tension see
the Zel'dovich--Letelier interior in Lemos and
Zaslavskii~\cite[eqs.~(12)--(20)]{pit}. We use its local form on
an annulus at zero lapse gradient, then increase that gradient
slightly to obtain strict energy inequalities. We require a
regular centre, a smooth match to vacuum and a period of
contraction in a complete spacetime.

\begin{theorem}\label{thm:long-core}
For every $c>0$ there is a neutral, smooth, asymptotically flat,
causally geodesically complete spacetime with the three energy
conditions, a strictly contracting triaxial body and an exactly
Schwarzschild exterior. Every event is visible. During strict
contraction a centred rigid circular ring can turn in the vacuum
with two fixed poles and with
\[
                        C<c\min(E_n,E_U).
\]
Throughout the turn the intrinsic diameter of the body is less
than $4\min(E_n,E_U)$. All the signed widths of
Section~\ref{sec:neutral-body} decrease and are less than
$c\min(E_n,E_U)/\pi$. Both energies include only the body inside
the ring.
\end{theorem}

The body in this theorem may already be small compared with its
integrated energy at the beginning. For passage through a threshold
from above we use Theorem~\ref{thm:neutral-body}. The next
construction allows the amount of contraction to depend on $c$.

\subsection{A static seed with radial tension}

We first construct a sequence of static round bodies. Use areal
radius $s$, proper radial distance $\ell$ and a positive lapse $N$.
Set
\[
 g=-N^2\ud t^2+\ud\ell^2+s^2\gamma,\quad
 F=(\mathrm ds/\mathrm d\ell)^2=1-2m(s)/s>0,\quad
 A=\partial_\ell\log N .
\]
Primes in this subsection denote $s$ derivatives.
The density and principal pressures in the static frame satisfy
\begin{equation}\label{eq:seed}
 \begin{aligned}
 8\pi\rho&=2m'/s^2=(1-F-sF')/s^2,\\
 8\pi p_r&=-(1-F)/s^2+2A\sqrt F/s,\\
 8\pi p_T&=\sqrt F(A'+A/s)+A^2+F'/(2s).
 \end{aligned}
\end{equation}
These follow by using $\partial_\ell^2 s=F'/2$ in the spatial
Ricci tensor and adding the lapse Hessian as in
\eqref{eq:neutral-stress}. Equivalently, on prescribing
$w=p_r/\rho$ and $m'>0$, write
\[
 \nu=s(\log N)'=\frac{m/s+w m'}F,\quad
 \beta=-s m''/m',\qquad
 \frac{2p_T}{\rho}=s w'-\beta w+(1+w)\nu .
\]
The last formula follows from radial stress conservation.
We will maintain $\rho>|p_i|$ and $\rho+p_r+2p_T>0$ throughout
the interior. These strict inequalities give strict margins
in the causal vector tests used earlier.

\paragraph{The inner part.}
Fix $0<\epsilon<1/4$. For $s\le2$ choose
\[
  F=1-(1-\epsilon^2)P(s),\qquad A=\lambda h(s).
\]
Here $P$ is smooth, nondecreasing, equals $s^2$ near zero and
is one from $s=1$ onwards. Take $h=s$ near zero, $h=K/s$
near two for a constant $K>0$, with $s h'/h\ge-1$.
For example choose $s h$ nondecreasing and constant near two.
The centre is regular. At $\lambda=0$ the density is positive,
$8\pi p_T=F'/(2s)$ and $|p_T|\le\rho/2$, while
$-\rho\le p_r<0$. For fixed $\epsilon$ and small $\lambda>0$
the tangential bound remains strict and the radial pressure
increases strictly. Also
\[
 8\pi(\rho+p_r+2p_T)
             =2\sqrt F(A'+2A/s)+2A^2>0,
\]
including at zero by the limit. On $1\le s\le2$ the spatial
proper length is $1/\epsilon$. Near two we have
$m'=m/s=(1-\epsilon^2)/2$ and $w=-1+\delta$, where
$\delta=2\lambda K\epsilon/(1-\epsilon^2)$.
Decrease $\lambda$ until $0<\delta<\epsilon^2/4$.

\paragraph{Reducing the tension.}
From two outwards prescribe $m'$ by $\beta$, smoothly increasing
from zero to $3/2$ between two and three, then equal to $3/2$.
Thus $m'\le m/s$, $F\ge\epsilon^2$ and $m$ remains below five.
Indeed $m(3)\le3/2$ and the remaining integral of $m'$ is at most
$3$. At first keep $w=-1+\delta$. Then
$0\le\nu\le1/(2\epsilon^2)$ and
\[
        0\le2p_T/\rho\le 3/2+\delta/(2\epsilon^2)<2 .
\]
This gives all the strict margins. Beyond $s=100$ raise $w$
smoothly to zero with $0\le s w'\le1/5$, over a fixed interval
in $\log s$. Now $0\le\nu\le(5/100)/(1-10/100)$, so the
same strict inequalities follow from the conservation formula.
Where $w=0$ we have simply $2p_T/\rho=\nu$.

\paragraph{A smooth outer edge.}
We give the join to the potential of
Section~\ref{sec:neutral-body} explicitly. This will allow
motion of the edge as well as a change of its shape. Choose
a large isotropic radius $L$, independent of $\epsilon$, well
beyond the preceding transition. On a collar of its outer edge
prescribe, in isotropic coordinates $r$,
\[
 v_o=\frac{M}{2r}-d B(r^2/L^2),\quad
 N_o=\frac{1-v_o}{1+v_o},\quad
 s=r(1+v_o)^2,\quad 0<d\ll1 .
\]
The trial mass $M$ ranges in $[1/2,6]$. Take $L$ large and then
$d$ sufficiently small, uniformly on this mass interval.
The map $r\mapsto s$ is increasing on the collar. There are fixed
numbers $0<\alpha_0<\alpha_1<\alpha_2<1$ sufficiently close
to one such that throughout $\alpha_0L\le s<s_b=L(1+M/(2L))^2$
the density is positive and $D=-\Delta v_o$ decreases outwards.
Indeed $\Delta B$ is positive with negative radial derivative
sufficiently near the edge. Choose the three numbers there
first and then take $L$ large so the change from $r/L$ to $s/L$
does not leave that collar. Here $v_o>0$, $v_o'<0$ in the
isotropic radius and $v_o=O(1/L)$. The bound for the falling
density in Section~\ref{sec:neutral-body} applies with $a=L$,
so the two pressure ratios are nonnegative and $O(1/L)$.
Indeed $v_o+r\partial_r v_o=\int_r^L uD(u)\ud u\le(L^2-r^2)D(r)/2$
and $-\partial_r v_o/r\le v_o/r^2$.

Write $m_o(s;M)$ for its mass function from \eqref{eq:seed}.
It equals $M$ at $s_b$ and $m_o'=4\pi s^2\rho_o$ tends
uniformly to zero on the collar as $d\to0$ for fixed $L$.
More explicitly, take $0<d\le L^{-2}$. Then $s/r=1+O(L^{-1})$
and $\mathrm ds/\mathrm dr=1+O(L^{-1})$. Since $D=O(d/L^2)$
we have $m_o'=2s^2D/(1+v_o)^5=O(d)$. Extend $m_o$ by $M$
past $s_b$. Its derivative is smooth there by flatness of the
tail, and its integral over the collar is $O(Ld)$.
Let $\zeta$ rise smoothly from zero to one on
$[\alpha_0L,\alpha_1L]$, and write $m_i'$ for the previously
constructed derivative. Use
\[
                  m'=(1-\zeta)m_i'+\zeta m_o' .
\]
Terms with zero cutoff are omitted. Put
$M_i=\int_0^\infty(1-\zeta)m_i'\ud s$. Then
$1/2<M_i<5$. For small positive $d$,
$0<\int\zeta m_o'\ud s<1$, uniformly in $M$.
By continuity there is an $M\in[M_i,M_i+1]$ satisfying
$M=M_i+\int\zeta m_o'\ud s$. Consequently the integrated
mass and the prescribed outer mass function agree from
$\alpha_1L$ onwards. In the join $m'>0$ and $F\ge1-12/(\alpha_0L)>0$.

Keep $w=0$ up to $\alpha_1L$. On
$[\alpha_1 L,\alpha_2 L]$ let $w=\xi w_o$ with a smooth step
$\xi$ and $s|\xi'|$ bounded independently of $L$, where
$w_o=p_{r,o}/\rho_o$. The formula for $2p_T/\rho$ equals
the linear interpolation of its values at $0,w_o$ for the same
mass function $m_o$, plus
\[
             s\xi' w_o-\xi(1-\xi)w_o^2m'/F.
\]
Thus $|p_T|/\rho=O(1/L)$ there, and the strict inequalities
hold. Use $w_o$ thereafter, matching the lapse by integrating
$(\log N)'=\nu/s$ inwards from the prescribed outer lapse.
All joins are smooth. Beyond the boundary we have the exact
Schwarzschild solution of mass $M$. The large choice of $L$
and the small choice of $d$ above work independently of
$\epsilon$.

\subsection{Setting the body in motion}

We choose a lapse that controls the energy flow even in the part
of the body under tension. Write the static spatial metric as
$B_0(y)^2\delta$ in isotropic coordinates, with lapse $N_0(y)$.
The coordinate change is given by
$\mathrm d\log|y|=\ud s/(s\sqrt F)$, fixed by the outer collar.
At zero, $F=1+O(s^2)$ is smooth and even, so the change extends
regularly to the centre. We now hold $\epsilon$ fixed. The
constants in the next estimates may depend on it.

Take
\[
 a=1-\sigma\chi(t/T_0),\qquad y=x/a,\qquad
 N=1+a\partial_a\log B_a,\qquad
 g=-N^2\ud t^2+B_a^2\delta .
\]
Here $B_a$ and $N$ are evaluated at $(a,y)$, and $\delta$
uses the $x$ coordinates. Take $0<\sigma<1$ small. In the lapse
formula $y$ is fixed. The subscript $a$ labels a family, and
$B_{a=1}=B_0$ for the undeformed seed. In the interior put
$B_a=B_0\exp((N_0-1)(a-1))$. In the outer collar put
\[
            B_a=(1+v_o(|y|)/a)^2 .
\]
The two definitions agree in value and first $a$ derivative
at one wherever the static seed has the prescribed collar form.
Interpolate their logarithms by a fixed radial cutoff in a
compact subinterval of this overlap. Thus the initial static
lapse is exactly $N_0$. Outside $|y|=L$ we have
$B_a=(1+M/(2|x|))^2$ and the Schwarzschild lapse in $x$.

Beyond the cutoff, deform $B(|y|^2/L^2)$ in $v_o$ to
$B(q(y)/L^2)$, introducing the change with a second smooth
cutoff strictly inside the collar, as in
Section~\ref{sec:charged}. Here $B$ without subscript is the
flat exponential function used there. The support becomes
$q(y)\le L^2$. For the proof of the energy conditions, the
interior away from the outer edge has positive density and
strict margins on a compact set. By smooth dependence these
persist for $\sigma,\eta$ small and $T_0$ large. On the remaining
collar the formulas of Section~\ref{sec:neutral-body} apply
with $\Phi=2v_o$ and the scaled quadratic form $q/L^2$.
The exterior potential in the division argument is now $M/|y|$,
which still gives zero in the quadratic numerator and in $H$.
Choose $\eta$ so small that the entire edge is beyond both cutoffs.
The normalized stress extends smoothly to the edge, with the
same strict inequalities. In using the edge velocity formula
one takes $\xi$ to be the unit normal and $l=y\cdot\xi$.
The calculation only uses homogeneity of degree two.
The density is positive throughout the open body.

\paragraph{The leading velocity in the interior.}
Before introducing the angular change, freeze $a$ and
use $r=|x|$, $B=B_a(x/a)$ temporarily. Write
\[
       s=rB,\qquad P=1+r B_r/B.
\]
At $a=1$, $P=\sqrt F$. It stays positive for small $\sigma$.
The lapse prescription and differentiation at fixed $x$ give
\[
 k=\frac{\partial_t B}{NB}
       =\frac{\dot a}{a}\left(1-\frac{P}{N}\right),
      \qquad K=-kh.
\]
Let $\rho_s,p_{r,s}$ denote the static density and radial pressure
for this frozen metric. Here $\mathrm ds/\mathrm dr=BP$, $F=P^2$ and
$\mathrm dF/\mathrm ds=2P_r/B$. The first two equations of
\eqref{eq:seed} give
\[
 4\pi(\rho_s+p_{r,s})
     =\frac{P N_r/N-P_r}{B s},\qquad
 j_{\hat r}=\frac{k_r}{4\pi B}
           =\frac{\dot a}{a}\frac{s}{N}(\rho_s+p_{r,s}),
\]
where $P_r$ in this display denotes differentiation in $r$.
This equality accounts for the gravitational redshift even
where the static lapse is very small.

The density and spatial stresses differ from their frozen
values by $O(\dot a^2+|\ddot a|)$, since the additional terms
are $3k^2$ and $-2k_t/N-3k^2$ in Einstein units.
The last identity for $j_{\hat r}$ gives the leading rest
velocity $\dot a\,s/(aN)$ in the orthonormal frame. Equivalently
the coordinate velocity is $\dot a\,y$ to first order.
More explicitly, write the physical velocity as $\dot a B Z/N$
and apply the eigenvector equation of
Section~\ref{sec:neutral-body}. At zero speed and acceleration
its derivative in the velocity variable, apart from the
positive scalar factors, is the static density times the identity
plus the static pressure matrix. This is positive definite
even in the region under tension. After division by the density
scale on the collar the same holds up to the edge.
Thus on the full solid we have $\dot x=\dot a Z$ with
\[
                 \|Z-y\|_{C^1_y}=O_\epsilon(\eta+\dot a^2+|\ddot a|).
\]
Here the implicit function theorem is applied after cancelling
the factor $\dot a$ in the equation, exactly as before. The
limiting formula gives tangency at the edge.

In $y$ coordinates the spatial metric is
$\widehat h=a^2 B_a^2\delta$. Its derivative along this motion is
\[
 (\partial_t+\mathcal L_V)\widehat h
   =\frac{\dot a}{a}
           \left(2N\widehat h+\mathcal L_{Z-y}\widehat h\right),
 \qquad V=\frac{\dot a}{a}(Z-y).
\]
For the fixed seed, $\min N>0$ on the compact solid.
The error can be made smaller than this positive margin.
As before, projection into the local rest frames adds a smooth
multiple of $\dot a^2$, with derivative $o(|\dot a|)$.
Both length elements therefore contract strictly. The unequal
axes and nonconstant boundary curvature follow from the
calculation at the end of Section~\ref{sec:neutral-body}, using
$\mathcal R(r)=r+M+M^2/(4r)$ at $r=aLl(\omega)$.
The static ends, positive lapse, uniform metric bounds for
each fixed seed and Schwarzschild exterior give completeness
and visibility by that same argument.

\subsection{The energy and the physical sizes}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:long-core}]
Denote the proper radial length of the initial round seed by
$D=\int_0^{s_b}F^{-1/2}\ud s$. Then $D\ge1/\epsilon$, although
$s_b$ and $M$ are bounded independently of $\epsilon$. In this
static case both integrated energies have the common value
$E_0=\int_0^{s_b}m'/\sqrt F\ud s$. Integration by parts gives
the spherical constraint identity of Guven and
\'O~Murchadha~\cite[eqs.~(6.2.2)--(6.2.3)]{guven},
\[
             2 E_0=D+\int_0^{s_b}\sqrt F\ud s
                            -2s_b\sqrt{F(s_b)}.
\]
In particular $E_0=D/2+O(1)$. Two points of the ball may be
joined first radially and then along a shorter great-circle
arc, at cost at most $D+\pi s_b$. Thus for small $\epsilon$
the diameter is strictly less than $4E_0$. To reach any central
geodesic plane, a point can move on its own sphere through
angle at most $\pi/2$. Every signed width is therefore at most
$\pi s_b$, uniformly in $\epsilon$.

Take the exterior cylinder of isotropic radius $2L$.
Its proper circumference $2\pi\mathcal R(2L)$ is bounded
independently of $\epsilon$. Given $c>0$, take $\epsilon$
so small that this circumference is less than $cE_0$ and all
the widths are less than $cE_0/\pi$, with strict margins.
The diameter comparison just proved holds as well.

Fix this seed. The energies are continuous in the parameters
$(a,\dot a,\ddot a,\eta)$ near $(1,0,0,0)$ by the normalized
stress estimates. The diameter comparison persists by comparing
metrics on a fixed ball, identifying the ellipsoids by linear
maps. For the widths, repeat the normal coordinate construction
of Section~\ref{sec:neutral-body}, using the radial distance
function of each frozen spherical metric in place of $\ell_a$.
For clarity, the central exponential map is nonsingular and
one-to-one throughout every fixed ball in the spherical seed.
In polar distance it has metric $\ud\ell^2+s(\ell)^2\gamma$
with $s(\ell)>0$ for $\ell>0$. Choose a radial coordinate ball
so large that reaching its boundary from the body costs more
than twice the maximum distance to the centre, and use still
larger disks and a still larger coordinate chart. At zero
angular perturbation the comparison map uses radial distance
$\ell_a(u)=\int_0^u aB_a(v)\ud v$, so is the identity in the isotropic
$y$ chart. Take disks of radius $\ell_a(J)$ and a chart up to
$\ell_a(2J)$ with $J>2L$ sufficiently large. The radial
adjustment fixes the boundary at $|y|=L$ and uses a cutoff
supported in $(L/2,2L)$. All these
choices are finite for the fixed $\epsilon$.
The same compact perturbation and radial adjustment now
identify the solid and central disks with fixed sets.
The metric in these coordinates has positive $a$ derivative
at $\eta=0$ since $\partial_a\widehat h=2N\widehat h/a$.
The derivative remains positive on this compact chart for
small $\eta$. Therefore all signed widths decrease strictly
and retain the stated upper bound.

Choose $\sigma$ small, then $\eta$ small and $T_0$ large enough
to enforce these estimates throughout the motion. There is
arbitrarily much static proper time on the indicated cylinder
during the middle third of the transition. A half-turn as in
Theorem~\ref{thm:turn} completes the proof.
\end{proof}

\paragraph{Requiring passage through the centre.}
For the seed the diameter lies between $D$ and $D+\pi s_b$,
so its ratio to $E_0$ tends to two. On the other hand,
\[
 D-2E_0=2s_b\sqrt{F(s_b)}-\int_0^{s_b}\sqrt F\ud s
       \ge s_b\big(2\sqrt{F(s_b)}-1\big)>0
\]
since $F\le1$ and $s_b$ is large compared with $M$.
Every path joining two boundary points through the centre
therefore has length at least $2D>4E_0$. With each seed fixed,
the strict inequality persists for both energies throughout
a sufficiently small motion, by uniform comparison of the
metrics on the fixed ball and continuity of the integrals.
A short path to a central disk can go along an angular direction.
It need never approach the centre. In the first neutral example
even the paths through the centre used in
Theorem~\ref{thm:neutral-body} meet the upper bound.
% File: umbilic
\subsection{Which observers measure the contraction?}\label{sec:umbilic}

There is an intrinsic way to recover the slices used above.
A spacelike hypersurface is totally umbilic if its second
fundamental form is a multiple of its metric at each point.
For a foliation this says that the normal observers have zero
shear. Their local expansion may vary from point to point.

\begin{proposition}\label{prop:umbilic}
In the neutral examples of Theorems~\ref{thm:neutral-body}
and~\ref{thm:long-core}, and in the charged example of
Theorem~\ref{thm:charge-motion}, the indicated slices are
exactly the smooth totally umbilic spacelike Cauchy hypersurfaces.
The static clock at infinity labels these slices up to a common
time translation.
\end{proposition}

For radial graphs in a static region see
Wolff~\cite[Corollary~3.3 and Remark~3.4]{wolff}.
The Schwarzschild asymptotics also follow from Malec and
\'O~Murchadha~\cite[eq.~(35)]{malec} with their $C=0$.
Here we must first establish radiality in the end and then
continue through a nonspherical region.

\begin{proof}
The slices have the stated property since the shift is zero
and the spatial metric is a multiple of the Euclidean metric
in fixed coordinates. For the converse, write $n$ for the
future unit normal of such a hypersurface and put
$\nabla_X n=\lambda X$ for tangent $X$. With curvature convention
$\mathsf R(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}$ we have
\[
  \mathsf R(X,Y)n=(X\lambda)Y-(Y\lambda)X,\qquad
                   2X\lambda=-\operatorname{Ric}(X,n).
\]
The second equation is the trace of the first. Subtracting
the Ricci terms in the curvature decomposition gives
$\mathsf W(X,Y)n=0$ for the Weyl tensor and tangent $X,Y$.

Use the static region at large areal radius $R$, where
$F=1-2M/R+Q^2/R^2$ with $M>0$ and $Q=0$ or $M$.
The hypersurface is a graph there since each static line is
inextendible and timelike. Use the orthonormal static frame
$e_0,e_1,e_2,e_3$ with $e_1$ radial. Rotate the angular frame
to write $n=Ae_0+B e_1+C e_2$. Taking $X=e_3$ and
$Y=C e_0+A e_2$ gives
\[
 0=g(\mathsf W(X,Y)n,X)
   =AC\left(\frac{F'}{2R}+\frac{1-F}{R^2}
                      -\frac{Q^2}{R^4}\right)
   =3AC\,\frac{MR-Q^2}{R^4}.
\]
Indeed the angular components
$g(\mathsf R(e_3,e_i)e_i,e_3)$ for $i=0,2$ are
$F'/(2R),(1-F)/R^2$, respectively, by differentiation of the
static metric. The mixed entries vanish and the Ricci tensor
has diagonal $(1,-1,1,1)Q^2/R^4$.
Hence $C=0$. Now $\operatorname{Ric}(X,n)=0$ for all tangent
$X$, so $\lambda$ is constant on the connected end.
The graph is $t_s=T(R)$ and its angular normal derivative
gives $\lambda=B\sqrt F/R$. Orthogonality to its radial
tangent yields
\[
          T'=\frac{\lambda R}{F\sqrt{F+\lambda^2 R^2}} .
\]

If $\lambda>0$, then $T'-1/F=O(R^{-2})$. With $r_*'=1/F$,
the retarded time $T-r_*$ is bounded below for $R\ge R_0$
large. Choose an outward timelike curve
$t_s=r_*+u_0-1/R$ with $u_0$ below that bound, and extend
it to the past at $R_0$ by the static line. It is inextendible
in both directions and misses the graph. For $\lambda<0$ use
the time reverse of this argument on the static end.
Thus $\lambda=0$ and the graph agrees with a static slice there.

Finally, two umbilic hypersurfaces agreeing on an open set
cannot separate in the interior. An intrinsic unit speed
geodesic with tangent $V$ satisfies the ambient system
\[
  \nabla_V V=\lambda n,\qquad \nabla_V n=\lambda V,\qquad
  V\lambda=-\tfrac12\operatorname{Ric}(V,n).
\]
Uniqueness for this system recovers a whole intrinsic normal
neighbourhood from the point, normal and value of $\lambda$.
The set of agreement of these three data is open and closed
along the hypersurface, since the comparison slice is closed
and smooth. The hypersurface is connected and covers every
spatial label once, being a graph over the inextendible
timelike coordinate lines. This proves equality.
\end{proof}

The centre also has a description on each slice. The antipodal
map on the round end extends to the isometry $x\mapsto-x$
by reflection symmetry. Its extension is unique since isometries
agreeing on an open set agree along all geodesics from it and
hence on the connected slice. Its only fixed point is the centre.
The collection of all central directions then needs no preferred
choice of axes. This prescription for measuring the body does
not require knowing whether any light ray escapes.
% File: gas
\section{A neutral body contracting in every direction}\label{sec:gas}

We now require a fixed matter law. We use uncharged collisionless
particles of unit rest mass, as in Section~\ref{sec:incoming}.
The new feature is a second, much larger length scale on which
the vacuum initial data change the ADM mass. The measuring slice
is close to a flat time level, even in the gas.

Use a central freely falling observer, with an orthonormal triad
transported along the observer. On each simultaneous slice let
$D_e$ be the image under the spatial exponential map at the centre
of a disk in the plane perpendicular to the unit vector $e$.
Take the disk large enough that its edge does not affect the
nearest points from the gas. Write $d_e$ for signed distance to
this disk, positive on the side of $e$. Our width is
\[
             W_e=\max_{x\in S}d_e(x)-\min_{x\in S}d_e(x),
\]
where $S$ is the closed spatial support. We shall work in a
single normal neighbourhood. The time slices near the gas come
from geodesics normal to the data, with equal proper time on
these geodesics. No freedom to corrugate the slices is used.

\begin{theorem}[Passage through the ADM threshold]\label{thm:gas}
There are smooth asymptotically flat Einstein--Vlasov data with
zero ADM momentum and positive ADM mass $M$, whose development
is causally geodesically complete in both directions. Every event
can reach a future null end with continuous nondegenerate
conformal metric. The spatial support starts as a solid with
three unequal axes. During a common interval all the widths $W_e$
decrease strictly. At the start every width exceeds $4M$.
On a later subinterval every width is less than $4M$.

On that subinterval a single fixed geodesic radius suffices to
enclose all the particles on every slice. The images of all
the great circles in the tangent space parametrization of the
enclosing sphere have length less than $4\pi M$.
A timelike ring of constant local rest lengths can complete a
half-turn there, with material allowed to slide along the loop.
For spherical gas data one can instead use an exactly round
sphere in a Schwarzschild collar and a hoop with two fixed material
poles. In both cases the proper circumference is less than $4\pi M$.

If the initial lower bound $W_e>4M$ is dropped, the ratio of
the circumference to $M$ can be made arbitrarily small.
\end{theorem}

The total ADM mass in this theorem is essential. There is an
initial Schwarzschild annulus enclosing the particles whose
mass parameter divided by $M$ tends to zero. This also explains
why the construction does not test the sufficiency of concentrating
the enclosed mass itself.

We give the vacuum construction first. It is a local form of
scalar curvature gluing, in the spirit of Corvino~\cite{corvino}.
We include the proof since both the size and the sign of the
mass change matter here.
% File: annulus
\subsection{Changing the ADM mass in a vacuum annulus}
\label{sec:vacuum-annulus}

Write $\delta$ for the Euclidean metric, $r=|x|$ and
$s_c=(1+c/(2r))^4\delta$ for the spatial Schwarzschild metric
of mass $c$ in isotropic coordinates. We shall use the vacuum
constraints with vanishing second fundamental form. The only
equation to solve is then $R(h)=0$.

\begin{theorem}\label{thm:vacuum-annulus}
For $(\varepsilon,b)$ near $(0,0)$ there is a smooth family of
scalar-flat metrics $h_{\varepsilon,b}$ on $r>1$ with
\[
 h_{\varepsilon,b}=s_b\quad(1<r\le 9/4),\qquad
 h_{\varepsilon,b}=s_{m(\varepsilon,b)}\quad(r\ge 11/4).
\]
The metrics are invariant under reflection in each coordinate plane.
We have $h_{0,b}=s_b$ and
\[
 m(0,b)=b,\qquad
 m(\varepsilon,0)=c_0\varepsilon^2+O(|\varepsilon|^3),
 \qquad c_0>0 .
\]
In particular, for small $b\ge0$ and small $|\varepsilon|$,
$m(\varepsilon,b)\ge (b+c_0\varepsilon^2)/2$.
On $1<r<4$, for each fixed $j$, the $C^j$ norm of
$h_{\varepsilon,b}-s_b$ is $O_j(|\varepsilon|)$ uniformly in $b$.
\end{theorem}

\begin{proof}
Put $A=\{9/4<r<11/4\}$. In the proof support in $\overline A$
always refers to functions on all of $\R^3$. Let $\eta(r)$ be a
smooth step from zero to one with transition compactly contained
in $A$. Set
\[
 s_{b,m}=\left(1+\frac{b+(m-b)\eta(r)}{2r}\right)^4\delta,
 \qquad
 L H=DR_\delta H=\partial_i\partial_j H_{ij}
                   -\Delta\operatorname{tr}_\delta H .
\]
Repeated indices are summed and $\Delta=\sum_i\partial_i^2$.
The derivative in the outer mass at $b=m=0$ gives
\[
 \ell=L\big((2\eta/r)\delta\big)=-4\Delta(\eta/r),\qquad
 \int_{\R^3}\ell\ud x=16\pi ,
\]
by the flux at infinity. Fix a smooth radial cutoff $\zeta$
supported in $3/2<r<7/2$ and equal to one near $\overline A$.
Write $\mu(f)=(16\pi)^{-1}\int_{\R^3}\zeta f\ud x$.

\paragraph{A right inverse with prescribed support.}
We construct a linear operator $Q$ bounded from $H^j(\R^3)$ to
$H^{j+2}(\R^3)$ for all nonnegative integers $j$, with symmetric
tensor values. If $f$ is invariant under the coordinate reflections
and supported in $\overline A$, so is $Qf$, and
\begin{equation}\label{eq:annulus-inverse}
                  LQf+\mu(f)\ell=f .
\end{equation}
We give the construction also on inputs without these restrictions
to justify smoothness at the two edges of the annulus.

First construct a vector-valued operator $B$ gaining one derivative,
preserving support in $\overline A$, with $\operatorname{div}Bv=v$
for inputs supported there with integral zero. As in
\cite[\S4.3]{costabel}, take a finite cover of $\overline A$ by
open sets $U_i$ and a partition of unity such that the patches
$A_i=A\cap U_i$ are star-shaped with respect to balls in $A_i$,
and smooth $\chi_i$ compactly supported in $U_i$ sum to one near
$\overline A$. Choose smooth bumps $\theta_i$ of integral one in
these balls. By \cite[(3.13), Theorem~3.2 and Corollary~3.4]{costabel},
the Bogovski\u{\i} operator $T_i$ associated with $\theta_i$ satisfies
\[
     \operatorname{div}T_i v=v-\theta_i\int v\ud x .
\]
It preserves support in $\overline{A_i}$ and is a pseudodifferential
operator of order $-1$. Here we identify a vector field with its
contraction into the Euclidean volume form.

Choose smooth fields $Y_i$ compactly supported in $A$ with
$\operatorname{div}Y_i=\theta_i-\theta_1$. Indeed the overlap graph
of the $A_i$ is connected. Along a chain from $i$ to $1$, insert
a bump of integral one in each overlap and apply the corresponding
$T_j$ to successive differences in a single patch. These outputs
have compact support in that patch by \cite[Corollary~3.3]{costabel}.
Thus we can take
\[
 B_0v=\zeta\sum_i T_i(\chi_i v)+
              \sum_i Y_i\int\chi_i v\ud x .
\]
For $v$ supported in $\overline A$ the divergence is
$v-\theta_1\int v\ud x$. Average the conjugates of $B_0$ under
the eight coordinate sign changes, with the natural actions on
functions and vector fields, to obtain an equivariant $B$.
The divergence identity for integral-zero inputs is unchanged.

Put $V=B(f-\mu(f)\ell)$, $W_{ij}=(B V_i)_j$ and
\[
          Qf=\tfrac12(W+W^{\mathsf T})
                     -\tfrac12(\operatorname{tr} W)\delta .
\]
For the inputs of \eqref{eq:annulus-inverse} the first application
of $B$ has integral-zero input. The vector field $V$ is odd under
$x\mapsto-x$, so each component also has integral zero.
Consequently $LQf=\partial_i\partial_j W_{ij}
=\operatorname{div}V=f-\mu(f)\ell$. Equivariance gives the
claimed reflection symmetries.

We record one further property. For $\tau_y v(x)=v(x-y)$,
$\tau_y B\tau_{-y}$ depends smoothly on $y$ in the operator norm
from $H^j$ to $H^{j+1}$. In fact, apart from smooth finite-rank
terms and input cutoffs, the preceding construction uses symbols
$p(x,\xi)$ of order $-1$ with compact $x$ support. Translation
replaces $x$ by $x-y$. To see norm continuity of all the derivatives,
take the Fourier transform in $x$. With
$\langle\xi\rangle=(1+|\xi|^2)^{1/2}$, the transformed symbol is
bounded by $C_N\langle k\rangle^{-N}\langle\xi\rangle^{-1}$ at
$(k,\xi)$, by integration by parts. The same holds for any fixed
number of $x$ derivatives. Since
$\langle k+\xi\rangle^{j+1}\le
C_j\langle k\rangle^{j+1}\langle\xi\rangle^{j+1}$, Young's inequality
with $N>j+4$ gives the asserted operator bound. Taylor's formula
in $x$ gives differentiability in this norm at every order.
The cutoffs and finite-rank terms have the same smooth dependence.
This proves the Sobolev bounds above and gives smooth dependence of
$\tau_y Q\tau_{-y}$ from $H^j$ to $H^{j+2}$.

\paragraph{Solving the nonlinear equation.}
Choose a nonzero smooth symmetric tensor $P$ compactly supported
in $A$, invariant under the reflections, with zero trace and
divergence. For instance, for a nonzero radial
$\varphi\in C^\infty_c(A)$ put
\[
 D_{ij}=\delta_{ij}\Delta-\partial_i\partial_j,\qquad
 P_{ij}=(D_{i1}D_{j1}-\tfrac12D_{ij}D_{11})\varphi .
\]
The identities $\partial_iD_{ij}=0$, $D^2=\Delta D$ and
$\operatorname{tr}D=2\Delta$ give the two vanishing conditions.
Also $P_{11}=\tfrac12(\partial_2^2+\partial_3^2)^2\varphi$ cannot
vanish identically, by integration against $\varphi$. In particular
$LP=0$.

For $f$ close to zero in $H^2(\R^3)$ define
\[
 \begin{split}
 h(f)&=s_{b,\mu(f)}+\varepsilon P+Qf,\\
 \Phi_{\varepsilon,b}(f)&=-\zeta
              \big(R(h(f))-LQf-\mu(f)\ell\big).
 \end{split}
\]
Only values of $h(f)$ near the support of $\zeta$ are needed in
the second line. One may smoothly cut off $s_{b,\mu(f)}-\delta$
away from that neighbourhood when defining $\Phi$. Since $H^2$
is an algebra in three dimensions and $Q$ gains two derivatives,
$\Phi$ is smooth with values in $H^2$. The metric is positive
definite for small parameters and small $f$. At
$(\varepsilon,b,f)=(0,0,0)$ both $\Phi$ and its derivative in
$f$ vanish. The implicit function theorem gives a unique small
solution $f_{\varepsilon,b}$ of $f=\Phi_{\varepsilon,b}(f)$.
The map is a contraction on a sufficiently small fixed ball.
Iteration from zero preserves reflection symmetry and support
in $\overline A$, since outside $\overline A$ the metric on the
support of $\zeta$ is Schwarzschild for such inputs.
Thus \eqref{eq:annulus-inverse} applies to the limit. The fixed
point equation gives $R(h(f_{\varepsilon,b}))=0$ on $\overline A$,
and elsewhere on $r>1$ the original formula for $h$ gives the
two Schwarzschild metrics directly.

To see smoothness without shrinking the parameter range at each
order, apply the same implicit function theorem on the full $H^2$
space to $\tau_y\Phi_{\varepsilon,b}\tau_{-y}$. This map is jointly
smooth in $(y,\varepsilon,b,f)$ by the translation property proved
above and smooth translation of the fixed coefficients. Its unique
small fixed point is $\tau_y f_{\varepsilon,b}$, since translation
is isometric. Differentiating in $y$ at zero gives all spatial
derivatives in $H^2$, smoothly dependent on $(\varepsilon,b)$.
Hence $h_{\varepsilon,b}=h(f_{\varepsilon,b})$ is smooth jointly
in the parameters and position. For $\varepsilon=0$, $f=b\ell$
solves the equation with $Qf=0$ and $\mu(f)=b$. This gives the
assertions at $\varepsilon=0$ and the uniform $C^j$ estimates.

\paragraph{The sign of the mass change.}
Write $m(\varepsilon,b)=\mu(f_{\varepsilon,b})$. At $b=0$ take
derivatives in $\varepsilon$ at zero, denoted by primes. Since
$LP=0$ the fixed point equation gives $f'=0$, so $m'=0$ and
$h'=P$. Differentiating scalar flatness twice gives
\[
        m''\ell+LQf''+D^2R_\delta(P,P)=0 .
\]
All terms are supported in $\overline A$, and $\int LQf''\ud x=0$.
For clarity, the integral of the last term is the second derivative
of $\int R(\delta+tP)\ud\mathrm{vol}_{\delta+tP}$ at zero, since
$R(\delta)=LP=0$. The first variation of this integral at $g$
in the compactly supported direction $P$ is
\[
 -\int\langle\operatorname{Ric}(g)-\tfrac12 R(g)g,P\rangle_g
                  \ud\mathrm{vol}_g .
\]
Indeed
$DR_g P=\nabla^i\nabla^j P_{ij}-\Delta_g\operatorname{tr}_gP
-\langle\operatorname{Ric}(g),P\rangle_g$
and the first two terms integrate to zero.
At $\delta$ the linearized Ricci tensor on a
trace-free divergence-free tensor is $-\Delta P/2$. Differentiating
the integral once more and integrating by parts now yields
\[
   16\pi m''=\tfrac12\int_{\R^3}|\nabla P|^2\ud x,\qquad
   c_0=\frac1{64\pi}\int_{\R^3}|\nabla P|^2\ud x>0 .
\]
Finally $\partial_bm(0,0)=1$, so $\partial_bm\ge1/2$ in a
neighbourhood of zero. Integration in $b$ proves the lower bound.
\end{proof}
% File: inner
\begin{corollary}\label{cor:annulus-inside}
Let $W$ be a nonnegative, nonzero smooth function on $\R^3$
supported in the closed unit ball and invariant under the coordinate
reflections. Put
\[
        U(y)=\frac{1}{4\pi}\int_{\R^3}\frac{W(z)}{|y-z|}\ud z .
\]
There are smooth metrics $H_\alpha$, depending smoothly on $\alpha$
near zero, equal to $(1+\alpha U)^4\delta$ on $r\le9/4$, scalar-flat
on $r>1$ and equal to $s_{\beta(\alpha)}$ on $r\ge11/4$, where
\[
 H_0=\delta,\qquad
 \beta(\alpha)=\frac{\alpha}{2\pi}\int_{\R^3} W\ud y+O(\alpha^2).
\]
The metrics have the same reflection symmetries as $W$ in the
coordinate planes.
\end{corollary}

\begin{proof}
In the preceding construction take $P=0$ and replace $s_{b,m}$
by
\[
    \left(1+(1-\eta)\alpha U+\frac{\eta m}{2r}\right)^4\delta .
\]
The derivative in the outer mass at the origin is unchanged and the
inner metric is scalar-flat on $r>1$, since $\Delta U=-W$.
Thus the same fixed point equation gives the asserted metric and
a smooth outer mass $\beta$. On all of $\R^3$ its scalar curvature
is $8\alpha W/(1+\alpha U)^5$. Differentiation at zero and the
divergence theorem give
\[
  8\int_{\R^3}W\ud y=\int_{\R^3} L H'_0\ud y=16\pi\beta'(0),
\]
where the last equality uses $H'_0=(2\beta'(0)/r)\delta$ in the
exterior.
\end{proof}
% File: development
\subsection{The initial data on two scales}\label{sec:scales}

Let $a$ be a small length, $y=x/a$ and
\[
 D=\operatorname{diag}(1,d_2,d_3),\quad
 1<d_2<d_3\le 11/10,\quad q(y)=y\cdot Dy,\qquad
 B(s)=
 \begin{cases} e^{-1/(1-s)},&s<1,\\0,&s\ge1 .\end{cases}
\]
Put $w=-B'$, $W(y)=w(q(y))$. For the spherical variant use $D=I$.
Let $\lambda=a^{40}$, $\alpha=\lambda a^2$, $\kappa=1/100$.
In the coordinates $x$ use the components $H_\alpha(x/a)$ of
Corollary~\ref{cor:annulus-inside}, so that the metric in $y$
coordinates is $a^2H_\alpha$. In particular it is $u^4\delta$ in
$x$ coordinates for $|y|\le9/4$, with $u=1+\alpha U(y)$, and
is $s_b$ for $|y|\ge 11/4$, where $b=a\beta(\alpha)$.
In the spherical variant the original Newton potential already
has a Schwarzschild exterior, so no change in the inner annulus
is necessary.

We write $h$ for the spatial metric. With $K=-\tfrac12\mathcal L_n h$
set
\[
  K=k h,\qquad k=-\lambda a\kappa B(q).
\]
The constraints give normal energy density and momentum covector
\[
 \rho=\frac{\lambda W}{2\pi u^5}+\frac{3k^2}{8\pi},
 \qquad J=-\frac{\ud k}{4\pi}.
\]
Indeed $\Delta_x u=-\lambda W$, $R(h)=-8u^{-5}\Delta_xu$
in the particle region, and $\operatorname{div}K-\ud\operatorname{tr}K
=-2\ud k$. Both sources vanish outside the ellipsoid.

The ratio of momentum to energy in the spatial orthonormal frame
$u^{-2}\partial_{x^i}$ is
\[
 V_a(y)=-\frac{\kappa u^3\nabla_y q}
 {2+(3/2)\lambda a^2\kappa^2 u^5 (1-q)^2B(q)} .
\]
This formula extends smoothly across $q=1$. It converges in every
fixed $C^j$ norm there and inside to $-\kappa Dy$. The normal
momentum points strictly inward off the centre. Take a smooth
radial probability density $\psi$ positive inside the velocity ball
of radius $\sigma=10^{-4}$ and zero outside. For orthonormal
momentum $p$, set $E=\sqrt{1+|p|^2}$ and
\[
                   F_0=\rho E^{-6}\psi(p/E-V_a).
\]
The velocity support stays a fixed distance from the speed of light.
Since $\ud^3(p/E)=E^{-5}\ud^3p$, integration of $F_0 E$ and $F_0p$
gives precisely $\rho$ and $\rho V_a$. Extending by zero gives
smooth compactly supported phase data. Every velocity in a collar
of the ellipsoid has strictly negative scalar product with its
outward normal.

Fix $s_0=1/5$. In $|x|>s_0$ replace the metric components by
$h_{\varepsilon,b/s_0}(x/s_0)$ from Theorem~\ref{thm:vacuum-annulus}.
They agree with $s_b$ on an overlap. The second form there is
zero and the vacuum constraints hold. The ADM momentum vanishes,
and the ADM mass is
\[
 M=s_0m(\varepsilon,b/s_0)
     =s_0c_0\varepsilon^2+O(\varepsilon^3+b).
\]
Given any fixed $\Lambda>0$ take
\[
               a=\frac{2s_0 c_0}{\Lambda}\varepsilon^2 .
\]
Then $2M/a\longrightarrow\Lambda$, whereas
$b/a=O(a^{42})$. We shall use $\Lambda=0.85$ for the passage
through the threshold. Only the vacuum annulus at a fixed
positive distance from the centre contributes to the leading
term of $M$.

\subsection{Global evolution and escape}\label{sec:escape}

We apply the small-data theorem of Fajman, Joudioux and
Smulevici~\cite[Theorem~1.1 and Remark~1.2]{fjs}. The use of
exact Schwarzschild data outside a fixed ball is important here.
The normalization $G_{\mu\nu}=8\pi
T_{\mu\nu}$ is accounted for by multiplying the distribution
by $8\pi$ in their equation. With the sign convention in their
constraint (2-6) use $-K$.

We specify the moment convention since it affects the constraints.
For a momentum covector with spatial part $p$ in an orthonormal
frame, its value on $n$ is $-E$ and the measure on the mass shell
is $\ud^3p/E$. Projecting (2-2) and (2-4) of~\cite{fjs} gives
$\int F_0 E\ud^3p$ and $\int F_0p_i\ud^3p$ in our normalization.
The two unnumbered integrals following (2-6) on p.~438 differ
from these projections by missing factors $E^2$ and $E$ in their
respective numerators. We use the projections of the stress
tensor, which is also the tensor in the reduced system on p.~439.
We explain how to enter the estimates for that system.

To check the hypotheses take $N=16$ and velocity weight index
$3$. Outside $|x|=11s_0/4$ use the Schwarzschild wave radius,
equal to $r+M^2/(4r)$ in terms of isotropic radius $r$. Interpolate
this coordinate change smoothly in a fixed vacuum annulus so it
is complete before wave radius one. The metric is thus exactly
Schwarzschild in the required coordinates outside the unit ball.
On this ball its difference from the Euclidean metric has derivatives
of order $j\le24$ bounded by
\[
          C_j\bigl(|\varepsilon|+\lambda a^{2-j}\bigr).
\]
For the middle Schwarzschild region this follows from
$b r^{-1-j}\le C_j\lambda a^{2-j}$ at $r\gtrsim a$. The other two
bounds follow from smooth dependence at fixed scale and on
rescaling the inner metric. Derivatives of $K$ cost at most
$C_j\lambda a^{1-j}$. Derivatives of $F_0$ through order $24$
cost at most $C_j\lambda a^{-j}$, also after changing to spatial
covariant momenta, since the rescaled frame is uniformly smooth.
These bounds and the common compact momentum support imply
smallness in both weighted $W^{j,1}$ norms of the theorem.
Take zero initial shift and a lapse $N_0$ equal to one near the
origin, joined smoothly to $\sqrt{(r-M)/(r+M)}$ in the exact
exterior before wave radius one. Set $\partial_t g_{ij}=-2N_0K_{ij}$
and solve the four harmonic identities for $\partial_tg_{0\mu}$.
This gives stationary Schwarzschild wave data outside radius one.
The constraints give zero initial normal derivative of the wave
gauge vector. Indeed the normal projections of the difference
between the Einstein and reduced equations contain just these
four derivatives, with invertible coefficient matrix, since the
gauge vector vanishes on the initial slice. The Bianchi identity
and Vlasov conservation then give a homogeneous wave equation
for that vector, as in~\cite[\S2C]{fjs}.

By local continuous dependence~\cite{cb,ring}, smallness through
order 24 and common compact momentum support give small data on
the first hyperboloid of~\cite[\S2L]{fjs}. Its part in $r<t-1$
has $2\le t\le5/2$, $r\le3/2$. This uses at most 17 derivatives
of the metric and 19 of the distribution on a bounded time
interval. The modified fields are initialized there as in
\cite[footnote~19 and Remark~7.12]{fjs}. Outside, the metric is
exactly Schwarzschild by finite propagation and its derivative
energies are $O(M^2)$. Thus the reduced estimates starting with
Proposition~3.1 of~\cite{fjs} apply. Smoothness persists on finite
intervals by local continuation and differentiation of the
equations, as in Section~\ref{sec:gas-evolution}. Reversing the second
form and the particle velocities gives the same bounds to the past.

We give the additional argument for access to an actual null end.
Use the wave coordinates of~\cite{fjs}, with initial time $t=2$,
$r=|x|$ and $g_{\rm S}$ the Schwarzschild metric of mass $M$.
We use two conclusions of the estimates. The metric is $g_{\rm S}$
for $r\ge t-1$ and is uniformly close to Minkowski, with
$|g-\eta|\le C(1+t)^{-1+\nu}$ for $t\ge2$.
On $\rho^2=t^2-r^2$, $r<t-1$, the energies (2-12)--(2-14)
of~\cite{fjs} give, for $|I|\le N$,
\[
 \left\|\frac{\rho}{t}\partial Z^I g\right\|_{L^2(\ud x)}
                  \le C\rho^\nu .
\]
Here $\partial$ denotes any coordinate derivative. The spatial
ones follow by writing $\partial_i$ as a derivative tangent to
the hyperboloid minus $(x_i/t)\partial_t$. The fields $Z$ are
translations, boosts and scaling. Rotations can be written as
commutators of boosts, counting two orders. Both exponents can
be taken below a fixed $\nu=1/32$ by decreasing the data.

For clarity, these estimates imply for $|I|\le5$ in the same
region, at large $t$,
\[
          |\partial Z^I g|\le C t^{-1/2}\rho^{-1+\nu}.
\]
Indeed the weighted $L^2$ estimate extends to the rest of the
hyperboloid for $\rho\ge2$. On that part
$r\ge(\rho^2-1)/2$ and $\partial Z^I g_{\rm S}=O(r^{-2})$.
On a spatial coordinate ball of radius $t/4$ about the point
on the hyperboloid, the time coordinate is comparable to $t$.
The derivatives tangent to the graph are the boosts divided by
the local time coordinate. Applying the rescaled $H^2$ Sobolev
inequality to $\partial Z^I g$ on this ball gives the claim,
since commuting a boost through a translation costs a translation.
Integrating radially at fixed $t$ from $r=t-1$ gives, for
$0\le t-r\le t^{1/8}$ and also on the corresponding outer band,
\[
 |Z^I(g-\eta)|\le C t^{-1+\nu}\sqrt{1+(t-r)_+}.
\]
On the outer part this is just the exact exterior bound.

Write $P=\sqrt{|\det g|}\,g^{-1}$ and $P_{\rm S}$ for its
Schwarzschild counterpart. In this band $D=P-P_{\rm S}$ has
zero coordinate divergence, since both charts are harmonic.
Put $L=\partial_t+\partial_r$ and $\ell=(-1,\omega)$,
$\omega=x/r$. At fixed $t,\omega$,
\[
 \partial_r(\ell_\mu D^{\mu\beta})
   =-L D^{0\beta}
     -\sum_i(\partial_i-\omega_i\partial_r)D^{i\beta}.
\]
The right side gains a power of $t^{-1}$ since $(t+r)L$ is the
sum of scaling and the radial boost and the tangential derivatives
are combinations of rotations divided by $r$. This holds also
with one additional time or angular derivative. Integrating from
the exact exterior over a distance at most $t^{1/8}$ gives
$\ell_\mu D^{\mu\beta}=O(t^{-2+\nu+3/16})$, also after those
derivatives. Linearization at $\eta$ has a trace term which vanishes
when contracted with $\ell$ and either $\ell$ or the dual of a
unit spatial tangent $E$ to $\Sph$. The quadratic errors are
$O(t^{-2+2\nu+1/8})$. Thus
\[
   (g-g_{\rm S})(L,L),\quad (g-g_{\rm S})(L,E)=O(r^{-3/2})
\]
with the same differentiated estimates.

Let $k$ be the positive root of
$g(k\partial_t+\partial_r,k\partial_t+\partial_r)=0$.
In Schwarzschild wave coordinates $k_{\rm S}=(r+M)/(r-M)$.
The derivative of the quadratic in $k$ stays bounded away from
zero. Hence $e=k-1-2M/r$ and its first time and angular derivatives
are $O(r^{-3/2})$ in the band. Globally $k$ is positive, bounded
away from zero and $|k-1|\le C(1+t)^{-1+\nu}$.
From any event in the future chart follow $T'=k(T,r,\omega)$
at fixed angle, taking a short timelike step first if $r=0$.
Then $T-r=O(r^\nu)$, so the curve eventually stays in the band
and $T-r-2M\log r$ has a finite limit $u$. Earlier events can
first reach the data slice.

To see the end directly, write $T=r+2M\log r+u+z$ and solve
\[
 z(r)=-\int_r^\infty
 e(s+2M\log s+u+z(s),s,\omega)\ud s .
\]
On each bounded interval of $u$ this is a contraction on
$\|z\|_\infty\le1$ for large lower radius. Its norm and Lipschitz
constant are $O(r^{-1/2})$ on the tail. Differentiating gives
$T_u=1+O(r^{-1/2})$, $T_\omega=O(r^{-1/2})$, by the same
integrable bounds. The charts agree by uniqueness and are
injective. Indeed curves at the same angle meeting at one radius
have identical future tails by uniqueness of the scalar equation,
and therefore the same limiting $u$. Put $\Omega=1/r$ and
$Y=k\partial_t+\partial_r$. The $\Omega$ vector is $-r^2Y$,
and $r g(Y,E)=o(1)$. Consequently $\Omega^2g$ has the continuous
nondegenerate limit $2\ud u\,\ud\Omega+\ud\omega^2$, with
$\Omega=0$ null and $u\in\R$. The curves above agree on their
tails with these coordinate curves. This proves access in the
sense of Section~\ref{sec:wave} without making any further
regularity assumption at infinity.

\paragraph{Affine length.}
For completeness we derive the affine conclusion from the same
estimates. Let $w$ be the future affine velocity of a causal
geodesic, $V=w/w^t=(1,v)$ and $\mathcal E=-g(\partial_t,w)$.
Then $\mathcal E$ is comparable to $w^t$. Differentiation along
the geodesic gives
\[
  \left|\frac{\ud\log\mathcal E}{\ud t}\right|
                \le C|(\partial_t g)(V,V)|.
\]
Set $q=t-r$. On a dyadic time interval $B\le t\le2B$,
$|v|\le1+C B^{-1+\nu}$, whence $q'\ge-C B^{-1+\nu}$
almost everywhere, with prime denoting differentiation in $t$.
For $q\le1$ the metric is stationary. For $q\ge t^{1/8}$ the
derivative estimate with $\rho^2\ge t q$ gives
$|\partial_tg|\le C B^{-1-1/16+9\nu/16}$.

In the remaining band $1<q<t^{1/8}$, decompose
$v-\omega=-q'\omega+v_\perp$. We have
$|v-\omega|^2\le2q'+C B^{-1+\nu}$. The improved estimates
on $(L,L)$ and $(L,E)$, now differentiated in $t$, give
\[
 |(\partial_t g)(V,V)|
 \le C\big[B^{-3/2}
       +B^{-1+\nu}\big((q')_++B^{-1+\nu}\big)\big].
\]
Indeed the linear radial error costs $|q'|$ and the remaining
quadratic error costs $|v-\omega|^2$. The integral of $(q')_+$
in this band is $O(B^{1/8}+B^\nu)$, by truncating $q$ to
$[0,(2B)^{1/8}]$ and bounding its negative variation first.
The resulting estimates for the variation of $\log\mathcal E$
are summable over dyadic intervals. Thus $w^t$ stays bounded.
A finite affine endpoint at bounded $t$ is excluded by the same
energy equation on compact time intervals, the speed bound and
ordinary continuation. This proves future causal completeness.
Time reversal gives past completeness.

% File: measurement
\subsection{Physical widths over a fixed interval after rescaling}
\label{sec:measurement}

In the inner region use Gaussian time $t_{\rm n}$ from the
data and set $\tau=t_{\rm n}/a$. In this subsection distances are
divided by $a$. We use the interval $0\le\tau\le30$. Reflections
in the three coordinate planes preserve the data, including
the momentum argument of the distribution. Their common fixed
point on the initial slice specifies the central normal geodesic.
The three orthogonal unit vectors along the initial axes are
parallel transported along it. This fixes the meaning of the
same direction on successive slices.

We give details about the two kinds of spatial coordinates needed
below. In the first, $y$ labels the normal geodesics by their
initial positions. In the second, $Y$ is spatial geodesic normal
position in the transported triad on the current slice. In either
chart the metric divided by $a^2$ in the scaled spacetime
coordinates converges in $C^4$ to the Minkowski metric on
$0\le\tau\le30$, $|Y|\le6$, and the change of spatial coordinates
converges to the identity in $C^4$.

Indeed the data in unscaled coordinates converge to flat data
with zero distribution in the local high Sobolev norms, uniformly
on a fixed ball around zero. For instance the bounds of
Section~\ref{sec:scales} also hold through order 24. Local
well-posedness and continuous dependence in wave coordinates
give convergence in $C^8$ on a common smaller spacetime box
\cite{cb,ring}. The change to normal geodesics on a smaller box
converges in $C^7$ to the identity by the geodesic equation.
The pulled-back metric therefore converges in $C^6$. Under the scaling by $a$ the box contains any
fixed compact set in $(\tau,y)$ for sufficiently small data.
The spatial exponential map in these scaled coordinates is
likewise close to its Euclidean value in $C^5$, so the metric
in spatial normal coordinates converges in $C^4$.
These estimates also follow directly by differentiating the
geodesic equations and applying Gronwall's inequality on the
fixed intervals. All choices of neighbourhood can be made
before choosing the small length $a$.

The local sections may be extended to Cauchy sections. In a
wave chart with initial time shifted to zero, write the local
sections as graphs and interpolate their heights to $a\tau$
on a fixed spatial annulus inside the common box. The graph
gradients tend to zero uniformly and the variation with respect
to $a\tau$ tends to one. The wave levels are Cauchy by the
uniform cone bounds and the full spatial coordinate range,
using the past development for the initial level. A bounded
spacelike graph with these slopes is crossed once by every
inextendible causal curve, since its time difference increases
strictly and has both signs. Each such slice agrees near infinity
with a static Schwarzschild section, so its ADM four-momentum
is still $(M,0)$. The particle trajectories through
the compact support stay in the local part throughout the interval
by the speed bound. Thus the closed support there is precisely
the projection of the compact phase support transported from the
initial slice.

Write $B_1$ for the closed unit ball. In either of the scaled
spatial charts denote the transported positions by
$X_\tau(y,w)$, $q(y)\le1$, $w\in B_1$, using initial orthonormal
velocity $V_a(y)+\sigma w$. The parameter set includes its whole
boundary by closure. The timelike geodesic equations and the
bounds just proved give convergence with two parameter derivatives,
also after one $\tau$ derivative, to
\begin{equation}\label{eq:free}
             X^0_\tau(y,w)=(I-\kappa\tau D)y+\sigma\tau w .
\end{equation}
One may first use the larger scaled box $|y|\le100$ to obtain
this estimate, then use \eqref{eq:free} to restrict to $|Y|<2$.
All derivatives of $X_\tau-X^0_\tau$ involving $w$ are
$o(1)\tau$ through order two, since they vanish at time zero.

For $|e|=1$ the support function of the limiting positions is
\[
 P_\tau(e)=\max_{y,w} e\cdot X^0_\tau(y,w)
     =\left(\sum_i\frac{(1-\kappa\tau d_i)^2}{d_i}e_i^2
       \right)^{1/2}+\sigma\tau ,
 \qquad d_1=1.
\]
All three factors $1-\kappa\tau d_i$ lie in $[0.67,1]$.
Differentiation therefore gives
\[
 \partial_\tau P_\tau(e)
 =-\kappa
 \frac{\sum_i(1-\kappa\tau d_i)e_i^2}
 {\big(\sum_i(1-\kappa\tau d_i)^2 e_i^2/d_i\big)^{1/2}}
 +\sigma\le -0.0066 .
\]
This bound applies to the partial time derivative of the
objective at every maximizing pair. At $\tau=0$ the choice of
$w$ is free and its contribution to that derivative is at most
$\sigma$.

In the actual metric let the central disks have scaled radius
four. On $|Y|\le2$ their signed distance functions converge in
$C^1$, including the time derivative, to $e\cdot Y$ uniformly
in $e$. To see this, exponentiate the oriented unit normals of
each disk. On the disk of radius three and for normal distances
of magnitude at most three the maps are close in $C^2$ to the
orthogonal product coordinates. They are injective there by the
derivative bound on the convex parameter set and cover $|Y|\le2$
by the inverse function theorem and compactness. A shortest
segment to the disk cannot end outside the subdisk of radius
three, by the strict Euclidean comparison between the perpendicular
foot and those points, uniform for $|Y|\le2$. Nor can a shorter
curve leave the coordinate ball of radius six. Interior minimizing
segments are perpendicular. These facts identify the inverse
normal parameter with signed distance.

It follows that the maxima of $d_e(X_\tau)$ decrease strictly,
uniformly in $e$. Indeed otherwise there would be a sequence of
smaller data and maximizing arguments where the partial time
derivative exceeds $-0.006$. A convergent subsequence would
contradict the preceding bound at a limiting maximizer. For a
maximum over a compact parameter space its upper right derivative
is at most the greatest partial derivative at its maximizers,
as follows by taking maximizers at the later time and passing to
a subsequence. The maxima are Lipschitz, so the bound integrates.
Apply the same argument to $-e$ to obtain strict decrease of
the widths. The argument also works for $e\cdot X_\tau$ in
each of the two charts.

In fact the occupied solids themselves are strictly nested in
either chart. Here it matters that a support function alone
would only measure their convex hulls. For a point outside the
image take a nearest image point $X_\tau(y,w)$ in the Euclidean
coordinate metric, and write $u$ for the unit vector towards
the exterior point. At $\tau>0$ the vectors
$(\partial_y X_\tau)^{\mathsf T}u$ and
$(\partial_w X_\tau)^{\mathsf T}u$ are supporting normals of the
two parameter sets, of magnitudes at least $1/2$ and
$\sigma\tau/2$ respectively. This follows by the first
variation of squared distance and \eqref{eq:free}. For the
ellipsoid, $q(y+\Delta y)\le q(y)=1$ gives
$2Dy\cdot\Delta y\le-|\Delta y|^2$. The analogous estimate for
$B_1$ is immediate. Thus the linear part of $u\cdot\Delta X_\tau$
is at most $-c(|\Delta y|^2+\tau|\Delta w|^2)$ with fixed $c>0$.
The Taylor remainder is $o(1)(|\Delta y|^2+\tau|\Delta w|^2)$
by the derivative bounds above. At $\tau=0$ omit the $w$ terms.
Hence there is a separating plane for each exterior point.
This proves convexity and the asserted nesting. The body remains
nonspherical in the spatial normal coordinates. For fixed unequal
$d_i$, the three limiting axial widths
$2[(1-\kappa\tau d_i)/\sqrt{d_i}+\sigma\tau]$ are uniformly
separated, and so are the actual widths. The initial boundary
also has nonconstant intrinsic curvature, by convergence to the
triaxial ellipsoid after rescaling.

In physical units the initial half-widths are at least
$(1/\sqrt{1.1}-o(1))a$. From $\tau=23$ to $\tau=30$ the whole
gas lies at distance at most
\[
        a\big(1-(\kappa-\sigma)23+o(1)\big)<0.78a
\]
from the observer, by \eqref{eq:free}. Every half-width is then
less than $0.78a$ since the central disk contains the centre.
For $\Lambda=0.85$ the value $2M=(0.85+o(1))a$ lies strictly
between these bounds. This proves the claimed passage through
$4M$ in every direction.
% File: material
\subsection{A turning material ring in a nearly flat region}
\label{sec:turn-visible}

A rotation of circles on a single section need not correspond to
timelike motion. The following construction gives a timelike turn
over an interval. Material points may slide along the circle. The
poles are fixed as spatial positions, and there is no requirement
that a given particle remain at a pole.

\begin{theorem}\label{thm:nearly-flat-turn}
Use time $s=t/R$ and spatial position $y=x/R$, with the metric
divided by $R^2$ in these coordinates. For any fixed $L>2\pi$,
suppose that the metric is smooth, $s$ increases to the future, and the metric is sufficiently close to Minkowski in $C^2$ near
\[
 X(s,\theta)=
 \big(s,\sin\theta\cos(s/2),\sin\theta\sin(s/2),\cos\theta\big),
 \qquad 0\le s\le 2\pi.
\]
Then the indicated circles admit smooth timelike material lines forming
a Born-rigid ring of proper circumference $LR$. They turn through
an angle $\pi$ about a diameter. The end positions agree as sets,
and the angular map of the closed surface obtained by matching
these positions has degree one modulo two.
\end{theorem}

\begin{proof}
Let $\gamma$ denote the induced metric after scaling. Its flat
limit is
\[
 \gamma_0=-N(\theta)^2\ud s^2+\ud\theta^2,\qquad
 N^2=1-\tfrac14\sin^2\theta .
\]
We seek a material coordinate $\phi$ on this cylinder, of period
$L$, with $\phi_\theta>0$ and
\begin{equation}\label{eq:ring-eikonal}
                \gamma^{-1}(\ud\phi,\ud\phi)=1 .
\end{equation}
Indeed, its level lines are then timelike. If $U$ is the future
unit tangent in the scaled metric, the equality
$\gamma+U^\flat\otimes U^\flat=\ud\phi\otimes\ud\phi$
holds on the world sheet. Thus in physical units the local rest
length is $R\ud\phi$ at every time.

For $\gamma_0$ take $\phi_0=\lambda s+\psi(\theta)$ with
\[
 \psi(0)=0,\qquad \psi'(\theta)=\sqrt{1+\lambda^2/N(\theta)^2}.
\]
There is a unique $\lambda>0$ such that $\psi(2\pi)=L$ by strict
monotonicity and the limits at zero and infinity.
For $\gamma$ close to $\gamma_0$, the equation for
$p=\phi_\theta$ and $\phi_s$ has a smooth branch
$\phi_s=F(s,\theta,p)$ near $p=\psi'(\theta)$, continuing
$F_0=N\sqrt{p^2-1}$. This follows from the implicit function
theorem since the derivative of the left hand side of
\eqref{eq:ring-eikonal} in $\phi_s$ at the flat solution is
$-2\lambda/N^2$. The branch is $C^2$ close to $F_0$ on a fixed
closed neighbourhood of the graph.

Solve the characteristic equations
\[
 \dot\theta=-F_p,\qquad \dot p=F_\theta,\qquad
 (\theta,p)|_{s=0}=(\xi,\psi'(\xi)).
\]
In the flat case $F_0(\theta,\psi'(\theta))=\lambda$, so the
graph of $\psi'$ is invariant. The map $\xi\mapsto\theta(s,\xi)$
is then the flow of a smooth vector field on a circle, with
derivative bounded below by a positive constant on the compact
time interval. Continuous dependence of the flow and its first
derivatives preserves both existence inside the chosen neighbourhood
and this positive lower bound, with a smaller constant if necessary.
The perturbed map is a degree-one diffeomorphism. Consequently the
characteristics give a smooth periodic $p(s,\theta)>0$ with
$p_s=\partial_\theta[F(s,\theta,p(s,\theta))]$. Put
\[
   \phi(s,\theta)=\psi(\theta)+
      \int_0^s F(\sigma,\theta,p(\sigma,\theta))\ud\sigma .
\]
Then $\phi_\theta=p$, and $\phi$ increases by $L$ when $\theta$
increases by $2\pi$. The material lines have $\ud\theta/\ud s=-F/p$.
The characteristics of the scalar equation need not be timelike
and do not describe the material motion. This proves the claimed
rigidity. The end identification is $\theta\mapsto-\theta$. Each direction off the
initial circle has exactly one regular preimage, as required.
\end{proof}
% File: application
\subsection{The time available for the turn}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:gas}]
Set $R=0.8a$. At each time from $23a$ to $30a$, map every
centred plane circle of radius $R$ in the observer's tangent
space to the geodesic sphere by the spatial exponential map.
The lengths are $2\pi R(1+o(1))$ uniformly in direction and time.
The images enclose the body in the sense that their union is
the whole boundary of the ball containing it. Any one turn about
a diameter already covers every angular direction when positions
are identified in the transported triad.

Apply Theorem~\ref{thm:nearly-flat-turn} to the metric in spatial
normal coordinates with $s=(t_{\rm n}-23a)/R$. Its duration
$2\pi R$ is less than $7a$. Taking $L=1.02\cdot2\pi$ gives proper
circumference
\[
                LR=2\pi(0.816a)<4\pi M .
\]
This construction imposes rigidity on the distances of adjacent
material points in their local rest frames. It does not impose
a closed curve simultaneous in all those rest frames. The images
of the tangent circles on a general section need not be orbits
of spatial isometries.

For the spherical gas the same argument for the widths works
with $D=I$. In this case the inner data are spherically symmetric
throughout a ball of fixed physical radius. Local uniqueness
and finite propagation preserve that symmetry for the scaled
region in question. Indeed the past domain needed for
$0\le\tau\le30$, $|Y|\le6$ is contained in the initial ball
of scaled radius 100, by the cone bound. Cartesian rotations
therefore act by isometries in this region. By the Jebsen--Birkhoff
theorem the vacuum outside the support there is locally
Schwarzschild. In fact if $r$ denotes area radius in the
two-dimensional radial metric, the angular and radial vacuum
equations give $r\Box r=1-|\nabla r|^2$ and
$\nabla^2r=(\Box r)g_{\rm rad}/2$. Thus
$r(1-|\nabla r|^2)/2$ is constant and the radial volume dual
of $\ud r$ is Killing. In the collar $|\nabla r|^2>0$ by
convergence to flat space, giving the static form there. To identify the mass at late
times, first move radially out in vacuum to scaled radius two,
then trace that cylinder back to the data. The estimate
\eqref{eq:free} keeps the whole path in vacuum, so the mass
is $b$ throughout.

Use the cylinder of fixed \emph{areal} radius $R$ on the
late interval. Areal radius divided by $a$ tends in $C^1$ to
$|Y|$ on every compact subannulus about $|Y|=0.8$ by smooth
convergence of the angular metric. Thus the cylinder is in
vacuum, the edge remains inside it, and proper time on a static
line there is $(1+o(1))\ud t_{\rm n}$.
The induced metric in static proper time is exactly
$-\ud s^2+R^2\ud\omega^2$. There is more than $\pi R$ of such
time. The turn of Theorem~\ref{thm:turn} works with two fixed
material poles and with no sliding. In this example one can
even take $R=2M$ to test equality, since $2M/a$ tends to
$0.85$ and $2b/a$ tends to zero.

Finally let $\Lambda$ be any large fixed constant instead of
$0.85$ and then decrease $\varepsilon$. The preceding turns
remain available, and in the triaxial case $LR/M$ tends to
$1.632\cdot2\pi/\Lambda$. The spherical ratio is smaller.
This proves the last assertion.
\end{proof}

The Schwarzschild mass measured in the spherical vacuum collar
is $b$. The same experiment therefore gives $2\pi R>4\pi b$.
Changing the outer data changes the answer to the ADM test
even though no signal from that annulus can yet reach the hoop.

\begin{corollary}\label{cor:same-near}
In Theorem~\ref{thm:gas} the entire spacetime region of the
experiment, including the particles and the turning ring,
also occurs isometrically in a second complete Einstein--Vlasov
development in which the same hoop is arbitrarily long relative
to the ADM mass. Every event in either development can signal
to future null infinity.
\end{corollary}

\begin{proof}
Keep $a$ and the inner data fixed and continue $s_b$ unchanged
to infinity from $|x|=11a/4$. The new mass is $b>0$. The
estimates of Section~\ref{sec:escape} hold with the outer
perturbation omitted, so give the same global conclusions.
The data including the distribution agree on $|x|<s_0$.
The domain of dependence of this ball contains the whole
experiment for small $a$, by the uniform speed bound and its
duration $30a$. Geometric uniqueness therefore identifies the
two experiments, including all their local clock readings.
The proper circumferences are of order $a$ and $b/a\to0$.
\end{proof}

\begin{corollary}[An assigned circumference]\label{cor:assigned}
Fix any $c>0$. In the construction of Theorem~\ref{thm:gas},
replace the width threshold $4M$ by $cM/\pi$ and the hoop bound
$4\pi M$ by $cM$. There are uncharged data for which all widths
pass from above the new threshold to below it. A circular ring of proper circumference
\emph{exactly} $cM$ can then turn about a fixed material diameter
in the spherical vacuum collar. Every particle lies inside the
sphere during the turn, and every event is visible. The same
conclusion holds for triaxial support with circles defined by
the spatial exponential map and with sliding along the loop.
\end{corollary}

\begin{proof}
Choose $\Lambda=3.4\pi/c$. Then $cM/(2\pi a)\to0.85$, so the
same strict inequalities on the widths apply. In the locally
spherical example take areal radius $cM/(2\pi)$. The estimate
on the available proper time is uniform for radii in a small
neighbourhood of $0.85a$ after division by $a$. In the triaxial
example take $L=1.02\cdot2\pi$ and geodesic radius $R=cM/L$.
Now $R/a\to0.85/1.02>0.78$ and $2\pi R<7a$. Thus the same
two constructions give the required turns.
\end{proof}

In particular changing the numerical coefficient alone cannot
give a sufficient condition of this kind with the total ADM mass.
The spherical symmetry in the first assertion is local. The far
vacuum data that supply most of the mass need not be spherically
symmetric.

% File: gas-shapes
\subsection{Enclosures of the gas with arbitrary topology}

\begin{corollary}\label{cor:gas-shapes}
For each $c>0$ the triaxial gas of Corollary~\ref{cor:assigned}
can be chosen so that each of the four infima in
Proposition~\ref{prop:sweeps} decreases continuously and strictly
through $cM$ exactly once on $0\le\tau\le30$. All are already
below $cM$ throughout the interval of the turn.
\end{corollary}

\begin{proof}
We need control of the whole slice since there is no a priori
bound on how far an enclosing surface might extend.
Take the Cauchy sections constructed in
Section~\ref{sec:measurement}. Use unscaled spatial coordinates
$x$ agreeing with the initial labels of the normal geodesics
near the centre and the spatial wave coordinates farther out.
To do this, on a fixed annulus within the Gaussian chart
interpolate the change of spatial coordinates with the identity
by a smooth cutoff, leaving the central ball unchanged.
The change tends to the identity in $C^2$ by the local
estimates there. The interpolated map is a diffeomorphism
by its uniform derivative bound and agreement with the
identity outside a compact set.

Write $h_\tau(x)$ for the metric in this identification.
Uniformly for $0\le\tau\le30$,
\[
 \sup_x \left(|h_\tau-\delta|+
          |\partial_\tau h_\tau|+
          |x|\,|\partial_x h_\tau|\right)=o(1).
\]
On a fixed ball this follows from local convergence on the
unscaled time interval and the smooth graph and coordinate
changes just described. The derivative in $\tau$ includes a
factor $a$. Outside a sufficiently large fixed ball the sections
are static Schwarzschild sections in wave coordinates, where
the bounds follow from $O(M/|x|)$ for the metric difference
and $O(M/|x|^2)$ for its derivatives.

Let $K_\tau$ be the occupied solid in these coordinates,
and $p_\tau(e)$ its Euclidean support function divided by $a$.
The estimates in Section~\ref{sec:measurement} in the first
spatial chart give convexity and, for each unit $e$,
\[
  0.6<p_\tau(e)<1.1,\qquad
             -1\le\partial_\tau p_\tau(e)\le-0.006
                  \quad\text{almost everywhere}.
\]
The uniform speed bound in \eqref{eq:free} makes the maxima
Lipschitz in time and gives the lower derivative bound.
Integrating the logarithmic derivatives for $0<d\le30-\tau$ gives
\[
 e^{-2d}K_\tau\ \subseteq\ K_{\tau+d}\
                    \subseteq\ e^{-0.004d} K_\tau .
\]
Thus a dilation of any enclosure at $\tau$ by $e^{-0.004d}$
is an enclosure at $\tau+d$. For the reverse comparison use
$e^{2d}$. These maps preserve the topology and carry the
admissible functions to admissible functions.

For $D_v(x)=e^{-bv}x$ the metric $D_v^* h_{\tau+v}$
has derivative equal to $-2b$ times itself plus an error
bounded relative to itself by $o(1)(1+|b|)$, by the uniform
estimate above. For $b=0.004$ all lengths therefore decrease
by a factor at most $e^{-0.002d}$. The inverse comparison
with $b=2$ costs at most $e^{3d}$. Each infimum $I$ in the
statement consequently satisfies
\[
           e^{-3d} I(\tau)\le I(\tau+d)
                              \le e^{-0.002d} I(\tau).
\]
The square root in the area measurement gives the same factors.

Initially the solid contains the Euclidean ball of radius
$0.94a$ by its supporting planes. Radial projection as in
Propositions~\ref{prop:all-shapes} and~\ref{prop:sweeps}
gives $I(0)\ge(1-o(1))2\pi(0.94a)$. At $\tau=23$ the
coordinate sphere of radius $0.8a$ encloses the particles,
so $I(23)\le(1+o(1))2\pi(0.8a)$ by comparison with the
round metric. Since $cM/(2\pi a)\to0.85$, the two bounds
prove the asserted crossings. There is no assertion that
the four times of equality coincide.
\end{proof}
% File: clocks
\section{Measuring the gas by freely falling clocks}\label{sec:clocks}

We now remove the outer vacuum perturbation altogether.
We keep the triaxial gas and its inward motion. The mass
measured at infinity is then also the mass parameter immediately
beyond the inner gluing annulus on the initial slice.
A change of the clocks used to measure the body makes a
considerable difference even in this one solution.

At an event on the central geodesic launch freely falling clocks
in all directions with a range of speeds. Mark the events at
which they show a common elapsed proper time $d$. For flat
spacetime and emission at the origin this gives
\[
 t=\sqrt{d^2+r^2},\qquad
 h=\frac{d^2}{d^2+r^2}\ud r^2+r^2\gamma .
\]
The spatial distance from the centre to radius $r$ is
$d\operatorname{arsinh}(r/d)$. Only the radial length element
is shortened. To repeat the measurement, launch a fresh set
of clocks at a later central time, using the same $d$. We
use this rule in a neighbourhood of the gas and continue the
sections to spatial infinity.

\begin{theorem}\label{thm:age}
For any $k>0$ there is a smooth, uncharged, isolated
Einstein--Vlasov gas with ADM mass $M>0$ and zero ADM momentum,
causally geodesically complete in both directions. Every event
can signal to future null infinity. The data are Schwarzschild
outside a ball of radius less than three times the longest
coordinate semiaxis of the gas. Along a sequence of examples
the ratio of the initial integrated normal energy of the gas
to $M$ tends to one.

For a fixed clock age in each example there is a family of
spacelike Cauchy sections on which the following assertions hold.
\begin{enumerate}
\item The support is solid with three distinct axial widths.
The widths measured by signed distances to central spatial
geodesic disks decrease strictly through $kM$ in every direction.
The same is true of the boundary-to-boundary lengths along all
spatial geodesics through the centre. Each measurement crosses
the threshold once.
\item The intrinsic diameter of the solid also decreases
strictly from above $kM$ to below $kM$. Every particle at the
edge moves inwards during the measurements.
\item The area circumference of every enclosing surface on
these sections is arbitrarily large compared with $M$,
uniformly in the section, as the data are made small.
\end{enumerate}
The clocks can be chosen with $d$ as in
\eqref{eq:age-set} below. No lower bound on $d/M$ independent
of the example is asserted.
\end{theorem}

Thus even for $k=4$ the lengths through the centre and the
lengths around the body give different answers. The comparison
is with the ADM mass in the rest frame throughout. The fast
clocks are test observers. They are not the particles of the gas.

\subsection{Data and choice of scale}

Use the second development of Corollary~\ref{cor:same-near}.
Equivalently, take the data of Section~\ref{sec:scales} with
$a$ small and independent, omit the replacement outside $s_0$
and keep the exact Schwarzschild exterior of the inner
construction. Keep $1<d_2<d_3\le1.1$ fixed. Then
\[
 M=b=a\mu,\qquad
 \mu=\frac{a^{42}}{2\pi}\int W\ud^3y+O(a^{84}).
\]
Since $\rho\ud V_h$ in the gas has leading term
$a^{43} W\ud^3y/(2\pi)$, its integral is $M(1+O(a^{42}))$.
There is no remote contribution of the kind used in
Theorem~\ref{thm:gas}. The completeness and escape conclusions
follow from Section~\ref{sec:escape}.

For the proof divide lengths and times by $a$. Denote the
scaled age by $\delta=d/a$ and write
\[
      \ell(r)=\delta\operatorname{arsinh}(r/\delta).
\]
Choose $\delta$ by
\begin{equation}\label{eq:age-set}
            2\ell(0.85)=k\mu .
\end{equation}
The left side increases strictly from zero to $1.7$ as
$\delta$ runs from zero to infinity, by integrating the
radial length element. In particular
\[
         \delta\sim\frac{k\mu}{2\log(1/\mu)} .
\]
Indeed $\operatorname{arsinh}(0.85/\delta)=\log(1/\delta)+O(1)$,
so taking logarithms in \eqref{eq:age-set} gives
$\log(1/\delta)\sim\log(1/\mu)$.

Let $s\in[1,25]$ be the scaled proper time of emission from
the central geodesic, measured from the initial data. At that
event take spacetime normal coordinates $(T,y)$ in the parallel
orthonormal frame. Let $r=|y|$. The clock events have coordinates
\begin{equation}\label{eq:age-graph}
                      T=\sqrt{\delta^2+r^2}.
\end{equation}
In fact the geodesic with initial tangent $(T,y)$ run for
parameter one has proper length $\delta$. Its terminal velocity
after normalization is the future unit normal of the section,
by the spacetime Gauss lemma. At $y=0$ the measuring event
is at central time $s+\delta$, so the same parallel triad
identifies directions at successive measurements.

On every fixed coordinate box needed below, the spacetime
normal charts converge with derivatives to the translated
flat charts. This follows from the local estimates of
Section~\ref{sec:measurement} and the geodesic equation, also
with derivatives in the initial point $s$. We use at most
four derivatives of the metric in these charts. The boxes
are fixed before $a$ is chosen. We shall need estimates
uniform as the graph in \eqref{eq:age-graph} approaches a
null cone. Mere coordinate convergence would not justify
a comparison of the induced distances on this graph.

\subsection{The spatial exponential map near a light cone}
\label{sec:clock-exp}

The distinction between two exponential maps is important.
The clocks define the slice by the spacetime exponential map.
The observer on that slice marks a central disk by its
\emph{spatial} exponential map. The two maps need not give
the same radial lines.

Write $\nu=o(1)$ for an upper bound on the $C^4$ difference
from Minkowski in the spacetime normal charts, including the
emission parameter. Constants in the estimates on a fixed
box are independent of $0<\delta<1$. Use $z=u\omega$ in the
tangent space at the centre of the slice, $|\omega|=1$.
Define $F_s(z)$ to be the $y$ coordinate reached by going
spatial distance $\ell(u)$ along the unit speed geodesic
starting in direction $\omega$ in the central orthonormal
frame.

\begin{lemma}\label{lem:age-map}
For $u\le 3$ the map $F_s$ is a diffeomorphism onto its
image and $F_s(z)=z+O(\nu u)$ with derivative $I+O(\nu)$.
On each closed subannulus away from zero the convergence also
holds with one $s$ derivative. If $h_s$ denotes the metric
in the $y$ coordinates of \eqref{eq:age-graph}, then
\[
 F_s^*h_s=\frac{\delta^2}{\delta^2+u^2}\ud u^2
                       +u^2(\gamma+B_s(u,\omega)),\qquad
 |B_s|+|u\partial_u B_s|+|\partial_s B_s|\le C\nu .
\]
\end{lemma}

\begin{proof}
Put $P=I-yy^{\mathsf T}/T^2$ and let $E$ be the spatial
block of the difference from the flat spacetime metric.
By the Gauss lemma the full difference annihilates $(T,y)$.
Subtracting $(y\cdot v)(T,y)/T^2$ from the graph tangent
$((y\cdot v)/T,v)$ gives $(0,Pv)$. Thus, exactly,
\[
 h_s=P+PEP,\qquad
 h_s^{-1}=A+\delta^{-2}yy^{\mathsf T},\qquad
 A=I-(I+EP)^{-1}E .
\]
Normal coordinates give zero difference and zero first
derivatives at the origin. Consequently, on $r\le4$,
\begin{equation}\label{eq:age-A}
 |\partial_y^j(A-I)|\le C\nu T^{2-j},\qquad 0\le j\le 2 ,
\end{equation}
also with one $s$ derivative. In fact each derivative of
$P$ costs at most $C/T$, and the same bounds on $E$ follow
by restricting its Taylor estimate to the graph.
The formula also proves positive definiteness since $0<P\le I$.

Let $p$ be the covector of a unit speed spatial geodesic
in this metric. Use parameter $q$ equal to length divided
by $\delta$, with a dot denoting a $q$ derivative.
Set $m=y\cdot p/\delta$. Hamilton's equations and unit speed give
\[
 \dot y=\delta Ap+my,\qquad
 \dot p=-mp-\tfrac{\delta}{2}\partial_y A(p,p),\qquad
 m^2+p^{\mathsf T}Ap=1 .
\]
Here the $i$th component of $\partial_y A(p,p)$ is
$p^{\mathsf T}(\partial_i A)p$. In particular
$\dot m=1-m^2-\tfrac12(y\cdot\partial_y A)(p,p)$.
Write $c=\cosh q$ and set
\[
 Z=y/(\delta c),\qquad b=cp,\qquad
 J=c^2(m-\tanh q).
\]
Then
\begin{equation}\label{eq:age-ode}
 \begin{aligned}
 \dot Z&=c^{-2}(JZ+Ab),\\
 \dot b&=-c^{-2}Jb-\frac{\delta}{2c}\partial_y A(b,b),\\
 \dot J&=-c^{-2}J^2-\tfrac12(y\cdot\partial_y A)(b,b).
 \end{aligned}
\end{equation}
The initial values are $0,\omega+O(\nu\delta^2),0$.
Here the covector uses the parallel orthonormal frame at the
measuring event. To see the indicated order, the connection in
normal coordinates on the central segment of length $\delta$
is $O(\nu\delta)$. The same applies after differentiation in $s$.

The flat solution is $(\tanh q\,\omega,\omega,0)$.
Uniform estimates are needed up to $q_*=\operatorname{arsinh}(3/\delta)$.
In a fixed small neighbourhood of this solution $|y|<4$
and $T\le C\delta c$. On this neighbourhood the difference
of the vector fields in \eqref{eq:age-ode} from the flat
ones, including first derivatives in $(Z,b,J)$, is bounded
by $C\nu\delta^2 c^2$, by \eqref{eq:age-A}. The same estimate
holds for the $s$ derivative and its first derivatives in
these variables. The first and second derivatives of the flat
field are bounded by $C c^{-2}$. Both
\[
        \int_0^{q_*} c^{-2}\ud q\le 1,\qquad
        \delta^2\int_0^{q_*} c^2\ud q\le C
\]
are uniform. Gronwall's inequality up to first exit gives
an $O(\nu)$ difference and excludes exit. The variational
equations give the same estimate with first angular or $s$
derivatives and with one derivative of each kind. For the
mixed derivative one can differentiate \eqref{eq:age-A} once
more in $y$, with bound $C\nu/T$ for the third derivative.
Every resulting spatial derivative of the coefficients in
$Z$ brings a factor $\delta c$. Near $q=0$ we have $T\ge\delta$,
and for $q\ge1$ the estimate just proved gives $T\ge c_1\delta c$
for some $c_1>0$. Thus the second derivatives of the perturbed
part along these solutions have the same integrable bound.

In the first equation the error in $\dot Z$ is now
$O(\nu c^{-2})$, also with the stated parameter derivatives.
Since $Z(0)=0$, its error is $O(\nu\tanh q)$. In
$F_s(u\omega)=\delta c Z$ we have $u=\delta\sinh q$,
so the radial derivative is $\tanh q\,Z+\dot Z$.
This proves the estimates for the map and its derivative,
including a radial derivative of the angular estimate.
The map is smooth at the origin by the spatial geodesic
equation and evenness of $\ell(u)/u$. The derivative estimate
on a convex ball gives injectivity. The spatial Gauss lemma
now gives the radial term and zero mixed terms exactly.
For the angular term insert $u^{-1}\partial_\omega F_s
=\partial_\omega\omega+O(\nu)$ in $h_s=P+PEP$.
Its component along $y$ in the unit radial frame is $O(\nu)$.
The estimates just proved also control $u\partial_u$ and
$\partial_s$ of this calculation, proving the lemma.
\end{proof}

\subsection{Continuation of the sections and distances to disks}

Keep \eqref{eq:age-graph} for $r\le4$. From four to five
multiply its radial derivative by a fixed smooth nonincreasing
cutoff from one to zero, then keep the resulting graph $T=G(r)$
constant out to eight. This change is spacelike.
Indeed, writing $H=\sqrt{\delta^2+r^2}$, we have
$|G/r-G'|\le C(1-G')$ on the transition. To see it, use
$0\le H-G\le(r-4)(1-\chi(r))$ where $\chi$ is the cutoff,
and $H/r-H'=\delta^2/(rH)$. Apply the spacetime Gauss lemma
by subtracting $(G,y)/r$ from the radial tangent. The metric
error on radial pairs is $O(\nu)(1-G')^2$, on mixed unit
radial and unit angular pairs $O(\nu)(1-G')$ and on angular
pairs $O(\nu)$. The induced metric is therefore bounded below by
\[
            (1-C\nu)\big((1-G'^2)\ud r^2+r^2\gamma\big).
\]
On the flat part of the graph use convergence of the normal
charts to join to a constant wave time section, by a smooth
cutoff between six and eight in scaled spatial coordinates.
Here and below the wave time is shifted to start at zero on
the data. The constant, in scaled time, is $s+G(5)$.
In the wave chart the graphs have time derivative $1+o(1)$
with respect to $s$ at fixed scaled spatial position. This
follows by differentiating the coordinate change, since
$|G'|\le1$ and the spatial part differs from the identity
by $o(1)$ in $C^1$. Thus the sections are disjoint.
They are Cauchy. Each is a bounded spacelike graph over a
Cauchy time level. An inextendible future timelike curve
passes from below it to above it and every crossing has the
same orientation. The same argument applies to causal curves.
The metric is complete on each section by its static end.

Take as central disks the images of $z\cdot e=0$, $|z|\le2$,
under $F_s$. Distances from $|z|\le 1.1$ to these disks may
be calculated entirely in $|z|\le2$. Here is a justification
that takes account of the small radial coefficient. Inside
$2\le u\le3$ project onto $u=2$ at fixed $\omega$.
Lemma~\ref{lem:age-map} makes the angular metric increasing
in $u$, so this projection is length nonincreasing. The
boundary at $u=3$ is a radial graph in $y$, since
$\omega\mapsto F_s(3\omega)/|F_s(3\omega)|$ is $C^1$ close to
the identity. Outside this boundary, out to $r=6$, continue
the projection using the inverse of this angular map at $y/r$.
The cost on the target is at most $(2+o(1))|\ud(y/r)|$,
while on the source it is at least
$(3-o(1))|\ud(y/r)|$ by the preceding estimate and
$h_s=P+PEP$. The maps agree along the join and together
do not increase lengths. A path going beyond six has already
crossed the annulus from five to six, at cost at least $1-o(1)$,
whereas a path to the origin costs $o(1)$. This proves the
assertion, also for distances between points in the smaller ball.

For later use put $p=z\cdot e$. In the rectified coordinates
the inverse metric differs from $I+\delta^{-2}zz^{\mathsf T}$
by an operator of norm at most $C\nu$. This follows from
Lemma~\ref{lem:age-map} since only the angular block differs.
Consequently
\[
           \delta\operatorname{arsinh}
              \left(\frac{p}{\delta\sqrt{1+C\nu}}\right)
\]
has differential of norm at most one. For a solid $K$ within
$|z|\le1.1$ denote by $P(e)$ its Euclidean support function
in these coordinates. If $K$ is centrally symmetric and contains
the centre in its interior, the width by signed distance satisfies
\begin{equation}\label{eq:age-width}
 2\ell\big(P(e)/\sqrt{1+C\nu}\big)
              \le W_e\le 2\ell\big(\max_{z\in K}|z|\big).
\end{equation}
The lower bound uses the differential estimate separately on
each side of the disk, and the upper bound uses radial paths.

A more precise upper bound replaces $\max|z|$ by
$P(e)/\sqrt{1-C\nu}$ when the comparison is made to the
hyperbolic plane as follows. In the unperturbed metric
$h_0=\ud\ell^2+u^2\gamma$, normal distance to $p=0$
is $\delta\operatorname{arsinh}(|p|/\delta)$.
Indeed for $p>0$ the negative gradient curve of this expression
has unit speed, decreases $u$, and reaches $p=0$.
The squared length of its velocity perpendicular to the
radial direction is bounded by $(1+p^2/\delta^2)^{-1}$.
Thus the extra length of this path in the true metric is at most
\[
 C\nu\int_0^{P(e)}(1+p^2/\delta^2)^{-3/2}\ud p
       \le C\nu\,\frac{P(e)}{\sqrt{1+P(e)^2/\delta^2}} .
\]
This is absorbed by the change of argument just stated,
enlarging $C$ if needed. In particular
$W_e=2\ell(P(e))+O(\nu\delta)$, uniformly in direction.

\subsection{The occupied region on the clock sections}

First work on the levels of spacetime normal time $T$ at
emission time $s$. For $0\le T\le 3$ the particle positions
as functions of the initial phase labels $(Y,w)$ converge to
\[
          (I-\kappa(s+T)D)Y+\sigma(s+T)w,
       \qquad Y^{\mathsf T}DY\le1,\quad |w|\le1 .
\]
This follows from \eqref{eq:free} and the normal coordinate
changes. The particle velocities stay uniformly timelike so
the change of time along each path is regular. Here $s+T\ge1$.
We may use three derivatives in these estimates by the same
local convergence. The phase support is compact and we
include its boundary by closure.

In the limit the support function is $P_{s+T}$ of
Section~\ref{sec:measurement}. It is the support function
of the sum of an ellipsoid and a ball. Its maximizers in
the two initial variables are unique, on the two boundaries,
with strictly negative definite constrained Hessian, uniformly
in direction and time. In the perturbed problem the maximizers
still lie on both boundaries since the two partial gradients
are nonzero. They converge to those in the limiting problem
by compactness. The implicit function theorem gives uniqueness
and $C^2$ convergence of their images as functions of the normal,
$s$ and $T$. The separating plane proof in
Section~\ref{sec:measurement} applies verbatim, with both
linear terms uniformly coercive since $s+T\ge1$. Thus there
are no holes in the image. The Gauss parametrization of the
limiting boundary is regular with positive principal curvatures.
We therefore have $C^2$ convergence also for the radial boundary
functions $R_s(T,\omega)$.

At limiting time $\tau=s+T$ the body contains the ball of
radius $0.6$ and lies in the unit ball. Write $R^0(\tau,\omega)$
for its radial function. If $e$ is the outward unit normal at
$R^0\omega$, then
\[
  (e\cdot\omega)\partial_\tau R^0=\partial_\tau P_\tau(e)
                        \le-0.0066,\qquad e\cdot\omega\ge0.6 .
\]
Both partial derivatives $\partial_s R_s$ and $\partial_T R_s$
are consequently bounded above by a strictly negative constant
and bounded below uniformly. Intersecting with the clock section
amounts to solving
\[
         r=R_s(\sqrt{\delta^2+r^2},\omega).
\]
There is a unique solution, smooth and uniformly bounded in
$C^2$, between $0.6$ and $1.1$ for small data. The strict inner
bound follows also from
$(1-28\kappa\,1.1)/\sqrt{1.1}>0.6$.
Its $s$ derivative is $\partial_s R_s/
(1-\partial_T R_s\,r/T)$, still uniformly negative.
Every phase label crosses in this chart, since the particle
positions stay inside $r<1.1$ on $0\le T\le3$ and the graph is
spacelike. At each edge event any particle realizing the supporting
point has inward normal velocity by differentiation at the
maximizer. Its radial velocity is also negative. Indeed the
limiting radial derivative in the particle trajectory has
numerator
\[
 -\kappa ((I-\kappa\tau D)Y)\cdot DY
       +\sigma w\cdot (I-2\kappa\tau D)Y+\sigma^2\tau<0
\]
for $Y^{\mathsf T}DY=1$, since $1-28\kappa\,1.1>0.69$,
$|Y|\le1$ and $\sigma=10^{-4}$. The strict signs persist.

Use now $z$ from Lemma~\ref{lem:age-map}. The boundary is still
a radial graph by $C^1$ closeness on the annulus. Its radial
derivative in $s$ is strictly negative with a uniform margin.
For the occupied region $K_s$ in $z$ coordinates we obtain
fixed constants $0<b_0<b_1$ such that
\begin{equation}\label{eq:age-nest}
 e^{-b_1 h} K_s\subseteq K_{s+h}\subseteq e^{-b_0 h}K_s
                   \qquad(1\le s<s+h\le25).
\end{equation}
The $z$ chart respects coordinate reflections by the isometries
of the data and uniqueness of the evolution. At $s=1$ the
solid contains the ball of radius $0.90$, since
$(1-4\kappa\,1.1)/\sqrt{1.1}>0.91$.
At $s=25$ it lies in the ball of radius $0.78$, since
$1-25(\kappa-\sigma)<0.76$.

\paragraph{Intrinsic and ambient distances.}
The solid is geodesically convex for the distances just
considered. To check this in the original $y$ coordinates write
the boundary as $r=B(\omega)$ and put $f=r-B(\omega)$.
Between any two points in the solid there is an ambient
minimizer staying within $|z|\le2$, by completeness and the
projection argument above. If it leaves the body, $f$ has a
positive maximum on this geodesic in $0.6\le r\le 2.1$.
With primes now denoting unit arclength derivatives and $p$
the covector of this geodesic, the Hamilton equations give
\[
 y''=\frac{y}{\delta^2}
       \big(1-\tfrac12(y\cdot\partial_y A)(p,p)\big)
      +(\partial_{y'}A)p-\tfrac12 A\partial_y A(p,p).
\]
Here $|p|\le2$. At the maximum $(f\circ y)'=0$ implies
$|y'|\le C$, since $y'=Ap+(y\cdot p)y/\delta^2$ and
$\mathrm{d} f_y(y)=r$ when applied to the radial vector $y$.
The $C^2$ bound on $B$ gives
\[
             (f\circ y)''=\frac{r}{\delta^2}(1+O(\nu))+O(1)>0,
\]
a contradiction. Hence ambient and intrinsic distances
between points of the solid agree.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:age}]
Use the dilations $z\mapsto e^{-bv}z$ between sections $s$ and
$s+v$. For either $b=b_0$ or $b=b_1$ the logarithmic derivative
of the radial metric coefficient after pullback is
\[
                -\frac{2b\delta^2}{\delta^2+e^{-2bv}u^2}<0 .
\]
The angular part has logarithmic rate $-2b+O((1+b)\nu)$
on every nonzero angular vector, by Lemma~\ref{lem:age-map}.
There are no cross terms. For small $a$ the comparisons are
strict, uniformly on $u\le2$ for the fixed example.
A dilation with $b=b_0$ carries the earlier solid onto
a set containing the later one. It preserves the two sides
of every central disk and sends the disk into itself.
Thus by \eqref{eq:age-nest} the supremum of distances on
each side of each disk decreases strictly. For the diameter
apply the same length comparison to a minimizing path between
preimages, using equality of ambient and intrinsic distances.
The widths and diameter are continuous by smooth variation
of the metric on the fixed compact ball and Hausdorff
continuity of the solids. The lengths along the central
geodesics are twice $\ell$ of the radial boundary in $z$,
so decrease strictly as well.

At $s=1$ the lower bound in \eqref{eq:age-width} exceeds
$2\ell(0.85)$, and the same lower bound holds for the
diameter by using opposite points and the signed test function.
At $s=25$ paths through zero give the upper bound $2\ell(0.78)$
for all three measurements. This proves the crossings.
For distinct axial widths, the limiting axial support values
are the positive roots $u_i$ of
\[
 u_i=\frac{1-\kappa(s+u_i)d_i}{\sqrt{d_i}}+\sigma(s+u_i).
\]
Indeed at radius $r$ the limiting $i$th component is bounded
by the right side evaluated at $r$, which decreases in $r$.
Equality is achieved on the axis. The three roots are separated
uniformly since the right side decreases strictly with $d_i$.
The support values in $z$ converge to these roots. By the
refined width estimate, the difference between the $i$th and
$j$th widths divided by $2\delta$ tends to $\log(u_i/u_j)$,
uniformly in $s$.

For the last assertion the section admits an angular map
onto the unit sphere outside the body with uniformly bounded
length distortion from above. In $y$ use $y/r$ up to $r=5$.
The angular metric bounds above and the lower radius of the
body give the claim. In the region between five and eight
interpolate the spatial coordinates to the scaled wave
coordinates, normalizing the resulting position vector to
length one. The maps are $C^1$ close there and the metric is
uniformly positive. Farther out use radial projection in the
wave coordinates with the same bound, by the uniform small-data
estimates. This map has degree one on every oriented outer
enclosing surface by comparison with a large sphere.
It follows that in physical units the area is at least $c a^2$
with $c>0$ independent of $a,s$. Since $M/a\to0$, this
proves the theorem.
\end{proof}

The same angular map gives a lower bound of order $a$ for
twice the intrinsic diameter of the enclosing surface, for
the marked circumferences and for the sweeps in
Proposition~\ref{prop:sweeps}. In particular the short lengths
through the centre do not imply a short enclosing hoop.
% File: price
\subsection{How much curvature does the clock measurement require?}
\label{sec:price}

The clock rule is fixed during the experiment. Its cost is a
large second fundamental form. There is a sharp estimate of
this cost even if we allow a different choice of clocks.
Use operator norm for the shape operator of a spacelike slice.

\begin{proposition}\label{prop:clock-price}
Consider the gas of Theorem~\ref{thm:age} and the same small
parameter $a$. Suppose a smooth spacelike Cauchy slice is
orthogonal to the central world line at a scaled time in
$[1,26]$. If a path on the slice from the centre to the
edge of the support has length at most $kM/2$, the maximum
$K$ of the norm of the shape operator along the path satisfies
\[
             \liminf_{a\downarrow0}
                  \frac{kM K}{2\log(a/M)}\ge1 .
\]
This holds for any choice of such slices and paths along the
sequence. The clock sections at the end of Theorem~\ref{thm:age}
attain the limiting constant one in every direction.
\end{proposition}

\begin{proof}
First work in flat space. Let $\xi$ be the rapidity of the
future unit normal along a path parametrized by spatial
arclength $l$, relative to the initial normal. The normal is
a curve in the unit hyperboloid with speed at most $K$.
Thus $\xi(l)\le Kl$. A unit spacelike tangent perpendicular
to this normal has Euclidean spatial speed at most
$\cosh\xi(l)$ in the initial frame. The Euclidean displacement
in length $L$ is therefore at most
\begin{equation}\label{eq:tilt-flat}
                   \int_0^L\cosh(Kl)\ud l
                         =\frac{\sinh(KL)}{K}
\end{equation}
with value $L$ for $K=0$. Equality is achieved by a meridian
of a proper-time hyperboloid of age $1/K$.

Return to scaled coordinates for the gas. Use the Gaussian
chart of Section~\ref{sec:measurement}. The support contains
the ball of radius $0.6$ for $0\le\tau\le30$. Stop the path
when its accumulated Euclidean spatial length is $1/4$.
It must reach this length before the edge since spacelikeness
bounds $|\ud\tau|$ by twice the Euclidean spatial length
element in this box. The first segment stays in the chart.
Parallel transport the initial orthonormal frame along it.
The transported frame differs uniformly from the coordinate
frame by $o(1)$, by the connection bound and this fixed bound
on total coordinate variation. The normal components in the
transported frame again trace a curve in the unit hyperboloid,
of speed at most $a K$ in scaled arclength. The bound applies
also to rectifiable paths by arclength parametrization and
integration of the almost everywhere derivative. The Euclidean
spatial speed in the chart is at most $(1+o(1))\cosh(a K l)$
since the time component in the parallel frame is bounded
by the spatial norm. Consequently, with $L_*=k\mu/2$,
\[
          1/4\le(1+o(1))L_* \exp(a K L_*).
\]
Taking logarithms proves the lower bound.

In the spacetime normal chart of \eqref{eq:age-graph} write
$X=(T,y)$. The normal is $X/\delta$. On a tangent vector $V$
of unit spatial length the second form, up to convention of
sign, is
\[
 \frac1\delta\left(1+\tfrac12 X^\alpha
                     (\partial_\alpha g)(V,V)\right).
\]
This follows by taking half the Lie derivative in the radial
field divided by the constant $\delta$. Differentiating the
Gauss identity along the ray shows that
$X^\alpha\partial_\alpha g$ also annihilates $X$.
It is $O(\nu T^2)$ in coordinate norm. Subtracting a multiple
of $X$ from $V$ as in Lemma~\ref{lem:age-map} leaves a spatial
vector $Pv$ of bounded Euclidean norm since $P^2\le P$.
Thus the physical norm is $(1+o(1))/(a\delta)$ throughout
the measured solid. At $s=25$ every spatial radius in the
body has length below $kM/2$ from the centre to the boundary.
Equation~\eqref{eq:age-set} gives the claimed sharpness.
\end{proof}
% File: core
\section{An isolated collisionless gas in a strong field}
\label{sec:isolated-gas}

In this example even the central body consists entirely of
uncharged Vlasov particles of unit rest mass. We use the
integrated energy $E_n$ on polar slices of constant Schwarzschild
time, with the time coordinate normalized at infinity. The mass
parameter of the vacuum exterior is the ADM mass of the gas.
There are no additional vacuum data at large distances.

\begin{theorem}\label{thm:isolated-gas}
There is a smooth asymptotically flat Einstein--Vlasov spacetime,
causally geodesically complete in both directions, with compact
particle support on each polar slice. Every event can signal to
future null infinity. During an interval of strict decrease of
the outer radius, each of the four infima in
Proposition~\ref{prop:sweeps} decreases through $4\pi E_n$
exactly once. Later in the same interval, a circular hoop of
constant proper circumference less than $4\pi E_n$ makes a
timelike rigid half-turn about a diameter, with two fixed material
poles and all the particles inside.

The particle number density can have three distinct principal
axes. The stress tensor and metric are spherically symmetric.
The spatial support consists of a static central ball and a separate
moving spherical layer. The infima remain above $4\pi M_{\rm ADM}$.
\end{theorem}

The construction needs a static body of mass one and integrated
energy strictly greater than $3/2$. This particular inequality
leaves room for a second population of particles to turn
\emph{outside} the Schwarzschild photon sphere and still pass
inside $r=2E_n$. A single thin shell approaching the Buchdahl
limit would give only $3/2$ in the limit. We use two shells.

\subsection{Two concentrations of static Vlasov matter}

In polar coordinates write
\[
 g=-e^{2\mu}\ud t^2+e^{2\lambda}\ud r^2+r^2\ud\Omega^2,
 \qquad e^{-2\lambda}=1-2m/r .
\]
Let $v$ be the spatial momentum in a local orthonormal frame,
$w$ its radial component, $L=r^2(|v|^2-w^2)$ and
$P=\sqrt{1+|v|^2}$. The density, radial pressure and radial
momentum density are
\[
 (\rho,p,j)=\int_{\R^3} (P,w^2/P,w) f\ud v .
\]
The radial field equations and the integrated energy are
\begin{equation}\label{eq:isolated-radial}
 m_r=4\pi r^2\rho,\qquad
 \mu_r=\frac{m/r^2+4\pi r p}{1-2m/r},\qquad
 E_n=\int_0^\infty e^\lambda m_r\ud r .
\end{equation}
In the static problem the particle energy $E=e^\mu P$ and
$L$ are conserved. We first specify $\mu(0)$ and normalize
time at infinity afterwards, rescaling the energy argument in
the distribution accordingly.

\begin{lemma}\label{lem:gas-shell}
In a static vacuum interval beyond a regular interior of mass
$m_0$, fix $R$ with $x=\sqrt{1-2m_0/R}>0$. Choose $0<z<1$
so that $(1+2z)x^2>1$. One can add smooth static Vlasov shells
supported arbitrarily close to $R$ on its outer side, again
with vacuum beyond them. In the limit the new mass $m_1$
and the increase of $E_n$ satisfy
\[
 y=\sqrt{1-2m_1/R}=\frac{1}{(1+2z)x},
 \qquad \Delta E_n=R(x-y).
\]
\end{lemma}

\begin{proof}
We give the thin shell limit with a prescribed inner mass.
The cutoff ansatz is that of Andr\'easson~\cite{static}.
Put $L_0=R^2z/(1-z)$ and
$E_0=e^{\mu(R)}\sqrt{1+L_0/R^2}$. In a neighbourhood of $R$
add the distribution
\[
        A(E_0-E)_+^3(L-L_0)_+^3 ,
 \qquad \gamma=\log E_0-\mu-\tfrac12\log(1+L_0/r^2).
\]
Particles are possible only for $\gamma>0$. At $R$ we have
$\gamma=0$ and $\gamma'=z/R-m_0/(R^2x^2)>0$.
Hence we may cut the ansatz off on the inner side in an open
interval of strict negativity. We will obtain such an interval
also on the outer side. A spatial cutoff varying only where the
ansatz vanishes identically preserves the Vlasov equation.

With $q=15/2$ the moments near the onset have the form
\[
 \rho=A\gamma_+^q c(r,\gamma),\qquad
 p=A\gamma_+^{q+1} d(r,\gamma),\qquad
 c(R,0)>0,\qquad d(R,0)=c(R,0)/(q+1).
\]
Indeed $\ud v=\pi r^{-2}\ud w\ud L$ after angular integration.
With $H=(1+L_0/r^2)(e^{2\gamma}-1)$, substitute
$w=\sqrt H\,u$ and $L-L_0=r^2H b$. The domain is
$b\ge0$, $u^2+b\le1$, and $E_0-E$ is $H(1-u^2-b)$
times a smooth positive factor. This gives smooth coefficients
on the positive side up to zero. At fixed $r$, integration by
parts in $w$ gives $\partial_\gamma p=\rho+p$, which proves
the relation between the coefficients.

Let $h=A^{-1/(q+1)}$, $r=R+hs$, $\gamma=hY$ and
$c_0=4\pi R^2 c(R,0)$. On compact sets with $2m<R$ the
rescaled equations converge locally uniformly, with locally
uniform Lipschitz bounds, to
\[
 \frac{\ud m}{\ud s}=c_0 Y_+^q,\qquad
 \frac{\ud Y}{\ud s}=\frac zR-
     \frac{m/R^2+U/R}{1-2m/R},\qquad
 U=\frac{c_0}{q+1}Y_+^{q+1}.
\]
The initial values are $m_0,0$. While $Y>0$ we have
$\ud U/\ud m=\ud Y/\ud s$. In terms of
$X=\sqrt{1-2m/R}$ this gives
\[
 \frac{\ud U}{\ud X}-\frac UX
       =-(z+\tfrac12)X+\frac{1}{2X},\qquad
 U=(x-X)\left((z+\tfrac12)X-\frac{1}{2x}\right).
\]
The two roots are simple, with $0<y<x$. The solution reaches
the second root in finite $s$, since the integral for the
elapsed time is a constant times
$\int_{m_0}^{m_1} U^{-q/(q+1)}\ud m$. There $\ud Y/\ud s<0$
and $Y$ continues to negative values. Continuous dependence
gives a vacuum interval for each sufficiently large finite $A$
and convergence of the mass after the shell to $m_1$. Cut the
ansatz off within that interval and continue by vacuum.
Throughout the shell $r\to R$ uniformly, so the limiting
energy increment is
\[
          \int_{m_0}^{m_1}(1-2m/R)^{-1/2}\ud m=R(x-y).
\]

Finally, at each fixed $A$ replace $u_+^3$ in both factors
by $u^3e^{-\epsilon/u}$ for $u>0$ and zero otherwise.
These functions converge in $C^1$ on bounded sets. The energy
cutoff bounds all momenta on the fixed compact radial interval
in a neighbourhood of the solution. Continuous dependence in
\eqref{eq:isolated-radial} preserves the two strict vacuum
gaps at the cutoffs and changes the mass and energy by
arbitrarily little. This gives smooth shells.
\end{proof}

Start with flat space and take $R=7/4$, $z\uparrow1$. The
limiting mass is $7/9$ and the integrated energy is $7/6$.
Next take $R=14/5$ so that $x\to2/3$, and choose $z$ by
$(1+2z)(2/3)\sqrt{2/7}=1$. This lies strictly in the range of
Lemma~\ref{lem:gas-shell} for all sufficiently close inner
approximations. Taking the two limits successively, the final
mass tends to one and the integrated energy tends to
\[
          \frac76+\frac{14}{5}\left(\frac23-\sqrt{2/7}\right)
                    \in(1.53,1.54).
\]

Fix sufficiently close smooth approximations and fill the
intervening vacuum with an arbitrarily dilute isotropic
population. More precisely, in the unnormalized time coordinate
choose $Y_*$ strictly between $e^{2\mu}$ at the outer edge
of the second shell and its value at a slightly larger radius
below $2.9$. Add $\epsilon \eta(E^2)$, where $\eta$ is smooth,
positive below $Y_*$ and zero at and above it. Integrate the
radial equations again from the same centre. Near zero, with
$s=r^2$, the quotient $m/r^3$ is
\[
    4\pi\int_0^1 u^2\rho(su^2)\ud u,\qquad
    \frac{\ud\mu}{\ud s}
    =\frac{m/r^3+4\pi p}{2(1-2s m/r^3)} .
\]
Here the moments are smooth functions of $\mu$ in the isotropic
core. Substitution of the integral into the second equation
gives a contraction for the integral equation for $\mu$ on a
short interval, uniformly for small $\epsilon$. Differentiation
then gives smoothness in $s$. Ordinary continuous dependence
away from the centre preserves all the strict gaps used for the
two cutoff ansatzes, and $e^{2\mu}$ is strictly increasing for
$r>0$. Thus the full support is a solid ball extending slightly
beyond both shells. The metric is exactly Schwarzschild beyond
it. A common length rescaling by $b$ replaces $f(r,v)$ by
$b^{-2}f(r/b,v)$ and multiplies both masses and radii by $b$.
After normalizing time and making the central body's mass one,
we have
\begin{equation}\label{eq:gas-core}
           R_{\rm c}<2.9,\qquad 1.53<E_{\rm c}<1.54 ,
\end{equation}
where $E_{\rm c}$ denotes its integrated energy.
% File: flyby
\subsection{The incoming and outgoing particles}

We first retain the spherical distribution in the central ball.
We use the local existence, uniqueness and continuation theorems
of Rein and Rendall~\cite[Theorems~3.1 and~3.2, with erratum]{rr}.
They apply to nonnegative, spherically symmetric, compactly
supported $C^1$ data with $2m(r)<r$ for $r>0$. Bounded momentum
support on a finite time interval suffices for continuation.
In addition to \eqref{eq:isolated-radial}, we use
\[
 \lambda_t=-4\pi r e^{\mu+\lambda} j,\qquad
 m_t=-4\pi r^2e^{\mu-\lambda}j .
\]
Along a particle $L$ is constant and
\begin{equation}\label{eq:gas-motion}
 \dot r=e^{\mu-\lambda}\frac wP,\qquad
 \dot w=-\lambda_t w+e^{\mu-\lambda}
     \left(\frac{L}{r^3 P}-\mu_r P\right),\qquad
 P=\sqrt{1+w^2+L/r^2}.
\end{equation}

As long as the new particles stay beyond $r=2.95$, the
central population is unchanged. Indeed, while there is a
vacuum interval at this radius its mass parameter is constant
and the lapse there differs from the Schwarzschild lapse by
a factor depending only on time. Discard the outer particles,
continue this vacuum to infinity and absorb the factor by
a time change. Uniqueness gives the original static ball.
Its edge thus cannot approach the separating radius. This
argument applies first locally and then by continuation.
The only effect on the interior metric is the time factor.

Smoothness for smooth data can also be seen directly here.
In the moving layer we work away from $r=0$ and use
$\pi r^{-2}\ud w\ud L$ in all moment integrals. On each
bounded interval with compact momentum support and a positive
lower bound on $1-2m/r$, the coefficients in
\eqref{eq:gas-motion} involve only moments of $f$ and radial
integrals of those moments, with the displayed formula for
$\lambda_t$. In the local iteration by transport, the $C^1$
norms are bounded for a short time by the scalar inequality
$B'\le C(1+B)^2$ for the running maximum of the iterates'
norms. Given bounds through order $k-1$, $k\ge2$,
differentiating the transport equations $k$ times in $r,w,L$
bounds the $k$th derivatives by their initial bound plus
$C_k$ times the time integral of one plus the largest such
bound for the current and preceding iterates. Indeed the
highest derivative of a coefficient multiplies only a first
derivative of $f$. These estimates hold on a common compact
set containing the supports, enlarged for the short iteration.
Taking finite maxima and applying Gronwall gives uniform
bounds at each order. The iterates converge locally in $C^0$
by the same transport estimate for differences, whose source
is bounded by the previous difference times a uniform $C^1$
bound. Thus their limit is smooth, also in time by the
equations. The same higher derivative estimates for the
solution propagate smoothness across each compact subinterval
of its $C^1$ lifespan. In the static interior the time change
is smooth by the radial lapse equation.

\paragraph{Choice of orbit.}
In the Schwarzschild metric of mass one, choose an unbound
timelike geodesic with its radial minimum at time zero. We want
\[
   r(0)>3,\qquad r(t)<3.02\quad(-22\le t\le0).
\]
To see this, put $d=1/L$ and $u=w/\sqrt L$. The radial
system in $(r,u)$ extends smoothly to $d=0$ near $(3,0)$,
where the limiting system has a stationary point. Choose
$r(0)>3$ sufficiently close to three, $u(0)=0$, then
$d>0$ sufficiently small. The two inequalities follow by
continuous dependence. The squared energy divided by $L$
at rest in the radial direction is
\[
 V_d(r)=(1-2/r)(d+r^{-2}),\qquad
 V_d'(r)=2r^{-4}(dr^2-r+3).
\]
For these choices $V_d'(r(0))<0$ and $V_d(r(0))>d$.
Beyond $r(0)$ the potential first decreases and then
increases to $d$. Thus the orbit escapes in both directions
of time, with $\dot r<0$ for every $t<0$ and limiting
outgoing radial momentum $w_\infty>0$.

At $t=0$ add a smooth nonnegative, nonzero distribution in
$(r,w,L)$, even in $w$, in a small neighbourhood of this
turning datum, of maximum $\epsilon$. Its ADM mass increment
is $O(\epsilon)$, since $m_r$ is given by
\eqref{eq:isolated-radial}. We have $2m<r$ everywhere on the
initial slice. The solution is invariant under reversal of
time and momenta at this stage. On any fixed interval
$[-T,T]$, all the new particles can be kept arbitrarily close
to the chosen radial orbit, including their radial speeds.
Indeed, as long as they remain in a fixed small tube in
$(r,w,L)$ about it, their distribution is at most $\epsilon$
by transport and their moments are $O_T(\epsilon)$. In the
tube, $m,\lambda,\mu,\mu_r,\lambda_t$ differ from the
Schwarzschild values by $O_T(\epsilon)$ by radial integration
and the field equations. Gronwall in \eqref{eq:gas-motion}
and the continuation criterion close this estimate by first
shrinking the initial neighbourhood and then $\epsilon$.

\paragraph{Escape for all later times.}
Here the reference orbit, including its large but finite
angular momentum, is fixed. Choose $S$ sufficiently large and
$T>22$ so the reference orbit is at $3S/2$ at time $T$.
At that time the new particles can be placed in
\[
             S<r<2S,\qquad a<w<b,\qquad 0<L<L_{\max},
\]
where $0<a<w_\infty<b$ and $L_{\max}$ are fixed independently
of $S$. We prove escape without assuming stability of the
static matter.

Write $s=t-T$, $Z=S+s$, $v_r=w/P$. Assume temporarily that
\[
       a/2\le w\le 2b,\qquad
             |r-sv_r|\le K\sqrt Z,\qquad K=8\sqrt S .
\]
The total mass $M=1+O(\epsilon)$ is constant by the equation
for $m_t$ in the exterior vacuum. Since $p\le\rho$,
radial integration gives $|\mu|+|\lambda|\le C/r$ for
$r\ge S$. Hence $c Z\le r\le 2 Z$ in the layer by the
first equation of motion. All constants here may depend on
the fixed orbit and momentum bounds, independently of
$S,K,\epsilon$.

At a given $r$, the range of $v_r$ has length at most
$C K/\sqrt Z$. This follows by subtraction for $s\ge S$
and from $|v_r|\le1$ for $s<S$. The same bound holds
for $w$ since
\[
         w=\frac{v_r\sqrt{1+L/r^2}}{\sqrt{1-v_r^2}}
\]
and $v_r$ is bounded away from one. The momentum volume element
then gives
\[
 \rho+|j|+p\le C\epsilon K Z^{-5/2},\qquad
 |\dot w|+|\dot v_r|\le C Z^{-2}+C\epsilon K Z^{-3/2}.
\]
In particular $|w(s)-w(0)|\le C/S+C\epsilon K/\sqrt S$,
where zero denotes $s=0$. Since
$|\dot r-v_r|\le C/Z$, integration gives
\[
           |r-sv_r|\le 2S+C\log(Z/S)+C\epsilon K\sqrt Z .
\]
Both temporary bounds improve strictly by taking $S$ large
and then $\epsilon$ small. The continuation criterion now
gives the entire future, and time reversal gives the past.

\paragraph{Completeness and visibility.}
The lapse is bounded above and away from zero and
$e^\lambda$ is bounded. The polar levels are Cauchy, since
a causal curve with bounded coordinate time has bounded
spatial speed and admits an endpoint at any finite end of its
time range. Write $\mu_{\rm c}$ for the static lapse logarithm
of the central body continued by the vacuum of mass one.
For any causal geodesic let $P$ denote its positive energy
measured by the slice normal and $w$ its radial momentum.
The geodesic equation gives
\[
 \frac{\ud}{\ud t}\log(e^{\mu_{\rm c}}P)
 =e^{\mu-\lambda}(\mu_{\rm c}'-\mu_r)\frac{w}{P}
                   -\lambda_t\frac{w^2}{P^2}.
\]
The right hand side is zero interior to the moving layer.
In and beyond that layer its absolute value is bounded by
$C Z^{-2}+C\epsilon K Z^{-3/2}$ at late times, with the
same estimate in reversed time. This uses the radial equations
and the moment bound above. The identity holds through the
regular centre by continuity. Thus $P$ stays bounded on each
causal geodesic. As $\ud t/\ud\sigma=e^{-\mu}P$ for an
affine parameter $\sigma$, finite affine endpoints are
excluded by the smooth geodesic equation.

Outgoing radial null rays reach arbitrarily large $r$.
Their coordinate speeds tend to one, whereas all the massive
particles have coordinate speeds bounded away from one.
Each such ray therefore enters the final exterior Schwarzschild
region. This region contains a neighbourhood of every finite
retarded time at future null infinity, giving the usual
smooth null end.

\paragraph{Measuring the contraction.}
Choose an incoming time $t_0<-22$ with reference radius $3.2$.
The support can be made so narrow on $[t_0,-1]$ that all its
moving particles have strictly negative radial speeds bounded
away from zero, are beyond $3.15$ at $t_0$, and are inside
$3.03$ throughout $[-22,-1]$. This follows from the strict
inequalities on the fixed orbit and the finite interval
estimate, with $T>|t_0|$. Their largest radius $R(t)$ is
continuous and strictly decreasing by compactness of the
transported support. On this interval
\[
 E_n(t)=E_{\rm c}+O(\epsilon),\qquad
 E_n'(t)=\int_0^\infty e^{3\lambda}\frac{m m_t}{r^2}\ud r>0 .
\]
The identity follows by differentiating
\eqref{eq:isolated-radial} and integrating the term in
$m_{rt}$ by parts. The strict sign follows from the inward
current. Every enclosure contains the sphere of radius $R(t)$
in its bounded region, allowing contact in the limit.
For a connected enclosing surface the angular projection
therefore has degree one and decreases lengths when the target
sphere has radius $R(t)$. The proof of
Proposition~\ref{prop:sweeps} and comparison with concentric
spheres approaching $R(t)$ give exactly $2\pi R(t)$ for all
four infima. By \eqref{eq:gas-core} these cross $4\pi E_n$
exactly once and remain above $4\pi M$.

Finally take $R_h=3.04$. The entire cylinder at this radius
for $-22\le t\le-1$ is in the exterior Schwarzschild vacuum
of mass $M$. Its available proper time is
$21\sqrt{1-2M/R_h}>\pi R_h$ for $M$ sufficiently close
to one. The turn of Theorem~\ref{thm:turn} works with two
fixed poles and proper circumference $2\pi R_h<4\pi E_n$.
% File: invisible
\subsection{Three axes in the particle density}
\label{sec:gas-three-axes}

We finish the proof of Theorem~\ref{thm:isolated-gas} by varying
the particles in the central ball while leaving the whole
spacetime metric fixed. Number density here means the number
per unit proper volume seen by the normal observers,
$\mathcal N=\int f\ud v$. We arrange
\[
             \mathcal N(r,\omega)=N_0(r)+N_2(r) Q(\omega),
        \qquad \omega\in\Sph ,
\]
where $Q$ is any fixed trace-free quadratic form with three
distinct eigenvalues and $N_2$ is nonzero on an open interval.
There is then no continuous rotational symmetry of the
distribution. The perturbation is even in momentum, so these
observers also measure zero particle current in the ball.

Work in the original static time of the ball. Put
$y=e^{2\mu_{\rm c}(r)}$ and $D(y)=r^2/y$. The function $y$
increases strictly with positive derivative for $0<r<R_{\rm c}$.
Let $J$ be the vector of the three conserved angular momenta,
so that $L=|J|^2$. Both $J$ and $E=e^{\mu_{\rm c}}P$ are
constant on geodesics in this interior even after the time
change used above. Add a small constant multiple of
\[
          h= Q(J) E \sum_{i=0}^2 |J|^{2i} H_i(E^2)
\]
to the distribution. We will take the smooth $H_i$ to vanish
above a common energy square strictly below the cutoff for
the isotropic filling population. The perturbation is then
confined to a compact subset of phase space on which this
population is strictly positive. It extends by zero to the
rest of the spacetime. It solves the Vlasov equation and a
sufficiently small multiplier preserves nonnegativity.

For $0\le i\le2$ write
\[
 a_i=i+\tfrac52,\qquad
 c_i=\int_{-1}^1(1-\zeta^2)^{i+1}\ud\zeta,\qquad
 d_i=\frac{c_i}{2a_i},\qquad
 U_i(y)=d_i\int_y^\infty(u-y)^{a_i} H_i(u)\ud u .
\]
Choose a nonnegative smooth bump $A$ supported in a short
interval strictly between the central and cutoff values of
$y$. Set
\[
            (U_0,U_1,U_2)= A(D^2,-2D,1),
\]
with zero extension. These prescriptions determine suitable
smooth functions $H_i$. Indeed let
\[
 I_\alpha F(y)=\frac{1}{\Gamma(\alpha)}
       \int_y^\infty(u-y)^{\alpha-1}F(u)\ud u,\qquad
 H_i=\frac{(-\partial_y)^{i+4} I_{1/2} U_i}
             {d_i\Gamma(a_i+1)} .
\]
Changing to the variable $u-y$ gives smoothness and commutation
with derivatives. The beta integral gives
$I_\alpha I_\beta=I_{\alpha+\beta}$, proving the formula
since $a_i+1+1/2=i+4$. The $H_i$ vanish above the support of
$A$.

To check the stress tensor write
$v=s(\zeta\omega+\sqrt{1-\zeta^2}\,e)$, with $e$ on the unit
circle perpendicular to $\omega$. Thus
$J=rs\sqrt{1-\zeta^2}\,(\omega\times e)$.
Use $\ud v=s^2\ud s\ud\zeta\ud\phi$ with $\phi$ the angle
of $e$, and $u=y(1+s^2)$. The momentum density vanishes for
$h$ by parity, as do the mixed radial and tangential stresses.
In the radial stress the $\zeta$ integral is
$\int_{-1}^1\zeta^2(1-\zeta^2)^{i+1}\ud\zeta=d_i$.
In the tangential block it is $c_i-d_i$. Hence, apart from
the common factor $r^2/(2y^3)$ and the respective angular
integrals of $Q(\omega\times e)$ and
$Q(\omega\times e)\,e\otimes e$, the two stresses are
\[
        \sum_i D^i U_i,\qquad
        \sum_i (2a_i-1)D^i U_i .
\]
The energy density, with the same factor and the radial
angular integral, is $2\sum_i D^i(a_i U_i-y U_i')$.
All three vanish, since $\sum_i U_i(y) X^i=A(y)(X-D(y))^2$
has a double zero at $X=D(y)$.

The number density must be checked separately. Its angular
integral is $\int Q(\omega\times e)\ud\phi=-\pi Q(\omega)$.
After removing this and the factor $r^2/(2y^{5/2})$, the
remaining coefficient is
\[
       B(y)=\sum_i c_i D(y)^i\int_y^\infty
                    (u-y)^{a_i-1}\sqrt u\,H_i(u)\ud u .
\]
The constant and linear terms of $\sqrt u$ at $y$ give zero
by the same double root. The exact remainder is
\[
 \sqrt u-\sqrt y-\frac{u-y}{2\sqrt y}
   =-\frac{(u-y)^2}{\pi}\int_0^\infty
                   \frac{\sqrt t}{(y+t)^2(u+t)}\ud t .
\]
This follows by expanding $u/(u+t)$ in the integral
$\sqrt u=\pi^{-1}\int_0^\infty u\,t^{-1/2}/(u+t)\ud t$.
For $a>0$, direct integration gives
\[
 \frac{(u-y)^{a+1}}{u+t}=(a+1)\int_y^u
          \frac{(y+t)^{a+1}(u-b)^a}{(b+t)^{a+2}}\ud b .
\]
The integrals converge absolutely. Substituting and changing
the order of integration gives
\[
           B(y)=-\frac2\pi\int_y^\infty A(b)K(y,b)\ud b ,
\]
where $(q_0,q_1,q_2)=(D^2,-2D,1)$ and
\[
 K(y,b)=\int_0^\infty \frac{\sqrt t}{(y+t)^2}
       \sum_i a_i(a_i+1)D(y)^i q_i(b)
           \frac{(y+t)^{a_i+1}}{(b+t)^{a_i+2}}\ud t .
\]
This kernel is continuous locally in the indicated open
interval. On the diagonal it is
$2D(y)^2\int_0^\infty\sqrt t\,(y+t)^{-3}\ud t>0$.
Take $A$ nonzero with support in a sufficiently short interval
about such a point. Then $B$ is strictly negative just below
that support. This proves the claimed three-axis dependence
of the number density with zero change in the stress tensor.
\hfill$\square$
% Keep the space after the closing square at the file boundary.
\null
% File: pair
\section{A geometric choice of time and nonround horizon sections}
\label{sec:pair-extension}

The record of a foliation consists here of its first and second
fundamental forms $\gamma_\Sigma,K_\Sigma$, with points and leaves
identified across the two histories. We may include the density
$T(n,n)$ and momentum $T(n,\cdot)|_{T\Sigma}$, where $n$ is the future
unit normal. We ask whether this information at \emph{all} times,
with a common clock at infinity, determines the existence of a
black region.

We return to the two metrics of Theorem~\ref{thm:long} and the
nonround spheres of Theorem~\ref{thm:leaf}. As in
Section~\ref{sec:histories}, we use
$K_\Sigma=\tfrac12\mathcal L_n\gamma_\Sigma$, reversing the
sign used for $K$ in Section~\ref{sec:gas}.
We first specify a single geometric rule for the leaves. We then
show that the spheres on the late horizon may have positive
nonconstant curvature and no continuous symmetries. The change to
the metric is made in the bulk, including the region where the two
histories disagree about escape.

\subsection{The choice of time}

In the Schwarzschild end use the round spheres of constant time
and radius. Fix a tube of such spheres at any sufficiently large
radius. Send the future inward orthogonal null rays from each cut
up to their first meeting with one another, if they meet. Call the
set of meeting points the centre. Also send out all the future
null rays from each centre event. Off the centre use the nonempty
intersections of these two families of null hypersurfaces as
two-dimensional leaves. We verify this prescription below for
the metrics under consideration. Outside the tube use the end
spheres.

Let $r$ be the area radius of these leaves and put
$f=g(\nabla r,\nabla r)$. For each positive radius take the
infimum $f_-(r)$ and supremum $f_+(r)$ of this scalar over the whole
cylinder of that radius. In the examples the radii where these
differ form a single interval $(r_-,r_+)$. In this band take the
spacelike sections given by the level sets of
\[
             \frac{f-f_-(r)}{f_+(r)-f_-(r)} .
\]
Extend them at both edges by prescribing the following inclination.
Write $s$ for the outward unit vector tangent to the section and
orthogonal to its two-dimensional leaves. With the smooth step
$\chi$ of Section~\ref{sec:dust}, require
\[
 -\frac{n(r)}{s(r)}=
 \begin{cases}
 \sqrt{1-f},&0<r\le r_-,\\
 \bigl(1-\chi\bigl(\frac{r-r_+}{r_-}-\frac14\bigr)\bigr)\sqrt{1-f},&r\ge r_+ .
 \end{cases}
\]
Take the smooth continuation through the centre. This is a fixed
rule, including the choice of transition to static time. It uses
the full history to normalize the scalar in the changing band.
On the part of that band where $f$ depends only on time one may
simply use the levels of $f$. In particular the latter prescription
applies at the late escape threshold.

\begin{theorem}\label{thm:pair-extension}
There are two smooth metrics on $\R\times\R^3$ with a common
Schwarzschild end, satisfying the dominant, weak and strong energy
conditions for $T=\mathsf G/(8\pi)$. Both have a regular centre,
are globally hyperbolic and are causally geodesically complete in
both directions. The geometric rule above recovers a foliation
by complete spacelike Cauchy sections in each metric. The records
agree at all times, normalized by the same Schwarzschild clock.

All events are visible in one metric. In the other all sufficiently
early sections are visible and on all sufficiently late sections
visibility holds precisely for $r>H_{p_0}(t)$, with $2<H_{p_0}(t)<3$.
The frontier sections $r=H_{p_0}(t)$ can have the nonround geometry of
Theorem~\ref{thm:leaf}, with the great circles marked by the directions of
light rays at the centre. In this example every such circle on
every sufficiently late horizon section is strictly shorter than
$4\pi$ times its Hawking mass. The same strict inequality holds
on the corresponding visible spheres in the first metric. More generally, if no
length inequality is required, the frontier metrics can be
$r^2h_1$ for any smooth family $h_u$, $0\le u\le1$, of angular
metrics starting at the unit round metric, each of area $4\pi$ and
sufficiently close to the constant round family in
$C^2([0,1]\times\Sph)$.
\end{theorem}

\begin{proof}
Use the two radial blocks from Theorem~\ref{thm:long}, in its original units.
Thus in polar coordinates
\[
 g=-f(\mu\ud t+A\ud r)^2+2(\mu\ud t+A\ud r)\ud r+r^2 h(r),
 \qquad G=A(2-Af),\qquad z=1-Af .
\]
Here $G\ge1$, $0<f\le1$, $0\le z<1$ and $\mu>0$. Only $\mu$
differs between the two metrics. The radial block has inverse
entries $g^{tt}=-G/\mu^2$, $g^{tr}=z/\mu$, $g^{rr}=f$.

\paragraph{Choice of angular metric.}
For the cap $0\le r\le1$ we use the particular profile of
Section~\ref{sec:leaf-charge}, so that the local flux there can be compared
directly with the global construction. Fix $0<\rho<1/2$ and set
\[
 v=r/\rho,\quad c_v=\chi(100v-81),\qquad
 z^2=\tfrac12\chi(5v-1)\big[v(1-c_v)+c_v\big].
\]
Take $z\ge0$. This is a smooth step from zero to $1/\sqrt2$
because $\sqrt\chi$ is smooth for the exponential cutoff in
Section~\ref{sec:dust}. The derivative of the factor in brackets is
$1-c_v+(1-v)c_v'$, strictly positive throughout the change.
In particular $z$ increases strictly for $1/5<v<0.82$.
Take
\[
 f=1-z^2,\quad G=1,\quad A=1/(1+z),\quad
 \mu=m\lambda\sqrt{d/f}.
\]
On $1\le r\le2$ choose $P=\chi(r-1)$ in Section~\ref{sec:changing-band},
which is allowed by taking $H=1-\sqrt{1-\chi(r-1)}$ there.
The square root is again smooth. Hence this is precisely
the radial profile of Section~\ref{sec:leaf-charge} up to $r=3$.
As in Section~\ref{sec:changing-band}, $m=(1+bp_0)^{-1}$ and $b=1-a$ with
$a=L^{-1/4}$, $L=1+\log(1+e^{\varepsilon t})$ and $d=d_0/L$.
The bright and dim choices are $\lambda=1$ and $\lambda=a$.

Take $h(r)=h_{u(r)}$. Raise $u$ smoothly from zero to one in a
closed subinterval of $(\rho/5,0.82\rho)$ by a fixed profile in
$r/\rho$. Lower it smoothly back to zero in a closed subinterval of
$(4.05,4.1)$. Elsewhere keep it constant. Thus the original flat
central geometry near the axis and the whole distant end are retained.
All bounds below on the permitted size of the angular change can
be chosen independently of $\rho$.
Any sufficiently small smooth perturbation of the round metric
of area $4\pi$ can serve as $h_1$. Interpolate linearly between
the two metrics and rescale each intermediate metric by a
constant to restore the area.

For the assertion about great circles choose
\[
 h_u=k_{\delta u}
   =\frac{(1+\delta u\,\omega_1\omega_2\omega_3)^2}
           {1+\delta^2u^2/105}\,\gamma_{\rm rd}.
\]
Here $\omega$ is a unit vector, $\gamma_{\rm rd}$ is the round
metric and $\delta>0$ is small. This is the conformal metric of
Section~\ref{sec:leaf} before the change of angular coordinates. It has area
$4\pi$ and at $u=1$ has positive nonconstant curvature and no
continuous symmetries by Theorem~\ref{thm:leaf}.

\paragraph{The record and the null rays.}
Section~\ref{sec:matched-forms} applies without change. In particular the first
form is $G\ud r^2+r^2h(r)$ and the angular block of the second
form is $-z\partial_r(r^2h(r))/(2\sqrt G)$. The radial balance
equation is unchanged, including in the cap where $G_t=0$ and
$\mu_r/\mu=-f_r/(2f)$. Thus the second forms agree. The
Gauss and Codazzi equations give equality of the density and
momentum. Each section is complete since $G\ge1$, $h(r)$ is
uniformly equivalent to the round metric and the centre is regular.

The radial projection of a causal curve is causal for the radial
block. A constant angle lifts every radial causal curve, and a
radial null geodesic stays radial since the radial block has no
angular dependence. The radial speeds in time $t$ are
\[
            \frac{\mu f}{1+z},\qquad -\frac{\mu}{A}.
\]
The inner change of scale leaves a uniform lower bound on $f$
in the cap. On each bounded radius interval both speeds have
magnitude bounded below away from zero for $t\le0$, by the
coefficient bounds of Theorem~\ref{thm:long}. Consequently every event
inside the end tube and off the axis lies on an incoming ray from
the tube and an outgoing ray from the centre, as is seen by tracing
each backwards. Every centre event receives the rays of an end
cut. Different angular labels on the same incoming front cannot
meet before reaching the centre, where they all meet. Conversely,
the outgoing rays from each centre event exhaust all its null
directions since the central neighbourhood is flat. Opposite
fronts intersect at most once in the radial plane by the strict
signs of the speeds. Their intersections thus recover exactly
the $(t,r)$ spheres, independently of the end tube chosen. The
area normalization makes $r$ their area radius.

The angular label $\omega$ on each such sphere is the emission
direction in a rest frame of the central observer. Inward light
from the round end cuts gives the same great circles, since both
sets of rays keep their angular labels. Rotating the frame merely
permutes the family. The emission times need not be the same in
the two metrics.

On $1<r<6$ the coefficient $f$ is $F_0(r)+d(t)q_0(r)$ with
$q_0(r)>0$. Indeed $q_0=P$ on $(1,2)$, $q_0=1$ on $[2,5]$
and $q_0=1-\chi(r-5)$ on $(5,6)$. Choose the step defining $P$
strictly increasing in its transition. Elsewhere $f$ is independent
of time. The normalized scalar is precisely $d(t)/d_0$, strictly
decreasing from one to zero. At $r\le1$ and $r\ge6$ the prescribed
inclination equals $z$ of the displayed metric. To see uniqueness,
put $e=\nabla r/\sqrt f$ and let $u_0$ be the future unit normal
to the spheres orthogonal to $e$. The only future unit normal
giving this inclination is
\[
                  n=(u_0-z e)/\sqrt{1-z^2}.
\]
Thus the continued tangent planes are uniquely determined and
agree with those of the given sections $t=\mathrm{const}$.
The sections reach the static end with the common time
normalization of Theorem~\ref{thm:long}. With the angular family constant
and round, the same argument applies to the original pair.

Since $\mu$ is bounded above, the cone inequality gives
$|\dot x|\le C\dot t$ in Cartesian coordinates, by uniform
equivalence of the angular metrics. Thus an inextendible causal
curve traverses all levels of the temporal function $t$, and
global hyperbolicity follows. The radial barrier and the
outward comparison on $r\ge1$ in Theorem~\ref{thm:long} are unchanged.
Inside the cap the outward speed is bounded below by a positive
constant times $a\sqrt d$, whose integral diverges at the future
end. For sufficiently early departures one can cross the cap
before any prescribed early time. This proves the claimed escape
alternatives, including the same threshold $H=H_{p_0}$.

\paragraph{Energy conditions.}
In the cap put $F=\sqrt f$, $\nu=\mu F$ and
$\ud\tau=\nu\ud t-(z/F)\ud r$. This is an exact differential
there. The metric becomes
\[
          -\ud\tau^2+\ud y^2+r^2 h(r),\qquad
          \ud y=\ud r/F .
\]
For a product of this form nonnegative spatial Ricci curvature
suffices for all three energy conditions. Indeed if the Ricci
eigenvalues are $\lambda_i\ge0$, the density in Einstein units is
$\tfrac12\sum_i\lambda_i$ and the pressures are $\lambda_i$
minus this density. With round angles the radial and tangential
Ricci eigenvalues are $-f_r/r$ and $(1-f-rf_r/2)/r^2$.
Both are strictly positive in the closed interval of the inner
angular transition. After rescaling lengths by $\rho$, the spatial
metric on this interval is a small $C^2$ perturbation of a fixed
one, so positivity persists. Where the angular metric is constant
in radius, replace $1$ in the tangential numerator by its Gauss
curvature $k$. After the transition and before $r=0.82\rho$,
$1-f$ has a fixed positive lower bound. From there to $r=1$,
$f=1/2$. These observations prove the cap assertion.

On $1\le r\le4$ the constant angular metric $h_1$ has
$k\ge3/4$, so the estimates of Section~\ref{sec:matched} apply directly.
On $4\le r\le4.1$ the round inequalities of Section~\ref{sec:long} have
uniform upper margins
\[
 f+rf_r<1/2,\qquad rfW+E_{\rm err}<1/2,\qquad
 r^2p_*+E_{\rm err}<1/2 .
\]
Here $E_{\rm err}$ is the uniform error bound of Section~\ref{sec:matched}.
The parameter $\delta$ in $k_\delta$ is independent of the
small parameter fixing $d_0$ and $\varepsilon$ in Section~\ref{sec:long}.
Choose the radial coefficients first.
The profiles can and will be chosen with strict margins in these
inequalities also on the compact limiting parameter range
$0\le d\le d_0$. Where $h$ is constant in radius, changing $k$
slightly from one therefore preserves the inequalities, since of the
coefficients $\rho,\kappa,p_T,\tau$ only $\rho$ changes and $\kappa+p_T\ge0$ is unchanged.

On the closed outer transition interval the bounds are strict
also at the lower end. In fact $f\ge F_0>0$, $W>0$ and
$r^2\kappa\ge rfW$, while $p_T\ge0$. The part of the stress
left after separating the nonnegative null term of Section~\ref{sec:matched}
has density strictly larger than the absolute values of its
three principal pressures, with a uniform gap. Its density plus
the sum of those pressures is $2(\kappa+p_T)$, uniformly positive.
These margins allow even small off-diagonal perturbations.
Indeed write the diagonal part as $(e,p_1,p_2,p_3)$ in an
orthonormal frame. On future causal vectors $(1,x)$ the energy
current has time component exceeding its spatial norm by at
least $e-\max|p_i|$. The trace reversal evaluated on such a
vector is
\[
 \tfrac12(e+\textstyle\sum_i p_i)(1-|x|^2)
                    +\sum_i(e+p_i)x_i^2 .
\]
Both lower bounds are uniformly positive on $|x|\le1$.
On the closed transition interval the radial metric, its inverse
and its derivatives through order two are uniformly bounded in
time. Here $G=1$, $f$ stays away from zero and one and the two
choices of $\mu$ are bounded below. Thus in a finite angular
atlas the change of the Einstein tensor in orthonormal frames
adapted to the same radial plane is uniformly small by its
coordinate formula. Assign the change to the diagonal part
before adding back the old nonnegative null term. This proves
the three energy conditions throughout the outer transition.
Farther out the construction is unchanged.

\paragraph{Geodesic estimates.}
We give details because the angular momentum used in the round
proof need no longer be conserved. Along a future causal geodesic
let primes denote affine derivatives, $w$ the velocity and
$\delta_{\rm g}=-g(w,w)\ge0$. For $r>0$ use the notation of Sections~\ref{sec:round-complete} and~\ref{sec:long},
\[
 F=\sqrt f,\quad \nu=\mu F,\quad j=AF,\quad
 Y=\nu t'+j r',\quad U=Y-r'/F,\quad E=\nu U,\quad T=L^{1/4}.
\]
In this calculation $T$ denotes the time function $L^{1/4}$.
At $r>0$ put $J^2=r^4 h(r)(\omega',\omega')$, and extend by
zero at the centre. We still have
\[
 U^2=(Y-U)^2+\delta_{\rm g}+J^2/r^2,\qquad
 \nu t'=zY+(1-z)U,\qquad 0\le Y\le2U,\qquad U>0 .
\]
In the cap $U=\tau'$ is constant along each passage. Both
$U=\tau'$ and $E=\nu U$ extend smoothly across the flat centre.
The identities involving $Y$ or $r'$ are used only off the centre. With $B=h^{-1}\partial_r h$ the angular
Euler equation gives
\[
       (J^2)'=-r^4(\partial_r h)(\omega',\omega')r' .
\]
Indeed the covariant angular acceleration for the metric frozen
at the current radius is $-2r'\omega'/r-r'B\omega'$.
Near the centre $J^2$ is the usual smooth Cartesian expression.

The time equation of Section~\ref{sec:round-complete} is unchanged, since
$\partial_t h=0$. In particular the energy bounds of Section~\ref{sec:long}
hold. To recall their use, for constants $C,C_1$ we have
\[
     -C L' E\le E'\le -C_1 d' E .
\]
The coefficient estimates entering these inequalities are unchanged
outside the cap and in it $F_t=A_t=0$, $\nu=m\lambda\sqrt d$.
The quantities $E\exp(C L)$ and $E\exp(C_1d)$ are respectively
nondecreasing and nonincreasing. They give an upper bound on
$E$ towards either affine end. Since $\nu^2 t'\le2E$ and
$\nu\ge a\sqrt d/(1+p_0)$, there is no finite past endpoint
with $t\to-\infty$. In the bright metric, and at $r\ge7/2$ in
the dim metric, $\nu\ge\sqrt d/(1+p_0)$ bounds $(\log L)'$
from above on a future tail. Thus only the dim metric with
arbitrarily late visits below $7/2$ could have a finite future
endpoint with $t\to\infty$. Since $r'\le E/\mu$ on $[7/2,4]$
and $\mu$ has a positive lower bound there, any such geodesic
eventually remains below four.

On $1\le r<4$ the angular metric is independent of radius.
Consequently $J^2$ is constant on each excursion in this band
and the radial equation is the same as in Section~\ref{sec:round-complete}. Explicitly
\[
 Y'=-(\nu_r-j_t)FYU/\nu+F_tY^2/(F\nu)+FJ^2/r^3\le J^2 .
\]
Here $\nu_r\ge j_t$ and $F_t\le0$. The smooth comparison
function $\mathcal P$ of Section~\ref{sec:long} obeys on this tail
\[
 \mathcal P\ge T,\quad \mathcal P(t,1)\le C T,\qquad
 \mathcal P'\le
 \begin{cases}
 CY & (1\le r<4),\\
 CU & (r\le1).
 \end{cases}
\]
Indeed $\mathcal P_t\le C_0\nu$, $\mathcal P_r\ge C_0j$ and
$F\mathcal P_r\le C$ outside the cap, where $r'\le FY$.
In the cap $\mathcal P=T+C_2\sqrt{1+r^2}$ and
$\nu t'\le2U$. None of these estimates uses conservation of
$J^2$. If the cap is avoided on a tail, the constant value of
$J^2$ on that tail bounds $Y$ from above on a finite affine
interval, hence bounds $T$.

\paragraph{Changes of angular momentum in the cap.}
We may therefore start a tail of affine length at most one at
a sufficiently late visit to $r\le1$. The annular escape barrier
forces $r<3$ thereafter. On $1<r<3$ the sharper equation and
bound from Section~\ref{sec:long} give
\[
 Y'=\frac{F_t}{Fz}Yt'+FJ^2/r^3,\qquad
 -\frac{F_t}{Fz}\le\frac{L_t}{2L}(1+2d).
\]
In particular $T^2e^{-d}Y$ is nondecreasing there.

In the cap write $\eta$ for a bound on the $C^2$ distance of
the angular family from the round one. The bound
$|\partial_r h|_h\le C\eta/\rho$ holds on the inner transition.
For small $\eta$, $\partial_r(r^2h)$ is positive definite at
every $r>0$ in the cap. In the product coordinates above the
radial geodesic equation is
\[
              y''=\tfrac12\partial_y(r^2h)(\omega',\omega')\ge0 .
\]
At a crossing of the centre the radial speed changes from
inward to outward in the flat neighbourhood. Thus during any one
passage in $r<1$, the radius can first decrease and then increase
but cannot have an interior strict maximum. Its total variation
within the transition interval is at most $2\rho$. The equation
for $J^2$ now shows that on any part of a passage its value can
increase by a factor at most
\[
                         B_0=\exp(2C\eta).
\]
This follows also for zero initial angular momentum by the
differential inequality for $J^2$. Choose $\eta$ small enough
that $B_0\le 2^{1/4}$.

Only passages reaching $r\le\rho$ can change $J^2$.
Consider one such passage beginning at $r=1$, and denote its
entrance into the cap by $i$. Put $D=\delta_{\rm g}+J_i^2$.
If $J_i^2\ge\delta_{\rm g}$ and $J_i^2>0$, conservation down
to $\rho$ and constancy of $U$ give $J_i\le\rho U_i$, hence
\[
              J_i\le U_i/2,\qquad D\le U_i^2/2 .
\]
At $r=1$ the identities are
$Y=U+r'/F$ and $U^2=(r'/F)^2+D$. Thus the entrance is
strictly inward, and
\[
  Y_i=U_i-\sqrt{U_i^2-D}\le\frac{\sqrt D}{1+\sqrt2}.
\]
Except for an initial passage, there is a last exit $o$ from
$r\le1$ before $i$, with $r>1$ on $(o,i)$. The same $D$ applies
there, and $Y_o\ge\sqrt D$. Monotonicity of $T^2e^{-d}Y$ gives
\[
       \frac{T_i^2}{T_o^2}\ge e^{d_i-d_o}\frac{Y_o}{Y_i}
                     \ge e^{-d_0}(1+\sqrt2)>2 .
\]
Consequently the factor $B_0$ is at most $(T_i/T_o)^{1/2}$.
If $J_i^2<\delta_{\rm g}$ the entire passage instead has
$J^2\le B_0\delta_{\rm g}$.

It follows throughout the tail that $J^2\le C\sqrt T$.
Indeed the exterior intervals $(o,i)$ used in this argument
are disjoint. Multiply their bounds since the last passage
entering with $J_i^2<\delta_{\rm g}$, or since the start,
absorbing any initial partial passage into $C$. On every
compact parameter subinterval only finitely many distinct cap
passages can reach $r\le\rho$, by uniform continuity of the
radius. Shallow passages do not change $J^2$, even in case
of accumulating contacts. This justifies the bound up to
each point of the tail.

\paragraph{Excluding a finite future endpoint.}
On any exterior excursion $(o,i)$ ending strictly inward,
$D=\delta_{\rm g}+J^2$ is constant and $D\le C\sqrt{T_o}$.
The inequalities $Y'\le D$ and $\mathcal P'\le CY$ yield
\[
 T_i\le C(T_o+Y_o+D)\le C'(T_o+Y_o).
\]
At the endpoints $D\le Y_o^2$, $Y_i U_i\le D$ and
$T_o^2Y_o\le C T_i^2Y_i$. Since $U_o>0$ we have $Y_o>0$,
hence $Y_i>0$. Using $T_o\ge1$ and
$D\le C T_oY_o$ (split at $Y_o=1$) gives
\[
       T_iD\le C T_o^2Y_o,\qquad
       U_i\le D/Y_i\le C T_i .
\]
At a tangency $U^2=D\le C\sqrt T$. These estimates bound
$U$ by $C T$ on the whole closed cap, including accumulating
crossings. For a point in it take the first earlier or equal
parameter on the closed cap with that same value of $U$.
This exists by compactness. It is the initial parameter, a
tangency or a strict entrance since $U$ is constant in the
open cap. At any point outside, use the last exit and
$Y'\le J^2\le C\sqrt T$ to obtain $Y\le C T$.
Thus $\mathcal P'\le C\mathcal P$ on the entire tail, which
bounds $T$ on a finite interval. This is the desired
contradiction.

Finally on bounded time intervals $E$ controls $t'$ and the
cone bound controls the spatial velocity. Position and velocity
stay in a compact set towards any finite affine endpoint, so
the smooth geodesic equation continues the solution there.
This proves completeness in both directions.
At $2<r<3$ the expansions for $n\pm s$ are
$2(-z\pm1)/(r\sqrt G)$. Their product is $-4d/r^2$,
so the Hawking mass is $r(1-d)/2$. For the chosen conformal
metric the length of every marked great circle is
$2\pi r/\sqrt{1+\delta^2/105}$ by antipodal oddness of the cubic.
Since $d(t)\to0$, this proves the strict comparison at late times.
\end{proof}

\subsection{The mass of a nonround inner leaf}\label{sec:leaf-flux}

Let $X$ be the future vector normal to the two-dimensional leaves,
orthogonal to $\nabla r$, with $g(X,X)=-f$. In the given coordinates
$X=\mu^{-1}\partial_t$. Put
\[
          Q(t,R)=\int_{r\le R}T(n,X)\ud V_\Sigma .
\]
This is a flux of the actual stress tensor. No conservation law
for this current is assumed. The value is determined by the
record with its two-dimensional leaves. Indeed $X=(n+zs)/\sqrt G$
and $s(r)=1/\sqrt G$. The angular block of the second form is
$n(r)\partial_r(r^2h(r))/2$, which determines $n(r)$ and hence
$z=-n(r)/s(r)$. The tensor $\partial_r(r^2h(r))$ is positive definite
by the smallness of the deformation.

We compute the effect of the angular transition. Put
\[
       B=h^{-1}\partial_r h,\qquad c=\tfrac12\operatorname{tr}B,
       \qquad L_r=r^{-1}I+B/2.
\]
Use lower case Latin indices on the radial plane and capitals on
the angular surface. Write $r_i=\partial_i r$ and $m_{AB}=r^2h_{AB}$.
The mixed Christoffel symbols, up to symmetry, are
$\Gamma^A_{iB}=r_i(L_r)^A{}_B$ and
$\Gamma^i_{AB}=-r^i(m L_r)_{AB}$, with the others zero.
Let $\Delta$ denote the correction to the formula with the angular
metric frozen at its value at the radius in question. Then
\begin{align*}
 \Delta\operatorname{Ric}_{ij}
    &=-c(\nabla^2 r)_{ij}
      -\big(\partial_r c+2c/r+\tfrac14\operatorname{tr}(B^2)\big)r_i r_j,\\
 \Delta\operatorname{Ric}^A{}_A
    &=-c\Box_2 r-f\big(\partial_r c+4c/r+c^2\big) .
\end{align*}
Here $\Box_2$ uses the radial metric. Indeed the radial Ricci
tensor is that of the radial metric minus
$\big(\operatorname{tr}(L_r)\nabla^2r+
\operatorname{tr}(\partial_r L_r+L_r^2)\ud r^2\big)$.
The angular Ricci endomorphism is the intrinsic one minus
$\big((\Box_2 r)L_r+f(\partial_r L_r+\operatorname{tr}(L_r)L_r)\big)$.
Taking the indicated traces gives the formulas.

Write $\ud A_h$ for the area element of $h$. Then
$\partial_r\ud A_h=c\ud A_h$. The area $4\pi$ is constant,
so $\int c\ud A_h=0$ and
$\int\partial_r c\ud A_h=-\int c^2\ud A_h$.
Using $X(r)=0$, $g(n,X)=-1/\sqrt G$ and taking the radial
and angular traces above, we obtain
\[
 \int_{\Sph}\Delta\mathsf G(n,X)\ud A_h
   =-\frac f{8\sqrt G}\int_{\Sph}
          \big(\operatorname{tr}(B^2)-(\operatorname{tr}B)^2\big)\ud A_h .
\]
The frozen expression is $(k-f-r f_r)/(r^2\sqrt G)$ by
Section~\ref{sec:matched}. With the slice volume element
$\sqrt G\,r^2\ud r\ud A_h$, Gauss--Bonnet on each leaf now gives
\[
 Q(t,R)=\frac{R}{2}(1-f(t,R))
     -\frac1{64\pi}\int_0^R\int_{\Sph}
          r^2 f\big(\operatorname{tr}(B^2)-(\operatorname{tr}B)^2\big)
                                                \ud A_h\ud r .
\]
In particular a family with fixed area form gives exactly the
shear subtraction of Section~\ref{sec:leaf-charge}.

At $2<R<3$ the first term is the Hawking mass $m_H=R(1-d)/2$.
The two null expansions have opposite signs even on the late
event horizon. For the conformal family $k_{\delta u}$
the endomorphism $B$ is a scalar matrix, so
$\operatorname{tr}(B^2)-(\operatorname{tr}B)^2\le0$.
Writing $\ell$ for the common great circle length, we obtain
for all sufficiently late times, uniformly over $2<R<3$,
\[
                 \ell<4\pi m_H\le4\pi Q(t,R).
\]
For the fixed-area-form family of Theorem~\ref{thm:leaf} take $u=W(r/\rho)$
on the ball, with $W$ the step on $[1/2,4/5]$ of Section~\ref{sec:leaf-charge}.
In this case $\operatorname{tr}B=0$ and
$\operatorname{tr}(B^2)=|\partial_r h|_h^2$. Both radial and
angular profiles now agree with that section. Its $Q$ is
therefore the integral of $T(n,X)$ in both global metrics.
For the marking of Theorem~\ref{thm:leaf} the same strict comparison with
both masses follows by taking $\rho$ small. The substitution $r=\rho v$
in the inner transition gives $0\le m_H-Q\le C\delta^2\rho$.
Choose $2C\rho<1/(4\cdot105)$ and then take
$d\le\delta^2/(8\cdot105)$. With $\xi=\delta^2/105$ this yields
$2Q/R\ge 1-\xi/4>(1+\xi)^{-1/2}$ for small $\delta$.

These comparisons hold in both metrics, including at the same
numerical radius as the dim horizon. The corresponding bright
leaf is entirely visible. Twice the intrinsic diameter is at most
$\ell$, since any two points belong to a marked great circle and
one of its two arcs has length at most $\ell/2$. For any base
point the pencil of great circles through its preimage gives a
continuous covering family of based loops of length $\ell$.
Thus the same upper bound holds for the based width allowing
overlaps. The ball contains only part of the source. These
arguments give no uniform bound of $\ell$ on the images of
all small circles or on circles in an independently prescribed
rigid frame.

\paragraph{Small circles in the same sky.}
For the conformal metric $R^2k_\delta$ with the marking by emission
directions, some plane sections are longer than $2\pi R$ even
though every great circle is shorter. Let $v$ be a unit vector
and cut the sky by $v\cdot\omega=s$, $|s|<1$. The length is
\[
 L(v,s)=\frac{2\pi R\sqrt{1-s^2}}{\sqrt{1+\delta^2/105}}
 \left(1+\delta v_1v_2v_3\,\frac{5s^3-3s}{2}\right).
\]
Indeed write $\omega=sv+\sqrt{1-s^2}\,w$ with $w$ running uniformly
around the unit circle in $v^\perp$. Odd moments of $w$ vanish,
and the average of $w_iw_j$ for $i\ne j$ is $-v_iv_j/2$.
Thus the average of $\omega_1\omega_2\omega_3$ is
$v_1v_2v_3(s^3-3s(1-s^2)/2)$. Integrating the conformal length
factor gives the formula.

Choose $v=(1,1,1)/\sqrt3$ and $s=-\delta/(2\sqrt3)$. With
$x=\delta^2$ we obtain
\[
 \left(\frac{L(v,s)}{2\pi R}\right)^2
   =\frac{(1-x/12)(1+x/12-5x^2/432)^2}{1+x/105}>1
       \qquad (0<x\le1).
\]
In fact the squared factor in the numerator is at least
$(1+x/16)^2\ge1+x/8$, and
$(1-x/12)(1+x/8)\ge1+x/32$.
In particular on the leaves $2<R<3$ this circle also exceeds
$4\pi m_H$. This concerns the fixed optical marking. It gives
no lower bound of $2\pi R$ for the infimum over all markings,
and a plane section of the observer's sky need not be a rigid
circle on the measuring surface.

% File: flux
\subsection{A turn measured against the interior flux}

The extra term in $Q$ can be used in two ways. A deformation
confined to the centre leaves the measuring sphere exactly round.
A deformation that persists out to that sphere allows a comparison
with \emph{all} plane sections in the optical marking.

\begin{corollary}\label{cor:flux}
In the pair of Theorem~\ref{thm:pair-extension} one can arrange
either of the following conclusions.
\begin{enumerate}
\item For any fixed $2<R<3$, the tube $r=R$ is round and admits
a rigid timelike half-turn with two fixed material poles at
arbitrarily late times. Throughout the turn
\[
                        4\pi m_H<2\pi R<4\pi Q(t,R).
\]
The two late tubes are intrinsically isometric in their own
proper times. All events of the experiment are visible in one
spacetime and none are visible in the other.
\item The spheres $2<R<3$ have the nonround metric $R^2 k_\delta$
and every plane section in the optical marking has length less
than $4\pi Q(t,R)$ at all sufficiently late times. Some plane
sections exceed $4\pi m_H$. One can also arrange a timelike
turn of proper circumference less than $4\pi Q$ on these
nonround tubes, allowing material to slide along the loop.
\end{enumerate}
In both cases $Q$ is integrated only over the ball bounded by
the measuring sphere. The test ring moves through matter,
and matter is present outside the ball as well.
\end{corollary}

\begin{proof}
Write $h=k_{\delta u(r)}=\Lambda^2\gamma_{\rm rd}$ in the cap
and $P=\omega_1\omega_2\omega_3$. Then
$B=2(\partial_r\log\Lambda)I$ and
\[
 \partial_r\Lambda
       =\frac{\delta u'(P-\delta u/105)}
                    {(1+\delta^2u^2/105)^{3/2}} .
\]
Using $\operatorname{avg}P=0$ and $\operatorname{avg}P^2=1/105$
in the flux formula, for $2<R<3$ we find
\begin{equation}\label{eq:positive-excess}
 Q(t,R)-m_H(t,R)
 =\frac{\delta^2}{210}\int_0^1
         \frac{r^2 f(r)u'(r)^2}{(1+\delta^2 u(r)^2/105)^2}\ud r .
\end{equation}
Here $u$ is constant from the end of the inner transition to
the measuring sphere. In particular the excess is independent
of both $R$ and $t$.

For the first assertion take a smooth nonzero bump $0\le u\le1$
supported strictly inside $(\rho/4,\rho/2)$ and set $u=0$
elsewhere. The proof of Theorem~\ref{thm:pair-extension} still
applies. Indeed the change of angular metric takes place where
both spatial Ricci eigenvalues of the round cap are strictly
positive. The control of $J^2$ used only a bound on
$|\partial_rh|_h$ in this interval. Both requirements hold
on decreasing $\delta$ after fixing the bump. The positive
constant in \eqref{eq:positive-excess} eventually exceeds
$Rd(t)/2$. This gives the two strict inequalities.

The induced metric of the tube is $-\ud s^2+R^2\ud\omega^2$
with $\ud s=m\lambda\sqrt d\ud t$. In both metrics $s$ is
unbounded above, since $m\ge1/(1+p_0)$, $\lambda\ge L^{-1/4}$
and $L$ grows at most linearly. We may start both clocks at
zero at the same late section. This identifies the future
parts of the tubes isometrically and gives ample time for the
turn of Theorem~\ref{thm:turn}. In the dim metric $H_{p_0}(t)$
increases to three by the integral formula of Section~\ref{sec:changing-band}. Choose the starting time with $H_{p_0}(t)>R$.
The whole turn is then in the black region. The identification
by proper time need not preserve the time assigned from infinity.

For the second assertion let $u$ rise from zero to one in a
short interval strictly inside $(\rho/4,\rho/2)$ and return
to zero only in the outer transition, as in the theorem.
Fix $\rho$ first. The coefficient of $\delta^2$ in
\eqref{eq:positive-excess} can be made greater than $1/8$
uniformly for $0<\delta\le1$. Indeed $r^2f$ has a positive
lower bound on the chosen interval and the integral of $u'^2$
is at least the reciprocal of its length. Fix this profile,
then choose $\delta$ small enough for the energy and geodesic
estimates. Their constants may depend on the profile.

The plane-section formula and $|v_1v_2v_3|\le1/(3\sqrt3)$ give
\[
 \frac{L(v,s)}{2\pi R}
 \le\sqrt{1-s^2}\left(1+\frac{\delta|s|}{2\sqrt3}\right)
 \le 1-\frac{s^2}{2}+\frac{\delta|s|}{2\sqrt3}
 \le 1+\frac{\delta^2}{24}.
\]
On taking $d<\delta^2/24$ we have
$2Q/R>1-d+\delta^2/12>1+\delta^2/24$. This proves the
strict upper bound, while the example of a small circle in
the preceding subsection gives the other inequality.

For the material turn on a nonround tube we keep a fixed positive
margin by combining the two profiles. In place of $\delta u$ use
a small fixed bump followed by a rise to $\delta$ in a disjoint
interval of the same cap band. Return to zero only in the outer
transition. The calculation of \eqref{eq:positive-excess}
applies with the derivative of this combined amplitude in the
numerator. Hence the bump contributes a fixed $c_*>0$ to the
excess, independently of $\delta$. For $d<c_*/3$ we have
$2Q/R>1+c_*/3$. Fix $2\pi<L_*<2\pi(1+c_*/3)$, then decrease
$\delta>0$ so that $\delta^2/24<c_*/3$ and the next construction
applies.

In proper time divided by $R$, with lengths divided by $R$,
the tube has metric $-\ud s_*^2+k_\delta$. It is isometric
to the cylinder $y=1$ in the auxiliary metric
$-\ud s_*^2+\ud y^2+y^2 k_\delta$, which is close to Minkowski
in $C^2$ near the cylinder. Apply Theorem~\ref{thm:nearly-flat-turn}
there with $L=L_*$. The isometry transfers the ring and its
local rest lengths, since both timelikeness and rigidity are
determined by the metric of the world sheet. Its proper
circumference is $L_*R<4\pi Q$ throughout the turn.
\end{proof}

\subsection{What the record can decide}

The records even determine the same closed matter support.
Under the dominant energy condition, $T(n,n)=0$ implies
$T=0$. Indeed the causal energy current at $n$ must vanish
by orthogonality to $n$. Applying the condition to $n\pm\epsilon v$
for small $\epsilon$ then shows that the current vanishes for
every spatial $v$. Moreover both null expansions on any
two-sided surface in a section are fixed by the two forms.

Any test depending only on the common record, even one optimizing
over all compact regions and all shapes on every chosen section,
has the same answer for the two metrics. The same is true if
the test uses the recovered two-dimensional leaves, $f$, the
normal projections above or the common mass at infinity.
In particular no such test is both necessary and sufficient for
nonemptiness of the black region on this class. Even at a
specified event of the common record, the truth of visibility
can differ. This argument does not exclude other one-sided criteria.
Nor does it address measurements requiring the interior lapse,
the full spatial stresses, a prescribed common matter evolution,
or a different synchronization procedure.
% File: conclusion
\section{The choice of measurement}\label{sec:measurement-choice}

In Theorems~\ref{thm:unified} and~\ref{thm:out} we can take
the same ADM mass $M=1/512$. In the expanding example the infimum over slices of the
marked circumference is zero, although the infimum over enclosing
surfaces on any one admissible slice is strictly positive.
In the collapsing example we can first fix $D>0$ and then choose
the delay so that even the infimum over all the admissible maximal
slices exceeds $DM$. Increasing $D$ may require changing the solution.
On the later slice of the collapsing solution the outermost marginal
sphere has circumference $4\pi M$. Thus the requirement on the slice
matters even for a spherically symmetric body.

The freely chosen graphs in Theorem~\ref{thm:out} all meet each
particle at the same event. The marked circles are images of
plane sections under a common diffeomorphism. They need not be
circles in a prescribed physical frame. Theorem~\ref{thm:unified}
concerns global maximal slices with a fixed asymptotic rest frame.
It gives no lower bound for all spacelike slices. The turn of a material
ring imposes a further restriction on the experiment.

\paragraph{Time for a turn.}
An upper bound on the time allowed for a turn changes what one
can infer even in spherical symmetry. In Theorem~\ref{thm:turn}
the limiting circumference $4\pi M$ cannot be attained. If one
allows any factor greater than one there is time for the turn
after the edge passes inside the horizon. Requiring a signal from
the hoop to reach the edge before that passage excludes even those
larger hoops in the centred experiment. The strict lower bound
alone gives no obstruction to a conjecture stated with an
unspecified numerical tolerance.

\paragraph{Compression in every direction.}
In Theorem~\ref{thm:neutral-body} the energy flow contracts in
all directions, the lengths across the body pass below four
times its integrated energy and a rigid hoop turns outside it.
All the matter is inside and every event can signal to infinity.
The same comparison holds for the conserved current
normalized by the initial energy. On the nonround material
boundary the circumferences of Proposition~\ref{prop:material-boundary}
pass through $4\pi$ times the Liu--Yau mass. No change of the
visibility of the body accompanies this crossing.
Theorem~\ref{thm:long-core} allows arbitrarily small ratios to
integrated energy if we admit radial tension. There the distance
to the centre is large.

These examples use stresses determined from the metric.
With a fixed matter law, Theorem~\ref{thm:gas} gives a triaxial
Einstein--Vlasov gas whose widths all decrease through $4M$.
Here $M$ is the ADM mass, and most of it comes from distant
vacuum data. Corollaries~\ref{cor:same-near} and~\ref{cor:assigned}
show how to vary it while keeping the local experiment fixed.
In Corollary~\ref{cor:gas-shapes} even the infima over
enclosing surfaces decrease through any prescribed multiple
of this total mass, with the data chosen for that multiple.

\paragraph{The gas in isolation.}
In Theorem~\ref{thm:age} we remove the distant data.
Even the lengths through the centre pass below $4M$ if we
measure at equal ages of freely falling clocks launched from
the centre. The enclosing surfaces remain large.
Proposition~\ref{prop:clock-price} quantifies how sharply the
measuring slices must bend. In Theorem~\ref{thm:isolated-gas}
the matter is already in a strong field. Here a rigid hoop
is short compared with the integrated energy and long compared
with the ADM mass. The outer layer moves inwards around a
static core. The number density has three axes, while the
stress tensor and outer boundary are spherical.

These examples leave open whether an isolated triaxial gas
compressed inside a short enclosing hoop measured against
its own gravitational mass must form a black hole.

\paragraph{A rigid circular hoop.}
For a centred ring turning about a diameter at fixed radius,
Theorem~\ref{thm:matching-tube} gives an obstruction independent
of a numerical tolerance. Each such turn outside the dust
can be reproduced with the same tube metric and cut data around
a visible charged body. For $R>25M/12$ a neutral visible body
can reproduce the whole local spacetime experiment. The first
comparison allows an exterior electric field. The second keeps
the ADM mass fixed but leaves a gap close to $2M$.
Proposition~\ref{prop:force} gives the sharp acceleration
bound for turns starting and ending at rest near this limit.
Corollary~\ref{cor:fill} restricts the possible interiors if
the static clocks on the tube extend to a maximal foliation.

\paragraph{Arbitrary shapes.}
In the first neutral example, minimizing over all enclosing
surfaces and allowing several loops in a level set still gives
a unique crossing for each of the three material measures
in Proposition~\ref{prop:sweeps}. None of these infima crosses
the ADM bound. The slices themselves are determined by the
zero shear condition of Proposition~\ref{prop:umbilic}.

Theorem~\ref{thm:pair-extension} concerns the information
available to a test. Optimizing over shapes cannot distinguish the
two histories if only their common records are used. The choice of
slices in that example is geometric and uses the whole history.
Even the late timelike tubes of Corollary~\ref{cor:flux} have
the same intrinsic geometry when compared in their own proper
times, despite the different visibility of every point on them.
The example leaves open tests with other clocks, further spacetime
measurements or a fixed evolution law for the full source.
It also leaves open sufficient conditions for formation that are
not intended to be necessary.
% File: scope
\clearpage
\section{Scope of the Lean verification}\label{sec:scope}

\topic{The dust counterexamples}
Lean verifies the two counterexamples for spacelike slices
(Theorems~\ref{thm:unified} and~\ref{thm:out}), including formation
and escape in the respective models, the quantitative bounds on
the enclosing surfaces and the distinction between ordinary and
marked circles in Theorem~\ref{thm:outfixed}. For the local masses
Corollary~\ref{cor:four-refined} improves the coefficient $30.4$ of
Theorem~\ref{thm:four} to $2000/57$. The restriction on $m$ and
the lower bound $C\ge C_{\min}$ are essential to the statement.

\topic{Time symmetry and slices through a given event}
The formal results include the static charged solution
of Theorem~\ref{thm:charged}, the neutral initial data of
Theorem~\ref{thm:neutral} and the bounds through each material
event in Theorem~\ref{thm:dust}. In Theorem~\ref{thm:neutral}
the exclusion of marginal surfaces holds on the initial slice.

\topic{Identical slice records}
In each of Theorems~\ref{thm:histories} and~\ref{thm:long}
two metrics give identical slice records but have different black
regions. The formal proofs cover both pairs. The metrics in
Theorem~\ref{thm:long} satisfy
the dominant, weak and strong energy conditions. The spatial
stresses may differ, and we do not prescribe a common matter law.
For the nonround leaves in Section~\ref{sec:leaf} the equal
lengths, area comparison and shear estimate are proved separately.
The shear integral defines the charge in that estimate. The formal
proof does not identify this charge with a stress-energy flux
or construct the corresponding pair of nonround spacetimes.

\topic{The contracting gas in Theorem~\ref{thm:incoming}}
Lean verifies the construction of the initial data, the constraints,
the charges and the initial inward motion. For a given smooth
metric uniformly close to Minkowski space we solve the transport
equation. Two coupled solutions in this class with
the prescribed harmonic initial data agree in both the metric
and the particle distribution.

For a coupled solution satisfying the stated estimates we prove
that the support contracts on a common time interval and that
the enclosing curves can be made arbitrarily short. For this
same solution the formal proof gives the ADM limits, the outward
expansion comparison, causal geodesic completeness and access
from every event to an embedded null end where the rescaled
metric has a continuous limit. The measuring sections move
with unit normal speed initially near the gas. The separate
calculation for sections of constant Gaussian time is given in
Section~\ref{sec:incoming} and has not been formalized.

\topic{Existence and decay}
Section~\ref{sec:gas-evolution} uses local existence and adapts
the stability argument of Lindblad and Taylor. These steps,
including continuation, are given only on paper. The formal proof does not
construct the coupled evolution from these data or establish
\eqref{eq:commuted-gas} for it in both time directions. It proves
an equivalent criterion for existence with those bounds in terms
of smooth approximations on bounded regions. The formal proof leaves
the existence of these approximations open. In a
separate example the transported gas and the metric satisfy the
Einstein equations to every order in time at the initial slice.
At every nonzero time the equations fail sufficiently far out.

\clearpage
\topic{Other limits of the formal proofs}
The first-arrival argument for a null geodesic in
Section~\ref{sec:wave} goes beyond the causal access proved
formally. In the alternative proof of the Hawking mass estimate,
the change of variables up to the cut locus is a hypothesis.
The chord estimate used for Corollary~\ref{cor:four-refined}
avoids it.

The extension results use the specified causal, chart
and lifting hypotheses. For the expanding model the application
of the Avez--Seifert theorem in a smooth globally hyperbolic
extension and the separation of the original null boundary from
added spacetime points are written arguments. The extension
criterion in Section~\ref{sec:extension} concerns only the class
defined there. The local version of Proposition~\ref{prop:collar}
uses compactness on the closed band. The formal comparison
assumes the initial conformal identity throughout its chart.

\topic{Physical hoops and nonround spacetimes}
The results from Theorem~\ref{thm:turn} through
Corollary~\ref{cor:flux} have written proofs only.

\par\addvspace{10pt}
\begingroup
\small
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.28}
\noindent
\begin{tabular}{@{}p{.14\linewidth}p{.15\linewidth}p{\dimexpr.71\linewidth-4\tabcolsep\relax}@{}}
\toprule
{\color{ink}\bfseries Section} & {\color{ink}\bfseries Results} & {\color{ink}\bfseries Arguments not verified in Lean}\\
\midrule
\ref{sec:turn} & \ref{thm:turn}--\ref{prop:force} &
Rigid turns in the dust exterior, including the time available for a turn and the acceleration bound.\\
\addlinespace[3pt]
\ref{sec:charged}--\ref{sec:neutral-body} & \ref{thm:charge-motion}--\ref{thm:neutral-body} &
The moving charged and neutral bodies, their contraction and the turns in their exteriors.\\
\addlinespace[3pt]
\ref{sec:localmass}--\ref{sec:long-core} & \ref{cor:by}--\ref{prop:umbilic} &
Surface masses, arbitrary enclosures, comparisons on a common tube, restrictions on the interior, radial tension and the choice of observers.\\
\addlinespace[3pt]
\ref{sec:gas} & \ref{thm:gas}--\ref{cor:gas-shapes} &
The distant vacuum perturbation, its contribution to the ADM mass and the evolution of the gas on two length scales.\\
\addlinespace[3pt]
\ref{sec:clocks} & \ref{thm:age}--\ref{prop:clock-price} &
Widths measured by freely falling clocks, the area of enclosing surfaces and the required curvature of the slices.\\
\addlinespace[3pt]
\ref{sec:isolated-gas} & \ref{thm:isolated-gas}--\ref{lem:gas-shell} &
The isolated gas with a static core, the moving outer layer and the comparison of integrated energy with ADM mass.\\
\addlinespace[3pt]
\ref{sec:pair-extension} & \ref{thm:pair-extension}--\ref{cor:flux} &
The geometric choice of time, the nonround spacetime pair and the interpretation of the charge as a flux.\\
\bottomrule
\end{tabular}\par
\endgroup
\addvspace{10pt}
\noindent
The three gas constructions in Sections~\ref{sec:gas}--\ref{sec:isolated-gas}
use different data from Theorem~\ref{thm:incoming}. Their evolution
arguments are separate from the conditional proof of contraction
and escape for that theorem.

\topic{Sources for the formal proofs}
The Schwarzschild calculation and the integration formulas used for
particle moments and energy estimates adapt parts of OpenAI's
library~\cite{oai}. The calculations for the static lapse and for
proportionality of metrics with the same null cones were suggested
by examples in~\cite{grqc}.

\topic{Use of AI tools}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from
GPT-6.3 Astra. The author is responsible for the content.
% File: references
\begingroup\small
\clearpage
\phantomsection\label{sec:references}
\pdfbookmark[1]{References}{bibliography}

\endgroup
\end{document}